\documentclass[10pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,mathtools,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\N}{\mathbf N}
\newcommand{\Z}{\mathbf Z}
\newcommand{\E}{\mathbb E}

\newcommand{\ud}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\Norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\pair}{\langle}{\rangle}
\def\avint{\mathop{\mathchoice
  {\,\rlap{\raise.15em\hbox{$\scriptstyle-$}}\!\!\int}%
  {\rlap{\hbox{$\scriptscriptstyle-$}}\!\int}%
  {\rlap{\hbox{$\scriptscriptstyle-$}}\!\int}%
  {\rlap{\hbox{$\scriptscriptstyle-$}}\!\int}}\nolimits}
\DeclareMathOperator{\supp}{supp}
\title[Extrapolation for multilinear matrix weights]{Extrapolation for multilinear matrix weights, directional Banach function spaces and applications}

\author[S. Kakaroumpas]{Spyridon Kakaroumpas}
\address{Institut f\"{u}r Mathematik, Julius-Maximilians-Universit\"{a}t W\"{u}rzburg, Emil-Fischer-Str. 41, 97074 W\"{u}rzburg, Germany}
\email{spyridon.kakaroumpas@uni-wuerzburg.de}

\author[S. Lappas]{Stefanos Lappas}
\address{Mathematisches Institut, Rheinische Friedrich-Wilhelms-Universit\"{a}t Bonn, Endenicher Allee 60, 53115 Bonn, Germany}
\email{lappas@math.uni-bonn.de; vlappas@hotmail.com}

\author[Z. Nieraeth]{Zoe Nieraeth}
\address{Instituto de Matem\'{a}ticas de la Universidad de Sevilla (IMUS), Edificio Celestino Mutis, Avenida Reina Mercedes s/n, 41012 Sevilla, Spain}
\email{zoe.nieraeth@gmail.com}


\begin{document}
\begin{abstract}
We prove extrapolation theorems for $m$-tuples of matrix weights that satisfy a joint Muckenhoupt condition in a limited range. For matrix weighted Lebesgue spaces we cover all exponents, including the endpoints, and we find the best possible power of the weight constant, which can be larger than for scalar weights. There is also an off-diagonal version. We then consider directional Banach function spaces, such as matrix weighted Lorentz, variable Lebesgue and Morrey spaces, and a class of quasi-Banach spaces. One can extrapolate to these spaces if one multilinear maximal function is bounded, and except for endpoint exponents this condition is necessary. For Banach spaces in the full range it is equivalent to the boundedness of a single non-degenerate multilinear Calder\'{o}n--Zygmund operator. We also find the best power for the multilinear maximal operator, which answers a question of the first and the third author, and for multilinear Calder\'{o}n--Zygmund operators. If all matrices have size at least two, then the sharp bound for scalar weights remains true for all Calder\'{o}n--Zygmund operators if and only if the target exponent is at most one. So an analogue of the matrix $A_2$ conjecture, which was disproved by Domelevo, Petermichl, Treil and Volberg, is true for multilinear operators in this range. For the Ahlfors--Beurling operator the matrix $A_p$ conjecture is false for matrices of size at least three, by a theorem of Bu, Yang and Yuan. Using an estimate of Domelevo and Petermichl, we show that for size two it is true up to a logarithmic factor, and for $p=2$ we find the exact order of this factor.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}
\label{s:intro}

\subsection{Background}
Extrapolation turns a weighted estimate for one choice of exponents into weighted estimates for a whole range of them. The method goes back to Rubio de Francia \cite{RdF}, and it exists by now in many versions. Two of them are relevant for us. The first one was proved in \cite{Nie1}. It concerns $m$-tuples of scalar weights that satisfy a joint Muckenhoupt condition with a lower and an upper restriction on the exponents, it allows infinite exponents, and it keeps track of the constants. The first theorem of this kind, for finite exponents, is due to Li, Martell and Ombrosi \cite{LMO}. In the second one the weighted Lebesgue spaces are replaced by Banach function spaces; for earlier results of this type see \cite{CGMP}. Here Cao \cite{Cao} proved a multilinear theorem in which the only hypothesis on the spaces is the boundedness of one multilinear maximal operator that involves all of them. This confirmed a conjecture from \cite{NieQ}.

For matrix weights, whose theory began with the work of Nazarov, Treil and Volberg \cite{NT,Vol}, extrapolation was an open problem for a long time. It was solved by Bownik and Cruz-Uribe \cite{BCU}, who also obtained the sharp dependence on the weight constant; see \cite{CUS,CUS2,Wat} for off-diagonal versions, \cite{KNV} for a limited range version, \cite{HY} for a version in a noncommutative setting, and the appendix of \cite{KSG} for the details in the case of complex vectors. In \cite{Nie} the theorem was extended to \emph{directional Banach function spaces}. These are spaces of $\C^n$-valued functions that contain the matrix weighted Lebesgue spaces in the same way as Banach function spaces contain the weighted Lebesgue spaces. Apart from an application in \cite{Wat}, to which we return below, these results are linear. A theory of $m$-tuples of matrix weights was developed in \cite{KN}. There, the weights $W_1,\ldots,W_m$ act on different spaces $\mathbf{C}^{n_1},\ldots,\mathbf{C}^{n_m}$, and their tensor product takes the role of the product weight.

In this paper we prove the extrapolation theorems that belong to this setting, first for matrix weighted Lebesgue spaces, with the best possible power of the weight constant, and then for directional Banach function spaces. For the smaller class of $m$-tuples whose weights satisfy separate Muckenhoupt conditions, an extrapolation theorem for Lebesgue spaces is also proved in \cite[Corollary 6.7]{Wat}, for more general families of sets than cubes.

\subsection{Matrix weighted Lebesgue spaces}
\label{ss:main}
We work in $\mathbf{R}^d$ with the Lebesgue measure and denote by $|E|$ the measure of a measurable set $E\subseteq\mathbf{R}^d$. If $0<|E|<\infty$, we write
\begin{equation*}
\langle f\rangle_{p,E}:=\bigg(\frac{1}{|E|}\int_E|f|^p\,\mathrm{d}x\bigg)^{\frac1p}
\end{equation*}
for $0<p<\infty$, and $\langle f\rangle_{\infty,E}:=\operatorname{ess\,sup}_{x\in E}|f(x)|$. We always set $\frac1\infty:=0$, and exponents of the form $\frac10$ are understood as $\infty$. By $|\cdot|$ we also denote the norm of a finite dimensional Hilbert space, and by $\|\cdot\|$ the norm of a linear operator between such spaces. The inner products $\langle\cdot,\cdot\rangle$ on $\mathbf{C}^n$ and on tensor products of such spaces are the standard ones, linear in the first variable. We also write $\avint_Ef$ and $\langle f\rangle_E$ for the average $\frac1{|E|}\int_Ef$ of a function with real, complex, vector or matrix values, and $p'$ is the conjugate exponent of $p\in[1,\infty]$.

A \emph{matrix weight} is a measurable function $W$ on $\mathbf{R}^d$ whose values are, almost everywhere, positive definite Hermitian matrices in $\mathbf{C}^{n\times n}$ for some $n\in\mathbf{N}$. For $p\in(0,\infty]$ and a measurable function $f:\mathbf{R}^d\to\mathbf{C}^n$ we set
\begin{equation*}
\|f\|_{L^p_{W}}:=\big\||Wf|\big\|_{L^p(\mathbf{R}^d)}.
\end{equation*}
Let $m\in\mathbf{N}$, let $n_1,\ldots,n_m\in\mathbf{N}$, and let $\vec{W}=(W_1,\ldots,W_m)$ be an $m$-tuple of matrix weights, where $W_j$ takes values in $\mathbf{C}^{n_j\times n_j}$. We write
\begin{equation*}
\mathbf{W}(x):=\bigotimes_{j=1}^mW_j(x),
\end{equation*}
which is a matrix weight acting on $\bigotimes_{j=1}^m\mathbf{C}^{n_j}$.

For $r_1,\ldots,r_m\in(0,\infty)$, $s\in(0,\infty]$ and $p_1,\ldots,p_m\in(0,\infty]$ we write $\vec{r}=(r_1,\ldots,r_m)$, $\vec{p}=(p_1,\ldots,p_m)$ and
\begin{equation*}
\frac1p:=\sum_{j=1}^m\frac1{p_j},\qquad\frac1r:=\sum_{j=1}^m\frac1{r_j}.
\end{equation*}
As in \cite{Nie1}, $(\vec{r},s)\leq\vec{p}$ means that $r_j\leq p_j$ for all $j\in\{1,\ldots,m\}$ and $p\leq s$.

\begin{definition}[{\cite[Definition 4.2]{KN}}]
\label{d:class}
Let $(\vec{r},s)\leq\vec{p}$. We say that $\vec{W}\in A_{\vec{p},(\vec{r},s)}$ if
\begin{equation*}
[\vec{W}]_{\vec{p},(\vec{r},s)}:=\sup_Q\Bigg(\avint_Q\prod_{j=1}^m\bigg(\avint_Q\|W_j(x)W_j(y)^{-1}\|^{t_j}\,\mathrm{d}y\bigg)^{\frac{t_{m+1}}{t_j}}\,\mathrm{d}x\Bigg)^{\frac1{t_{m+1}}}<\infty,
\end{equation*}
where the supremum is taken over all cubes $Q\subseteq\mathbf{R}^d$, and $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j}$ for $j\leq m$, $\frac1{t_{m+1}}:=\frac1p-\frac1s$. If one of these exponents is infinite, then the average is replaced by the essential supremum.
\end{definition}

If $n_1=\cdots=n_m=1$, this is the class of \cite[Definition 2.1]{Nie1}. For scalar weights, $\vec{r}=(1,\ldots,1)$ and $s=\infty$ it is the class of \cite{LOPTT}, with a different normalisation. For $\vec{p}$ and $\vec{q}$ with $(\vec{r},s)\leq\vec{p}$, $(\vec{r},s)\leq\vec{q}$ we define
\begin{equation}
\label{e:Gamma}
\begin{split}
\Gamma(\vec{p},\vec{q}):=\max\Bigg(&\max\bigg(1,\frac{\frac1q-\frac1s}{\frac1p-\frac1s}\bigg)+\max_{\substack{j=1,\ldots,m\\n_j\geq2}}\max\bigg(1,\frac{\frac1{r_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}\bigg)-1,\\
&\frac{\frac1{r_1}-\frac1{q_1}}{\frac1{r_1}-\frac1{p_1}},\ldots,\frac{\frac1{r_m}-\frac1{q_m}}{\frac1{r_m}-\frac1{p_m}}\Bigg),
\end{split}
\end{equation}
where a quotient $\frac00$ is interpreted as $1$, and where the maximum over the indices with $n_j\geq2$ is interpreted as $1$ if there are no such indices. Our first main result is the following.

\begin{theorem}
\label{t:main}
Let $r_1,\ldots,r_m\in(0,\infty)$, $s\in(0,\infty]$, and let $p_1,\ldots,p_m,q_1,\ldots,q_m\in(0,\infty]$ with $\vec{q}\geq(\vec{r},s)$ and $\vec{p}\geq(\vec{r},s)$. Assume that $p_j>r_j$ for all $j\in\{1,\ldots,m\}$ with $q_j>r_j$, and that $p<s$ if $q<s$.
\begin{enumerate}
\item[(i)] Let $f_j:\mathbf{R}^d\to\mathbf{C}^{n_j}$, $j=1,\ldots,m$, and $h:\mathbf{R}^d\to\bigotimes_{j=1}^m\mathbf{C}^{n_j}$ be measurable, and suppose that there is an increasing function $\phi_{\vec{q}}:(0,\infty)\to(0,\infty)$ such that
\begin{equation}
\label{e:hyp}
\|h\|_{L^q_{\mathbf{W}}}\leq\phi_{\vec{q}}\big([\vec{W}]_{\vec{q},(\vec{r},s)}\big)\prod_{j=1}^m\|f_j\|_{L^{q_j}_{W_j}}
\end{equation}
for all $\vec{W}\in A_{\vec{q},(\vec{r},s)}$. Then
\begin{equation}
\label{e:concl}
\|h\|_{L^p_{\mathbf{W}}}\leq\phi_{\vec{p},\vec{q},\vec{r},s}\big([\vec{W}]_{\vec{p},(\vec{r},s)}\big)\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}
\end{equation}
for all $\vec{W}\in A_{\vec{p},(\vec{r},s)}$, where
\begin{equation}
\label{e:phi}
\phi_{\vec{p},\vec{q},\vec{r},s}(t)=(2m+4)^{\frac2r}\,\phi_{\vec{q}}\big(C\,t^{\Gamma(\vec{p},\vec{q})}\big)
\end{equation}
with a constant $C>0$ that depends only on $d,n_1,\ldots,n_m,\vec{p},\vec{q},\vec{r},s$.
\item[(ii)] Let $\vec{p}\neq\vec{q}$. The power $\Gamma(\vec{p},\vec{q})$ in \eqref{e:phi} is the smallest possible one. More precisely, let $\gamma,c_1,c_2>0$ be numbers for which part (i) holds for all functions $f_1,\ldots,f_m,h$ and all functions $\phi_{\vec{q}}(t)=Kt$, $K>0$, with $c_1\phi_{\vec{q}}(c_2t^\gamma)$ in place of \eqref{e:phi}. Then $\gamma\geq\Gamma(\vec{p},\vec{q})$.
\end{enumerate}
\end{theorem}

Here and below we use the convention $0\cdot\infty:=0$ on the right-hand sides of \eqref{e:hyp} and \eqref{e:concl}. In particular, if $f_j=0$ almost everywhere for some $j$, then \eqref{e:hyp} says that $h=0$ almost everywhere.

The assumptions on $\vec{p}$ say that a conclusion with $p_j=r_j$ or $p=s$ is possible only if the same equality holds for $\vec{q}$. Thus, all exponents of \cite[Theorem 2.2]{Nie1} and of the endpoint discussion that follows it are included.

\begin{remark}
\label{r:compare}
In \cite[Theorem 2.2]{Nie1} the power of $t$ is
\begin{equation}
\label{e:gammaN}
\max\Bigg(\frac{\frac1{r_1}-\frac1{q_1}}{\frac1{r_1}-\frac1{p_1}},\ldots,\frac{\frac1{r_m}-\frac1{q_m}}{\frac1{r_m}-\frac1{p_m}},\frac{\frac1q-\frac1s}{\frac1p-\frac1s}\Bigg).
\end{equation}
This number is at least $1$, and it is at most $\Gamma(\vec{p},\vec{q})$. The two numbers are equal in each of the following cases:
\begin{itemize}
\item $q\geq p$;
\item $q_j\leq p_j$ for all $j\in\{1,\ldots,m\}$;
\item $n_j=1$ for all $j\in\{1,\ldots,m\}$ with $q_j>p_j$.
\end{itemize}
The first two cases contain the linear case $m=1$, where we recover the power of \cite{BCU}, see also \cite{Wat} and, for limited ranges and a different class of matrix weights, \cite[Theorem 1.6]{KNV}, and the third case contains the scalar case, where we recover the power of \cite{Nie1}. On the other hand, suppose that $q<p$ and that $q_j>p_j$ for some $j$ with $n_j\geq2$. Then $\Gamma(\vec{p},\vec{q})$ is strictly larger than \eqref{e:gammaN}, unless the maximum in \eqref{e:Gamma} is equal to one of the quotients with $n_j=1$. If it is strictly larger, then by Theorem \ref{t:main}(ii) the scalar power is \emph{not} admissible for matrix weights. For scalar weights, $m=1$ and the full range the sharp powers are due to Dragi\v cevi\'c, Grafakos, Pereyra and Petermichl \cite{DGPP} and to Duoandikoetxea \cite{Duo}.
\end{remark}

\begin{remark}
\label{r:meaning}
Part (ii) is a statement about extrapolation as a general principle, that is, about all functions $f_1,\ldots,f_m,h$ simultaneously. For a fixed operator, the estimate that one gets from \eqref{e:phi} may or may not be sharp. Both cases occur, see Subsection \ref{ss:remarks}.
\end{remark}

\subsection{Off-diagonal estimates}
\label{ss:introoff}
In Theorem \ref{t:main} the exponent on the left-hand side is given by $\frac1p=\sum_{j=1}^m\frac1{p_j}$. For fractional integrals and fractional maximal operators one needs a target exponent $p^*$ with $\frac1{p^*}=\frac1p-\alpha$, and the class of weights changes accordingly. In Section \ref{s:off} we show that the method also works in this case, for all $\alpha\in\R$ and with the analogous power of the weight constant, see Theorem \ref{t:off}. For $s>0$ and $\alpha\leq0$ this power is the best possible one. For $\alpha>0$ we prove this, for all increasing functions in the hypothesis together, except for one configuration of the exponents. The case $s<0$ is considered in Theorem \ref{t:neg}. For $m=1$ such results were proved in \cite{Wat}, and for $\alpha>0$ and under a stronger condition on the weights in \cite{CUS,CUS2}.

\subsection{Directional Banach function spaces}\label{sec:main}
In the second part of the paper we replace the matrix weighted Lebesgue spaces by general spaces of vector valued functions. In this part we always assume that
\begin{equation}\label{introlim}
 r_j\in[1,\infty)\quad(1\le j\le m),\qquad s\in(\tfrac1m,\infty],\qquad\sum_j\frac1{r_j}>\frac1s,
\end{equation}
and we call $\vec r=(1,\dots,1)$, $s=\infty$ the full range. Inequalities between tuples, such as $\vec p>\vec r$, are understood componentwise.

Let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces over $\C^{n_1},\dots,\C^{n_m}$ in the sense of \cite{Nie}. The definition is recalled in Section \ref{secdir}; the main examples are the spaces $X_W=\{f:\abs{Wf}\in X\}$ with a Banach function space $X$ and a matrix weight $W$. We write $\mathbf X_j'$ for the K\"othe dual of $\mathbf X_j$, with the norm $\Norm g_{\mathbf X_j'}=\sup\{\int_{\R^d}\abs{\pair{f,g}}:\Norm f_{\mathbf X_j}\le1\}$, and $\mathbf X_j''$ for the K\"othe dual of $\mathbf X_j'$. We always have $\mathbf X_j\subseteq\mathbf X_j''$, and $\mathbf X_j''=\mathbf X_j$ with equal norms if and only if $\mathbf X_j$ has the Fatou property, see Section \ref{secdir}. This is true for the usual examples, such as weighted Lebesgue, Lorentz, variable Lebesgue and Morrey spaces, but we do not assume it.

Two objects are needed to state the results. The target space is the space $\mathbf X$ of all $h:\R^d\to\bigotimes_j\C^{n_j}$ with
\begin{equation}\label{introtarget}
 \Norm h_{\mathbf X}:=\sup\Big\{\Big(\int_{\R^d}\abs{\pair{h,g_1\otimes\dots\otimes g_m}}^{1/m}\Big)^m:\ \Norm{g_j}_{\mathbf X_j'}\le1\Big\}<\infty .
\end{equation}
For $\mathbf X_j=L^{p_j}_{W_j}$ with $p_j\ge1$ and $p<\infty$ this is $L^p_{\mathbf W}$ with an equivalent quasi-norm, for scalar functions it is the pointwise product of the spaces $\mathbf X_j''$, and for $m=1$ it is $\mathbf X_1''$. In general $\mathbf X$ is a directional quasi-Banach function space over $\bigotimes_j\C^{n_j}$ in the sense of \cite{Nie}, see Lemma \ref{Xtensor}. In \cite[Definition 2.2]{KN} the product of directional Banach function spaces is defined for the spaces $\mathbf X_j=(X_j)_{W_j}$, and it is left open how to define it in general. The space \eqref{introtarget} is defined for all directional Banach function spaces, and for the spaces in Proposition \ref{prop:ex} it agrees with the definition in \cite{KN}, if they have the Fatou property. The second object is the maximal function
\begin{equation}\label{intromax}
\begin{gathered}
 M_{\vec r,s}(\vec f,\vec g)(z):=\sup_{Q\ni z}A_Q(\vec f,\vec g),\\
 A_Q(\vec f,\vec g):=\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Q\abs{\pair{f_j(y),g_j(x)}}^{r_j}\ud y\Big)^{\frac\tau{mr_j}}\ud x\Big)^{1/\tau},\qquad\frac1\tau:=1-\frac1{ms},
\end{gathered}
\end{equation}
for $f_j\in\mathbf X_j$, $g_j\in\mathbf X_j'$. We say that $(\mathbf X_1,\dots,\mathbf X_m)$ satisfies the \emph{maximal condition} if
\begin{equation}\label{introJM}
 \int_{\R^d}M_{\vec r,s}(\vec f,\vec g)\le C_M\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf X_j'}^{1/m}\qquad\text{for all }f_j\in\mathbf X_j,\ g_j\in\mathbf X_j' .
\end{equation}
For example, let $m=1$, $r_1=1$, $s=\infty$ and $1<p<\infty$, and let $\mathbf X_1=L^p_W$ with a matrix weight $W$. Then $\mathbf X_1'=L^{p'}_{W^{-1}}$, and \eqref{introJM} is the estimate
\[
 \int_{\R^d}\sup_{Q\ni z}\avint_Q\avint_Q\abs{\pair{f(y),g(x)}}\ud y\ud x\ud z\le C_M\Norm{Wf}_{L^p}\Norm{W^{-1}g}_{L^{p'}}
\]
for all $f\in L^p_W$ and $g\in L^{p'}_{W^{-1}}$. It holds if and only if $W$ is in the matrix class $A_p$, that is, in $A_{p,(1,\infty)}$, see Theorem \ref{thmEx}(a). For scalar functions \eqref{introJM} is a reformulation of the hypothesis of Cao \cite{Cao}.

\begin{theorem}\label{thmE}
Let \eqref{introlim} hold, let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces that satisfy the maximal condition \eqref{introJM}, and let $\vec p$ be a tuple of exponents with $r_j\le p_j\le\infty$ and $p\le s$. Let $\mathcal F$ be a family of tuples $(h,f_1,\dots,f_m)$ of measurable functions $h:\R^d\to\bigotimes_j\C^{n_j}$ and $f_j:\R^d\to\C^{n_j}$, and let $\phi:[0,\infty)\to[0,\infty)$ be nondecreasing. Suppose that
\[
 \Norm h_{L^p_{\mathbf W}}\le\phi\big([\vec W]_{\vec p,(\vec r,s)}\big)\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{W_j}}
\]
for all tuples of matrix weights $\vec W\in A_{\vec p,(\vec r,s)}$ of sizes $n_1,\dots,n_m$ and all $(h,f_1,\dots,f_m)\in\mathcal F$ with $f_j\in L^{p_j}_{W_j}$ for all $j$. Then
\[
 \Norm h_{\mathbf X}\le2^{2m}\,\phi\big(C_0\,C_M^m\big)\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}\qquad\text{for all }(h,f_1,\dots,f_m)\in\mathcal F\text{ with }f_j\in\mathbf X_j,
\]
where $C_M$ is the constant in \eqref{introJM}, and $C_0$ depends only on $d$, $m$, $n_j$, $\vec p$, $\vec r$ and $s$.
\end{theorem}

The theorem can also be applied to operators that are not multilinear. By Theorem \ref{thmEx}(a) we can take $\mathbf X_j=L^{u_j}_{V_j}$ for all $\vec u>\vec r$ with $u<s$ and all matrix weights $\vec V\in A_{\vec u,(\vec r,s)}$; then $\mathbf X=L^u_{\mathbf V}$ with equivalent quasi-norms. For these spaces Theorem \ref{t:main}(i) says more, since it also allows $r_j<1$ and gives the best power of the constant. For $n_1=\dots=n_m=1$, $s>1$ and spaces with the Fatou property Theorem \ref{thmE} is due to Cao \cite[Theorem 1.1]{Cao}, with a constant of the same form. So in the full range Theorem \ref{thmE} can be regarded as a version of \cite[Conjecture 6.5]{NieQ} for matrix weights and directional Banach function spaces. For $m=1$ and $1<p<\infty$ in the full range it contains, together with the next theorem, the result in \cite[Theorem 6.1]{Nie} for complex valued functions, with a different form of the constant, and $\mathbf X_1''=\mathbf X_1$ is not assumed.

The next theorem describes the condition \eqref{introJM} in three ways: by the existence of matrix weights, by estimates for sparse families of cubes, and, in the full range, by the boundedness of singular integrals. Fix $\eta\in(0,1)$. We call a family $\mathcal S$ of cubes \emph{sparse} if there are pairwise disjoint measurable sets $E_Q\subseteq Q$, $Q\in\mathcal S$, with $\abs{E_Q}\ge\eta\abs Q$.

An $m$-linear operator $T$ on scalar functions has a canonical extension $\widetilde T$ to vector valued functions, which was introduced in \cite{KN}. Its values are in $\bigotimes_j\C^{n_j}$, and it is given by
\[
 \widetilde T(h_1v_1,\dots,h_mv_m):=T(h_1,\dots,h_m)\,v_1\otimes\dots\otimes v_m\qquad(h_j\text{ scalar},\ v_j\in\C^{n_j}).
\]
By an $m$-linear Calder\'on--Zygmund operator we mean an $m$-linear operator that is bounded from $L^{p_1}\times\dots\times L^{p_m}$ to $L^p$ for some $1<p_1,\dots,p_m<\infty$ and has a kernel whose modulus of continuity satisfies the Dini condition, as in \cite[Section 5.1]{COY}. We call such an operator with kernel $K$ \emph{non-degenerate} if there is $c_K\in(0,1)$ such that for every $z\in\R^d$ and every $\rho>0$ there is $z'\in\R^d$ with $\rho\le\abs{z-z'}\le c_K^{-1}\rho$ and
\begin{equation}\label{nondeg}
 \abs{K(z',z,\dots,z)}\ge c_K\rho^{-md},\qquad\abs{K(z,z',\dots,z')}\ge c_K\rho^{-md} .
\end{equation}
Related conditions, formulated for the operator instead of the kernel, are used in \cite[Section 6.4]{KN} and \cite{NieM}. An example is the $m$-linear Riesz transform $R_1^{(m)}$ with kernel
\[
 K(x,\vec y):=\frac{(x-y_1)\cdot e_1}{(\sum_j\abs{x-y_j}^2)^{(md+1)/2}} ,
\]
where $e_1$ is the first unit vector in $\R^d$ and one can take $z'=z+\rho e_1$. For $m=1$ this is a multiple of the first Riesz transform. Let $L^\infty_c$ be the space of bounded functions with compact support.

\begin{theorem}\label{thmB}
Let \eqref{introlim} hold, and let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces. The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item $(\mathbf X_1,\dots,\mathbf X_m)$ satisfies the maximal condition \eqref{introJM}.
\item For every $\vec p>\vec r$ with $p<s$ there is a constant $D$ such that for all nonzero $f_j\in\mathbf X_j$, $g_j\in\mathbf X_j'$ there is a tuple of matrix weights $\vec W$ of sizes $n_1,\dots,n_m$ with
\[
 [\vec W]_{\vec p,(\vec r,s)}\le D,\qquad\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{W_j}}\Norm{g_j}_{L^{p_j'}_{W_j^{-1}}}\le D\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}\Norm{g_j}_{\mathbf X_j'} .
\]
\item The statement in \textup{(b)} holds for one $\vec p>\vec r$ with $p<s$.
\item There is $C$ such that for all sparse families $\mathcal S$ and all $f_j\in\mathbf X_j$, $g_j\in\mathbf X_j'$
\[
 \sum_{Q\in\mathcal S}\abs Q\,A_Q(\vec f,\vec g)\le C\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf X_j'}^{1/m}.
\]
\end{enumerate}
In the full range $\vec r=(1,\dots,1)$, $s=\infty$ each of the following statements is also equivalent to \textup{(a)}.
\begin{enumerate}[label=(\alph*),start=5]
\item For every $m$-linear Calder\'on--Zygmund operator $T$ there is $C$ with $\Norm{\widetilde T(\vec f)}_{\mathbf X}\le C\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $f_j\in\mathbf X_j\cap L^\infty_c$.
\item The estimate in \textup{(e)} holds for one non-degenerate $m$-linear Calder\'on--Zygmund operator $T$, for instance for $T=R_1^{(m)}$.
\end{enumerate}
\end{theorem}

By Theorem \ref{TJ} the statement (b) also holds for $\vec p\ge\vec r$ with $p\le s$, and the weights can be chosen such that $[\vec W]_{\vec p,(\vec r,s)}\le C_0C_M^m$ and that the second inequality holds with any given number larger than $2^{2m}$ in place of $D$, where $C_0$ depends only on $d,m,n_j$ and the exponents. The proof of the equivalence of (a) and (d) shows that the best constants in \eqref{introJM} and in (d) are comparable, with factors that depend only on $d,m,n_j,\eta$ and the exponents.

The maximal condition is not only sufficient for the conclusion of Theorem \ref{thmE}, but also necessary, except for endpoint exponents.

\begin{theorem}\label{thmnecfam}
Let \eqref{introlim} hold, let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces, and let $\vec p>\vec r$ with $p<s$. Suppose that for all $\mathcal F$ and $\phi$ as in Theorem \ref{thmE} that satisfy the weighted estimate there for this $\vec p$ there is $C$ with $\Norm h_{\mathbf X}\le C\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $(h,f_1,\dots,f_m)\in\mathcal F$ with $f_j\in\mathbf X_j$. Then $(\mathbf X_1,\dots,\mathbf X_m)$ satisfies the maximal condition \eqref{introJM}.
\end{theorem}

For scalar functions, the full range and spaces with the Fatou property the necessity also follows from \cite[Theorem 1.4]{Cao}, because by Theorem \ref{t:czo}(i) the conclusion of Theorem \ref{thmE} can be applied to all $m$-linear Calder\'on--Zygmund operators; for $m=1$ see \cite{Rut} and \cite[Theorem 1.2]{NieM}. For endpoint exponents the condition is not necessary: for $m=1$ in the full range and $p=\infty$ the conclusion of Theorem \ref{thmE} holds for $\mathbf X_1=L^\infty$ (take $W_1=1$), but \eqref{introJM} does not.

\emph{Comments on Theorem \ref{thmB}.} For scalar functions, $p_j<\infty$ and spaces with the Fatou property Cao \cite[Theorem 3.1]{Cao} proved (a)$\Rightarrow$(b) with $\Norm[\big]{\prod_j\abs{g_j}^{1/m}}_{L^{(mp)'}_{w^{-1/m}}}^m$ in place of the larger product $\prod_j\Norm{g_j}_{L^{p_j'}_{W_j^{-1}}}$, where $w:=\prod_jW_j$ is the product of the scalar weights; for $m=1$ the two statements are the same. For $m=1$ in the full range, weights as in (b) were constructed in \cite{Nie} if $\mathbf X_1''=\mathbf X_1$ and the convex-set valued maximal operator is bounded on $\mathbf X_1$ and $\mathbf X_1'$.

For scalar functions and $s>1$ the equivalence of (a) and (d) is contained in \cite[Theorem 1.4]{Cao}, and also the equivalence of (a) and (e), with the family of all $m$-linear Riesz transforms. The proof of the latter uses that the kernel has constant sign for suitable $x,y_j$ and that one may assume $f_j\ge0$, which is not possible for vector valued functions. For $m=1$ and scalar functions the equivalence of (e), the boundedness of all Riesz transforms and that of the maximal operator on the space and its K\"othe dual is due to Rutsky \cite{Rut}, see also \cite[Theorem 1.2]{NieM}. For a single non-degenerate linear operator, which need not be a Calder\'on--Zygmund operator, and order-continuous spaces with the Fatou property it was proved in \cite[Theorem A]{NieM}, after a result of Rutsky \cite{Rut14,Rut19} under assumptions of convexity and concavity. For matrix weighted Lebesgue spaces it was shown in \cite[Theorem 6.12]{KN} that the boundedness of a single $m$-linear Calder\'on--Zygmund operator with a similar non-degeneracy property implies $\vec W\in A_{\vec p}$, the class for the full range. For more general spaces the method there gives uniform bounds for averaging operators \cite[Theorem 6.15]{KN}.

\emph{A sufficient condition.} If $\mathbf X_j''=\mathbf X_j$ for all $j$, then in the full range it is enough that the convex-set valued maximal operator of \cite{BCU} is bounded on every $\mathbf X_j$ and on every $\mathbf X_j'$. Indeed, by \cite[Theorem 6.4]{Nie} there are then weights $W_j\in A_{p_j}$ as in (b) of Theorem \ref{thmB} for every single space, $1<p_j<\infty$ (the saturation assumptions there hold by Lemma \ref{satur}), and by H\"older's inequality $(W_1,\dots,W_m)$ is in the multilinear class. By \cite{Nie,NP} this is satisfied, for example, by variable Lebesgue spaces with suitable matrix weights. For $m\ge2$ \eqref{introJM} does not imply such estimates for the individual spaces. This can be seen from Theorem \ref{thmEx}(a), because the individual weights $W_j$ need not belong to $A_{p_j}$.

\subsection{Examples of spaces}\label{ss:spaces}
For the most common spaces the maximal condition can be verified by means of conditions on the weights and the exponents, and in several cases these are also necessary. For variable Lebesgue spaces we use the following class of weights. Let $p_1(\cdot),\dots,p_m(\cdot)$ be measurable functions on $\R^d$, $\frac1{p(\cdot)}:=\sum_j\frac1{p_j(\cdot)}$, and suppose that, with essential infima and suprema,
\begin{equation}\label{pvar}
 r_j<p_j^-:=\inf p_j(\cdot)\le p_j^+:=\sup p_j(\cdot)<\infty\quad(1\le j\le m),\qquad\inf_x\frac1{p(x)}>\frac1s .
\end{equation}
Let $\frac1{t_j(\cdot)}:=\frac1{r_j}-\frac1{p_j(\cdot)}$, $\frac1{t_{m+1}(\cdot)}:=\frac1{p(\cdot)}-\frac1s$ and $\kappa:=\sum_j\frac1{r_j}-\frac1s$. For an exponent $u(\cdot)$ and a cube $Q$ let
\[
 \Norm f_{L^{u(\cdot)}(Q)}:=\inf\Big\{\lambda>0:\ \int_Q\Big(\frac{\abs{f(x)}}\lambda\Big)^{u(x)}\ud x\le1\Big\},
\]
and write $L_x^{u(\cdot)}(Q)$ if the norm is taken in the variable $x$. Then $\vec W\in A_{\vec p(\cdot),(\vec r,s)}$ means that
\begin{equation}\label{Apv}
 [\vec W]_{\vec p(\cdot),(\vec r,s)}:=\sup_Q\frac1{\abs Q^\kappa}\,\Big\|\,\prod_{j=1}^m\Big\|\,\Norm{W_j(x)W_j(y)^{-1}}\,\Big\|_{L_y^{t_j(\cdot)}(Q)}\,\Big\|_{L_x^{t_{m+1}(\cdot)}(Q)}<\infty .
\end{equation}
If the exponents are constant, then the expression in \eqref{Apv} is
\[
 \sup_Q\frac1{\abs Q^\kappa}\Big(\int_Q\prod_{j=1}^m\Big(\int_Q\Norm{W_j(x)W_j(y)^{-1}}^{t_j}\ud y\Big)^{t_{m+1}/t_j}\ud x\Big)^{1/t_{m+1}},
\]
and since $\kappa=\sum_{j=1}^{m+1}\frac1{t_j}$, this is the constant $[\vec W]_{\vec p,(\vec r,s)}$ in Definition \ref{d:class}. For $m=1$, $r_1=1$, $s=\infty$ this class was introduced in \cite{CUPe}, see also \cite{CUP,NP}. For scalar weights it was introduced in \cite{CUG} for $m=2$ in the full range, and in \cite{KL1} in general; the class \eqref{Apv} for scalar weights is the one in \cite[Definition 2.16]{KL2} without a shift of the exponents. The shifted classes appear in Subsection \ref{sec:off}. A function $u$ on $\R^d$ is \emph{log-H\"older continuous} if there are $C$ and $u_\infty$ with $\abs{u(x)-u(y)}\le\frac C{-\log\abs{x-y}}$ for $\abs{x-y}<\frac12$ and $\abs{u(x)-u_\infty}\le\frac C{\log(e+\abs x)}$ for all $x$.

\begin{theorem}\label{thmEx}
Let \eqref{introlim} hold, let $W_1,\dots,W_m$ be matrix weights and $\vec W=(W_1,\dots,W_m)$.
\begin{enumerate}[label=(\alph*)]
\item Let $\vec p>\vec r$ with $p<s$. Then $(L^{p_1}_{W_1},\dots,L^{p_m}_{W_m})$ satisfies the maximal condition \eqref{introJM} if and only if $\vec W\in A_{\vec p,(\vec r,s)}$.
\item For $1\le j\le m$ let $E_j$ be a rearrangement invariant Banach function space of scalar functions with the Fatou property and the Boyd indices $p_j^-\le p_j^+$ (both are $p$ for $L^p$). Let
\[
 r_j<p_j^-\le p_j^+<\infty\quad(1\le j\le m),\qquad\sum_{j=1}^m\frac1{p_j^+}>\frac1s ,
\]
and let $\vec W$ belong to $A_{\vec p,(\vec r,s)}$ for $\vec p=(p_1^-,\dots,p_m^-)$ and for $\vec p=(p_1^+,\dots,p_m^+)$. Then the spaces $\mathbf X_j:=\{f:\abs{W_jf}\in E_j\}$ satisfy \eqref{introJM}. If $p_j^-=p_j^+$ for all $j$, then the condition on $\vec W$ is also necessary.
\item Let $p_1(\cdot),\dots,p_m(\cdot)$ be log-H\"older continuous functions with \eqref{pvar}. Then the spaces $\mathbf X_j:=\{f:\abs{W_jf}\in L^{p_j(\cdot)}\}$ satisfy \eqref{introJM} if and only if $\vec W\in A_{\vec p(\cdot),(\vec r,s)}$.
\end{enumerate}
\end{theorem}

Part (b) contains the matrix weighted Lorentz spaces: for $E_j=L^{p_j,q_j}$ (with an equivalent norm), $r_j<p_j<\infty$, $1\le q_j\le\infty$ and $p<s$ we have $p_j^-=p_j^+=p_j$, and the necessary and sufficient condition on the weights is $\vec W\in A_{\vec p,(\vec r,s)}$. In (c) the log-H\"older continuity is not needed for the necessity of the condition, and the target space $\mathbf X$ is the space of all $h$ with $\abs{\mathbf Wh}\in L^{p(\cdot)}$, with an equivalent quasi-norm. In the scalar case Cao \cite[Theorem 1.5]{Cao} gave necessary and sufficient conditions for weighted Lebesgue, Lorentz and variable Lebesgue spaces and for Morrey spaces with power weights, for $s>1$ and finite exponents; in his Lorentz spaces $L^{p,q}(w^p)$ the weight is a measure, while here all weights are multipliers. For scalar weights and $s>1$ the sufficiency in (b) follows from the results in \cite{Cao} if $\vec W\in A_{\vec p,(\vec r,s)}$ for all $\vec p$ with $p_j\in\{p_j^-,p_j^+\}$, see \cite[Theorem 1.2]{Cao}; here the two extreme choices are sufficient. A more general criterion for (b) is Proposition \ref{prop:ex}. Morrey spaces with matrix weights, and in particular with power weights, are considered in Proposition \ref{prop:morrey}.

\subsection{Off-diagonal estimates for directional spaces}\label{sec:off}
Theorem \ref{thmE} also has an off-diagonal version, which we state in terms of products. For $\alpha>0$ and a directional Banach function space $\mathbf Y$ let $\mathbf Y\cdot L^{1/\alpha}$ be the space of all products $fh$ with $f\in\mathbf Y$, $h\in L^{1/\alpha}$ scalar, and the quasi-norm $\inf\Norm f_{\mathbf Y}\Norm h_{L^{1/\alpha}}$. We fix $r_j\in[1,\infty)$, $s\in(\frac1m,\infty]$ and numbers $\alpha_j$ with
\begin{equation}\label{offlim}
 -1<\alpha_j<\frac1{r_j}\quad(1\le j\le m),\qquad\sum_j\min\Big(1,\frac1{r_j}-\alpha_j\Big)>\frac1s,
\end{equation}
and let $\alpha:=\sum_j\alpha_j$ and $\frac1{s_\alpha}:=\frac1s+\alpha$. We consider exponents $\vec p$ with
\begin{equation}\label{admC}
 r_j\le p_j\le\infty,\quad0\le\frac1{p_j}-\alpha_j\le1\quad(1\le j\le m),\qquad\frac1{p^*}:=\sum_j\frac1{p_j}-\alpha\ge\frac1s ,
\end{equation}
and the class $A_{\vec p,(\vec r,s_\alpha)}$ with the constant
\begin{equation}\label{offclass}
 [\vec W]_{\vec p,(\vec r,s_\alpha)}=\sup_Q\Bigg(\avint_Q\prod_{j=1}^m\bigg(\avint_Q\Norm{W_j(x)W_j(y)^{-1}}^{t_j}\ud y\bigg)^{\frac{t_{m+1}}{t_j}}\ud x\Bigg)^{\frac1{t_{m+1}}},
\end{equation}
where $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j}$ for $j\le m$ and $\frac1{t_{m+1}}:=\frac1{p^*}-\frac1s$. This is Definition \ref{d:class} with $s_\alpha$ in place of $s$, where negative values of $s_\alpha$ are allowed, as in \cite{KN}. For $r_j=1$, $s=\infty$, scalar weights and $\alpha>0$ it is the class that is used for multilinear fractional integrals in \cite{Moe}. Let $\mathbf X_j,\mathbf Y_j$ be directional Banach function spaces over $\C^{n_j}$ such that, with equivalent quasi-norms,
\begin{equation}\label{offrel}
 \mathbf X_j=\mathbf Y_j\ \text{ if }\alpha_j=0,\qquad\mathbf X_j=\mathbf Y_j\cdot L^{1/\alpha_j}\ \text{ if }\alpha_j>0,\qquad\mathbf Y_j''=\mathbf X_j''\cdot L^{1/\abs{\alpha_j}}\ \text{ if }\alpha_j<0,
\end{equation}
and let $\mathbf Y$ be the space that is defined by \eqref{introtarget} with $\mathbf Y_j$ in place of $\mathbf X_j$. It is also a directional quasi-Banach function space. The basic example is $\mathbf X_j=L^{p_j}_{V_j}$, $\mathbf Y_j=L^{p_j^*}_{V_j}$ with $\frac1{p_j^*}=\frac1{p_j}-\alpha_j\in[0,1]$. If $\mathbf X_j$ and $\mathbf Y_j$ have the Fatou property, then the last relation in \eqref{offrel} is $\mathbf Y_j=\mathbf X_j\cdot L^{1/\abs{\alpha_j}}$. The maximal condition \eqref{introJM} is replaced by
\begin{equation}\label{offJM}
 \Norm{M_{\vec r,s}(\vec f,\vec g)}_{L^\sigma}\le C_M\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m}\quad\text{for all }f_j\in\mathbf X_j,\ g_j\in\mathbf Y_j',\qquad\frac1\sigma:=1+\frac\alpha m .
\end{equation}

\begin{theorem}\label{thmF}
Let \eqref{offrel} and \eqref{offJM} hold, and let $\vec p$ satisfy \eqref{admC}. Let $\mathcal F$ and $\phi$ be as in Theorem \ref{thmE}, and suppose that
\[
 \Norm h_{L^{p^*}_{\mathbf W}}\le\phi\big([\vec W]_{\vec p,(\vec r,s_\alpha)}\big)\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{W_j}}
\]
for all tuples of matrix weights $\vec W\in A_{\vec p,(\vec r,s_\alpha)}$ of sizes $n_1,\dots,n_m$ and all $(h,f_1,\dots,f_m)\in\mathcal F$ with $f_j\in L^{p_j}_{W_j}$ for all $j$. Then
\[
 \Norm h_{\mathbf Y}\le C_0\,\phi\big(C_0\,C_M^m\big)\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}\qquad\text{for all }(h,f_1,\dots,f_m)\in\mathcal F\text{ with }f_j\in\mathbf X_j ,
\]
where $C_M$ is the constant in \eqref{offJM}, and $C_0$ depends only on $d$, $m$, $n_j$, the exponents and the constants in \eqref{offrel}. If $\alpha\le0$, $p_j>r_j$ for all $j$ and $p^*<s$, then \eqref{offJM} is also necessary for this conclusion, in the same sense as in Theorem \ref{thmnecfam}.
\end{theorem}

Theorem \ref{thmF} can be applied to variable Lebesgue spaces. Let $p_1(\cdot),\dots,p_m(\cdot)$ be measurable functions, $\frac1{p_j^*(\cdot)}:=\frac1{p_j(\cdot)}-\alpha_j$ and $\frac1{p^*(\cdot)}:=\sum_j\frac1{p_j(\cdot)}-\alpha=\sum_j\frac1{p_j^*(\cdot)}$, and suppose that
\begin{equation}\label{pvaroff}
 r_j<\inf p_j(\cdot)\le\sup p_j(\cdot)<\infty,\quad1<\inf p_j^*(\cdot)\le\sup p_j^*(\cdot)<\infty~~(1\le j\le m),\quad\inf_x\frac1{p^*(x)}>\frac1s .
\end{equation}
We define the class $A_{\vec p(\cdot),(\vec r,s_\alpha)}$ by \eqref{Apv}, where now
\begin{equation}\label{Apvoff}
 \frac1{t_{m+1}(\cdot)}:=\frac1{p^*(\cdot)}-\frac1s,\qquad\kappa:=\sum_{j=1}^m\frac1{r_j}-\frac1s-\alpha .
\end{equation}
For constant exponents this is \eqref{offclass}, and for $\alpha_1=\dots=\alpha_m=0$ it is the class in \eqref{Apv}. For scalar weights and $\alpha\ge0$ it is contained in \cite[Definition 2.16]{KL2}. For $r_1=\dots=r_m=1$ and $s=\infty$ see also \cite{CHSW}, where scalar weights and, for $m=1$, matrix weights are considered.

\begin{proposition}\label{propVoff}
Let \eqref{offlim} and \eqref{pvaroff} hold, let $p_1(\cdot),\dots,p_m(\cdot)$ be log-H\"older continuous, and let $\vec W$ be a tuple of matrix weights. Then the spaces
\[
 \mathbf X_j:=\{f:\abs{W_jf}\in L^{p_j(\cdot)}\},\qquad\mathbf Y_j:=\{f:\abs{W_jf}\in L^{p_j^*(\cdot)}\}
\]
satisfy \eqref{offrel}, and they satisfy \eqref{offJM} if and only if $\vec W\in A_{\vec p(\cdot),(\vec r,s_\alpha)}$. The space $\mathbf Y$ is the space of all $h$ with $\abs{\mathbf Wh}\in L^{p^*(\cdot)}$, with an equivalent quasi-norm.
\end{proposition}

So for these weights Theorem \ref{thmF} gives off-diagonal extrapolation from weighted Lebesgue spaces with constant exponents to weighted variable Lebesgue spaces. The proof is in Subsection \ref{sec:var}. For the necessity the log-H\"older continuity is not needed.

For $\alpha_1=\dots=\alpha_m=0$ and $\mathbf Y_j=\mathbf X_j$ Theorem \ref{thmF} is Theorem \ref{thmE}, up to the value of the constant, together with Theorem \ref{thmnecfam}. For $m=1$ and scalar functions an off-diagonal extrapolation theorem on quasi-Banach function spaces, under assumptions of convexity and concavity, is proved in \cite[Theorem A]{NieQ}. The equivalence of (a), (b) and (c) in Theorem \ref{thmB} also holds for \eqref{offJM}, see Theorem \ref{TJ}. In Theorem \ref{thm:fracint} we apply Theorem \ref{thmF} to multilinear fractional integrals.

\subsection{Exponents below one and quasi-Banach spaces}\label{sec:quasi}
In Theorem \ref{t:main} the numbers $r_1,\dots,r_m,s$ are arbitrary, whereas so far we assumed $r_j\ge1$ and $s>\frac1m$ for general spaces. For smaller values one has to admit exponents $p_j<1$, and thus quasi-Banach spaces, whose K\"othe duals may be trivial. We replace the K\"othe dual by the following spaces. Let $0<a\le1$. For a complete quasi-normed space $\mathbf Z$ of measurable functions $\R^d\to\C^n$ with the ideal property let $\mathbf Z^{(a)}$ be the space of all $g$ with
\[
 \Norm g_{\mathbf Z^{(a)}}:=\sup\Big\{\Big(\int_{\R^d}\abs{\pair{f,g}}^a\Big)^{1/a}:\ \Norm f_{\mathbf Z}\le1\Big\}<\infty .
\]
We call $\mathbf Z$ \emph{$a$-reflexive} if $\mathbf Z=(\mathbf Z^{(a)})^{(a)}$ with equivalent quasi-norms, and if $\R^d$ is, up to null sets, the union of countably many sets $E$ with $\one_Ee_i\in\mathbf Z$ for all $i$, and also of countably many sets $E$ with $\one_Ee_i\in\mathbf Z^{(a)}$ for all $i$. For $a=1$ these are the directional Banach function spaces with the Fatou property, up to equivalence of norms. For smaller $a$ the condition is weaker. For example, let $E$ be a quasi-Banach function space on $\R^d$ with the Fatou property that contains the characteristic functions of sets that cover $\R^d$ as above, and suppose that $E$ is $a$-convex, that is,
\[
 \Norm[\Big]{\Big(\sum_{i=1}^k\abs{f_i}^a\Big)^{1/a}}_E\le C\Big(\sum_{i=1}^k\Norm{f_i}_E^a\Big)^{1/a}\qquad\text{for all }k\text{ and }f_1,\dots,f_k\in E .
\]
Then $E_W:=\{f:\abs{Wf}\in E\}$ is $a$-reflexive for every matrix weight $W$. Indeed, $\{g:\abs g^{1/a}\in E\}$ is a Banach function space with the Fatou property, up to equivalence of norms, and if $Z$ denotes its K\"othe dual, then $(E_W)^{(a)}=\{g:\abs{W^{-1}g}^a\in Z\}$ with equivalent quasi-norms. In particular $L^p_W$ is $a$-reflexive for $a\le p\le\infty$, and $(L^p_W)^{(a)}=L^u_{W^{-1}}$ with $\frac1u=\frac1a-\frac1p$.

Let now
\begin{equation}\label{limQ}
 r_1,\dots,r_m\in(0,\infty),\qquad s\in(0,\infty],\qquad\sum_{j=1}^m\frac1{r_j}>\frac1s,\qquad0<a\le\min(1,r_1,\dots,r_m),
\end{equation}
and let $\mathbf X_1,\dots,\mathbf X_m$ be $a$-reflexive spaces over $\C^{n_1},\dots,\C^{n_m}$. Let $\frac1\tau:=\frac1a-\frac1{ms}$; this number is positive because $\frac ma\ge\sum_j\frac1{r_j}$. We define $M_{\vec r,s}$ by \eqref{intromax} with this $\tau$, and in place of \eqref{introJM} we consider the condition
\begin{equation}\label{JMQ}
 \Norm{M_{\vec r,s}(\vec f,\vec g)}_{L^a}\le C_M\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf X_j^{(a)}}^{1/m}\qquad\text{for all }f_j\in\mathbf X_j,\ g_j\in\mathbf X_j^{(a)} .
\end{equation}
The target space $\mathbf X$ is the space of all $h:\R^d\to\bigotimes_j\C^{n_j}$ with
\begin{equation}\label{targetQ}
 \Norm h_{\mathbf X}:=\sup\Big\{\Big(\int_{\R^d}\abs{\pair{h,g_1\otimes\dots\otimes g_m}}^{\frac am}\Big)^{\frac ma}:\ \Norm{g_j}_{\mathbf X_j^{(a)}}\le1\Big\}<\infty .
\end{equation}
For $a=1$ these are the previous definitions.

\begin{theorem}\label{thmQ}
Let \eqref{limQ} hold, and let $\mathbf X_1,\dots,\mathbf X_m$ be $a$-reflexive.
\begin{enumerate}[label=(\alph*)]
\item The condition \eqref{JMQ} holds if and only if for one $\vec p>\vec r$ with $p<s$ there is a constant $D$ such that for all nonzero $f_j\in\mathbf X_j$, $g_j\in\mathbf X_j^{(a)}$ there is a tuple $\vec W$ of matrix weights with
\[
 [\vec W]_{\vec p,(\vec r,s)}\le D,\qquad\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{W_j}}\Norm{g_j}_{L^{u_j}_{W_j^{-1}}}\le D\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}\Norm{g_j}_{\mathbf X_j^{(a)}},\qquad\frac1{u_j}:=\frac1a-\frac1{p_j}.
\]
In this case the same is true for every $\vec p\ge\vec r$ with $p\le s$.
\item Let \eqref{JMQ} hold, let $\vec p\ge\vec r$ with $p\le s$, and let $\mathcal F$ and $\phi$ be as in Theorem \ref{thmE}, with the weighted estimate there for this $\vec p$. Then
\[
 \Norm h_{\mathbf X}\le C_0\,\phi\big(C_0\,C_M^m\big)\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}\qquad\text{for all }(h,f_1,\dots,f_m)\in\mathcal F\text{ with }f_j\in\mathbf X_j,
\]
where $C_0$ depends only on $d$, $m$, $n_j$, $a$, the exponents and the constants in the $a$-reflexivity.
\item Let $p_1(\cdot),\dots,p_m(\cdot)$ be log-H\"older continuous with
\[
 r_j<\inf p_j(\cdot)\le\sup p_j(\cdot)<\infty\quad(1\le j\le m),\qquad\inf\sum_{j=1}^m\frac1{p_j(\cdot)}>\frac1s,
\]
and let $\vec W$ be a tuple of matrix weights. Then the spaces $\mathbf X_j:=\{f:\abs{W_jf}\in L^{p_j(\cdot)}\}$ are $a$-reflexive, and they satisfy \eqref{JMQ} if and only if $\vec W\in A_{\vec p(\cdot),(\vec r,s)}$, with the constant in \eqref{Apv}. The target space is the space of all $h$ with $\abs{\mathbf Wh}\in L^{p(\cdot)}$, with an equivalent quasi-norm.
\item Conversely, let $\vec p>\vec r$ with $p<s$. Suppose that for all $\mathcal F$ and $\phi$ as in Theorem \ref{thmE} that satisfy the weighted estimate there for this $\vec p$ there is $C$ with $\Norm h_{\mathbf X}\le C\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $(h,f_1,\dots,f_m)\in\mathcal F$ with $f_j\in\mathbf X_j$. Then \eqref{JMQ} holds.
\end{enumerate}
\end{theorem}

By (b) and (d) the condition \eqref{JMQ} holds for $a$-reflexive spaces if and only if one can extrapolate to the target space \eqref{targetQ} from one $\vec p>\vec r$ with $p<s$, and then this is possible from every $\vec p\ge\vec r$ with $p\le s$. The number $a$ can be chosen freely in the range \eqref{limQ}, as long as the spaces are $a$-reflexive. So for the matrix weighted Lebesgue spaces in the whole range of Theorem \ref{t:main} the condition \eqref{JMQ} is equivalent to $\vec W\in A_{\vec p,(\vec r,s)}$ if all $p_j$ are finite, apart from the endpoints $p_j=r_j$ and $p=s$. For $a=1$ the theorem contains the corresponding statements for $r_j\ge1$ and spaces with the Fatou property. For $n_1=\dots=n_m=1$ and $a<s$ one can pass to the functions $\abs{f_j}^a$ and $\abs h^a$ and to the exponents $\frac{r_j}a\ge1$ and $\frac sa>1$, and then (b) follows from the scalar case of Theorem \ref{thmE}, which is due to Cao. For vector valued functions there is no such reduction. The proof is given in Subsection \ref{sec:pQ}.

\emph{Spaces without convexity.} We call a space $\mathbf Z$ of functions with values in $\C^n$ \emph{$a$-convex} if there is a constant $C$ with
\[
 \Norm[\Big]{\Big(\sum_{i=1}^N\abs{\varphi_i}^a\Big)^{1/a}e_1}_{\mathbf Z}\le C\Big(\sum_{i=1}^N\Norm{\varphi_ie_1}_{\mathbf Z}^a\Big)^{1/a}
\]
for all $N$ and all scalar functions $\varphi_1,\dots,\varphi_N$. This property does not change if the quasi-norm is replaced by an equivalent one. Every $a$-reflexive space is $a$-convex, because $\int\sum_i\abs{\varphi_i}^a\abs{\pair{e_1,g}}^a\le\sum_i\Norm{\varphi_ie_1}_{\mathbf Z}^a$ for all $g$ with $\Norm g_{\mathbf Z^{(a)}}\le1$. We now show that extrapolation does not need any convexity. Let $r_1,\dots,r_m\in(0,\infty)$ and $s\in(0,\infty]$ with $\sum_j\frac1{r_j}>\frac1s$, and let $\Norm\cdot_{\mathbf X_1},\dots,\Norm\cdot_{\mathbf X_m}$ and $\Norm\cdot_{\mathbf X}$ be arbitrary functionals with values in $[0,\infty]$ on the measurable functions with values in $\C^{n_1},\dots,\C^{n_m}$ and in $\bigotimes_j\C^{n_j}$. For $\vec p>\vec r$ with $p<s$ we say that \emph{extrapolation from $\vec p$ to $(\vec{\mathbf X},\mathbf X)$ is possible} if for every increasing function $\phi:(0,\infty)\to(0,\infty)$ there is a constant $C_\phi$ such that
\[
 \Norm h_{L^p_{\mathbf W}}\le\phi\big([\vec W]_{\vec p,(\vec r,s)}\big)\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{W_j}}\quad\text{for all }\vec W\in A_{\vec p,(\vec r,s)}\qquad\text{implies}\qquad\Norm h_{\mathbf X}\le C_\phi\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j},
\]
for all measurable $h,f_1,\dots,f_m$ with $\Norm{f_j}_{\mathbf X_j}<\infty$, where $0\cdot\infty:=0$. The spaces in the following theorem are defined by means of the annuli $R_k:=\{x\in\R^d:2^k\le\abs x<2^{k+1}\}$, $k\in\Z$, and of quasi-norms $\Norm\cdot_{Y_1},\dots,\Norm\cdot_{Y_m},\Norm\cdot_Y$ on sequences $b=(b_k)_{k\in\Z}$, $b_k\in[0,\infty]$, that are monotone, that is, $b\le b'$ implies $\Norm b\le\Norm{b'}$. The quasi-norms may take the value $\infty$, and $\Norm b=\infty$ if $b_k=\infty$ for some $k$. We suppose that for every $\varepsilon>0$ there is a constant $C_\varepsilon$ with
\begin{equation}\label{Yshift}
 \Norm[\Big]{\Big(\sup_{l\in\Z}2^{-\varepsilon\abs{k-l}}b_l\Big)_{k}}_{Y_j}\le C_\varepsilon\Norm b_{Y_j},\qquad\Norm[\Big]{\Big(\prod_{j=1}^mb^j_k\Big)_k}_Y\le C\prod_{j=1}^m\Norm{b^j}_{Y_j}.
\end{equation}

\begin{theorem}\label{thmR}
Let $\vec r,s$ be as above.
\begin{enumerate}[label=(\alph*)]
\item If extrapolation from one $\vec p>\vec r$ with $p<s$ to $(\vec{\mathbf X},\mathbf X)$ is possible, then it is possible from all such $\vec p$.
\item Let $\vec p>\vec r$ with $p<s$ and $p_j<\infty$ for all $j$, and let $\delta_j\in\R$ with $\delta_j<\frac1{r_j}-\frac1{p_j}$ for all $j$ and $\delta:=\sum_j\delta_j>\frac1s-\frac1p$. Let $Y_1,\dots,Y_m,Y$ satisfy \eqref{Yshift}, and let
\[
 \Norm f_{\mathbf X_j}:=\Norm[\big]{\big(2^{kd\delta_j}\Norm{\one_{R_k}f}_{L^{p_j}}\big)_k}_{Y_j},\qquad\Norm h_{\mathbf X}:=\Norm[\big]{\big(2^{kd\delta}\Norm{\one_{R_k}h}_{L^p}\big)_k}_Y .
\]
Then extrapolation from every tuple as in \textup{(a)} to $(\vec{\mathbf X},\mathbf X)$ is possible.
\item There are spaces $\mathbf X_1=\mathbf X$ as in \textup{(b)}, for $m=1$ and all $r_1<p_1<s$, $p_1<\infty$, and all $\delta_1$ as there, that are complete, have the Fatou property and are not $a$-convex for any $a>0$.
\end{enumerate}
\end{theorem}

Theorem \ref{thmQ} applies only to $a$-reflexive spaces. By (c) there are spaces to which one can extrapolate and which are not $a$-reflexive for any $a\in(0,1]$. The spaces in (b) are Herz spaces with a general sequence space; for operators on spaces of this type see for example \cite{WeYa}. Quasi-Banach lattices that are not $a$-convex for any $a>0$ were constructed by Kalton \cite[Theorem 2.2 and Example 2.4]{Kal} with pathological submeasures. The example in (c) is based on the same idea, with explicit set functions on finite sets.

\subsection{Maximal operators and singular integrals}\label{ss:introops}
Two consequences of our method do not involve extrapolation. The first one concerns the maximal operator
\begin{equation}\label{e:Mdef}
M_{\vec{W},\vec{r}}(f_1,\ldots,f_m)(x):=\sup_{Q\ni x}\prod_{j=1}^m\big\langle|W_j(x)f_j|\big\rangle_{r_j,Q},
\end{equation}
where the supremum is taken over all cubes $Q$ containing $x$. For $m=1$ and $r_1=1$ this is the operator of Christ and Goldberg \cite{CG}, applied to $W_1f_1$. The weighted bound in \cite[Theorem 5.4]{KN} contains a \emph{sum} over the indices $j$ in the power of the weight constant, whereas for scalar weights there is a \emph{maximum} \cite{LMS1,Nie1}. Whether this can be improved was left open in \cite[Section 1.3]{KN}. The maximum is correct for matrix weights as well.

\begin{theorem}\label{thmmax}
Let $r_j\in(0,\infty)$, $r_j<p_j\leq\infty$ for $1\leq j\leq m$, and $\vec{W}\in A_{\vec{p},(\vec{r},\infty)}$. Then
\begin{equation*}
\|M_{\vec{W},\vec{r}}(f_1,\ldots,f_m)\|_{L^p(\mathbf{R}^d)}\leq C\,[\vec{W}]_{\vec{p},(\vec{r},\infty)}^{\gamma}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\qquad\text{with}\quad\gamma=\max_{1\leq j\leq m}\frac{\frac1{r_j}}{\frac1{r_j}-\frac1{p_j}},
\end{equation*}
where $C$ depends only on $d$, the $n_j$ and the exponents. No smaller power has this property.
\end{theorem}

This is part (i) of Theorem \ref{t:max}, where we also determine the best power for the corresponding fractional maximal operators. For these operators the estimate was proved in \cite{IM} for $m=1$, and in \cite{LMS2} for scalar weights under an additional condition on the exponents; for scalar weights see also \cite{ZK}. The second consequence concerns multilinear Calder\'{o}n--Zygmund operators. Here, too, the sum in the weighted bound of \cite{KN} can be replaced by a maximum. We determine the best power for all exponents and all dimensions $n_1,\ldots,n_m$, see Theorem \ref{t:sparse} and Theorem \ref{t:czo}. In the linear case this is the power of Cruz-Uribe, Isralowitz and Moen \cite{CIM}, whose optimality was proved in \cite{DPTV} for $p=2$ and in \cite{JQWX} for all $p$. The main examples for the optimality use the weights from part (ii) of Theorem \ref{t:main} and variants of them.

For $m=1$ the matrix $A_p$ conjecture, which for $p=2$ is the matrix $A_2$ conjecture, says that matrix weights satisfy the same sharp estimate as scalar weights. It is false for all $p\in(1,\infty)$, see \cite{DPTV,JQWX}. For multilinear operators the answer depends on $p$. Let $p_1,\ldots,p_m\in(1,\infty]$ with $p<\infty$. For scalar weights the sharp estimate for an $m$-linear Calder\'{o}n--Zygmund operator $T$ is
\begin{equation}\label{e:dich}
\|\widetilde T(f_1,\ldots,f_m)\|_{L^p_{\mathbf{W}}}\leq C\,[\vec{W}]_{\vec{p},(\vec{r},\infty)}^{\gamma_0}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}},\qquad\gamma_0:=\max(p,p_1',\ldots,p_m'),
\end{equation}
with $\vec r=(1,\ldots,1)$, see \cite{LMS1} for $p\geq1$ and \cite{CoRe,LeNa,Nie1} for all $p$. We consider this estimate for all $\vec{W}\in A_{\vec{p},(\vec{r},\infty)}$ and all bounded functions $f_j:\mathbf{R}^d\to\mathbf{C}^{n_j}$ with compact support, where $C$ does not depend on $\vec{W}$ and $f_1,\ldots,f_m$.

\begin{theorem}\label{thmdich}
Let $\vec{p}$ be as above.
\begin{enumerate}[label=(\roman*)]
\item If $n_1=\cdots=n_m=1$, then \eqref{e:dich} holds for all $m$-linear Calder\'{o}n--Zygmund operators on $\mathbf{R}^d$, and no smaller power has this property.
\item For arbitrary $n_1,\ldots,n_m$ the estimate \eqref{e:dich} holds for all these operators if and only if at least one of the following conditions is satisfied: $p\leq1$; or $p_j=\infty$ for all $j$ with $n_j\geq2$; or there is an $i$ with $n_i=1$ and $p_i'\geq p+\max_{n_j\geq2}\frac{p_j'}{p_j}$.
\item Let $T$ be one non-degenerate $m$-linear Calder\'{o}n--Zygmund operator, and suppose that it is not the case that one of the numbers $n_1,\ldots,n_m$ is $2$ and all others are $1$. Then \eqref{e:dich} holds for $T$ if and only if at least one of the conditions in \textup{(ii)} is satisfied.
\end{enumerate}
In particular, if $n_1,\ldots,n_m\geq2$, then \eqref{e:dich} holds for all $m$-linear Calder\'{o}n--Zygmund operators if and only if $p\leq1$. If in addition $m\geq2$ or $n_1\geq3$, then it holds for a given non-degenerate operator if and only if $p\leq1$.
\end{theorem}

Thus, for matrices of size at least two, the sharp estimate for scalar weights remains true for all operators if and only if $p\leq1$. This range does not occur for $m=1$. For $m=1$ and operators of convolution type with H\"older continuous kernels (iii) is due to Bu, Yang and Yuan \cite{BYY}; their condition of non-degeneracy is weaker than ours, since it corresponds to only one of the two inequalities in \eqref{nondeg}. The best power for matrix weights is given in Theorem \ref{t:czo} for all sizes. Theorem \ref{thmdich} follows from this result and from Theorem \ref{t:nondeg}, where we show that this power is necessary for every single non-degenerate operator. The case that one matrix has size two and all others have size one is excluded in (iii). In this case the lower bound is true if the kernel is not symmetric in a certain sense, but it is not true for all operators, see Theorem \ref{t:size2}. An example is the Ahlfors--Beurling operator. For $p=2$ the order of the best bound for this operator depends on the size of the matrices as follows.

\begin{theorem}\label{thmAB}
Let $T$ be the Ahlfors--Beurling operator on $\mathbf{C}=\mathbf{R}^2$,
\begin{equation}\label{e:AB}
Tf(z):=-\frac1\pi\operatorname{p.v.}\int_{\mathbf{C}}\frac{f(w)}{(z-w)^2}\,\mathrm{d}w ,
\end{equation}
and let $N_n(t)$ be the supremum of the norms of $\widetilde T$ on $L^2_W$ over all matrix weights $W$ of size $n$ with $[W]_{2,(1,\infty)}\leq t$. There are constants $C_n$ such that for all large $t$
\begin{equation*}
N_1(t)\leq C_1\,t^2,\qquad C_2^{-1}\,t^2(\log t)^{\frac12}\leq N_2(t)\leq C_2\,t^2(\log t)^{\frac12},\qquad N_n(t)\leq C_n\,t^3\quad(n\geq3),
\end{equation*}
and the powers in the estimates for $N_1$ and for $N_n$, $n\geq3$, cannot be replaced by smaller ones.
\end{theorem}

Here $[W]_{2,(1,\infty)}^2$ is the usual matrix $A_2$ characteristic. For martingale multipliers such a dependence on the size was discovered by Domelevo and Petermichl \cite{DoPe}, and for matrices of size two we use both their estimate and their weights. The bound for $N_1$ is due to Petermichl and Volberg \cite{PeVo}. For $n\geq3$ the upper bound is contained in \cite{NPTV}, and it is shown in \cite{BYY} that the power is optimal. For $p\neq2$ and matrices of size two see Theorems \ref{t:size2} and \ref{t:loglog}.

Theorems \ref{t:czo} and \ref{thmE} give bounds on directional Banach function spaces. We say that an $m$-linear operator $T$, which is defined on bounded functions with compact support, \emph{extends to a bounded operator from $\mathbf X_1\times\dots\times\mathbf X_m$ to $\mathbf X$} if the functions $\widetilde T(\one_{E_N}f_1,\dots,\one_{E_N}f_m)$, $E_N:=\{x:\abs x\le N,\ \abs{f_j(x)}\le N\text{ for all }j\}$, converge in measure on bounded sets for all $f_j\in\mathbf X_j$, and if the limit is $m$-linear in $(f_1,\dots,f_m)$ and is bounded in $\mathbf X$ by $C\prod_j\Norm{f_j}_{\mathbf X_j}$. The functions in $L^\infty_c$ need not be dense in $\mathbf X_j$.

\begin{theorem}\label{thmops}
Let $\vec r=(1,\dots,1)$ and $s=\infty$, and let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces that satisfy the maximal condition \eqref{introJM}. Then every $m$-linear Calder\'on--Zygmund operator $T$ extends to a bounded operator from $\mathbf X_1\times\dots\times\mathbf X_m$ to $\mathbf X$.
\end{theorem}

In Section \ref{s:opsdir} we show that the norm is at most $C\,C_M^m$ with the constant $C_M$ in \eqref{introJM}. For $m=1$ and spaces with the Fatou property a bound by the product of the norms of the convex-set valued maximal operator on $\mathbf X_1$ and on $\mathbf X_1'$ is proved in \cite[Corollary D]{Nie}. By Theorem \ref{thmB} the maximal condition is also necessary, if the operator is non-degenerate. For Banach function spaces of scalar functions the result is contained in \cite[Theorem 1.8]{Cao}. By Theorem \ref{thmEx} the result contains bounds on matrix weighted Lorentz spaces and variable Lebesgue spaces, and by Proposition \ref{prop:morrey} on matrix weighted Morrey spaces. For $m=1$ and log-H\"older continuous exponents the bounds for Calder\'on--Zygmund operators on matrix weighted variable Lebesgue spaces are due to Nieraeth and Penrod \cite[Theorem A]{NP}, who also proved that the condition on the weight is necessary. In the survey \cite{CUsur} the extension of the results of \cite{KN} to variable Lebesgue spaces is mentioned as an open problem. For $m\geq2$, Calder\'on--Zygmund operators and log-H\"older continuous exponents with $1<p_j^-\le p_j^+<\infty$, Theorems \ref{thmops} and \ref{thmEx}(c) give such an extension.

\subsection{On the proofs}
\label{ss:proofidea}
We begin with Theorem \ref{t:main}. The proof in \cite{Nie1} has two sources of strength that are not available for matrices. It uses powers of weights, and it uses that the weight classes are invariant under permutations of the $m+1$ weights $w_1,\ldots,w_m,\big(\prod_{j=1}^mw_j\big)^{-1}$. What survives of the symmetry is an exchange of exponents. If we set
\begin{equation}
\label{e:mplus1}
\frac1{p_{m+1}}:=1-\frac1p,\qquad\frac1{q_{m+1}}:=1-\frac1q,\qquad\frac1{r_{m+1}}:=1-\frac1s,
\end{equation}
where negative numbers are allowed, then $\frac1{r_{m+1}}-\frac1{p_{m+1}}=\frac1p-\frac1s$ and
\begin{equation}
\label{e:sums}
\sum_{j=1}^{m+1}\frac1{p_j}=\sum_{j=1}^{m+1}\frac1{q_j}=1.
\end{equation}
Passing from $\vec{p}$ to $\vec{q}$ therefore means that some of the numbers $\frac1{r_j}-\frac1{p_j}$, $j=1,\ldots,m+1$, increase, others decrease, and their sum does not change.

Suppose first that only one of these numbers decreases. Given $\vec{W}\in A_{\vec{p},(\vec{r},s)}$, we construct $\vec{V}\in A_{\vec{q},(\vec{r},s)}$ of the form
\begin{equation*}
V_j:=F^{-\left(\frac1{p_j}-\frac1{q_j}\right)}W_j
\end{equation*}
with \emph{one} scalar function $F\in L^1(\mathbf{R}^d)$ for all indices $j$. The general case follows by iteration. This function is obtained from a Rubio de Francia algorithm. In order not to lose powers of the weight constant, we need operators in this algorithm whose bounds do not depend on the weights. For scalar weights these are maximal operators with respect to weighted measures, see \cite[Lemma 2.17]{Nie1}. For matrix weights the natural measures change from cube to cube, since the relevant direction in $\mathbf{C}^{n_j}$ does, and maximal operators of this kind need not be bounded uniformly in the weights. We avoid this problem by inserting a factor which measures, on each cube separately, how far the weight is from satisfying Jensen's inequality with equality. With this factor the operators become bounded, and the factors themselves are controlled jointly by a single power of the weight constant. This is what replaces the reverse H\"{o}lder inequalities that are used in \cite{Gol,KN}.

In the linear case, the iteration algorithm in \cite{BCU} acts on convex-set valued functions. It is applied to an operator that preserves the scalar multiples of the ellipsoids given by the weight, see \cite[Section 1.3]{Nie}, where also a proof without this feature is given. We work with scalar functions from the start. The matrix structure enters only through the reducing operators and through the constants attached to a cube.

For part (ii) of Theorem \ref{t:main} we use three examples. In the first two the weights are scalar multiples of the identity. The third one, which gives the first number in \eqref{e:Gamma}, consists of weights on $\mathbf{C}^2$ whose eigenvectors turn a little at every scale. This idea goes back to \cite{DPTV}. In one of the two directions the weight $\mathbf{W}$ is almost critical, in the other one $W_1^{-1}$ is.

For directional spaces there are no exponents of the spaces that could be compared with $\vec p$, and we need matrix weights that are adapted to given functions $f_j\in\mathbf X_j$ and $g_j\in\mathbf X_j'$, as in (b) of Theorem \ref{thmB}. Cao \cite{Cao} obtained scalar weights as fixed points of a relation that is convex in logarithmic coordinates, and we follow this strategy. The space of positive definite matrices is not linear, but convexity in logarithmic coordinates has an analogue, in which weighted geometric means of matrices are used. The fixed point is obtained by a variant of the Rubio de Francia algorithm, in which an iterated geometric mean takes the place of the series of iterates. In place of the duality theory for products of Banach lattices we use two lemmas that are proved by means of extremal problems: a factorisation lemma, where we maximise a determinant, and a lemma of minimax type, where we minimise a sum of exponentials and use Jensen's inequality. This gives (a)$\Rightarrow$(b) in Theorem \ref{thmB}. Once the weights are known, Theorem \ref{thmE} follows from H\"older's inequality.

For the implication (f)$\Rightarrow$(a) in Theorem \ref{thmB} we follow the plan of \cite{Cao}. We first extend the operator to functions with values in a Hilbert space. This gives an estimate for all cubes of a sparse family at the same time, but the averages contain an additional factor, which is small at points that belong to many cubes of the family. The lemma of minimax type and an iteration remove this factor, first in one variable and then in all variables. This is the estimate (d) for sparse families, which implies the maximal condition by a choice of stopping cubes. For the necessity in Theorems \ref{thmnecfam} and \ref{thmF} we test with operators that are built from sparse families and random signs.

\subsection{Organisation}
Section \ref{s:classes} contains the facts about matrix weights that we need for Theorem \ref{t:main}, and it introduces the constants attached to a single cube. In Section \ref{s:maximal} we prove a maximal estimate that does not depend on the weights, and two stopping time estimates. Section \ref{s:step} contains the construction of the new weights, and Section \ref{s:proofi} the proof of part (i) of Theorem \ref{t:main}. In Section \ref{s:proofii} we prove part (ii), and in Section \ref{s:off} the off-diagonal version. Section \ref{s:appl} is about maximal operators, sparse operators and singular integrals. It also contains the proofs of Theorems \ref{thmmax}, \ref{thmdich} and \ref{thmAB}.

The other sections are about directional Banach function spaces. Section \ref{sec:prelim} contains some further facts about matrix weights. Directional spaces and the target space are introduced in Section \ref{secdir}. In Section \ref{secjoint} we prove Theorems \ref{thmE}, \ref{thmF}, \ref{thmQ}, \ref{thmR}, \ref{thmnecfam} and \ref{thmEx}, the equivalence of (a)--(d) in Theorem \ref{thmB}, Proposition \ref{propVoff}, and the results on Morrey spaces. The construction of the matrix weights, which is the longest proof, is given in Subsections \ref{sec:pTJc}--\ref{sec:pend}. It does not depend on the applications that precede it. In Section \ref{sec:riesz} we prove the equivalence of (a), (e) and (f) in Theorem \ref{thmB}, and Section \ref{s:opsdir} contains the proof of Theorem \ref{thmops} and bounds for multilinear fractional integrals. Sections \ref{secdir}--\ref{sec:riesz} can be read independently of Sections \ref{s:maximal}--\ref{s:appl}, except that Section \ref{sec:riesz} uses Theorem \ref{t:czo}(i) and Subsection \ref{sec:pR} uses Theorem \ref{t:main}(i).

Theorem \ref{t:size2}(ii), Theorem \ref{t:log} and the estimate for $N_2$ in Theorem \ref{thmAB} depend on the preprint \cite{DoPe}. All other results are independent of it.

\section{Matrix weight classes}
\label{s:classes}

\subsection{Notation}
We write $A\lesssim B$ if $A\leq cB$ with a constant $c>0$ that depends only on $d,m,n_1,\ldots,n_m$ and on the exponents that are present, and $A\simeq B$ if $A\lesssim B$ and $B\lesssim A$. The constants never depend on the weights, on the functions or on the cubes. We write $\one_E$ for the indicator function of a set $E$. A \emph{weight} is a measurable function $w:\mathbf{R}^d\to(0,\infty)$, and $w(E):=\int_Ew\,\mathrm{d}x$. We denote by $\mathcal{L}(\mathbf{C}^n)$ the space of linear operators on $\mathbf{C}^n$. We will often use that $\|AB\|=\|BA\|$ if $A,B$ are Hermitian, and that the norm of a tensor product of operators is the product of the norms.

In all sections up to Section \ref{s:appl}, except for Section \ref{s:off}, the numbers $\frac1{p_{m+1}},\frac1{q_{m+1}},\frac1{r_{m+1}}$ are defined by \eqref{e:mplus1}, and $t_1,\ldots,t_{m+1}$ are the exponents in Definition \ref{d:class} for the tuple $\vec{p}$.

$B(x,t)$ is the ball with centre $x$ and radius $t$, $\ell(Q)$ is the side length of a cube $Q$, and $M$ is the Hardy--Littlewood maximal operator. For a scalar function $h$ and $a\geq1$ let $M_ah:=M(|h|^a)^{\frac1a}$. The letters $c,C$ denote positive constants that may change from line to line; their dependence is indicated where it matters. Some letters have different meanings in different sections. For instance, $\kappa$ and $\rho$ always have the meaning given last.

\subsection{Dyadic grids}
As in \cite[Section 2.2]{Nie1} we fix $3^d$ dyadic grids $\mathcal{D}^1,\ldots,\mathcal{D}^{3^d}$ such that for each cube $Q\subseteq\mathbf{R}^d$ there are an index $i\in\{1,\ldots,3^d\}$ and a cube $\widetilde Q\in\mathcal{D}^i$ with $Q\subseteq\widetilde Q$ and $|\widetilde Q|\leq6^d|Q|$. We set $\mathcal{D}:=\bigcup_{i=1}^{3^d}\mathcal{D}^i$, which is a countable family. Since $\langle g\rangle_{a,Q}\leq6^{\frac da}\langle g\rangle_{a,\widetilde Q}$ for all $a\in(0,\infty]$, it suffices to consider the cubes in $\mathcal{D}$ in Definition \ref{d:class}, at the cost of a factor $6^{d\left(\frac1r-\frac1s\right)}$.

\subsection{Reducing operators}
We use the following special case of \cite[Corollary 2.5 and Lemma 2.6]{KN}. Let $a\in(0,\infty]$, let $Q$ be a cube and let $V:Q\to\mathcal{L}(\mathbf{C}^n)$ be a measurable function whose values are positive definite Hermitian matrices almost everywhere and which satisfies $\langle\|V\|\rangle_{a,Q}<\infty$. Then there is a positive definite Hermitian matrix $A\in\mathcal{L}(\mathbf{C}^n)$ with
\begin{equation}
\label{e:reducing}
\langle\|VB\|\rangle_{a,Q}\simeq\|AB\|\quad\text{for all }B\in\mathcal{L}(\mathbf{C}^n),\qquad\langle|Vu|\rangle_{a,Q}\simeq|Au|\quad\text{for all }u\in\mathbf{C}^n,
\end{equation}
where the implicit constants depend only on $a$ and $n$. Such an $A$ is called a reducing operator of $V$.

Let $(\vec{r},s)\leq\vec{p}$ and $\vec{W}\in A_{\vec{p},(\vec{r},s)}$. By \cite[Proposition 3.2]{KN} we have
\begin{equation*}
\langle\|W_j^{-1}\|\rangle_{t_j,Q}<\infty,\quad j=1,\ldots,m,\qquad\langle\|\mathbf{W}\|\rangle_{t_{m+1},Q}<\infty
\end{equation*}
for all cubes $Q$. We denote by $A_{j,Q}$ the reducing operator of $W_j^{-1}$ with $a=t_j$, so that
\begin{equation}
\label{e:Aj}
\langle\|W_j^{-1}B\|\rangle_{t_j,Q}\simeq\|A_{j,Q}B\|,\qquad\langle|W_j^{-1}u|\rangle_{t_j,Q}\simeq|A_{j,Q}u|.
\end{equation}
Moreover, we set $\mathbf{A}_Q:=\bigotimes_{j=1}^mA_{j,Q}$ and
\begin{equation}
\label{e:psi}
\psi_Q(x):=\|\mathbf{W}(x)\mathbf{A}_Q\|=\prod_{j=1}^m\|W_j(x)A_{j,Q}\|.
\end{equation}
Since $\|W_j(x)W_j(y)^{-1}\|=\|W_j(y)^{-1}W_j(x)\|$, \eqref{e:Aj} with $B=W_j(x)$ gives
\begin{equation}
\label{e:inner}
\big\langle\|W_j(x)W_j^{-1}\|\big\rangle_{t_j,Q}\simeq\|W_j(x)A_{j,Q}\|
\end{equation}
for almost every $x$. Consequently,
\begin{equation}
\label{e:psichar}
\langle\psi_Q\rangle_{t_{m+1},Q}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}\quad\text{for all cubes }Q,\qquad[\vec{W}]_{\vec{p},(\vec{r},s)}\lesssim\sup_{Q\in\mathcal{D}}\langle\psi_Q\rangle_{t_{m+1},Q}.
\end{equation}

\subsection{Constants attached to a cube}
\label{ss:local}
Let $(\vec{r},s)\leq\vec{p}$ and $\vec{W}\in A_{\vec{p},(\vec{r},s)}$. For a cube $Q$ and $j\in\{1,\ldots,m\}$ we define
\begin{equation*}
\kappa_j(Q):=\sup_{u\in\mathbf{C}^{n_j}\setminus\{0\}}\frac{\langle|W_j^{-1}u|\rangle_{t_j,Q}}{\exp\Big(\frac1{|Q|}\int_Q\log|W_j^{-1}u|\,\mathrm{d}x\Big)},
\end{equation*}
and
\begin{equation*}
\kappa_{m+1}(Q):=\sup_{u}\frac{\langle|\mathbf{W} u|\rangle_{t_{m+1},Q}}{\exp\Big(\frac1{|Q|}\int_Q\log|\mathbf{W} u|\,\mathrm{d}x\Big)},
\end{equation*}
where the second supremum is taken over all non-zero \emph{elementary tensors} $u=u_1\otimes\cdots\otimes u_m$, $u_j\in\mathbf{C}^{n_j}$. By Jensen's inequality these numbers are at least $1$. If we need to indicate the weights and the exponents, we write $\kappa_j^{\vec{W},\vec{p}}(Q)$. Estimates for the single functions $|W_j^{-1}u|$ and $|\mathbf{W}u|$ can be found in \cite[Theorem 4.4, Proposition 4.5 and Corollary 4.13]{KN}. We need estimates for products of these numbers. The following lemma is the reason for the shape of \eqref{e:Gamma}.

\begin{lemma}
\label{l:joint}
Let $(\vec{r},s)\leq\vec{p}$ and $\vec{W}\in A_{\vec{p},(\vec{r},s)}$. For all cubes $Q$ we have
\begin{equation*}
\prod_{j=1}^m\kappa_j(Q)\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}\qquad\text{and}\qquad\kappa_{m+1}(Q)\prod_{\substack{j=1,\ldots,m\\n_j=1}}\kappa_j(Q)\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}.
\end{equation*}
In particular, $[\vec{W}]_{\vec{p},(\vec{r},s)}\gtrsim1$.
\end{lemma}

\begin{proof}
Let $u_j,v_j\in\mathbf{C}^{n_j}\setminus\{0\}$ be related by
\begin{equation}
\label{e:dual}
v_j=\frac{A_{j,Q}^2u_j}{|A_{j,Q}u_j|^2},\qquad\text{or, equivalently,}\qquad u_j=\frac{A_{j,Q}^{-2}v_j}{|A_{j,Q}^{-1}v_j|^2}.
\end{equation}
Then $\langle v_j,u_j\rangle=1$ and $|A_{j,Q}^{-1}v_j||A_{j,Q}u_j|=1$. Since $W_j(x)$ is Hermitian, we have
\begin{equation}
\label{e:dualpoint}
|W_j(x)v_j||W_j(x)^{-1}u_j|\geq|\langle W_j(x)v_j,W_j(x)^{-1}u_j\rangle|=1
\end{equation}
for almost every $x$, with equality if $n_j=1$. We put $v:=v_1\otimes\cdots\otimes v_m$. From $|\mathbf{W} v|\leq\psi_Q|\mathbf{A}_Q^{-1}v|$ and \eqref{e:psichar} we obtain
\begin{equation}
\label{e:Wv}
\langle|\mathbf{W} v|\rangle_{t_{m+1},Q}\prod_{j=1}^m|A_{j,Q}u_j|\leq\langle\psi_Q\rangle_{t_{m+1},Q}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}.
\end{equation}
The logarithms of all functions that appear here are integrable over $Q$. Indeed, the positive parts of $\log|W_j^{-1}u_j|$ and of $\log|\mathbf{W} v|$ are integrable. By \eqref{e:dualpoint} we have $\log|W_jv_j|\geq-\log|W_j^{-1}u_j|$, and
\begin{equation*}
\log|W_jv_j|=\log|\mathbf{W} v|-\sum_{i\neq j}\log|W_iv_i|\leq\log|\mathbf{W} v|+\sum_{i\neq j}\log|W_i^{-1}u_i|.
\end{equation*}
Thus $\log|W_jv_j|$ is integrable, and since $\log|W_j^{-1}u_j|\geq-\log|W_jv_j|$, so is $\log|W_j^{-1}u_j|$.

For the first estimate let $u_1,\ldots,u_m$ be arbitrary and define $v_1,\ldots,v_m$ by \eqref{e:dual}. By \eqref{e:Aj}, \eqref{e:dualpoint}, Jensen's inequality and \eqref{e:Wv},
\begin{align*}
\prod_{j=1}^m\frac{\langle|W_j^{-1}u_j|\rangle_{t_j,Q}}{\exp\Big(\frac1{|Q|}\int_Q\log|W_j^{-1}u_j|\,\mathrm{d}x\Big)}&\lesssim\exp\bigg(\frac1{|Q|}\int_Q\log|\mathbf{W} v|\,\mathrm{d}x\bigg)\prod_{j=1}^m|A_{j,Q}u_j|\\
&\leq\langle|\mathbf{W} v|\rangle_{t_{m+1},Q}\prod_{j=1}^m|A_{j,Q}u_j|\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}.
\end{align*}

For the second estimate let $v=v_1\otimes\cdots\otimes v_m\neq0$ be arbitrary and define $u_1,\ldots,u_m$ by \eqref{e:dual}. If $n_j=1$, then the quotient in the definition of $\kappa_j(Q)$ does not depend on the vector, and there is equality in \eqref{e:dualpoint}. We apply \eqref{e:dualpoint} for the indices with $n_j\geq2$, then Jensen's inequality and \eqref{e:Aj}, to get
\begin{align*}
&\exp\bigg(-\frac1{|Q|}\int_Q\log|\mathbf{W} v|\,\mathrm{d}x\bigg)\prod_{n_j=1}\exp\bigg(-\frac1{|Q|}\int_Q\log|W_j^{-1}u_j|\,\mathrm{d}x\bigg)\\
&\qquad=\prod_{n_j\geq2}\exp\bigg(-\frac1{|Q|}\int_Q\log|W_jv_j|\,\mathrm{d}x\bigg)\\
&\qquad\leq\prod_{n_j\geq2}\exp\bigg(\frac1{|Q|}\int_Q\log|W_j^{-1}u_j|\,\mathrm{d}x\bigg)\lesssim\prod_{n_j\geq2}|A_{j,Q}u_j|.
\end{align*}
We multiply by $\langle|\mathbf{W} v|\rangle_{t_{m+1},Q}$ and by $\langle|W_j^{-1}u_j|\rangle_{t_j,Q}\simeq|A_{j,Q}u_j|$ for the indices with $n_j=1$, and use \eqref{e:Wv}. Taking the supremum over $v$ finishes the proof.
\end{proof}

\begin{corollary}
\label{c:comb}
Let $(\vec{r},s)\leq\vec{p}$ and $\vec{W}\in A_{\vec{p},(\vec{r},s)}$, and let $a_1,\ldots,a_{m+1}\geq0$. For all cubes $Q$ we have
\begin{equation*}
\prod_{j=1}^{m+1}\kappa_j(Q)^{a_j}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}^{\max\left(a_{m+1}+\max_{n_j\geq2}a_j,\,a_1,\ldots,a_m\right)},
\end{equation*}
where the implicit constant depends in addition on $a_1,\ldots,a_{m+1}$, and where the maximum over the indices $j\in\{1,\ldots,m\}$ with $n_j\geq2$ is interpreted as $0$ if there are no such indices.
\end{corollary}

\begin{proof}
Let $\alpha_1$ and $\alpha_2$ be the maxima of the $a_j$ over the $j\in\{1,\ldots,m\}$ with $n_j=1$ and with $n_j\geq2$, respectively, or $0$ if there are no such indices. By Lemma \ref{l:joint} there is a constant $c\geq1$ such that $X:=\log\big(c[\vec{W}]_{\vec{p},(\vec{r},s)}\big)$ satisfies
\begin{equation*}
\log\kappa_{m+1}(Q)\leq X-Y,\qquad\sum_{n_j\geq2}\log\kappa_j(Q)\leq X-Y,\qquad\text{where}\quad Y:=\sum_{n_j=1}\log\kappa_j(Q)\in[0,X].
\end{equation*}
Hence the logarithm of the left-hand side is at most $(a_{m+1}+\alpha_2)(X-Y)+\alpha_1Y$. This is an affine function of $Y\in[0,X]$, so it is at most $\max(a_{m+1}+\alpha_2,\alpha_1)X$.
\end{proof}

If $n_j\geq2$, then $\kappa_{m+1}(Q)\kappa_j(Q)$ is in general not bounded by the weight constant. For $d=1$, $m\geq1$ and $n_1=2$ one can take $W_1(x)=\operatorname{diag}(|x|^{-a},|x|^b)$ and all other weights equal to the identity. If $\frac1{t_1},\frac1{t_{m+1}}>0$ and if $0<a<\frac1{t_{m+1}}$ and $0<b<\frac1{t_1}$ are close to these upper bounds, then $\kappa_{m+1}([-1,1])$ is large because of the first entry, and $\kappa_1([-1,1])$ is large because of the second one.

\section{Two types of maximal estimates}
\label{s:maximal}

\subsection{An estimate that does not depend on the weights}

\begin{lemma}
\label{l:embed}
Let $(\sigma_u)_{u\in\mathcal U}$ be a family of locally integrable weights, and for each $Q\in\mathcal{D}$ let $K(Q)\in[1,\infty)$ be such that
\begin{equation}
\label{e:Khyp}
\langle\sigma_u\rangle_{1,Q}\leq K(Q)\exp\bigg(\frac1{|Q|}\int_Q\log\sigma_u\,\mathrm{d}x\bigg)\qquad\text{for all }u\in\mathcal U.
\end{equation}
For each $Q\in\mathcal{D}$ let $u(Q)\in\mathcal U$, and let $0<\theta<1$. Then the operator
\begin{equation*}
\mathcal{M}F(x):=\sup_{\substack{Q\in\mathcal{D}\\Q\ni x}}\frac1{K(Q)}\bigg(\frac1{|Q|}\int_Q\bigg(\frac{\sigma_{u(Q)}}{\langle\sigma_{u(Q)}\rangle_{1,Q}}\bigg)^{1-\theta}F^\theta\,\mathrm{d}x\bigg)^{\frac1\theta},\qquad F\geq0,
\end{equation*}
satisfies $\|\mathcal{M}F\|_{L^1(\mathbf{R}^d)}\leq c_{\theta,d}\|F\|_{L^1(\mathbf{R}^d)}$.
\end{lemma}

The point is that $c_{\theta,d}$ depends neither on the weights $\sigma_u$ nor on the numbers $K(Q)$ nor on the choice of the $u(Q)$.

\begin{proof}
It is enough to consider one of the grids and, by monotone convergence, a finite family $\mathcal{Q}$ of cubes in it. We choose for each $x\in\bigcup_{Q\in\mathcal{Q}}Q$ a cube in $\mathcal{Q}$ at which the supremum is attained, and we let $E_Q\subseteq Q$ be the set of those $x$ for which $Q$ was chosen. The sets $E_Q$ are pairwise disjoint. We put
\begin{equation*}
\lambda_Q:=\frac{|E_Q|}{|Q|K(Q)}\in[0,1],\qquad\Phi_Q:=\sum_{\substack{Q'\in\mathcal{Q}\\Q'\subseteq Q}}\lambda_{Q'}\one_{Q'}.
\end{equation*}

\emph{Step 1.} We claim that $\int_Q\Phi_Q\sigma_u\,\mathrm{d}x\leq4\sigma_u(Q)$ for all $Q\in\mathcal{Q}$ and $u\in\mathcal U$. By \eqref{e:Khyp} and Jensen's inequality, $K(Q')^{-1}\langle\sigma_u\rangle_{1,Q'}\leq\langle\sigma_u\rangle_{\frac12,Q'}$. If $M$ denotes the dyadic maximal operator with respect to the given grid, we get
\begin{align*}
\int_Q\Phi_Q\sigma_u\,\mathrm{d}x&=\sum_{\substack{Q'\in\mathcal{Q}\\Q'\subseteq Q}}|E_{Q'}|\frac{\langle\sigma_u\rangle_{1,Q'}}{K(Q')}\\
&\leq\sum_{\substack{Q'\in\mathcal{Q}\\Q'\subseteq Q}}\int_{E_{Q'}}\big(M(\sigma_u^{\frac12}\one_Q)\big)^2\,\mathrm{d}x\leq\big\|M(\sigma_u^{\frac12}\one_Q)\big\|_{L^2(\mathbf{R}^d)}^2\leq4\sigma_u(Q).
\end{align*}

\emph{Step 2.} For $Q\in\mathcal{Q}$ and $k=0,1,2,\ldots$ let $\Omega_k(Q):=\{x\in Q:\Phi_Q(x)\geq9k\}$. We claim that
\begin{equation}
\label{e:decay}
\sigma_u(\Omega_k(Q))\leq2^{-k}\sigma_u(Q)\qquad\text{for all }u\in\mathcal U.
\end{equation}
For $k=0$ this is trivial, and for $k=1$ it follows from Step 1. Let $k\geq1$ and suppose that \eqref{e:decay} holds for $k$. Let $\mathcal{Q}_k$ be the collection of the maximal cubes $Q'\in\mathcal{Q}$, $Q'\subseteq Q$, for which the sum of all $\lambda_{Q''}$ with $Q''\in\mathcal{Q}$, $Q'\subseteq Q''\subseteq Q$ is at least $9k$. These cubes are pairwise disjoint and their union is $\Omega_k(Q)$. By maximality, $\Phi_Q<9k+\Phi_{Q'}$ on $Q'\in\mathcal{Q}_k$. Hence $\Omega_{k+1}(Q)\cap Q'\subseteq\{x\in Q':\Phi_{Q'}(x)>9\}$, and by Step 1 for $Q'$ this set has $\sigma_u$-measure at most $\frac49\sigma_u(Q')\leq\frac12\sigma_u(Q')$. Summing over $Q'\in\mathcal{Q}_k$ we obtain $\sigma_u(\Omega_{k+1}(Q))\leq\frac12\sigma_u(\Omega_k(Q))$, which proves the claim.

\emph{Step 3.} Let $Q\in\mathcal{Q}$ and $D_k(Q):=\Omega_k(Q)\setminus\Omega_{k+1}(Q)$. By H\"{o}lder's inequality and \eqref{e:decay} for $u=u(Q)$,
\begin{align*}
\int_Q\bigg(\frac{\sigma_{u(Q)}}{\langle\sigma_{u(Q)}\rangle_{1,Q}}\bigg)^{1-\theta}F^\theta\,\mathrm{d}x&\leq\sum_{k=0}^\infty\bigg(\frac{\sigma_{u(Q)}(\Omega_k(Q))}{\langle\sigma_{u(Q)}\rangle_{1,Q}}\bigg)^{1-\theta}\bigg(\int_{D_k(Q)}F\,\mathrm{d}x\bigg)^\theta\\
&\leq|Q|^{1-\theta}\sum_{k=0}^\infty2^{-k(1-\theta)}\bigg(\int_{D_k(Q)}F\,\mathrm{d}x\bigg)^\theta.
\end{align*}
Applying H\"{o}lder's inequality once more, now to the sum over $k$ with the weights $2^{-k(1-\theta)}$, we find
\begin{equation*}
|Q|\bigg(\frac1{|Q|}\int_Q\bigg(\frac{\sigma_{u(Q)}}{\langle\sigma_{u(Q)}\rangle_{1,Q}}\bigg)^{1-\theta}F^\theta\,\mathrm{d}x\bigg)^{\frac1\theta}\lesssim\sum_{k=0}^\infty2^{-k(1-\theta)}\int_{D_k(Q)}F\,\mathrm{d}x.
\end{equation*}
By the choice of the sets $E_Q$ it follows that
\begin{equation*}
\int_{\mathbf{R}^d}\mathcal{M}F\,\mathrm{d}x\lesssim\sum_{Q\in\mathcal{Q}}\lambda_Q\sum_{k=0}^\infty2^{-k(1-\theta)}\int_{D_k(Q)}F\,\mathrm{d}x=\int_{\mathbf{R}^d}F(x)\sum_{k=0}^\infty2^{-k(1-\theta)}\sum_{\substack{Q\in\mathcal{Q}\\x\in D_k(Q)}}\lambda_Q\,\mathrm{d}x.
\end{equation*}
Fix $x$ and let $Q_1\subsetneq Q_2\subsetneq\cdots$ be the cubes in $\mathcal{Q}$ that contain $x$. Then $\Phi_{Q_i}(x)=\lambda_{Q_1}+\cdots+\lambda_{Q_i}$, and $x\in D_k(Q_i)$ means that this partial sum lies in $[9k,9k+9)$. Since $\lambda_Q\leq1$, the inner sum is at most $10$. This proves the lemma.
\end{proof}

\subsection{Two stopping time estimates}
The estimates in this subsection go back to Goldberg \cite{Gol}; see also \cite[Lemma 5.6]{KN}. We need them for all exponents, including the endpoints, and we start with the common part of the proofs.

\begin{lemma}
\label{l:half}
Let $I$ be a finite set, let $a_i\in(0,\infty]$ for $i\in I$, and let $c>0$. There is a number $\Lambda>1$ that depends only on $c$ and on the $a_i$ such that the following holds. If $Q$ is a cube, if $h_i\geq0$ are functions on $Q$ with $\langle h_i\rangle_{a_i,Q}\leq c$, and if $\mathcal{Q}$ is a collection of pairwise disjoint cubes $Q'\subseteq Q$ with
\begin{equation*}
c\prod_{i\in I}\langle h_i\rangle_{a_i,Q'}>\Lambda\qquad\text{for all }Q'\in\mathcal{Q},
\end{equation*}
then $\sum_{Q'\in\mathcal{Q}}|Q'|\leq\frac12|Q|$.
\end{lemma}

\begin{proof}
If $a_i=\infty$, then $\langle h_i\rangle_{a_i,Q'}\leq c$ for all $Q'\subseteq Q$. Thus we may remove these indices and replace $\Lambda$ by $\Lambda\max(1,c)^{-|I|}$. If no index remains, then $\mathcal{Q}=\emptyset$ for $\Lambda$ large. Otherwise we put $\frac1a:=\sum_{i\in I}\frac1{a_i}\in(0,\infty)$. By H\"{o}lder's inequality for sums,
\begin{equation*}
\bigg(\frac{\Lambda}{c}\bigg)^a\sum_{Q'\in\mathcal{Q}}|Q'|\leq\sum_{Q'\in\mathcal{Q}}\prod_{i\in I}\bigg(\int_{Q'}h_i^{a_i}\,\mathrm{d}x\bigg)^{\frac a{a_i}}\leq\prod_{i\in I}\bigg(\int_Qh_i^{a_i}\,\mathrm{d}x\bigg)^{\frac a{a_i}}\leq\max(1,c)^{a|I|}|Q|,
\end{equation*}
and the claim follows if $\Lambda$ is large.
\end{proof}

Let $(\vec{r},s)\leq\vec{p}$ and $\vec{W}\in A_{\vec{p},(\vec{r},s)}$. For $l\in\{1,\ldots,m\}$ and a cube $Q$ we consider the function
\begin{equation*}
W_l\prod_{\substack{j=1,\ldots,m\\j\neq l}}\|W_jA_{j,Q}\|.
\end{equation*}
Its norm is at most $\|A_{l,Q}^{-1}\|\psi_Q$, so by \eqref{e:psichar} it has a reducing operator $C_{l,Q}\in\mathcal{L}(\mathbf{C}^{n_l})$ with $a=t_{m+1}$. We set
\begin{equation}
\label{e:zeta}
\zeta_{l,Q}(x):=\|W_l(x)C_{l,Q}^{-1}\|\prod_{\substack{j=1,\ldots,m\\j\neq l}}\|W_j(x)A_{j,Q}\|,\qquad\text{so that}\qquad\langle\zeta_{l,Q}\rangle_{t_{m+1},Q}\simeq1,
\end{equation}
and
\begin{equation}
\label{e:g}
g_{l,Q}(x):=\|C_{l,Q}W_l(x)^{-1}\|\quad\text{for }l\in\{1,\ldots,m\},\qquad g_{m+1,Q}(x):=\psi_Q(x).
\end{equation}

\begin{lemma}
\label{l:stop}
Let $l\in\{1,\ldots,m+1\}$ with $\frac1{r_l}-\frac1{p_l}>0$, and let $\mathcal{Q}$ be a finite family of cubes in one of the grids $\mathcal{D}^i$. Then for all $Q\in\mathcal{Q}$
\begin{equation*}
\int_Q\sup_{\substack{Q'\in\mathcal{Q}\\Q'\subseteq Q}}\big(g_{l,Q'}\one_{Q'}\big)^{t_l}\,\mathrm{d}x\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}^{t_l}|Q|.
\end{equation*}
\end{lemma}

\begin{proof}
We first show that for all cubes $Q$
\begin{equation}
\label{e:gsingle}
\langle g_{l,Q}\rangle_{t_l,Q}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}.
\end{equation}
For $l=m+1$ this is \eqref{e:psichar}. For $l\leq m$, \eqref{e:Aj} and the definition of $C_{l,Q}$ give
\begin{equation*}
\langle\|C_{l,Q}W_l^{-1}\|\rangle_{t_l,Q}\simeq\|A_{l,Q}C_{l,Q}\|=\|C_{l,Q}A_{l,Q}\|\simeq\langle\psi_Q\rangle_{t_{m+1},Q}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}.
\end{equation*}

Next we compare two cubes $Q'\subseteq Q$. Let $\Delta_{Q,Q'}:=\prod_{j=1}^m\|A_{j,Q}^{-1}A_{j,Q'}\|$ if $l=m+1$, and $\Delta_{Q,Q'}:=\|C_{l,Q'}C_{l,Q}^{-1}\|$ if $l\leq m$. Then
\begin{equation}
\label{e:gcompare}
g_{l,Q'}\leq\Delta_{Q,Q'}\,g_{l,Q}.
\end{equation}
By \eqref{e:Aj} for the cube $Q'$ we have $\|A_{j,Q}^{-1}A_{j,Q'}\|=\|A_{j,Q'}A_{j,Q}^{-1}\|\simeq\langle\|W_j^{-1}A_{j,Q}^{-1}\|\rangle_{t_j,Q'}$. If $l\leq m$, this and $\|W_jA_{j,Q'}\|\leq\|W_jA_{j,Q}\|\|A_{j,Q}^{-1}A_{j,Q'}\|$ imply
\begin{equation*}
\|C_{l,Q'}C_{l,Q}^{-1}\|\simeq\bigg\langle\|W_lC_{l,Q}^{-1}\|\prod_{j\neq l}\|W_jA_{j,Q'}\|\bigg\rangle_{t_{m+1},Q'}\lesssim\langle\zeta_{l,Q}\rangle_{t_{m+1},Q'}\prod_{j\neq l}\langle\|W_j^{-1}A_{j,Q}^{-1}\|\rangle_{t_j,Q'}.
\end{equation*}
In both cases $\Delta_{Q,Q'}$ is bounded by a constant times a product of averages over $Q'$ of functions whose corresponding averages over $Q$ are $\simeq1$. By Lemma \ref{l:half} there is a number $\Lambda>1$, not depending on the weights, such that the maximal cubes $Q'\in\mathcal{Q}$, $Q'\subseteq Q$, with $\Delta_{Q,Q'}>\Lambda$ have total measure at most $\frac12|Q|$. We denote the collection of these cubes by $\mathcal{Q}(Q)$.

Since $\mathcal{Q}$ is finite, there is a smallest number $B\geq0$ such that the left-hand side of the asserted estimate is at most $B|Q|$ for all $Q\in\mathcal{Q}$. Fix $Q\in\mathcal{Q}$. If $Q'\in\mathcal{Q}$, $Q'\subseteq Q$, is not contained in a cube of $\mathcal{Q}(Q)$, then $g_{l,Q'}\leq\Lambda g_{l,Q}$ by \eqref{e:gcompare}. Hence, by \eqref{e:gsingle},
\begin{align*}
\int_Q\sup_{\substack{Q'\in\mathcal{Q}\\Q'\subseteq Q}}\big(g_{l,Q'}\one_{Q'}\big)^{t_l}\,\mathrm{d}x&\leq\int_Q\big(\Lambda g_{l,Q}\big)^{t_l}\,\mathrm{d}x\\
&\quad+\sum_{R\in\mathcal{Q}(Q)}\int_R\sup_{\substack{Q'\in\mathcal{Q}\\Q'\subseteq R}}\big(g_{l,Q'}\one_{Q'}\big)^{t_l}\,\mathrm{d}x\\
&\leq c\,[\vec{W}]_{\vec{p},(\vec{r},s)}^{t_l}|Q|+\frac B2|Q|,
\end{align*}
so $B\leq2c\,[\vec{W}]_{\vec{p},(\vec{r},s)}^{t_l}$.
\end{proof}

\section{The construction of the new weights}
\label{s:step}

\subsection{Setting}
\label{ss:setting}
In this section we fix $\vec{p},\vec{q}\geq(\vec{r},s)$ with $p<\infty$ and $\vec{W}\in A_{\vec{p},(\vec{r},s)}$, and we put
\begin{equation*}
J_+:=\bigg\{j\in\{1,\ldots,m+1\}:\frac1{p_j}>\frac1{q_j}\bigg\}.
\end{equation*}
We assume that there is \emph{exactly one} $l\in\{1,\ldots,m+1\}$ with $\frac1{p_l}<\frac1{q_l}$, and that
\begin{equation}
\label{e:posplus}
\frac1{r_j}-\frac1{p_j}>0\qquad\text{for all }j\in J_+.
\end{equation}
By \eqref{e:sums} the set $J_+$ is not empty, and
\begin{equation}
\label{e:balance}
\sum_{j\in J_+}\bigg(\frac1{p_j}-\frac1{q_j}\bigg)=\frac1{q_l}-\frac1{p_l}.
\end{equation}
Moreover, $\frac1{r_l}-\frac1{p_l}>\frac1{r_l}-\frac1{q_l}\geq0$. The case $\frac1{q_l}=\frac1{r_l}$ is included, and so are the cases in which $\frac1{p_j}=\frac1{q_j}=\frac1{r_j}$ for some of the remaining indices. For $j\in J_+$ we put
\begin{equation*}
\theta_j:=\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{q_j}}\in(0,1).
\end{equation*}
For $j\in J_+$ with $j\leq m$ and $u\in\mathbf{C}^{n_j}\setminus\{0\}$ let $w_{j,u}:=|W_j^{-1}u|$, and for non-zero elementary tensors $u$ let $w_{m+1,u}:=|\mathbf{W} u|$. For $F\geq0$ and a cube $Q$ we define
\begin{equation}
\label{e:Mj}
M_{j,Q}(F):=\kappa_j(Q)^{-t_j}\sup_u\Bigg(\frac1{|Q|}\int_Q\Bigg(\frac{w_{j,u}}{\langle w_{j,u}\rangle_{t_j,Q}}\Bigg)^{\frac1{\frac1{r_j}-\frac1{q_j}}}F^{\theta_j}\,\mathrm{d}x\Bigg)^{\frac1{\theta_j}}
\end{equation}
and $M_Q(F):=\max_{j\in J_+}M_{j,Q}(F)$. Since
\begin{equation*}
\bigg(\frac1{r_j}-\frac1{q_j}\bigg)\theta_j=\frac1{p_j}-\frac1{q_j},\qquad\bigg(\frac1{r_j}-\frac1{q_j}\bigg)(1-\theta_j)=\frac1{r_j}-\frac1{p_j},
\end{equation*}
the definition of $M_{j,Q}(F)$ can be read as the estimate
\begin{equation}
\label{e:up}
\Big\langle w_{j,u}F^{\frac1{p_j}-\frac1{q_j}}\Big\rangle_{\frac1{\frac1{r_j}-\frac1{q_j}},Q}\leq\langle w_{j,u}\rangle_{t_j,Q}\,\kappa_j(Q)^{\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}}\,M_{j,Q}(F)^{\frac1{p_j}-\frac1{q_j}}
\end{equation}
for all $j\in J_+$ and all $u$.

\subsection{A Rubio de Francia algorithm}

\begin{lemma}
\label{l:S}
Let $j\in J_+$. The operators
\begin{equation*}
\mathcal{M}_jF:=\sup_{Q\in\mathcal{D}}M_{j,Q}(F)\one_Q,\qquad\mathcal{S}_jF:=\sup_{Q\in\mathcal{D}}\bigg(\frac{g_{l,Q}}{[\vec{W}]_{\vec{p},(\vec{r},s)}}\bigg)^{t_l}M_{j,Q}(F)\one_Q
\end{equation*}
satisfy $\|\mathcal{M}_jF\|_{L^1(\mathbf{R}^d)}\lesssim\|F\|_{L^1(\mathbf{R}^d)}$ and $\|\mathcal{S}_jF\|_{L^1(\mathbf{R}^d)}\lesssim\|F\|_{L^1(\mathbf{R}^d)}$ for all measurable $F\geq0$.
\end{lemma}

\begin{proof}
For $\mathcal{M}_j$ we apply Lemma \ref{l:embed} with $\sigma_u:=w_{j,u}^{t_j}$, $\theta:=\theta_j$ and $K(Q):=\kappa_j(Q)^{t_j}$, which is finite by Lemma \ref{l:joint}. Condition \eqref{e:Khyp} is the definition of $\kappa_j(Q)$. For $u(Q)$ we take a vector for which the supremum in \eqref{e:Mj} is attained up to a factor $2$. If $F\in L^1(\mathbf{R}^d)$, then H\"{o}lder's inequality gives $M_{j,Q}(F)\leq\langle F\rangle_{1,Q}<\infty$.

For $\mathcal{S}_j$ it is enough to consider a finite family $\mathcal{Q}$ of cubes in one grid. We decompose into level sets as in the proofs of \cite[Theorem 3.2]{Gol} and \cite[Theorem 5.4]{KN}. For $k\in\mathbf{Z}$ let $\mathcal{Q}_k$ be the collection of the maximal cubes $R\in\mathcal{Q}$ with $2^k<M_{j,R}(F)\leq2^{k+1}$. If $x$ is a point at which the supremum over $\mathcal{Q}$ is positive and attained at $Q\in\mathcal{Q}$, then $2^k<M_{j,Q}(F)\leq2^{k+1}$ for some $k$ and $Q\subseteq R$ for some $R\in\mathcal{Q}_k$. By Lemma \ref{l:stop},
\begin{align*}
&\int_{\mathbf{R}^d}\sup_{Q\in\mathcal{Q}}\bigg(\frac{g_{l,Q}}{[\vec{W}]_{\vec{p},(\vec{r},s)}}\bigg)^{t_l}M_{j,Q}(F)\one_Q\,\mathrm{d}x\\
&\qquad\leq\sum_{k\in\mathbf{Z}}2^{k+1}\sum_{R\in\mathcal{Q}_k}\int_R\sup_{\substack{Q\in\mathcal{Q}\\Q\subseteq R}}\bigg(\frac{g_{l,Q}\one_Q}{[\vec{W}]_{\vec{p},(\vec{r},s)}}\bigg)^{t_l}\,\mathrm{d}x\\
&\qquad\lesssim\sum_{k\in\mathbf{Z}}2^k\big|\{\mathcal{M}_jF>2^k\}\big|\lesssim\|\mathcal{M}_jF\|_{L^1(\mathbf{R}^d)}.
\end{align*}
Now the estimate for $\mathcal{M}_j$ gives the result.
\end{proof}

\begin{lemma}
\label{l:F}
Let $f\in L^1(\mathbf{R}^d)$ be positive almost everywhere. Then there is a measurable function $F$ with $f\leq F<\infty$ almost everywhere, $\|F\|_{L^1(\mathbf{R}^d)}\leq2\|f\|_{L^1(\mathbf{R}^d)}$, and
\begin{equation}
\label{e:Fprop}
M_Q(F)\lesssim F(x),\qquad\bigg(\frac{g_{l,Q}(x)}{[\vec{W}]_{\vec{p},(\vec{r},s)}}\bigg)^{t_l}M_Q(F)\lesssim F(x)
\end{equation}
for all $Q\in\mathcal{D}$ and almost every $x\in Q$.
\end{lemma}

\begin{proof}
Let $\theta:=\min_{j\in J_+}\theta_j$. Let $S$ be one of the operators $\mathcal{M}_j$, $\mathcal{S}_j$, and let $\varphi_1,\varphi_2,\ldots\geq0$. By \eqref{e:Mj}, $M_{j,Q}\big(\varphi^{\frac1\theta}\big)^\theta$ is a supremum over $u$ of constants times norms of $\varphi$ in weighted spaces $L^{\theta_j/\theta}(Q)$, and $\frac{\theta_j}\theta\geq1$. So Minkowski's inequality gives $S\big(\big(\sum_i\varphi_i\big)^{\frac1\theta}\big)^\theta\leq\sum_iS\big(\varphi_i^{\frac1\theta}\big)^\theta$. Hence
\begin{equation*}
T\varphi:=\sum_{j\in J_+}\Big(\mathcal{M}_j\big(\varphi^{\frac1\theta}\big)^\theta+\mathcal{S}_j\big(\varphi^{\frac1\theta}\big)^\theta\Big),\qquad\varphi\geq0,
\end{equation*}
is countably subadditive and positively homogeneous, and by Lemma \ref{l:S} we have $\|T\varphi\|_{L^{1/\theta}(\mathbf{R}^d)}\leq c\|\varphi\|_{L^{1/\theta}(\mathbf{R}^d)}$. For $\lambda>1$ we set
\begin{equation*}
F:=\bigg(\sum_{k=0}^\infty\frac{T^k(f^\theta)}{(\lambda c)^k}\bigg)^{\frac1\theta}.
\end{equation*}
Then $F\geq f$ and $\|F\|_{L^1(\mathbf{R}^d)}\leq\big(\frac\lambda{\lambda-1}\big)^{\frac1\theta}\|f\|_{L^1(\mathbf{R}^d)}$, which is at most $2\|f\|_{L^1(\mathbf{R}^d)}$ for a suitable $\lambda$ that depends only on $\theta$. Finally, $T(F^\theta)\leq\lambda cF^\theta$, which contains \eqref{e:Fprop}.
\end{proof}

\subsection{Properties of the new weights}
Let $F$ be as in Lemma \ref{l:F} and set
\begin{equation}
\label{e:V}
V_j:=F^{-\left(\frac1{p_j}-\frac1{q_j}\right)}W_j,\quad j=1,\ldots,m,\qquad\text{so that}\qquad\mathbf{V}=F^{\frac1{p_{m+1}}-\frac1{q_{m+1}}}\mathbf{W}=F^{\frac1q-\frac1p}\mathbf{W}.
\end{equation}

\begin{proposition}
\label{p:new}
We have
\begin{equation}
\label{e:newchar}
[\vec{V}]_{\vec{q},(\vec{r},s)}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}\sup_{Q\in\mathcal{D}}\prod_{j\in J_+}\kappa_j^{\vec{W},\vec{p}}(Q)^{\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}},
\end{equation}
and for all $j\in J_+$ and $Q\in\mathcal{D}$
\begin{equation}
\label{e:newkappa}
\kappa_j^{\vec{V},\vec{q}}(Q)\lesssim\kappa_j^{\vec{W},\vec{p}}(Q)^{\frac{\frac1{r_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}}.
\end{equation}
\end{proposition}

\begin{proof}
Fix $Q\in\mathcal{D}$. As $F>0$ almost everywhere, we have $0<M_{j,Q}(F)<\infty$ for $j\in J_+$. We begin with \eqref{e:newkappa}. The numerator in the definition of $\kappa_j^{\vec{V},\vec{q}}(Q)$ is the left-hand side of \eqref{e:up}. For the denominator we use that $F\gtrsim M_{j,Q}(F)$ almost everywhere on $Q$ by \eqref{e:Fprop}, and get
\begin{align*}
\exp\bigg(\frac1{|Q|}\int_Q\log\Big(w_{j,u}F^{\frac1{p_j}-\frac1{q_j}}\Big)\,\mathrm{d}x\bigg)&=\exp\bigg(\frac1{|Q|}\int_Q\log w_{j,u}\,\mathrm{d}x\bigg)\exp\bigg(\frac1{|Q|}\int_Q\log F\,\mathrm{d}x\bigg)^{\frac1{p_j}-\frac1{q_j}}\\
&\gtrsim\exp\bigg(\frac1{|Q|}\int_Q\log w_{j,u}\,\mathrm{d}x\bigg)M_{j,Q}(F)^{\frac1{p_j}-\frac1{q_j}}.
\end{align*}
In the quotient the powers of $M_{j,Q}(F)$ cancel, and what remains is at most a constant times
\begin{equation*}
\kappa_j^{\vec{W},\vec{p}}(Q)^{1+\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}}=\kappa_j^{\vec{W},\vec{p}}(Q)^{\frac{\frac1{r_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}}.
\end{equation*}

For the proof of \eqref{e:newchar} we write $\kappa_j(Q)$ for $\kappa_j^{\vec{W},\vec{p}}(Q)$, and for $x\in Q$ and $j\in\{1,\ldots,m\}$ we set
\begin{equation*}
G_j(x):=\Big\langle\|W_j(x)W_j^{-1}\|F^{\frac1{p_j}-\frac1{q_j}}\Big\rangle_{\frac1{\frac1{r_j}-\frac1{q_j}},Q},
\end{equation*}
so that, by \eqref{e:V},
\begin{equation}
\label{e:Gprod}
\prod_{j=1}^m\big\langle\|V_j(x)V_j^{-1}\|\big\rangle_{\frac1{\frac1{r_j}-\frac1{q_j}},Q}=F(x)^{\frac1q-\frac1p}\prod_{j=1}^mG_j(x).
\end{equation}
If $j\in J_+$, let $(e_i)$ be an orthonormal basis of $\mathbf{C}^{n_j}$. Since
\begin{equation*}
\|W_j(x)W_j(y)^{-1}\|\leq\|W_j(x)A_{j,Q}\|\|W_j(y)^{-1}A_{j,Q}^{-1}\|\lesssim\|W_j(x)A_{j,Q}\|\sum_{i=1}^{n_j}|W_j(y)^{-1}A_{j,Q}^{-1}e_i|
\end{equation*}
and the averages of the functions $|W_j^{-1}A_{j,Q}^{-1}e_i|$ are $\simeq1$ by \eqref{e:Aj}, the estimate \eqref{e:up} gives
\begin{equation}
\label{e:Gplus}
G_j(x)\lesssim\|W_j(x)A_{j,Q}\|\,\kappa_j(Q)^{\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}}M_Q(F)^{\frac1{p_j}-\frac1{q_j}},\qquad j\in J_+,~j\leq m.
\end{equation}
If $\frac1{p_j}=\frac1{q_j}$, then $G_j(x)\simeq\|W_j(x)A_{j,Q}\|$ by \eqref{e:inner}. For the remaining index $l$ we put
\begin{equation*}
\theta:=\frac{\frac1{q_l}-\frac1{p_l}}{\frac1{r_l}-\frac1{p_l}}\in(0,1],\qquad\text{so that}\qquad\frac1{r_l}-\frac1{q_l}=(1-\theta)\bigg(\frac1{r_l}-\frac1{p_l}\bigg).
\end{equation*}
The second estimate in \eqref{e:Fprop} says that
\begin{equation}
\label{e:Fneg}
F^{-\left(\frac1{q_l}-\frac1{p_l}\right)}\lesssim\bigg(\frac{[\vec{W}]_{\vec{p},(\vec{r},s)}}{g_{l,Q}}\bigg)^{\theta}M_Q(F)^{-\left(\frac1{q_l}-\frac1{p_l}\right)}\qquad\text{almost everywhere on }Q.
\end{equation}

\emph{The case $l=m+1$.} Here $q>p$ and $J_+\subseteq\{1,\ldots,m\}$. We multiply \eqref{e:Gplus} over $j\in J_+$ and use \eqref{e:Fneg}, where $g_{m+1,Q}=\psi_Q$. By \eqref{e:balance} the powers of $M_Q(F)$ cancel, and \eqref{e:Gprod} is at most a constant times
\begin{equation*}
[\vec{W}]_{\vec{p},(\vec{r},s)}^{\theta}\,\psi_Q(x)^{1-\theta}\prod_{j\in J_+}\kappa_j(Q)^{\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}}.
\end{equation*}
Since $\frac1q-\frac1s=(1-\theta)\big(\frac1p-\frac1s\big)$, we have
\begin{equation*}
\langle\psi_Q^{1-\theta}\rangle_{\frac1{\frac1q-\frac1s},Q}=\langle\psi_Q\rangle_{t_{m+1},Q}^{1-\theta}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}^{1-\theta},
\end{equation*}
where for $\theta=1$ both sides are equal to $1$. This proves \eqref{e:newchar}.

\emph{The case $l\leq m$.} Since $\|W_l(x)W_l(y)^{-1}\|\leq\|W_l(x)C_{l,Q}^{-1}\|g_{l,Q}(y)$, we have
\begin{equation*}
\|W_l(x)W_l(y)^{-1}\|g_{l,Q}(y)^{-\theta}\leq\|W_l(x)W_l(y)^{-1}\|^{1-\theta}\|W_l(x)C_{l,Q}^{-1}\|^{\theta}.
\end{equation*}
Together with \eqref{e:Fneg} and \eqref{e:inner} this shows that
\begin{align*}
G_l(x)&\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}^{\theta}M_Q(F)^{-\left(\frac1{q_l}-\frac1{p_l}\right)}\|W_l(x)C_{l,Q}^{-1}\|^{\theta}\Big\langle\|W_l(x)W_l^{-1}\|^{1-\theta}\Big\rangle_{\frac1{\frac1{r_l}-\frac1{q_l}},Q}\\
&\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}^{\theta}M_Q(F)^{-\left(\frac1{q_l}-\frac1{p_l}\right)}\|W_l(x)C_{l,Q}^{-1}\|^{\theta}\|W_l(x)A_{l,Q}\|^{1-\theta}.
\end{align*}
We multiply this with \eqref{e:Gplus} for $j\in J_+\cap\{1,\ldots,m\}$ and with the estimates for the other indices. By \eqref{e:psi}, \eqref{e:zeta} and \eqref{e:balance}, \eqref{e:Gprod} is at most a constant times
\begin{equation}
\label{e:case2}
[\vec{W}]_{\vec{p},(\vec{r},s)}^{\theta}\Bigg(\prod_{\substack{j\in J_+\\j\leq m}}\kappa_j(Q)^{\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}}\Bigg)M_Q(F)^{-\left(\frac1q-\frac1p\right)}F(x)^{\frac1q-\frac1p}\psi_Q(x)^{1-\theta}\zeta_{l,Q}(x)^{\theta}.
\end{equation}
In this case $\frac1q\geq\frac1p$. By H\"{o}lder's inequality,
\begin{equation*}
\Big\langle F^{\frac1q-\frac1p}\psi_Q^{1-\theta}\zeta_{l,Q}^{\theta}\Big\rangle_{\frac1{\frac1q-\frac1s},Q}\leq\Big\langle F^{\frac1q-\frac1p}\psi_Q\Big\rangle_{\frac1{\frac1q-\frac1s},Q}^{1-\theta}\Big\langle F^{\frac1q-\frac1p}\zeta_{l,Q}\Big\rangle_{\frac1{\frac1q-\frac1s},Q}^{\theta}.
\end{equation*}
If $q=p$, then the right-hand side is at most a constant times $[\vec{W}]_{\vec{p},(\vec{r},s)}^{1-\theta}$ by \eqref{e:psichar} and \eqref{e:zeta}, and \eqref{e:newchar} follows. If $q<p$, then $m+1\in J_+$. Let $(e_i)$ be the orthonormal basis of $\bigotimes_{j=1}^m\mathbf{C}^{n_j}$ that consists of the tensor products of the standard basis vectors. Then $\psi_Q\lesssim\sum_i|\mathbf{W}\mathbf{A}_Qe_i|$, the vectors $\mathbf{A}_Qe_i$ are elementary tensors, and by \eqref{e:psichar}
\begin{equation*}
\langle|\mathbf{W}\mathbf{A}_Qe_i|\rangle_{t_{m+1},Q}\leq\langle\psi_Q\rangle_{t_{m+1},Q}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}.
\end{equation*}
Similarly, $\zeta_{l,Q}\lesssim\sum_i|\mathbf{W}\mathbf{B}e_i|$, where $\mathbf{B}$ is the tensor product of $C_{l,Q}^{-1}$ and the $A_{j,Q}$ with $j\neq l$, and the averages of these functions are $\lesssim1$ by \eqref{e:zeta}. Therefore \eqref{e:up} for the index $m+1$ yields
\begin{equation*}
\Big\langle F^{\frac1q-\frac1p}\psi_Q\Big\rangle_{\frac1{\frac1q-\frac1s},Q}^{1-\theta}\Big\langle F^{\frac1q-\frac1p}\zeta_{l,Q}\Big\rangle_{\frac1{\frac1q-\frac1s},Q}^{\theta}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}^{1-\theta}\,\kappa_{m+1}(Q)^{\frac{\frac1q-\frac1p}{\frac1p-\frac1s}}M_Q(F)^{\frac1q-\frac1p}.
\end{equation*}
Inserting this in \eqref{e:case2}, the powers of $M_Q(F)$ cancel and \eqref{e:newchar} follows. In both cases we used that it suffices to take the supremum over $Q\in\mathcal{D}$.
\end{proof}

\begin{lemma}
\label{l:norms}
Suppose that $0<\|h\|_{L^p_{\mathbf{W}}}<\infty$ and that $0<\|f_j\|_{L^{p_j}_{W_j}}<\infty$ for all $j\in\{1,\ldots,m\}$. Then the function $F$ in Lemma \ref{l:F} can be chosen in such a way that, in addition,
\begin{equation*}
\|h\|_{L^p_{\mathbf{W}}}\prod_{j=1}^m\|f_j\|_{L^{q_j}_{V_j}}\leq(2m+4)^{2\left(\frac1{q_l}-\frac1{p_l}\right)}\|h\|_{L^q_{\mathbf{V}}}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}.
\end{equation*}
\end{lemma}

\begin{proof}
We apply Lemma \ref{l:F} to
\begin{equation*}
f:=\sum_{\substack{j\in J_+\\j\leq m}}\frac{|W_jf_j|^{p_j}}{\|f_j\|_{L^{p_j}_{W_j}}^{p_j}}+\frac{|\mathbf{W} h|^p}{\|h\|_{L^p_{\mathbf{W}}}^p}+e^{-\pi|x|^2}.
\end{equation*}
Then $\|f\|_{L^1(\mathbf{R}^d)}\leq m+2$ and $\|F\|_{L^1(\mathbf{R}^d)}\leq2m+4$. Note that $p_j<\infty$ for $j\in J_+$, $j\leq m$.

Let $j\in J_+$ with $j\leq m$. By $F\geq f$ we have $F^{-\left(\frac1{p_j}-\frac1{q_j}\right)}\leq|W_jf_j|^{-1+\frac{p_j}{q_j}}\|f_j\|_{L^{p_j}_{W_j}}^{1-\frac{p_j}{q_j}}$ where $f_j\neq0$. Hence $|V_jf_j|\leq|W_jf_j|^{\frac{p_j}{q_j}}\|f_j\|_{L^{p_j}_{W_j}}^{1-\frac{p_j}{q_j}}$, and
\begin{equation*}
\|f_j\|_{L^{q_j}_{V_j}}\leq\|f_j\|_{L^{p_j}_{W_j}}.
\end{equation*}
This is also true if $q_j=\infty$. If $l\leq m$, then H\"{o}lder's inequality with $\frac1{q_l}=\frac1{p_l}+\big(\frac1{q_l}-\frac1{p_l}\big)$ gives
\begin{equation*}
\|f_l\|_{L^{q_l}_{V_l}}=\Big\||W_lf_l|F^{\frac1{q_l}-\frac1{p_l}}\Big\|_{L^{q_l}(\mathbf{R}^d)}\leq\|F\|_{L^1(\mathbf{R}^d)}^{\frac1{q_l}-\frac1{p_l}}\|f_l\|_{L^{p_l}_{W_l}}.
\end{equation*}
For the indices $j\leq m$ with $\frac1{p_j}=\frac1{q_j}$ nothing changes. It remains to consider $h$. Let
\begin{equation*}
\delta:=\sum_{\substack{j\in J_+\\j\leq m}}\bigg(\frac1{p_j}-\frac1{q_j}\bigg)\leq\frac1{q_l}-\frac1{p_l},\qquad\delta':=\delta+\frac1q-\frac1p,\qquad\frac1a:=\frac1p+\delta'=\frac1q+\delta.
\end{equation*}
By \eqref{e:balance} we have $\delta'=\frac1{q_l}-\frac1{p_l}$ if $l\leq m$, and $\delta'=0$ if $l=m+1$. In particular $\delta'\geq0$. By $F\geq f$ we have $|\mathbf{W} h|^{p\delta'}\leq\|h\|_{L^p_{\mathbf{W}}}^{p\delta'}F^{\delta'}$. Since $a(1+p\delta')=p$, H\"{o}lder's inequality yields
\begin{align*}
\|h\|_{L^p_{\mathbf{W}}}^{1+p\delta'}&=\big\||\mathbf{W} h|^{1+p\delta'}\big\|_{L^a(\mathbf{R}^d)}\leq\|h\|_{L^p_{\mathbf{W}}}^{p\delta'}\Big\||\mathbf{W} h|F^{\frac1q-\frac1p}F^{\delta}\Big\|_{L^a(\mathbf{R}^d)}\\
&\leq\|h\|_{L^p_{\mathbf{W}}}^{p\delta'}\|h\|_{L^q_{\mathbf{V}}}\|F\|_{L^1(\mathbf{R}^d)}^{\delta}.
\end{align*}
We divide by $\|h\|_{L^p_{\mathbf{W}}}^{p\delta'}$ and multiply all estimates. The total power of $\|F\|_{L^1(\mathbf{R}^d)}$ is at most $2\big(\frac1{q_l}-\frac1{p_l}\big)$, and $\|F\|_{L^1(\mathbf{R}^d)}\leq2m+4$.
\end{proof}

\section{Proof of Theorem \ref{t:main}, part \textup{(i)}}
\label{s:proofi}

Let $\vec{p},\vec{q}$ be as in Theorem \ref{t:main}. If $\vec{p}=\vec{q}$ there is nothing to prove, so let $\vec{p}\neq\vec{q}$. We define
\begin{equation*}
J_+:=\bigg\{j\in\{1,\ldots,m+1\}:\frac1{p_j}>\frac1{q_j}\bigg\},\qquad J_-:=\bigg\{j\in\{1,\ldots,m+1\}:\frac1{p_j}<\frac1{q_j}\bigg\},
\end{equation*}
which are not empty by \eqref{e:sums}. If $j\in J_+$, then $\frac1{r_j}\geq\frac1{p_j}>\frac1{q_j}$, so by the assumption on $\vec{p}$
\begin{equation}
\label{e:positive}
\frac1{r_j}-\frac1{p_j}>0\qquad\text{for all }j\in J_+.
\end{equation}

\emph{Step 1: one exponent decreases at a time.} This reduction is taken from Step 2 of the proof of \cite[Theorem 3.1]{Nie1}. Let $J_-=\{l_1,\ldots,l_K\}$ and, for $k=0,\ldots,K$,
\begin{equation*}
\lambda_k:=\frac{\sum_{i=1}^k\Big(\frac1{q_{l_i}}-\frac1{p_{l_i}}\Big)}{\sum_{i=1}^K\Big(\frac1{q_{l_i}}-\frac1{p_{l_i}}\Big)},\qquad0=\lambda_0<\lambda_1<\cdots<\lambda_K=1.
\end{equation*}
We define $\vec{p}^{\,k}$ through
\begin{equation*}
\frac1{p_j^k}:=\frac1{p_j}-\lambda_k\bigg(\frac1{p_j}-\frac1{q_j}\bigg)\quad\text{for }j\in J_+,\qquad\frac1{p_{l_i}^k}:=\begin{cases}\frac1{q_{l_i}}&\text{if }i\leq k,\\\frac1{p_{l_i}}&\text{if }i>k,\end{cases}
\end{equation*}
and $\frac1{p_j^k}:=\frac1{p_j}$ for the remaining $j$. By \eqref{e:sums} the sum of these numbers over $j\in\{1,\ldots,m+1\}$ is $1$, so $\frac1{p_{m+1}^k}$ is consistent with \eqref{e:mplus1}. We have $\vec{p}^{\,0}=\vec{p}$, $\vec{p}^{\,K}=\vec{q}$, and since all numbers lie between those for $\vec{p}$ and those for $\vec{q}$, we have $\vec{p}^{\,k}\geq(\vec{r},s)$. The pair $\vec{p}^{\,k},\vec{p}^{\,k+1}$ satisfies the assumptions of Subsection \ref{ss:setting} with $l=l_{k+1}$, because $\frac1{r_j}-\frac1{p_j^k}\geq\frac1{r_j}-\frac1{p_j}>0$ for $j\in J_+$, and because $p^k<\infty$ for $k<K$. To see the last claim, suppose that $\frac1{p^k}=0$. Then $\frac1{p_j^k}=0$ for all $j\leq m$, and since $\lambda_k<1$ this is impossible for $j\in J_+$ with $j\leq m$. Hence $J_+=\{m+1\}$, that is, $q<p$, and $0=\frac1{p^k}\geq\frac1p$ shows that $p=\infty$. Then $s=\infty$ and $p=s$, while $q<s$, which is excluded.

\emph{Step 2: iteration.} Let $\vec{W}\in A_{\vec{p},(\vec{r},s)}$. Suppose first that $f_j=0$ almost everywhere for some $j$. The tuple for which every weight is the identity belongs to $ A_{\vec{q},(\vec{r},s)}$, so \eqref{e:hyp} gives $h=0$ and \eqref{e:concl} holds. If no $f_j$ vanishes almost everywhere and $\|f_j\|_{L^{p_j}_{W_j}}=\infty$ for some $j$, then \eqref{e:concl} is trivial. We may therefore assume that $0<\|f_j\|_{L^{p_j}_{W_j}}<\infty$ for all $j$. By replacing $h$ with $h\one_E$ for bounded sets $E$ on which $|\mathbf{W} h|$ is bounded, and by monotone convergence, we may also assume that $0<\|h\|_{L^p_{\mathbf{W}}}<\infty$.

Let $\varepsilon>0$, $\vec{W}^0:=\vec{W}$ and $h^0:=h$. If $\vec{W}^k$ and $h^k$ are given, where the norms of $h^k$ and of $f_1,\ldots,f_m$ with respect to $\vec{W}^k$ and $\vec{p}^{\,k}$ are positive and finite, let $\vec{W}^{k+1}$ be the tuple $\vec{V}$ from Lemma \ref{l:norms} for the exponents $\vec{p}^{\,k},\vec{p}^{\,k+1}$. By the proof of Lemma \ref{l:norms} the norms of the $f_j$ are again positive and finite. If necessary, we replace $h^k$ by $h^{k+1}:=h^k\one_E$ with a bounded set $E$ on which $|\mathbf{W}^{k+1}h^k|$ is bounded, so that the norm of $h^{k+1}$ is finite, and we choose $E$ so large that the estimate in Lemma \ref{l:norms} holds with an additional factor $1+\varepsilon$ if $h$ is replaced by $h^{k+1}$ on the right-hand side. After $K$ steps we obtain $\vec{V}:=\vec{W}^K$ with
\begin{equation}
\label{e:chain}
\|h\|_{L^p_{\mathbf{W}}}\prod_{j=1}^m\|f_j\|_{L^{q_j}_{V_j}}\leq(1+\varepsilon)^K(2m+4)^{2\sum_{l\in J_-}\left(\frac1{q_l}-\frac1{p_l}\right)}\|h\|_{L^q_{\mathbf{V}}}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}.
\end{equation}
The exponent of $2m+4$ is at most $2\sum_{l=1}^{m+1}\big(\frac1{r_l}-\frac1{p_l}\big)=2\big(\frac1r-\frac1s\big)\leq\frac2r$.

\emph{Step 3: the weight constant.} By \eqref{e:newkappa} and induction on $k$,
\begin{equation*}
\kappa_j^{\vec{W}^k,\vec{p}^{\,k}}(Q)\lesssim\kappa_j^{\vec{W},\vec{p}}(Q)^{\frac{\frac1{r_j}-\frac1{p_j^k}}{\frac1{r_j}-\frac1{p_j}}}\qquad\text{for all }j\in J_+,~Q\in\mathcal{D}.
\end{equation*}
Since $\frac1{p_j^k}-\frac1{p_j^{k+1}}=(\lambda_{k+1}-\lambda_k)\big(\frac1{p_j}-\frac1{q_j}\big)$ for $j\in J_+$, \eqref{e:newchar} becomes
\begin{equation*}
[\vec{W}^{k+1}]_{\vec{p}^{\,k+1},(\vec{r},s)}\lesssim[\vec{W}^k]_{\vec{p}^{\,k},(\vec{r},s)}\sup_{Q\in\mathcal{D}}\Bigg(\prod_{j\in J_+}\kappa_j^{\vec{W},\vec{p}}(Q)^{\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}}\Bigg)^{\lambda_{k+1}-\lambda_k}.
\end{equation*}
We multiply these estimates. Since the numbers $\lambda_{k+1}-\lambda_k$ add up to $1$, we arrive at
\begin{equation}
\label{e:mixed}
[\vec{V}]_{\vec{q},(\vec{r},s)}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}\sup_{Q\in\mathcal{D}}\prod_{j\in J_+}\kappa_j^{\vec{W},\vec{p}}(Q)^{\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}}.
\end{equation}

\emph{Step 4: the power.} We apply Corollary \ref{c:comb} for $Q\in\mathcal{D}$ with $a_j:=\big(\frac1{p_j}-\frac1{q_j}\big)t_j$ for $j\in J_+$ and $a_j:=0$ otherwise. Since
\begin{equation*}
1+\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}=\frac{\frac1{r_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}},
\end{equation*}
and since for $j\notin J_+$ this quotient is at most $1$, it follows from \eqref{e:Gamma} that
 $[\vec{V}]_{\vec{q},(\vec{r},s)}\leq C[\vec{W}]_{\vec{p},(\vec{r},s)}^{\Gamma(\vec{p},\vec{q})}$. We now apply \eqref{e:hyp} to $\vec{V}$, insert the result in \eqref{e:chain}, divide by $\prod_{j=1}^m\|f_j\|_{L^{q_j}_{V_j}}$ and let $\varepsilon\to0$. As $\phi_{\vec{q}}$ is increasing, this proves \eqref{e:concl} with \eqref{e:phi}.\qed

\section{Proof of Theorem \ref{t:main}, part \textup{(ii)}}
\label{s:proofii}

\subsection{Reduction to three estimates}
Let $\vec{p}\neq\vec{q}$ be as in Theorem \ref{t:main} and let $\gamma,c_1,c_2$ be as in part (ii). We say that an index $j\in\{1,\ldots,m+1\}$ is \emph{increasing} if $\frac1{p_j}>\frac1{q_j}$. Then $\frac1{r_j}-\frac1{p_j}>0$ by \eqref{e:positive}, and in \eqref{e:Gamma} exactly the quotients that belong to increasing indices are larger than $1$. By \eqref{e:sums} there is at least one increasing index. Consequently, it suffices to show that
\begin{equation}
\label{e:three}
\begin{aligned}
\gamma&\geq\frac{\frac1{r_i}-\frac1{q_i}}{\frac1{r_i}-\frac1{p_i}}&&\text{if }i\in\{1,\ldots,m\}\text{ is increasing},\\
\gamma&\geq\frac{\frac1q-\frac1s}{\frac1p-\frac1s}&&\text{if }q<p,\\
\gamma&\geq\frac{\frac1q-\frac1s}{\frac1p-\frac1s}+\frac{\frac1{r_i}-\frac1{q_i}}{\frac1{r_i}-\frac1{p_i}}-1&&\text{if }q<p,\text{ and }i\in\{1,\ldots,m\}\text{ is increasing with }n_i\geq2.
\end{aligned}
\end{equation}
By symmetry we may assume that $i=1$. In each of the three cases we construct for every large $t$ a tuple $\vec{W}$, functions $f_1,\ldots,f_m,h$ and a number $K=K(t)>0$ such that
\begin{gather}
\label{e:want1}
[\vec{W}]_{\vec{p},(\vec{r},s)}\lesssim t,\\
\label{e:want2}
\|h\|_{L^q_{\mathbf{V}}}\leq K\,[\vec{V}]_{\vec{q},(\vec{r},s)}\prod_{j=1}^m\|f_j\|_{L^{q_j}_{V_j}}\qquad\text{for all }\vec{V}\in A_{\vec{q},(\vec{r},s)},\\
\label{e:want3}
\|h\|_{L^p_{\mathbf{W}}}\gtrsim K\,t^{\gamma_0}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}},
\end{gather}
where $\gamma_0$ is the respective right-hand side in \eqref{e:three}, and where the last product is finite and positive. By \eqref{e:want2} we can use part (i) with $\phi_{\vec{q}}(t):=Kt$, and by the assumption on $\gamma$, \eqref{e:want1} and \eqref{e:want3} we get $Kt^{\gamma_0}\lesssim c_1Kc_2t^\gamma$ for all large $t$, so $\gamma\geq\gamma_0$. The implicit constants in this section may depend on $\vec{p},\vec{q},\vec{r},s,d,m,n_1,\ldots,n_m$, but not on $t$. Observe that $p<\infty$: otherwise $p=s=\infty$, hence $q=\infty$ by assumption, and then $\vec{p}=\vec{q}=(\infty,\ldots,\infty)$.

\subsection{A tree of cubes}
\label{ss:tree}
Let $\ell\geq3$ be an integer and put $\Lambda:=2^{d\ell-1}$. We call $P_0:=[0,1)^d$ the cube of generation $0$. If $P$ is a cube of generation $k$, we choose two different dyadic subcubes $P^+$ and $P^-$ of $P$ whose side length is $2^{-\ell}$ times the one of $P$ and which are contained in the cube with the same centre as $P$ and half its side length. These are cubes of generation $k+1$. We stop at a generation $N$. For a cube $P$ of generation $k<N$ let $E_P:=P\setminus(P^+\cup P^-)$, so that $|E_P|=(1-\Lambda^{-1})|P|\geq\frac12|P|$, and for generation $N$ let $E_P:=P$. The sets $E_P$ are a partition of $P_0$. We denote by $L_k$ the union of the sets $E_P$ over the cubes $P$ of generation $k$. If $P$ is a cube of generation $k$ and $k\leq i\leq N$, then
\begin{equation}
\label{e:meas}
\tfrac12\Lambda^{-(i-k)}|P|\leq|L_i\cap P|\leq\Lambda^{-(i-k)}|P|,
\end{equation}
and each cube of generation $i$ in $P$ has the same share of $L_i\cap P$. For $P'\in\{P^+,P^-\}$ we denote by $\widetilde{P'}$ the other one of the two cubes.

In all examples we have $W_j(x)=I$, the identity matrix, for $j\in\{2,\ldots,m\}$. The weight $W_1$ is constant on each $E_P$, and on $\mathbf{R}^d\setminus P_0$ it has the value that it has on $E_{P_0}$. The functions vanish outside $P_0$.

\begin{lemma}
\label{l:cubes}
Suppose that the number $B\geq1$ satisfies
\begin{equation*}
\Bigg(\avint_P\bigg(\avint_P\|W_1(x)W_1(y)^{-1}\|^{t_1}\,\mathrm{d}y\bigg)^{\frac{t_{m+1}}{t_1}}\,\mathrm{d}x\Bigg)^{\frac1{t_{m+1}}}\leq B
\end{equation*}
for all cubes $P$ of the tree, with $t_1$ and $t_{m+1}$ as in Definition \ref{d:class}, and $\|W_1(x)W_1(y)^{-1}\|\leq B$ whenever $x\in E_Q$ and $y\in E_{Q'}$ with $Q,Q'\in\{P,P^+,P^-\}$ for some $P$. Then $[\vec{W}]_{\vec{p},(\vec{r},s)}\lesssim B$, where the constant may depend on $\ell$.
\end{lemma}

\begin{proof}
Let $Q\subseteq P_0$ be a cube, let $P$ be the smallest cube of the tree that contains $Q$, and let $k$ be its generation. If the side length of $Q$ is at least $2^{-\ell-2}$ times the one of $P$, we can estimate the averages over $Q$ by a constant times the averages over $P$. Otherwise $Q$ does not intersect any cube of generation $k+2$, because the distance of such a cube to the complement of the cube of generation $k+1$ containing it is at least $2^{-\ell-2}$ times the side length of $P$, and $Q$ is not contained in a cube of generation $k+1$. Hence $\|W_1(x)W_1(y)^{-1}\|\leq B$ for all $x,y\in Q$.

Let now $Q\not\subseteq P_0$. If the side length of $Q$ is less than $\frac14$, then $Q$ does not intersect a cube of generation $1$, and $W_1$ is constant on $Q$. If it is at least $\frac14$, then $\frac1{|Q|}\int_Qg\,\mathrm{d}x\lesssim\frac1{|P_0|}\int_{P_0}g\,\mathrm{d}x$ for all functions $g\geq0$ which outside of $P_0$ are equal to their constant value on $E_{P_0}$, because $|E_{P_0}|\geq\frac12|P_0|$. The same holds with essential suprema. We use this for both variables and are back at $P_0$.
\end{proof}

Next we collect what is common to the three proofs of \eqref{e:want2} and \eqref{e:want3}. Let $e_j\in\mathbf{C}^{n_j}$ be unit vectors. For $j\in\{2,\ldots,m\}$ we always take
\begin{equation}
\label{e:fj}
f_j:=\Lambda^{\frac k{p_j}}e_j\qquad\text{on }L_k,\quad k=0,\ldots,N,
\end{equation}
and $f_1$ will satisfy $|W_1f_1|\lesssim\Lambda^{\frac k{p_1}}$ on $L_k$. Since $|L_k|\leq\Lambda^{-k}$, it follows that
\begin{equation}
\label{e:fnorm}
\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\lesssim\prod_{j=1}^m(N+1)^{\frac1{p_j}}\lesssim N^{\frac1p}.
\end{equation}
Let $\vec{V}\in A_{\vec{q},(\vec{r},s)}$, and for the cubes $P$ of the tree let $A_{j,P}$ and $\mathbf{A}_P$ be the reducing operators from Section \ref{s:classes} for $\vec{V}$ and $\vec{q}$. Suppose that $E\subseteq P$ and $z\in\mathbf{C}^{n_j}$ satisfy
\begin{equation}
\label{e:zavg}
|Tz|\lesssim\langle|Tf_j|\one_E\rangle_{r_j,P}\qquad\text{for all }T\in\mathcal{L}(\mathbf{C}^{n_j}).
\end{equation}
We apply this to $T=A_{j,P}^{-1}$ and use H\"{o}lder's inequality with $\frac1{r_j}=\big(\frac1{r_j}-\frac1{q_j}\big)+\frac1{q_j}$ to get
\begin{equation}
\label{e:zest}
|A_{j,P}^{-1}z|\lesssim\big\langle\|A_{j,P}^{-1}V_j^{-1}\||V_jf_j|\one_E\big\rangle_{r_j,P}\lesssim\langle|V_jf_j|\one_E\rangle_{q_j,P}.
\end{equation}
For $j\in\{2,\ldots,m\}$ and a cube $P$ of generation $k$ we can take $z=\Lambda^{\frac k{p_j}}e_j$ and $E=E_P$.

\subsection{The first estimate}
\label{ss:ex1}
Let $1$ be an increasing index. Then $p_1<\infty$. For large $t$ let $M\geq2$ be the smallest integer with $M\geq t^{\left(\frac1{r_1}-\frac1{p_1}\right)^{-1}}$, let $\ell:=3$, $N:=2M$, and
\begin{equation*}
a_k:=\Lambda^{\left(1-\frac1M\right)\left(\frac1{r_1}-\frac1{p_1}\right)k},\qquad W_1^{-1}:=a_kI,\qquad f_1:=\Lambda^{\frac k{p_1}}a_ke_1\qquad\text{on }L_k,\quad0\leq k\leq N,
\end{equation*}
as well as
\begin{equation*}
h:=M^{\frac1{r_1}}\Lambda^{\frac kp}a_k\,e_1\otimes\cdots\otimes e_m\qquad\text{on }L_k,\quad0\leq k\leq N-M,
\end{equation*}
and $h:=0$ on $L_k$ for $k>N-M$.

\emph{Proof of \eqref{e:want1}.} Let $P$ have generation $k$. On $P$ we have $\|W_1\|\leq a_k^{-1}$, and
\begin{equation*}
\langle\|W_1^{-1}\|\rangle_{t_1,P}\leq\Bigg(\sum_{i=k}^N\Lambda^{-(i-k)}\Lambda^{\left(1-\frac1M\right)i}\Bigg)^{\frac1{r_1}-\frac1{p_1}}\lesssim M^{\frac1{r_1}-\frac1{p_1}}a_k\lesssim ta_k.
\end{equation*}
Since $a_k\leq a_{k+1}\lesssim a_k$, the second assumption of Lemma \ref{l:cubes} is also satisfied, and \eqref{e:want1} follows.

\emph{Proof of \eqref{e:want2}.} Let $P$ have generation $k\leq N-M$, and put $E:=P\cap(L_{k+1}\cup\cdots\cup L_{k+M})$ and $z:=M^{\frac1{r_1}}\Lambda^{\frac k{p_1}}a_ke_1$. By \eqref{e:meas} we have, for every $T$,
\begin{align*}
\langle|Tf_1|\one_E\rangle_{r_1,P}^{r_1}&\geq\frac12\sum_{i=1}^M\Lambda^{-i}\Lambda^{\frac{(k+i)r_1}{p_1}}a_{k+i}^{r_1}|Te_1|^{r_1}\\
&=\frac12\Lambda^{\frac{kr_1}{p_1}}a_k^{r_1}|Te_1|^{r_1}\sum_{i=1}^M\Lambda^{-\frac iM\left(1-\frac{r_1}{p_1}\right)}\gtrsim|Tz|^{r_1}.
\end{align*}
So \eqref{e:zavg} holds for $j=1$. On $E_P$ the function $h$ is equal to $z\otimes\Lambda^{\frac k{p_2}}e_2\otimes\cdots\otimes\Lambda^{\frac k{p_m}}e_m$. Suppose that $q<\infty$. By \eqref{e:zest}, \eqref{e:psichar} for $\vec{V}$ and since $\frac1q\geq\frac1q-\frac1s$, we get
\begin{equation*}
\int_{E_P}|\mathbf{V} h|^q\,\mathrm{d}x\lesssim|P|\,[\vec{V}]_{\vec{q},(\vec{r},s)}^q\,\langle|V_1f_1|\one_E\rangle_{q_1,P}^q\prod_{j=2}^m\langle|V_jf_j|\one_{E_P}\rangle_{q_j,P}^q.
\end{equation*}
We sum over $P$ and use H\"{o}lder's inequality with $\sum_{j=1}^m\frac q{q_j}=1$. A point lies in at most one of the sets $E_P$, and it lies in the sets $E$ of at most $M$ cubes $P$. Hence \eqref{e:want2} holds with $K\simeq M^{\frac1{q_1}}$. If $q=\infty$, then all $q_j$ are infinite, and the pointwise version of this argument gives \eqref{e:want2} with $K\simeq1$.

\emph{Proof of \eqref{e:want3}.} We have $|\mathbf{W} h|=M^{\frac1{r_1}}\Lambda^{\frac kp}$ on $L_k$ for $k\leq N-M$, so $\|h\|_{L^p_{\mathbf{W}}}\gtrsim M^{\frac1{r_1}}N^{\frac1p}$. Now \eqref{e:want3} follows from \eqref{e:fnorm} and
\begin{equation*}
M^{\frac1{r_1}}=M^{\frac1{q_1}}M^{\frac1{r_1}-\frac1{q_1}}\gtrsim K\,t^{\frac{\frac1{r_1}-\frac1{q_1}}{\frac1{r_1}-\frac1{p_1}}}.
\end{equation*}

\subsection{The second estimate}
\label{ss:ex2}
Let $q<p$. Then $\frac1p-\frac1s>0$ and $q<\infty$. For large $t$ let $M\geq2$ be the smallest integer with $M\geq t^{\left(\frac1p-\frac1s\right)^{-1}}$, let $\ell:=3$, $N:=2M$, and
\begin{equation*}
b_k:=\Lambda^{\left(1-\frac1M\right)\left(\frac1p-\frac1s\right)k},\qquad W_1:=b_kI,\qquad f_1:=\Lambda^{\frac k{p_1}}b_k^{-1}e_1\qquad\text{on }L_k,\quad0\leq k\leq N.
\end{equation*}
If $P$ has generation $k$, then $\|W_1^{-1}\|\leq b_k^{-1}$ on $P$, and as before $\langle\|W_1\|\rangle_{t_{m+1},P}\lesssim M^{\frac1p-\frac1s}b_k$. Since $b_k\leq b_{k+1}\lesssim b_k$, Lemma \ref{l:cubes} gives \eqref{e:want1}.

For $0\leq k<i\leq N$ with $i-k\leq M$ we put
\begin{equation*}
\mu_{i,k}:=M^{-\frac1s}\Lambda^{\frac{i-k}s}\Lambda^{\frac kp}b_k^{-1}=M^{-\frac1s}\Lambda^{\frac is}\Lambda^{\frac kM\left(\frac1p-\frac1s\right)}.
\end{equation*}
For fixed $i$ these at most $M$ numbers are comparable to each other. We define
\begin{equation*}
h:=M^{\frac1q}\mu_{i,i-M}\,e_1\otimes\cdots\otimes e_m\qquad\text{on }L_i,\quad M\leq i\leq N,
\end{equation*}
and $h:=0$ on $L_i$ for $i<M$.

\emph{Proof of \eqref{e:want2}.} On $L_i$ with $M\leq i\leq N$ we have
\begin{equation*}
|\mathbf{V} h|^q=M\mu_{i,i-M}^q|\mathbf{V}(e_1\otimes\cdots\otimes e_m)|^q\lesssim\sum_{k=i-M}^{i-1}\mu_{i,k}^q|\mathbf{V}(e_1\otimes\cdots\otimes e_m)|^q.
\end{equation*}
For a cube $P$ of generation $k$ let
\begin{equation}
\label{e:eta}
\eta_P:=\sum_{\substack{1\leq i\leq M\\k+i\leq N}}M^{-\frac1s}\Lambda^{\frac is}\one_{L_{k+i}\cap P},\qquad\text{so that}\qquad\langle\eta_P\rangle_{s,P}\leq1
\end{equation}
by \eqref{e:meas}. Note that \eqref{e:zavg} holds for $j=1$, $z=\Lambda^{\frac k{p_1}}b_k^{-1}e_1$ and $E=E_P$. By \eqref{e:zest} and H\"{o}lder's inequality with $\frac1q=\frac1s+\big(\frac1q-\frac1s\big)$ we find
\begin{align*}
\int_{\mathbf{R}^d}|\mathbf{V} h|^q\,\mathrm{d}x&\lesssim\sum_P\int_P\eta_P^q\|\mathbf{V}\mathbf{A}_P\|^q\,\mathrm{d}x\prod_{j=1}^m\langle|V_jf_j|\one_{E_P}\rangle_{q_j,P}^q\\
&\lesssim[\vec{V}]_{\vec{q},(\vec{r},s)}^q\sum_P|P|\prod_{j=1}^m\langle|V_jf_j|\one_{E_P}\rangle_{q_j,P}^q,
\end{align*}
and H\"{o}lder's inequality for the sum gives \eqref{e:want2} with $K\simeq1$.

\emph{Proof of \eqref{e:want3}.} On $L_i$ with $M\leq i\leq N$ we have
\begin{equation*}
|\mathbf{W} h|\simeq M^{\frac1q-\frac1s}\Lambda^{\frac is}\Lambda^{\frac iM\left(\frac1p-\frac1s\right)}b_i=M^{\frac1q-\frac1s}\Lambda^{\frac ip}.
\end{equation*}
Hence $\|h\|_{L^p_{\mathbf{W}}}\gtrsim M^{\frac1q-\frac1s}N^{\frac1p}$, and \eqref{e:want3} follows from \eqref{e:fnorm}, because $M^{\frac1q-\frac1s}\geq t^{\left(\frac1q-\frac1s\right)\left(\frac1p-\frac1s\right)^{-1}}$.

\subsection{The third estimate}
\label{ss:ex3}
Let $q<p$ and let $1$ be an increasing index with $n_1\geq2$. The idea is to combine the two previous examples in two different directions of $\mathbf{C}^2$. If these directions were fixed, the two effects would not interact. Therefore we let them turn slightly from one generation to the next. Weights of this kind were introduced by Domelevo, Petermichl, Treil and Volberg \cite{DPTV} for $p=2$ and used in \cite{JQWX} for all $p$, and our construction is a variant of theirs.

\subsubsection*{The weight}
We fix $\ell\geq3$ such that
\begin{equation}
\label{e:ell}
\Lambda^{\frac12\left(\frac1p-\frac1s+\frac1{r_1}-\frac1{p_1}\right)}\geq4.
\end{equation}
For large $t$ let $M_1,M_{m+1}\geq2$ be the smallest integers with
\begin{equation*}
M_1\geq t^{\frac1{\frac1{r_1}-\frac1{p_1}}},\qquad M_{m+1}\geq t^{\frac1{\frac1p-\frac1s}},
\end{equation*}
let $N:=2(M_1+M_{m+1})$, and for $k=0,\ldots,N$ let
\begin{equation*}
a_k:=\Lambda^{\left(1-\frac1{M_1}\right)\left(\frac1{r_1}-\frac1{p_1}\right)k},\qquad b_k:=\Lambda^{\left(1-\frac1{M_{m+1}}\right)\left(\frac1p-\frac1s\right)k},\qquad\beta_k:=\frac1{a_kb_k}.
\end{equation*}
By \eqref{e:ell} we have $\beta_{k+1}\leq\frac14\beta_k$, and $\beta_{k+1}\simeq\beta_k$. To each cube $P$ of the tree we assign a number $\rho_P$ through $\rho_{P_0}:=0$ and $\rho_{P^\pm}:=\rho_P\pm\beta_{k+1}$ if $P$ has generation $k<N$. If $Q\subseteq P$ are cubes of the tree and $P$ has generation $k$, then
\begin{equation}
\label{e:rho}
|\rho_Q-\rho_P|\leq\sum_{i=k+1}^N\beta_i\leq\frac43\beta_{k+1}\leq\frac13\beta_k.
\end{equation}
If moreover $Q\subseteq P'\in\{P^+,P^-\}$, then \eqref{e:rho} for $P'$ and $|\rho_{\widetilde{P'}}-\rho_{P'}|=2\beta_{k+1}$ show that
\begin{equation}
\label{e:opposite}
\frac53\beta_{k+1}\leq|\rho_{\widetilde{P'}}-\rho_Q|\leq\frac73\beta_{k+1}.
\end{equation}
In $\mathbf{C}^2$ we consider the orthogonal vectors $x_P:=(1,\rho_P)$ and $y_P:=(-\rho_P,1)$ and their normalisations $\hat x_P:=x_P/|x_P|$ and $\hat y_P:=y_P/|y_P|$. For cubes $P,Q$ of the tree we have
\begin{equation}
\label{e:angle}
|\langle\hat x_Q,\hat y_P\rangle|\leq|\rho_Q-\rho_P|.
\end{equation}
We identify $\mathbf{C}^{n_1}$ with $\mathbf{C}^2\oplus\mathbf{C}^{n_1-2}$ and define, on $E_P$ for a cube $P$ of generation $k$,
\begin{equation*}
W_1^{-1}:=a_k\Big(M_1^{-\left(\frac1{r_1}-\frac1{p_1}\right)}\hat x_P\hat x_P^*+\beta_k\hat y_P\hat y_P^*\Big)\oplus I,\qquad f_1:=M_1^{-\left(\frac1{r_1}-\frac1{p_1}\right)}\Lambda^{\frac k{p_1}}a_k(x_P\oplus0).
\end{equation*}
Then $|W_1f_1|=\Lambda^{\frac k{p_1}}|x_P|\simeq\Lambda^{\frac k{p_1}}$ on $L_k$.

\begin{lemma}
\label{l:exchar}
We have $[\vec{W}]_{\vec{p},(\vec{r},s)}\lesssim t$.
\end{lemma}

\begin{proof}
We check the assumptions of Lemma \ref{l:cubes}. Let $P$ have generation $k$ and set
\begin{equation*}
B:=a_k\big(\hat x_P\hat x_P^*+\beta_k\hat y_P\hat y_P^*\big)\oplus I.
\end{equation*}
Let $x\in E_Q$, where $Q\subseteq P$ has generation $i\geq k$. We expand $\hat x_P$ and $\hat y_P$ in the orthonormal basis $\hat x_Q,\hat y_Q$ and use \eqref{e:angle} and \eqref{e:rho} to obtain
\begin{align*}
\|W_1(x)^{-1}B^{-1}\|&\lesssim1+\frac{a_i}{a_k}\bigg(M_1^{-\left(\frac1{r_1}-\frac1{p_1}\right)}+\beta_i\beta_k+\frac{M_1^{-\left(\frac1{r_1}-\frac1{p_1}\right)}\beta_k+\beta_i}{\beta_k}\bigg)\\
&\lesssim1+\frac{a_i}{a_k}\bigg(M_1^{-\left(\frac1{r_1}-\frac1{p_1}\right)}+\frac{\beta_i}{\beta_k}\bigg)
\end{align*}
and, since $\frac{a_k\beta_k}{a_i\beta_i}=\frac{b_i}{b_k}$,
\begin{equation*}
\|W_1(x)B\|\lesssim1+\frac{a_k}{a_i}\bigg(M_1^{\frac1{r_1}-\frac1{p_1}}+\frac{\beta_k}{\beta_i}+M_1^{\frac1{r_1}-\frac1{p_1}}\beta_k^2+\frac{\beta_k}{\beta_i}\bigg)\lesssim M_1^{\frac1{r_1}-\frac1{p_1}}+\frac{b_i}{b_k}.
\end{equation*}
By \eqref{e:meas} and $\beta_i\leq4^{-(i-k)}\beta_k$ it follows that
\begin{equation*}
\langle\|W_1^{-1}B^{-1}\|\rangle_{t_1,P}\lesssim1+\Bigg(\sum_{i=k}^N\Lambda^{-(i-k)}\Lambda^{\left(1-\frac1{M_1}\right)(i-k)}\bigg(\frac1{M_1}+4^{-(i-k)\left(\frac1{r_1}-\frac1{p_1}\right)^{-1}}\bigg)\Bigg)^{\frac1{r_1}-\frac1{p_1}}\lesssim1
\end{equation*}
and
\begin{equation*}
\langle\|W_1B\|\rangle_{t_{m+1},P}\lesssim M_1^{\frac1{r_1}-\frac1{p_1}}+\Bigg(\sum_{i=k}^N\Lambda^{-(i-k)}\Lambda^{\left(1-\frac1{M_{m+1}}\right)(i-k)}\Bigg)^{\frac1p-\frac1s}\lesssim M_1^{\frac1{r_1}-\frac1{p_1}}+M_{m+1}^{\frac1p-\frac1s}\lesssim t.
\end{equation*}
Because of $\|W_1(x)W_1(y)^{-1}\|\leq\|W_1(x)B\|\|B^{-1}W_1(y)^{-1}\|$, the first assumption of Lemma \ref{l:cubes} holds with a constant multiple of $t$ as the bound. For the second one let $x\in E_Q$, $y\in E_{Q'}$ with $Q,Q'\in\{P,P^+,P^-\}$. The numbers $a_i$ and $\beta_i$ for the generations of $Q$ and $Q'$ are comparable, and $|\rho_Q-\rho_{Q'}|\lesssim\beta_k$. Thus the same expansion gives $\|W_1(x)W_1(y)^{-1}\|\lesssim1+M_1^{\frac1{r_1}-\frac1{p_1}}\beta_k^2\lesssim t$.
\end{proof}

\subsubsection*{The function $h$}
For $x\in P_0$ and $k\leq i$, where $x\in L_i$, let $P_k(x)$ be the cube of generation $k$ that contains $x$. For $x\in L_i$ and $\max(0,i-M_{m+1})\leq k\leq i-1$ we set
\begin{equation*}
\mu_{i,k}:=M_{m+1}^{-\frac1s}\Lambda^{\frac{i-k}s}M_1^{\frac1{p_1}}\Lambda^{\frac kp}a_k,\qquad g_k(x):=\mu_{i,k}\,\Big(x_{\widetilde{P_{k+1}(x)}}\oplus0\Big)\otimes e_2\otimes\cdots\otimes e_m.
\end{equation*}
We define
\begin{equation*}
h(x):=M_{m+1}^{\frac1q}g_{i-M_{m+1}}(x)\qquad\text{for }x\in L_i,\quad M_{m+1}\leq i\leq N-M_1,
\end{equation*}
and $h:=0$ elsewhere. By the definition of $b_k$ and $\beta_k$ we have
\begin{equation}
\label{e:mu}
\mu_{i,k}=\frac{\nu_{i,k}}{\beta_k},\qquad\nu_{i,k}:=M_{m+1}^{-\frac1s}M_1^{\frac1{p_1}}\Lambda^{\frac is}\Lambda^{\frac k{M_{m+1}}\left(\frac1p-\frac1s\right)},
\end{equation}
and for fixed $i$ the numbers $\nu_{i,k}$, $i-M_{m+1}\leq k\leq i$, are comparable to each other.

\begin{lemma}
\label{l:claim}
If $t$ is large enough, then
\begin{equation*}
|Th(x)|^q\lesssim\sum_{k=i-M_{m+1}}^{i-1}|Tg_k(x)|^q
\end{equation*}
for all $x\in L_i$ with $M_{m+1}\leq i\leq N-M_1$ and all linear operators $T$ on $\bigotimes_{j=1}^m\mathbf{C}^{n_j}$.
\end{lemma}

\begin{proof}
Let $x\in E_Q$, where $Q$ has generation $i$. By \eqref{e:opposite} we can write $x_{\widetilde{P_{k+1}(x)}}=x_Q+\varepsilon_k\beta_k(0,1)$ with real numbers $\varepsilon_k$ that satisfy $c\leq|\varepsilon_k|\leq C$ for constants $0<c\leq C$. We denote by $u$ and $v$ the images under $T$ of the elementary tensors that are formed from $x_Q$ and from $(0,1)$. By \eqref{e:mu},
\begin{equation*}
|Tg_k(x)|\simeq\nu_{i,i}\bigg|\frac1{\beta_k}u+\varepsilon_kv\bigg|.
\end{equation*}
Let $k_0:=i-M_{m+1}$. If $\frac1{\beta_k}|u|\geq2C|v|$ for some $k\geq k_0$, then
\begin{equation*}
\bigg|\frac1{\beta_k}u+\varepsilon_kv\bigg|\geq\frac1{2\beta_k}|u|\gtrsim\frac1{\beta_{k_0}}|u|+|v|.
\end{equation*}
If $\frac1{\beta_k}|u|\leq\frac c2|v|$ for some $k\geq k_0$, then
\begin{equation*}
\bigg|\frac1{\beta_k}u+\varepsilon_kv\bigg|\geq\frac c2|v|\gtrsim\frac1{\beta_{k_0}}|u|+|v|.
\end{equation*}
In both cases $|Tg_k(x)|\gtrsim|Tg_{k_0}(x)|$. Since $\frac1{\beta_{k+1}}\geq\frac4{\beta_k}$, the number of the remaining $k$ is bounded by a constant that depends only on $\frac Cc$. If $M_{m+1}$ is at least twice this constant, then at least half of the $M_{m+1}$ indices satisfy $|Tg_k(x)|\gtrsim|Tg_{k_0}(x)|$, and we get
\begin{equation*}
|Th(x)|^q=M_{m+1}|Tg_{k_0}(x)|^q\lesssim\sum_{k=k_0}^{i-1}|Tg_k(x)|^q.\qedhere
\end{equation*}
\end{proof}

\subsubsection*{Proof of \eqref{e:want2}}
Let $P$ have generation $k\leq N-M_1$, let $P'\in\{P^+,P^-\}$, and put
\begin{equation*}
z:=M_1^{\frac1{p_1}}\Lambda^{\frac k{p_1}}a_k\big(x_{\widetilde{P'}}\oplus0\big),\qquad E:=P\cap(L_{k+1}\cup\cdots\cup L_{k+M_1}).
\end{equation*}
We claim that \eqref{e:zavg} holds for $j=1$. Let $i\in\{1,\ldots,M_1\}$. When $Q$ runs through the cubes of generation $k+i$ in $\widetilde{P'}$, the numbers $\rho_Q-\rho_{\widetilde{P'}}$ are distributed symmetrically around $0$. For two vectors $u,v$ and $\varepsilon\in\mathbf{R}$, at least one of the numbers $|u+\varepsilon v|$, $|u-\varepsilon v|$ is not smaller than $|u|$. Hence $|T(x_Q\oplus0)|\geq|T(x_{\widetilde{P'}}\oplus0)|$ for at least half of these cubes $Q$. By \eqref{e:meas},
\begin{align*}
\langle|Tf_1|\one_E\rangle_{r_1,P}^{r_1}&\gtrsim\sum_{i=1}^{M_1}\Lambda^{-i}M_1^{-\left(1-\frac{r_1}{p_1}\right)}\Lambda^{\frac{(k+i)r_1}{p_1}}a_{k+i}^{r_1}\big|T(x_{\widetilde{P'}}\oplus0)\big|^{r_1}\\
&=M_1^{-1}\Lambda^{\frac{kr_1}{p_1}}M_1^{\frac{r_1}{p_1}}a_k^{r_1}\big|T(x_{\widetilde{P'}}\oplus0)\big|^{r_1}\sum_{i=1}^{M_1}\Lambda^{-\frac i{M_1}\left(1-\frac{r_1}{p_1}\right)}\gtrsim|Tz|^{r_1},
\end{align*}
as claimed. Let $\eta_P$ be defined as in \eqref{e:eta} with $M_{m+1}$ in place of $M$. On $P'\cap L_i$ with $k<i\leq k+M_{m+1}$ we have
\begin{equation*}
g_k=\eta_P\,z\otimes\Lambda^{\frac k{p_2}}e_2\otimes\cdots\otimes\Lambda^{\frac k{p_m}}e_m.
\end{equation*}
We apply Lemma \ref{l:claim} with $T=\mathbf{V}(x)$, then \eqref{e:zest} and H\"{o}lder's inequality with $\frac1q=\frac1s+\big(\frac1q-\frac1s\big)$, to get
\begin{align*}
\int_{\mathbf{R}^d}|\mathbf{V} h|^q\,\mathrm{d}x&\lesssim\sum_P\int_P\eta_P^q\|\mathbf{V}\mathbf{A}_P\|^q\,\mathrm{d}x\,\langle|V_1f_1|\one_E\rangle_{q_1,P}^q\prod_{j=2}^m\langle|V_jf_j|\one_{E_P}\rangle_{q_j,P}^q\\
&\lesssim[\vec{V}]_{\vec{q},(\vec{r},s)}^q\sum_P|P|\,\langle|V_1f_1|\one_E\rangle_{q_1,P}^q\prod_{j=2}^m\langle|V_jf_j|\one_{E_P}\rangle_{q_j,P}^q,
\end{align*}
where the sum is over the cubes $P$ of generation at most $N-M_1$ and $E$ depends on $P$. Since a point lies in the sets $E$ of at most $M_1$ cubes $P$, H\"{o}lder's inequality for the sum gives \eqref{e:want2} with $K\simeq M_1^{\frac1{q_1}}$.

\subsubsection*{Proof of \eqref{e:want3}}
Let $x\in E_Q$, where $Q$ has generation $i$ with $M_{m+1}\leq i\leq N-M_1$, and let $k:=i-M_{m+1}$. The vector $\hat y_Q\oplus0$ is an eigenvector of $W_1(x)$ with eigenvalue $(a_i\beta_i)^{-1}=b_i$. By \eqref{e:opposite},
\begin{equation*}
\big|\big\langle x_{\widetilde{P_{k+1}(x)}},\hat y_Q\big\rangle\big|=\frac{\big|\rho_{\widetilde{P_{k+1}(x)}}-\rho_Q\big|}{|y_Q|}\simeq\beta_k,
\end{equation*}
and by \eqref{e:mu} we conclude that
\begin{equation*}
|\mathbf{W}(x)h(x)|\gtrsim M_{m+1}^{\frac1q}\,\mu_{i,k}\,\beta_k\,b_i\simeq M_{m+1}^{\frac1q-\frac1s}M_1^{\frac1{p_1}}\Lambda^{\frac is}\Lambda^{\frac i{M_{m+1}}\left(\frac1p-\frac1s\right)}b_i=M_{m+1}^{\frac1q-\frac1s}M_1^{\frac1{p_1}}\Lambda^{\frac ip}.
\end{equation*}
There are more than $\frac N2$ such $i$, so $\|h\|_{L^p_{\mathbf{W}}}\gtrsim M_{m+1}^{\frac1q-\frac1s}M_1^{\frac1{p_1}}N^{\frac1p}$. By \eqref{e:fnorm} it remains to observe that
\begin{equation*}
M_{m+1}^{\frac1q-\frac1s}M_1^{\frac1{p_1}}=M_1^{\frac1{q_1}}M_{m+1}^{\frac1q-\frac1s}M_1^{\frac1{p_1}-\frac1{q_1}}\gtrsim K\,t^{\frac{\frac1q-\frac1s}{\frac1p-\frac1s}+\frac{\frac1{p_1}-\frac1{q_1}}{\frac1{r_1}-\frac1{p_1}}},
\end{equation*}
and that $\frac{\frac1{p_1}-\frac1{q_1}}{\frac1{r_1}-\frac1{p_1}}=\frac{\frac1{r_1}-\frac1{q_1}}{\frac1{r_1}-\frac1{p_1}}-1$. This finishes the proof of Theorem \ref{t:main}.\qed

\section{The off-diagonal case}
\label{s:off}

\subsection{Exponents and result}
In Theorem \ref{t:main} the target exponent $p$ is determined by $\vec{p}$. We now allow a shift, as it occurs for fractional integrals. Let $\alpha\in\mathbf{R}$, and for $\vec{p},\vec{q}\in(0,\infty]^m$ let
\begin{equation}
\label{e:star}
\frac1{p^*}:=\frac1p-\alpha,\qquad\frac1{q^*}:=\frac1q-\alpha.
\end{equation}
Throughout this section $r_1,\ldots,r_m\in(0,\infty)$, and $s\in(0,\infty]$ or $s\in(-\infty,0)$, and we assume that $r_j\leq p_j$, $r_j\leq q_j$ for all $j$, and that
\begin{equation}
\label{e:starrange}
\frac1{p^*}\geq\frac1s,\qquad\frac1{q^*}\geq\frac1s.
\end{equation}
Moreover, let $p^*,q^*\in(0,\infty]$; for $s>0$ this follows from \eqref{e:starrange}, and for $s<0$ it implies \eqref{e:starrange}. Negative values of $s$ are also allowed in \cite{KN}. Let $\frac1{s_\alpha}:=\frac1s+\alpha$; this number may be negative. Since $\frac1p-\frac1{s_\alpha}=\frac1{p^*}-\frac1s$, the constant
\begin{equation*}
[\vec{W}]_{\vec{p},(\vec{r},s_\alpha)}=\sup_Q\Bigg(\avint_Q\prod_{j=1}^m\bigg(\avint_Q\|W_j(x)W_j(y)^{-1}\|^{t_j}\,\mathrm{d}y\bigg)^{\frac{t_{m+1}}{t_j}}\,\mathrm{d}x\Bigg)^{\frac1{t_{m+1}}}
\end{equation*}
with $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j}$ for $j\leq m$ and $\frac1{t_{m+1}}:=\frac1{p^*}-\frac1s$ is defined as in Definition \ref{d:class}, and similarly for $\vec{q}$. If $\vec W$ is in the class, then $\langle\|W_j^{-1}\|\rangle_{t_j,Q}$ and $\langle\|\mathbf W\|\rangle_{t_{m+1},Q}$ are finite for all cubes $Q$. For $W_j^{-1}$ this follows from $\|W_j(y)^{-1}\|\leq\|W_j(x)^{-1}\|\|W_j(x)W_j(y)^{-1}\|$, and then for $\mathbf W$ from $\|\mathbf W\|\leq\|\mathbf A_Q^{-1}\|\psi_Q$. In the proofs we also write $[\vec{W}]$ for the constant with $\vec{p}$ and $[\vec{V}]$ for the constant with $\vec{q}$. For $m=1$, $r_1=1$ and $s=\infty$ this is the class that is used for fractional integrals with matrix weights in \cite{IM}. We put
\begin{equation}
\label{e:deltas}
\delta_j:=\frac1{r_j}-\frac1{p_j},\quad\delta_j^0:=\frac1{r_j}-\frac1{q_j}\quad(1\leq j\leq m),\qquad\delta_{m+1}:=\frac1{p^*}-\frac1s,\quad\delta_{m+1}^0:=\frac1{q^*}-\frac1s,
\end{equation}
and, with $\frac00:=1$,
\begin{equation}
\label{e:Gammaoff}
\Gamma_\alpha(\vec{p},\vec{q}):=\max\Bigg(\max\bigg(1,\frac{\delta_{m+1}^0}{\delta_{m+1}}\bigg)+\max_{\substack{j=1,\ldots,m\\n_j\geq2}}\max\bigg(1,\frac{\delta_j^0}{\delta_j}\bigg)-1,~\frac{\delta_1^0}{\delta_1},\ldots,\frac{\delta_m^0}{\delta_m}\Bigg),
\end{equation}
where the maximum over the indices with $n_j\geq2$ is interpreted as $1$ if there are no such indices. For $\alpha=0$ this is the number in \eqref{e:Gamma}.

\begin{theorem}
\label{t:off}
Suppose that $p_j>r_j$ for all $j\in\{1,\ldots,m\}$ with $q_j>r_j$, and that $\delta_{m+1}>0$ if $\delta_{m+1}^0>0$. If $s<0$, suppose also that $p^*<\infty$ if $q^*<\infty$.
\begin{enumerate}
\item[(i)] Let $f_j:\mathbf{R}^d\to\mathbf{C}^{n_j}$ and $h:\mathbf{R}^d\to\bigotimes_{j=1}^m\mathbf{C}^{n_j}$ be measurable, let $\phi:(0,\infty)\to(0,\infty)$ be increasing, and suppose that
\begin{equation*}
\|h\|_{L^{q^*}_{\mathbf{W}}}\leq\phi\big([\vec{W}]_{\vec{q},(\vec{r},s_\alpha)}\big)\prod_{j=1}^m\|f_j\|_{L^{q_j}_{W_j}}\qquad\text{for all }\vec{W}\in A_{\vec{q},(\vec{r},s_\alpha)}.
\end{equation*}
Then
\begin{equation}
\label{e:offconcl}
\|h\|_{L^{p^*}_{\mathbf{W}}}\leq C\,\phi\Big(C\,[\vec{W}]_{\vec{p},(\vec{r},s_\alpha)}^{\Gamma_\alpha(\vec{p},\vec{q})}\Big)\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\qquad\text{for all }\vec{W}\in A_{\vec{p},(\vec{r},s_\alpha)},
\end{equation}
where $C$ depends only on $d,n_1,\ldots,n_m,\vec{p},\vec{q},\vec{r},s,\alpha$.
\item[(ii)] Let $\alpha\leq0$, $s>0$ and $\vec{p}\neq\vec{q}$. If $\gamma,c_1,c_2>0$ are numbers for which part (i) holds for all functions $f_1,\ldots,f_m,h$ and all $\phi(t)=Kt$, $K>0$, with $c_1\phi\big(c_2[\vec{W}]^\gamma\big)$ in \eqref{e:offconcl}, then $\gamma\geq\Gamma_\alpha(\vec{p},\vec{q})$.
\item[(iii)] Let $\alpha>0$, $s>0$ and $\vec{p}\neq\vec{q}$. If $\gamma>0$ is a number for which part (i) holds for all $f_1,\ldots,f_m,h$ and all $\phi(t)=Kt^N$, $K>0$, $N\in\mathbf{N}$, with $c_1\phi\big(c_2[\vec{W}]^\gamma\big)$ in \eqref{e:offconcl}, with constants $c_1,c_2>0$ that may depend on $N$, then
\begin{equation}
\label{e:offlow}
\gamma\geq\max\bigg(\frac{\delta_1^0}{\delta_1},\ldots,\frac{\delta_{m+1}^0}{\delta_{m+1}}\bigg).
\end{equation}
\end{enumerate}
\end{theorem}

For $s<0$ the situation is different, because the class then contains weights that are not locally in $L^{q^*}$. We determine what the hypothesis of part (i) means in this case, for $\alpha\geq0$ under the additional assumption that $q_j<\infty$ and $f_j\in L^{q_j}(\mathbf{R}^d)$.

\begin{theorem}
\label{t:neg}
Let $s<0$. In \textup{(i)} and \textup{(ii)} let $q_1,\ldots,q_m<\infty$, and let $f_1,\ldots,f_m,h$ and $\phi$ satisfy the hypothesis of Theorem \ref{t:off}(i), where $f_j\in L^{q_j}(\mathbf{R}^d)$ for all $j$.
\begin{enumerate}
\item[(i)] If $\alpha>0$, then $h=0$ almost everywhere.
\item[(ii)] If $\alpha=0$, then $h=\ell\,f_1\otimes\cdots\otimes f_m$ with a scalar function $\ell$ such that $|\ell|\leq C\phi(C)$, where $C$ depends only on $d,n_1,\ldots,n_m,\vec{q},\vec{r},s$. Hence for all exponents $\vec{p}$ and all matrix weights $\vec{W}$
\begin{equation*}
\|h\|_{L^p_{\mathbf{W}}}\leq C\phi(C)\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}.
\end{equation*}
\item[(iii)] Let $\alpha<0$, let $\vec{p}\neq\vec{q}$ be as in Theorem \ref{t:off}(i), and let $\lambda:=\alpha s_\alpha$, so that $0<\lambda<1$. If $\gamma,c_1,c_2>0$ are numbers for which Theorem \ref{t:off}(i) holds for all $f_1,\ldots,f_m,h$ and all functions $\phi(t)=Kt^\lambda$, $K>0$, with $c_1\phi\big(c_2[\vec{W}]^\gamma\big)$ in \eqref{e:offconcl}, then $\gamma\geq\Gamma_\alpha(\vec{p},\vec{q})$.
\end{enumerate}
\end{theorem}

So for $s<0$, $\alpha\geq0$, $q_1,\ldots,q_m<\infty$ and $f_j\in L^{q_j}(\mathbf{R}^d)$ no power of the weight constant is needed. For $\alpha<0$ the power $\Gamma_\alpha(\vec{p},\vec{q})$ is the best possible one in a theorem for all increasing functions $\phi$.

For $\alpha>0$ and $s>0$ the right-hand side of \eqref{e:offlow} is $\Gamma_\alpha(\vec{p},\vec{q})$, unless $q^*<p^*$ and $q_j>p_j$ for some $j$ with $n_j\geq2$. So apart from this case the power cannot be improved in a theorem for all increasing functions $\phi$. For $m=1$ exactly one of the two quotients is larger than $1$ if $p_1\ne q_1$, and
\begin{equation*}
\Gamma_\alpha(p_1,q_1)=\max\bigg(\frac{\delta_1^0}{\delta_1},\frac{\delta_2^0}{\delta_2}\bigg).
\end{equation*}
For $m=1$ a result with this power is due to Waters, see \cite[Theorems 4.10 and 5.1]{Wat}, also for convex-set valued functions; for other bases of sets the bound there depends on the norms of the corresponding maximal operators. For scalar weights and $m=1$ see Duoandikoetxea \cite{Duo}. For scalar weights extrapolation theorems of off-diagonal type for $m\geq2$ can be found in \cite[Theorem 4.5]{COY} and \cite{CeSo} for joint classes, and in \cite{Sau}, with explicit constants, for weights that satisfy separate conditions; there it is also observed that only the exponents of the weight class determine the constant.

In the exceptional case with $0<s<\infty$ the right-hand side of \eqref{e:offlow} is in general too small, as the next result shows.

\begin{proposition}
\label{p:offexc}
Let $\alpha>0$, $0<s<\infty$, $n_1\geq2$, and let $\delta_1=\delta_{m+1}=:\delta>0$, $\delta_1^0>\delta_1$ and $\delta_{m+1}^0>\delta_{m+1}$. If $\gamma,c_1,c_2>0$ are numbers for which part (i) of Theorem \ref{t:off} holds for all $f_1,\ldots,f_m,h$ and all $\phi(t)=Kt$, with $c_1\phi\big(c_2[\vec{W}]^\gamma\big)$ in \eqref{e:offconcl}, then
\begin{equation*}
\gamma\geq\frac1\delta\bigg(\frac1{p_1}-\frac1s-\alpha+\frac{1}{1+s\alpha}\Big(\frac1{q^*}+\alpha-\frac1{q_1}\Big)\bigg).
\end{equation*}
\end{proposition}

If $\alpha\to0$ and the other exponents converge to exponents with the same properties, then this bound tends to $\frac{\delta_{m+1}^0}{\delta_{m+1}}+\frac{\delta_1^0}{\delta_1}-1$. So under the assumptions of the proposition and for small $\alpha>0$ the best power is larger than the right-hand side of \eqref{e:offlow}, if none of the quotients $\frac{\delta_j^0}{\delta_j}$, $2\leq j\leq m$, is larger than both $\frac{\delta_1^0}{\delta_1}$ and $\frac{\delta_{m+1}^0}{\delta_{m+1}}$. For example, let $m=2$, $r_1=2$, $r_2=1$, $\frac1s=\frac3{10}$, $\frac1{p_1}=\frac3{10}$, $\frac1{p^*}=\frac12$, $\frac1{q_1}=\frac1{10}$, $\frac1{q^*}=\frac7{10}$. Then both quotients are $2$, $\Gamma_\alpha(\vec{p},\vec{q})=3$, and for $\alpha=\frac1{100}$ the power is at least $2.9$. For fractional integrals the best power for matrix weights is the same as for scalar weights, see Yang, Yuan and Zhang \cite{YYZ}. Earlier bounds for fractional integrals with matrix weights were proved in \cite{IM} and, also for iterated commutators, in \cite{CULM}.

\subsection{Proof of part (i)}
We use the definitions of Sections \ref{s:classes}--\ref{s:proofi} with
\begin{equation}
\label{e:mplus1off}
\frac1{p_{m+1}}:=1-\frac1{p^*},\qquad\frac1{q_{m+1}}:=1-\frac1{q^*},\qquad\frac1{r_{m+1}}:=1-\frac1s
\end{equation}
in place of \eqref{e:mplus1}, and with $p^*,q^*$ in place of the target exponents $p,q$. Then $\frac1{r_{m+1}}-\frac1{p_{m+1}}=\delta_{m+1}$, and \eqref{e:sums} becomes
\begin{equation}
\label{e:sumsoff}
\sum_{j=1}^{m+1}\frac1{p_j}=\sum_{j=1}^{m+1}\frac1{q_j}=1+\alpha.
\end{equation}
In Sections \ref{s:classes}, \ref{s:maximal} and \ref{s:step}, apart from Lemma \ref{l:norms}, the exponents enter only through the numbers $\frac1{r_j}-\frac1{p_j}$, $\frac1{r_j}-\frac1{q_j}$, $1\leq j\leq m+1$, their differences, and the equality of the two sums in \eqref{e:sums}, that is, through \eqref{e:balance}. The value of the sums is not used. In particular, for the weights
\begin{equation*}
V_j=F^{-\left(\frac1{p_j}-\frac1{q_j}\right)}W_j\qquad\text{we have}\qquad\mathbf{V}=F^{\frac1{p_{m+1}}-\frac1{q_{m+1}}}\mathbf{W}=F^{\frac1{q^*}-\frac1{p^*}}\mathbf{W}.
\end{equation*}
Hence the results of these sections hold here as well, where in Lemma \ref{l:norms}, whose proof uses \eqref{e:balance} only, the function $h$ is considered in $L^{p^*}_{\mathbf{W}}$ and in $L^{q^*}_{\mathbf{V}}$, and where the case $p^*=\infty$ has to be discussed.

The relation $\frac1p=\sum_{j=1}^m\frac1{p_j}$ was used in Step 1 in Section \ref{s:proofi}, where we have shown that $p^k<\infty$ for $k<K$. Now let $\vec{p}^{\,k}$ be as there, and let $p^{*,k}$ be the corresponding target exponents, $\frac1{p^{*,k}}=1-\frac1{p_{m+1}^k}$. If $m+1\in J_+$, then $\frac1{q^*}>\frac1{p^*}$, and $\frac1{p^{*,k}}\geq\frac1{p^*}$ for all $k$. Here $p^*=\infty$ is impossible: for $s<0$ this is an assumption, and for $s>0$ it would imply $s=\infty$ and $\delta_{m+1}=0<\delta_{m+1}^0$. If $m+1\notin J_+$, then $\frac1{p^{*,k}}$ does not increase with $k$. So if $p^{*,k}=\infty$ for some $k<K$, then also $p^{*,k+1}=\infty$. In this step the tensor product of the weights does not change, and the norm of $h$ remains the same. The index $l_{k+1}$ is different from $m+1$, and in the proof of Lemma \ref{l:norms} we omit the summand that contains $h$ in the definition of $f$; the estimates for $f_1,\ldots,f_m$ remain true.

Steps 2 and 3 do not change. The exponent of $2m+4$ in \eqref{e:chain} is now at most $2\sum_{l=1}^{m+1}\big(\frac1{r_l}-\frac1{p_l}\big)$, which is a constant. In Step 4 we apply Corollary \ref{c:comb} as before, and since $1+\frac{\frac1{p_j}-\frac1{q_j}}{\frac1{r_j}-\frac1{p_j}}=\frac{\delta_j^0}{\delta_j}$ for $j\in J_+$, we obtain the power $\Gamma_\alpha(\vec{p},\vec{q})$.\qed

\subsection{Proof of part (ii)}
Let $\alpha\leq0$. We use the examples of Section \ref{s:proofii}, with $p^*$ and $q^*$ in place of $p$ and $q$ in the definitions of $h$, of $b_k$ and of $\mu_{i,k}$, in the choice of $M$ in the second example and of $\ell$ and $M_{m+1}$ in the third one, and in \eqref{e:want1}--\eqref{e:want3}, where the weight constants are now those with $s_\alpha$ in place of $s$. The functions $f_j$ do not change. So if $P$ is a cube of generation $k$, then the value of $h$, or of $g_k$, that comes from $P$ is $\Lambda^{-k\alpha}$ times a tensor product of vectors $z$ as in \eqref{e:zavg}, and in the second and the third example also times $\eta_P$. The estimates of the weight constants do not change, because they depend only on the numbers in \eqref{e:deltas}. In \eqref{e:fnorm} we have $\sum_{j=1}^m\frac1{p_j}=\frac1p$ as before.

In the proofs of \eqref{e:want2} we get sums over the cubes $P$ of the tree of the form
\begin{equation}
\label{e:treesum}
[\vec{V}]^{q^*}\sum_P|P|\,\Lambda^{-k\alpha q^*}\prod_{j=1}^m\big\langle|V_jf_j|\one_{E_j(P)}\big\rangle_{q_j,P}^{q^*},
\end{equation}
where $k$ is the generation of $P$ and $E_j(P)\subseteq P$ are the sets that are used there: $E_j(P)=E_P$, except possibly for $j=1$, where $E_1(P)$ is the set $E$, and a point belongs to $E_1(P)$ for at most $M_1$ cubes $P$ ($M_1=M$ in the first and $M_1=1$ in the second example). As $|P|=2^{-d\ell k}=2^{-k}\Lambda^{-k}$ and $1-\frac{q^*}q=-\alpha q^*$, \eqref{e:treesum} is equal to
\begin{equation}
\label{e:treesum2}
[\vec{V}]^{q^*}\sum_P2^{k\alpha q^*}\prod_{j=1}^m\bigg(\int_{E_j(P)}|V_jf_j|^{q_j}\,\mathrm{d}x\bigg)^{\frac{q^*}{q_j}}.
\end{equation}
(For $q_j=\infty$ we use essential suprema. If $q^*=\infty$, then $\alpha=0$, and this case is contained in Theorem \ref{t:main}.) Since $|\alpha|q^*+\sum_{j=1}^m\frac{q^*}{q_j}=1$ and since there are $2^k$ cubes of generation $k$, H\"{o}lder's inequality bounds \eqref{e:treesum2} by
\begin{equation*}
[\vec{V}]^{q^*}\bigg(\sum_P2^{-k}\bigg)^{|\alpha|q^*}M_1^{\frac{q^*}{q_1}}\prod_{j=1}^m\|f_j\|_{L^{q_j}_{V_j}}^{q^*}\leq[\vec{V}]^{q^*}(N+1)^{|\alpha|q^*}M_1^{\frac{q^*}{q_1}}\prod_{j=1}^m\|f_j\|_{L^{q_j}_{V_j}}^{q^*}.
\end{equation*}
Hence \eqref{e:want2} holds with the numbers $K$ of Section \ref{s:proofii}, multiplied by $(N+1)^{|\alpha|}$. On the other hand, the lower bounds for $\|h\|$ now contain the factor $N^{\frac1{p^*}}=N^{\frac1p+|\alpha|}$ in place of $N^{\frac1p}$, while \eqref{e:fnorm} is unchanged. So the additional factors cancel, and we obtain the three estimates in \eqref{e:three} with the quotients $\frac{\delta_i^0}{\delta_i}$ and $\frac{\delta_{m+1}^0}{\delta_{m+1}}$.\qed

\subsection{Proof of part (iii)}
Let $\alpha>0$. The sums in \eqref{e:treesum2} are not controlled any more, because of the factors $2^{k\alpha q^*}$, and the lower bound for $\|h\|$ loses the factor $N^{-\alpha}$. Therefore we use a \emph{chain} of cubes in place of the tree: every cube $P$ of generation $k<L$ contains only one cube $P^+$ of generation $k+1$. We put $\Lambda:=2^{d\ell}$ with $\ell=3$ and $E_P:=P\setminus P^+$, and we denote by $P_k$ the cube of generation $k$. Then $|P_k|=\Lambda^{-k}$, $L_k=E_{P_k}$, \eqref{e:meas} holds, and so does Lemma \ref{l:cubes} with the same proof.

\emph{The index $m+1$.} Since $\vec{p}\neq\vec{q}$, one of the quotients in \eqref{e:offlow} is larger than $1$ by \eqref{e:sumsoff}, and it suffices to consider the indices with this property. Let $\delta_{m+1}^0>\delta_{m+1}$, that is, $q^*<p^*$; then $q^*<\infty$. We use the second example in Section \ref{s:proofii} for this chain, with $L=2M$, $b_k:=\Lambda^{\left(1-\frac1M\right)\delta_{m+1}k}$, $W_1:=b_kI$, $f_1:=\Lambda^{\frac k{p_1}}b_k^{-1}e_1$ on $L_k$, and
\begin{equation*}
\mu_{i,k}:=M^{-\frac1s}\Lambda^{\frac{i-k}s}\Lambda^{\frac k{p^*}}b_k^{-1},\qquad h:=M^{\frac1q}\mu_{i,i-M}\,e_1\otimes\cdots\otimes e_m\quad\text{on }L_i,\quad M\leq i\leq L.
\end{equation*}
Observe the power $\frac1q=\frac1{q^*}+\alpha$ of $M$. As before $[\vec{W}]\lesssim t$ if $M$ is the smallest integer with $M\geq t^{1/\delta_{m+1}}$, and for fixed $i$ the numbers $\mu_{i,k}$, $i-M\leq k\leq i$, are comparable. So with $g_k:=\mu_{i,k}\,e_1\otimes\cdots\otimes e_m$ on $L_i$, $k<i\leq k+M$, and $g_k:=0$ elsewhere, we have $|\mathbf{V}h|^q\lesssim\sum_k|\mathbf{V}g_k|^q$. Since $q\leq q^*$, Minkowski's inequality in $L^{q^*/q}$ yields
\begin{equation*}
\|h\|_{L^{q^*}_{\mathbf{V}}}^q\lesssim\sum_k\|g_k\|_{L^{q^*}_{\mathbf{V}}}^q.
\end{equation*}
On $L_i$ the function $g_k$ is $\eta_{P_k}\Lambda^{-k\alpha}$ times the tensor product of the values of $f_1,\ldots,f_m$ on $E_{P_k}$, with $\eta_P$ as in \eqref{e:eta}, where $N$ is replaced by $L$. As in Subsection \ref{ss:ex2} it follows that
\begin{equation*}
\|g_k\|_{L^{q^*}_{\mathbf{V}}}\lesssim[\vec{V}]\,|P_k|^{\frac1{q^*}}\Lambda^{-k\alpha}\prod_{j=1}^m\langle|V_jf_j|\one_{E_{P_k}}\rangle_{q_j,P_k}=[\vec{V}]\prod_{j=1}^m\|f_j\one_{E_{P_k}}\|_{L^{q_j}_{V_j}},
\end{equation*}
because $\frac1{q^*}+\alpha-\frac1q=0$. By H\"{o}lder's inequality with $\sum_{j=1}^m\frac q{q_j}=1$ the hypothesis holds with $\phi(t)=Kt$, $K\simeq1$. On the other hand $|\mathbf{W}h|\simeq M^{\frac1q-\frac1s}\Lambda^{\frac i{p^*}}$ on $L_i$, so $\|h\|_{L^{p^*}_{\mathbf{W}}}\gtrsim M^{\frac1q-\frac1s+\frac1{p^*}}$, while $\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\lesssim M^{\frac1p}=M^{\frac1{p^*}+\alpha}$. The quotient is $\gtrsim M^{\frac1{q^*}-\frac1s}\geq t^{\delta_{m+1}^0/\delta_{m+1}}$. Hence $\gamma\geq\frac{\delta_{m+1}^0}{\delta_{m+1}}$.

\emph{The other indices.} By symmetry it suffices to consider the index $1$, and we assume that $\delta_1^0>\delta_1$. Then $p_1<\infty$ and $\delta_1>0$. A single application of the first example in Section \ref{s:proofii} loses a factor that depends on $\alpha$. We therefore use $N$ steps of this example at once, for the function $\phi(t)=Kt^N$. In this part the implicit constants may depend on $N$, but not on $M$. Let $L:=(N+1)M$, $a(k):=\Lambda^{\left(1-\frac1M\right)\delta_1k}$, and
\begin{equation*}
W_1^{-1}:=a(k)I,\quad f_1:=\Lambda^{\frac k{p_1}}a(k)e_1,\qquad W_j:=I,\quad f_j:=\Lambda^{\frac k{p_j}}e_j\quad(j\geq2)\qquad\text{on }E_{P_k},~0\leq k\leq L.
\end{equation*}
As in Subsection \ref{ss:ex1} we get $[\vec{W}]_{\vec{p},(\vec{r},s_\alpha)}\lesssim M^{\delta_1}$, and $\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\lesssim M^{\frac1p}$. Let
\begin{equation*}
h:=M^{(N-1)\delta_1^0+\frac1{r_1}}\Lambda^{-k\alpha}f_1\otimes\cdots\otimes f_m\quad\text{on }E_{P_k},~0\leq k\leq M,
\end{equation*}
and $h:=0$ elsewhere. Then $|\mathbf{W}h|=M^{(N-1)\delta_1^0+\frac1{r_1}}\Lambda^{\frac k{p^*}}$ on $E_{P_k}$, $k\leq M$, and therefore
\begin{equation}
\label{e:chainlow}
\|h\|_{L^{p^*}_{\mathbf{W}}}\gtrsim M^{(N-1)\delta_1^0+\frac1{r_1}+\frac1{p^*}}\gtrsim M^{(N-1)\delta_1^0+\frac1{r_1}-\alpha}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}.
\end{equation}
We claim that for all $\vec{V}\in A_{\vec{q},(\vec{r},s_\alpha)}$
\begin{equation}
\label{e:chainup}
\|h\|_{L^{q^*}_{\mathbf{V}}}\lesssim M^{\max\left(0,\frac1{q_1}-\alpha\right)}[\vec{V}]_{\vec{q},(\vec{r},s_\alpha)}^N\prod_{j=1}^m\|f_j\|_{L^{q_j}_{V_j}}.
\end{equation}

\begin{proof}[Proof of \eqref{e:chainup}]
For $\vec{V}$ and $\vec{q}$ let $A_{j,P}$ be the reducing operators as in \eqref{e:Aj}. For a set $E$ of positive measure let
\begin{equation*}
c(E):=\inf\bigg\{\bigg(\int_E|V_1^{-1}u|^{\frac1{\delta_1^0}}\,\mathrm{d}x\bigg)^{\delta_1^0}:~u\in\mathbf{C}^{n_1},~\langle u,e_1\rangle=1\bigg\}.
\end{equation*}
If $E^1,E^2,\ldots$ are pairwise disjoint subsets of $E$, then clearly
\begin{equation}
\label{e:csum}
c(E)^{\frac1{\delta_1^0}}\geq\sum_ic(E^i)^{\frac1{\delta_1^0}}.
\end{equation}
\emph{Step 1.} We show that $c(P_k)\lesssim[\vec{V}]\,c(E_{P_k})$. Let $P=P_k$, and let $u_j,v_j\in\mathbf{C}^{n_j}\setminus\{0\}$ be related by \eqref{e:dual}. From $|\mathbf{V}(v_1\otimes\cdots\otimes v_m)|\leq\|\mathbf{V}\mathbf{A}_P\|\prod_j|A_{j,P}^{-1}v_j|$, \eqref{e:psichar} and $|E_P|\geq\frac12|P|$ we get
\begin{equation*}
[\vec{V}]\gtrsim\prod_{j=1}^m|A_{j,P}u_j|\,\bigg\langle\prod_{j=1}^m|V_jv_j|\bigg\rangle_{\frac1{\delta_{m+1}^0},E_P}\geq\prod_{j=1}^m\frac{|A_{j,P}u_j|}{\langle|V_j^{-1}u_j|\rangle_{\frac1{\delta_j^0},E_P}},
\end{equation*}
where the last step follows from $|V_jv_j|\geq|V_j^{-1}u_j|^{-1}$, see \eqref{e:dualpoint}, and from Jensen's inequality for the logarithms. For $j\geq2$ the quotient is $\gtrsim1$ by \eqref{e:Aj}. Hence $\langle|V_1^{-1}u|\rangle_{\frac1{\delta_1^0},P}\simeq|A_{1,P}u|\lesssim[\vec{V}]\langle|V_1^{-1}u|\rangle_{\frac1{\delta_1^0},E_P}$ for all $u$, and the claim follows.

\emph{Step 2.} For $1\leq j\leq m$ and $0\leq k\leq L$ let $I_j(k):=\int_{E_{P_k}}|V_jf_j|^{q_j}\,\mathrm{d}x$. If $\langle u,e_1\rangle=1$, then $1\leq|V_1^{-1}u||V_1e_1|$. H\"{o}lder's inequality with $\frac1{r_1}=\delta_1^0+\frac1{q_1}$ and $|E_{P_k}|\simeq\Lambda^{-k}$ give
\begin{equation}
\label{e:clow}
c(E_{P_k})\gtrsim\Lambda^{-\frac k{r_1}+\frac k{p_1}}a(k)\,I_1(k)^{-\frac1{q_1}}=\Lambda^{-\frac{k\delta_1}M}I_1(k)^{-\frac1{q_1}}\gtrsim I_1(k)^{-\frac1{q_1}},\qquad0\leq k\leq L.
\end{equation}
(If $q_1=\infty$, then $I_1(k)^{\frac1{q_1}}$ is replaced by the essential supremum of $|V_1f_1|$ on $E_{P_k}$, and similarly below.)

\emph{Step 3.} By \eqref{e:csum} and Step 1, for $0\leq k\leq NM$,
\begin{equation*}
c(P_k)\geq M^{\delta_1^0}\min_{k<i\leq k+M}c(E_{P_i})\gtrsim\frac{M^{\delta_1^0}}{[\vec{V}]}\min_{k<i\leq k+M}c(P_i).
\end{equation*}
Let $0\leq k\leq M$. We use this $N-1$ times. For the last cube $P_i$, $i\leq k+(N-1)M$, we use \eqref{e:csum}, \eqref{e:clow} and the inequality $\sum_{l=1}^Mx_l^{-\theta}\geq M^{1+\theta}\big(\sum_{l=1}^Mx_l\big)^{-\theta}$ for $x_l>0$ with $\theta:=\frac1{q_1\delta_1^0}$. With $I_1^*(k):=\sum_{k<l\leq k+NM}I_1(l)$ this gives
\begin{equation}
\label{e:cPk}
c(P_k)\gtrsim\bigg(\frac{M^{\delta_1^0}}{[\vec{V}]}\bigg)^{N-1}M^{\delta_1^0+\frac1{q_1}}I_1^*(k)^{-\frac1{q_1}}=[\vec{V}]^{-(N-1)}M^{(N-1)\delta_1^0+\frac1{r_1}}I_1^*(k)^{-\frac1{q_1}}.
\end{equation}

\emph{Step 4.} Let $P=P_k$ with $0\leq k\leq M$. Since $\frac1{q^*}\geq\frac1{q^*}-\frac1s$, \eqref{e:psichar} gives
\begin{equation*}
\langle|\mathbf{V}(e_1\otimes\cdots\otimes e_m)|\rangle_{q^*,P}\lesssim[\vec{V}]\prod_{j=1}^m|A_{j,P}^{-1}e_j|.
\end{equation*}
We have $|A_{j,P}^{-1}e_j|=\sup_u\frac{|\langle e_j,u\rangle|}{|A_{j,P}u|}$. So $|A_{1,P}^{-1}e_1|\simeq|P|^{\delta_1^0}c(P)^{-1}$, and for $j\geq2$ the argument in Step 2 yields $|A_{j,P}^{-1}e_j|\lesssim|P|^{\delta_j^0}\Lambda^{k\delta_j}I_j(k)^{\frac1{q_j}}$. When we multiply these estimates with the value of $h$, the total power of $\Lambda^k$ is
\begin{equation*}
-\frac1{q^*}-\alpha+\sum_{j=1}^m\frac1{p_j}+\Big(1-\frac1M\Big)\delta_1-\sum_{j=1}^m\delta_j^0+\sum_{j=2}^m\delta_j=-\frac{\delta_1}M\leq0,
\end{equation*}
because $\frac1{q^*}+\alpha=\sum_{j=1}^m\frac1{q_j}$. Together with \eqref{e:cPk} we obtain
\begin{equation*}
\|h\one_{E_P}\|_{L^{q^*}_{\mathbf{V}}}\lesssim[\vec{V}]^N\,I_1^*(k)^{\frac1{q_1}}\prod_{j=2}^mI_j(k)^{\frac1{q_j}}.
\end{equation*}

\emph{Step 5.} We may assume that $\|f_j\|_{L^{q_j}_{V_j}}=1$ for all $j$. Then $I_1^*(k)\leq1$ and $\sum_kI_j(k)\leq1$ for $j\geq2$. If $q^*=\infty$, the claim follows. Otherwise let $\beta:=\sum_{j=2}^m\frac{q^*}{q_j}$. If $\beta\geq1$, then $\sum_{k=0}^M\prod_{j=2}^mI_j(k)^{q^*/q_j}\leq1$. If $\beta<1$, then by H\"{o}lder's inequality this sum is at most $(M+1)^{1-\beta}$, and $\frac{1-\beta}{q^*}=\frac1{q^*}-\sum_{j=2}^m\frac1{q_j}=\frac1{q_1}-\alpha$. This proves \eqref{e:chainup}.
\end{proof}

By \eqref{e:chainup} the hypothesis holds with $\phi(t)=Kt^N$ and $K\simeq M^{\max\left(0,\frac1{q_1}-\alpha\right)}$. If the conclusion holds with the power $\gamma$, then \eqref{e:chainlow} implies that
\begin{equation*}
M^{(N-1)\delta_1^0+\frac1{r_1}-\alpha}\lesssim M^{\max\left(0,\frac1{q_1}-\alpha\right)}M^{N\gamma\delta_1}
\end{equation*}
for all large $M$. Therefore
\begin{equation}
\label{e:gammaN2}
\gamma\geq\frac{(N-1)\delta_1^0+\frac1{r_1}-\max\left(\alpha,\frac1{q_1}\right)}{N\delta_1},
\end{equation}
and for $N\to\infty$ we get $\gamma\geq\frac{\delta_1^0}{\delta_1}$. This completes the proof of Theorem \ref{t:off}.\qed

\begin{remark}
\label{r:linear}
If $\alpha\leq\frac1{q_1}$, then the right-hand side of \eqref{e:gammaN2} is $\frac{\delta_1^0}{\delta_1}$ already for $N=1$, so in this case functions $\phi(t)=Kt$ are sufficient. If in the example with $N=1$ several weights are chosen in the same way as $W_1$, say those with $j\in S\subseteq\{1,\ldots,m\}$, and $h:=M^{\sum_{j\in S}\frac1{r_j}}\Lambda^{-k\alpha}f_1\otimes\cdots\otimes f_m$ on $E_{P_k}$ for $k\leq M$, $L=2M$, then the same argument gives for $\phi(t)=Kt$ the lower bound
\begin{equation*}
\gamma\geq\frac{\sum_{j\in S}\frac1{r_j}-\max\left(\alpha,\sum_{j\in S}\frac1{q_j}\right)}{\sum_{j\in S}\delta_j}
\end{equation*}
whenever the denominator is positive. The number in Theorem \ref{t:max}(ii) has the same form.
\end{remark}

\subsection{Proof of Proposition \ref{p:offexc}}
We use the tree of cubes and the third example in Subsection \ref{ss:ex3}, with $p^*,q^*$ in place of $p,q$ in \eqref{e:ell} and in the definitions of $b_k$ and $\mu_{i,k}$, and with $M_1=M_{m+1}=:M$, where $M$ is the smallest integer with $M\geq t^{1/\delta}$. Let $N:=3M$. For $j\geq2$ we restrict the functions $f_j$ to the generations $0\leq k<M$, and $f_1$ to the generations $0\leq k\leq2M$. Let $g_k$ be defined as there, for $0\leq k<M$ on $L_i$ with $M\leq i<2M$, and put
\begin{equation*}
h:=M^{\frac1{q^*}}g_0\quad\text{on }L_i,\quad M\leq i<2M,
\end{equation*}
and $h:=0$ elsewhere. In \eqref{e:eta} the sum is taken over $1\leq i<2M$; then still $\langle\eta_P\rangle_{s,P}\lesssim1$. By \eqref{e:mu} the numbers $\nu_{i,k}=\beta_k\mu_{i,k}$, $0\leq k<M\leq i<2M$, are for fixed $i$ comparable to each other. As in Lemma \ref{l:exchar}, $[\vec{W}]\lesssim t$. We have $|\mathbf{W}g_0|\gtrsim M^{\frac1{p_1}-\frac1s}\Lambda^{\frac i{p^*}}$ on $L_i$, $M\leq i<2M$, so that
\begin{equation}
\label{e:exclow}
\|h\|_{L^{p^*}_{\mathbf{W}}}\gtrsim M^{\frac1{q^*}+\frac1{p_1}-\frac1s+\frac1{p^*}}\gtrsim M^{\frac1{q^*}+\frac1{p_1}-\frac1s-\alpha}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}.
\end{equation}

Now let $\vec{V}\in A_{\vec{q},(\vec{r},s_\alpha)}$, and assume that $\|f_j\|_{L^{q_j}_{V_j}}=1$ for all $j$. Let $g:=M^{-\frac1{q^*}}h$ and
\begin{equation*}
Y:=[\vec{V}]^{-q^*}\int_{\mathbf{R}^d}|\mathbf{V}g|^{q^*}\,\mathrm{d}x.
\end{equation*}
The proof of Lemma \ref{l:claim} shows that there is a constant $C_0$ such that for every $x\in L_i$, $M\leq i<2M$, all but at most $C_0$ of the indices $0\leq k<M$ satisfy
\begin{equation}
\label{e:good}
|\mathbf{V}(x)g(x)|\lesssim|\mathbf{V}(x)g_k(x)|.
\end{equation}
For $0\leq k<M$ let $X_k$ be the set of all $x$ for which \eqref{e:good} holds. Since $\sum_{k<M}\int_{X_k}|\mathbf{V}g|^{q^*}\geq(M-C_0)[\vec{V}]^{q^*}Y$, for at least $M-2C_0$ of these $k$ we have $\int_{X_k}|\mathbf{V}g|^{q^*}\,\mathrm{d}x\geq\frac12[\vec{V}]^{q^*}Y$. Let $k$ be one of these indices, and for the cubes $P$ of generation $k$ let
\begin{equation*}
y_P:=[\vec{V}]^{-q^*}\int_{P\cap X_k}|\mathbf{V}g|^{q^*}\,\mathrm{d}x,\qquad\text{so that}\qquad\sum_Py_P\geq\tfrac12Y.
\end{equation*}
As in the derivation of \eqref{e:treesum2},
\begin{equation}
\label{e:yP}
y_P\lesssim2^{k\alpha q^*}\prod_{j=1}^mI_{j,P}^{\frac{q^*}{q_j}},\qquad I_{j,P}:=\int_{E_j(P)}|V_jf_j|^{q_j}\,\mathrm{d}x.
\end{equation}
Since $g=g_0$, we can also use $k=0$ in \eqref{e:good}, for all $x$. The cubes of generation $k<M$ have equal shares of $\int_{P_0}\eta_{P_0}^s\,\mathrm{d}x$, because $h$ lives on the generations $i\geq M$. So if $\mathcal{P}$ is a set of cubes of generation $k$, then H\"{o}lder's inequality with $\frac1{q^*}=\frac1s+\delta_{m+1}^0$ yields
\begin{equation*}
\sum_{P\in\mathcal{P}}y_P\lesssim\big(2^{-k}\#\mathcal{P}\big)^{\frac{q^*}s}.
\end{equation*}
In particular $Y\lesssim1$. We may assume that $Y>0$. Let $y_{(1)}\geq y_{(2)}\geq\ldots$ be the positive ones among the numbers $y_P$ in decreasing order. Then $\sum_{i\leq l}y_{(i)}\lesssim(2^{-k}l)^{\frac{q^*}s}$ and hence $y_{(l)}\lesssim2^{-\frac{kq^*}s}l^{\frac{q^*}s-1}$ for all $l$. So there is a constant $c>0$ such that for $l_0:=c\,2^kY^{\frac s{q^*}}$ the sum of the $y_{(l)}$ with $l\leq l_0$ is at most $\frac14Y$, and the sum of those with $l>l_0$ is at least $\frac14Y$. Since $\alpha>0$, we have $q<q^*<s$ and $1-\frac q{q^*}=\alpha q$. Therefore
\begin{equation*}
\sum_Py_P^{\frac q{q^*}}\geq\sum_{l>l_0}y_{(l)}\,y_{(l)}^{-\alpha q}\gtrsim\Big(2^{\frac{kq^*}s}l_0^{1-\frac{q^*}s}\Big)^{\alpha q}\sum_{l>l_0}y_{(l)}\gtrsim2^{k\alpha q}\,Y^{\frac q{q^*}(1+s\alpha)}.
\end{equation*}
Together with \eqref{e:yP} we see that for at least $M-2C_0$ of the indices $k<M$
\begin{equation*}
\sum_P\prod_{j=1}^mI_{j,P}^{\frac q{q_j}}\gtrsim Y^{\frac q{q^*}(1+s\alpha)},
\end{equation*}
where the sum is over the cubes of generation $k$. If we sum over $k<M$, then by H\"{o}lder's inequality with $\sum_{j=1}^m\frac q{q_j}=1$ the left-hand side is at most $M^{\frac q{q_1}}$, because a point lies in at most $M$ of the sets $E_1(P)$. With $\lambda:=\frac1{1+s\alpha}$ we get $Y^{\frac1{q^*}}\lesssim M^{-\lambda\left(\frac1q-\frac1{q_1}\right)}$. So the hypothesis holds with $\phi(t)=Kt$ and
\begin{equation*}
K\simeq M^{\frac1{q^*}-\lambda\left(\frac1q-\frac1{q_1}\right)}.
\end{equation*}
We compare this with \eqref{e:exclow}, where $M\geq t^{1/\delta}$, and use $\frac1q=\frac1{q^*}+\alpha$. This proves the proposition.\qed

\subsection{Proof of Theorem \ref{t:neg}}
\label{ss:neg}
Let $\delta^0:=\delta_{m+1}^0=\frac1{q^*}-\frac1s$, so that $\delta^0>\frac1{q^*}$. Recall that the exponents in the class for $\vec{q}$ are $\frac1{\delta_j^0}$ and $\frac1{\delta^0}$. If $v_1,\ldots,v_m>0$ are scalar functions that are radially decreasing with respect to the same point, if $v:=\prod_{j=1}^mv_j$, and if $v^{1/\delta^0}$ is a Muckenhoupt $A_1$ weight, then for all cubes $Q$
\begin{equation*}
\langle v\rangle_{\frac1{\delta^0},Q}\leq C\inf_Qv=C\prod_{j=1}^m\inf_Qv_j\leq C\prod_{j=1}^m\langle v_j^{-1}\rangle_{\frac1{\delta_j^0},Q}^{-1},
\end{equation*}
because the infima over $Q$ are attained in the same limit, at the points of $Q$ with the largest distance to the given point. So the tuples $(v_1B_1,\ldots,v_mB_m)$ with constant positive definite matrices $B_j$ belong to $A_{\vec{q},(\vec{r},s_\alpha)}$, and their constant depends only on the exponents, $d$ and the $A_1$ constant of $v^{1/\delta^0}$.

\emph{Part \textup{(i)}.} Let $\alpha>0$. Then $\frac1{q^*}<\frac1q$ and $\frac1{q^*}<\delta^0$, and we can choose $\eta_j\in(0,\frac1{q_j})$ such that $\eta:=\sum_{j=1}^m\eta_j$ satisfies $\frac1{q^*}<\eta<\delta^0$. For $x_0\in\mathbf{R}^d$ and $0<\varepsilon<1$ let
\begin{equation*}
v_j(x):=1+(\varepsilon+|x-x_0|)^{-d\eta_j}.
\end{equation*}
Then $v$ is comparable to $1+(\varepsilon+|x-x_0|)^{-d\eta}$, and since $\frac\eta{\delta^0}<1$, the function $v^{1/\delta^0}$ is an $A_1$ weight with a constant that does not depend on $\varepsilon$ and $x_0$. For almost every $x_0$ the norms of $v_jf_j$ in $L^{q_j}$ are bounded for $\varepsilon\to0$, because $|f_j|^{q_j}$ is integrable and $|x|^{-d\eta_jq_j}$ is locally integrable. On the ball $B$ with centre $x_0$ and radius $\varepsilon$ we have $v\geq c\varepsilon^{-d\eta}$. So the hypothesis for $V_j:=v_jI$ gives $\varepsilon^{-d\eta}\|h\one_B\|_{L^{q^*}}\leq C(x_0)$, that is,
\begin{equation*}
\langle|h|\rangle_{q^*,B}\leq C(x_0)\,\varepsilon^{d\left(\eta-\frac1{q^*}\right)}\to0\qquad(\varepsilon\to0),
\end{equation*}
and hence $h=0$ almost everywhere.

\emph{Part \textup{(ii)}.} Let $\alpha=0$, so that $q^*=q<\infty$ and $\delta^0>\frac1q$. We choose $\eta>0$ with $\frac{1+\eta}q<\delta^0$ and put, for $x_0\in\mathbf{R}^d$ and $\varepsilon>0$,
\begin{equation*}
F(x):=\varepsilon^{d\eta}(\varepsilon+|x-x_0|)^{-d(1+\eta)},\qquad v_j:=F^{\frac1{q_j}},\qquad V_j:=v_jB_j,
\end{equation*}
with positive definite matrices $B_j$. Then $v=F^{\frac1q}$, and $v^{1/\delta^0}$ is an $A_1$ weight with a constant that does not depend on $\varepsilon$ and $x_0$. The hypothesis with $V_j=B_j$ shows that $h\in L^q$. The integral of $F$ does not depend on $\varepsilon$. Hence for almost all $x_0$ the hypothesis for $V_1,\ldots,V_m$ gives as $\varepsilon\to0$, by Lebesgue's differentiation theorem for the functions $|(B_1\otimes\cdots\otimes B_m)h|^q$ and $|B_jf_j|^{q_j}$,
\begin{equation*}
|(B_1\otimes\cdots\otimes B_m)h(x_0)|\leq C\phi(C)\prod_{j=1}^m|B_jf_j(x_0)|,
\end{equation*}
at first for all $B_j$ from a countable dense set and then for all positive definite, and also for all positive semidefinite matrices $B_j$. If $B_1$ is the orthogonal projection onto the orthogonal complement of $f_1(x_0)$ and $B_j=I$ for $j\geq2$, then the right-hand side is $0$. The same is true for the other indices. So $h(x_0)$ is a multiple of $f_1(x_0)\otimes\cdots\otimes f_m(x_0)$, and with $B_j=I$ we get the bound for $\ell$. The last claim is H\"older's inequality.

\emph{Part \textup{(iii)}.} Let $\alpha<0$ and $\widehat\alpha:=\frac1{s_\alpha}=\alpha+\frac1s$. Then $\widehat\alpha<\alpha<0$ and $\lambda=\alpha/\widehat\alpha\in(0,1)$. The class for the parameters $\widehat\alpha$ and $\widehat s:=\infty$ is the same as the class for $\alpha$ and $s$, and also the numbers in \eqref{e:deltas} and $\Gamma_{\widehat\alpha}(\vec{p},\vec{q})=\Gamma_\alpha(\vec{p},\vec{q})$ are the same. The target exponents for $\widehat\alpha$ are $\frac1{\widehat p}:=\frac1p-\widehat\alpha=\delta_{m+1}$ and $\frac1{\widehat q}:=\frac1q-\widehat\alpha=\delta^0$, and
\begin{equation}
\label{e:lamex}
\frac1{p^*}=\frac\lambda{\widehat p}+\frac{1-\lambda}p,\qquad\frac1{q^*}=\frac\lambda{\widehat q}+\frac{1-\lambda}q .
\end{equation}

Let $\gamma_0$ be one of the right-hand sides in \eqref{e:three}, with the quotients $\frac{\delta_i^0}{\delta_i}$ and $\frac{\delta_{m+1}^0}{\delta_{m+1}}$, whose maximum is $\Gamma_\alpha(\vec{p},\vec{q})$. In the proof of Theorem \ref{t:off}(ii) for $\widehat\alpha$ and $\widehat s$ we have constructed for every large $t$ a tuple $\vec{W}$ with $[\vec{W}]\lesssim t$, functions $f_1,\ldots,f_m,H$ and a number $K$ with
\begin{equation}
\label{e:Hhat}
\|H\|_{L^{\widehat q}_{\mathbf{V}}}\leq K[\vec{V}]\prod_{j=1}^m\|f_j\|_{L^{q_j}_{V_j}}\quad\text{for all }\vec{V}\in A_{\vec{q},(\vec{r},s_\alpha)},\qquad\|H\|_{L^{\widehat p}_{\mathbf{W}}}\gtrsim K\,t^{\gamma_0}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}},
\end{equation}
and $H$ is of the form $H=H_1\otimes\cdots\otimes H_m$ with $H_j=e_j$ for $j\geq2$ on the set where $H\neq0$. We may assume that $f_1,\ldots,f_m$ vanish on the set where $H\neq0$: if we divide each set $E_P$ into two halves of equal measure and multiply the $f_j$ by the characteristic function of the first and $H$ by the one of the second half, then in all estimates only the constants change. Let $a:=\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}$ and $u:=|\mathbf{W}H|/\|H\|_{L^{\widehat p}_{\mathbf{W}}}$. On the set where $H\neq0$ let
\begin{equation*}
\widetilde f_j:=\|f_j\|_{L^{p_j}_{W_j}}\,u^{\frac{\widehat p}{p_j}}\frac{H_j}{|W_jH_j|},\qquad h:=\bigg(\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}u^{\frac{\widehat p}{p_j}}|W_jH_j|^{-1}\bigg)^{1-\lambda}H,
\end{equation*}
and $\widetilde f_j:=0$, $h:=0$ elsewhere. Then $\|\widetilde f_j\|_{L^{p_j}_{W_j}}=\|f_j\|_{L^{p_j}_{W_j}}$. For all matrix weights $\vec{V}$ we have pointwise
\begin{equation}
\label{e:hHf}
|\mathbf{V}h|=|\mathbf{V}H|^\lambda\prod_{j=1}^m|V_j\widetilde f_j|^{1-\lambda},
\end{equation}
because $|\mathbf{V}H|=\prod_j|V_jH_j|$. By \eqref{e:lamex}, H\"older's inequality and \eqref{e:Hhat},
\begin{equation*}
\|h\|_{L^{q^*}_{\mathbf{V}}}\leq\|H\|_{L^{\widehat q}_{\mathbf{V}}}^\lambda\prod_{j=1}^m\|\widetilde f_j\|_{L^{q_j}_{V_j}}^{1-\lambda}\leq K^\lambda[\vec{V}]^\lambda\prod_{j=1}^m\|f_j+\widetilde f_j\|_{L^{q_j}_{V_j}},
\end{equation*}
since $f_j$ and $\widetilde f_j$ have disjoint supports. So the functions $f_j+\widetilde f_j$ and $h$ satisfy the hypothesis of Theorem \ref{t:off}(i) with $\phi(t)=K^\lambda t^\lambda$. On the other hand, \eqref{e:hHf} for $\vec{V}=\vec{W}$ gives $|\mathbf{W}h|=\|H\|_{L^{\widehat p}_{\mathbf{W}}}^\lambda a^{1-\lambda}u^{\lambda+(1-\lambda)\frac{\widehat p}p}$, and the exponent of $u$ is $\frac{\widehat p}{p^*}$ by \eqref{e:lamex}. As $u$ has the norm $1$ in $L^{\widehat p}$,
\begin{equation*}
\|h\|_{L^{p^*}_{\mathbf{W}}}=\|H\|_{L^{\widehat p}_{\mathbf{W}}}^\lambda a^{1-\lambda}\gtrsim K^\lambda t^{\lambda\gamma_0}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\gtrsim K^\lambda t^{\lambda\gamma_0}\prod_{j=1}^m\|f_j+\widetilde f_j\|_{L^{p_j}_{W_j}}.
\end{equation*}
By the assumption on $\gamma$ the left-hand side is at most $CK^\lambda t^{\lambda\gamma}\prod_j\|f_j+\widetilde f_j\|_{L^{p_j}_{W_j}}$. Hence $t^{\lambda\gamma_0}\leq Ct^{\lambda\gamma}$ for all large $t$, and $\gamma\geq\gamma_0$.\qed
\section{Maximal operators and singular integrals}
\label{s:appl}

\subsection{The matrix weighted multilinear maximal operator}
Let $\vec{W}$ be an $m$-tuple of matrix weights and $r_1,\ldots,r_m\in(0,\infty)$. By \cite[Theorem 5.4]{KN} the operator $M_{\vec{W},\vec{r}}$ in \eqref{e:Mdef} is bounded from $L^{p_1}_{W_1}\times\cdots\times L^{p_m}_{W_m}$ to $L^p(\mathbf{R}^d)$ if $r_j<p_j$ for all $j\in\{1,\ldots,m\}$ and $\vec{W}\in A_{\vec{p},(\vec{r},\infty)}$, and the power of the weight constant in that result is
\begin{equation*}
1+\sum_{j=1}^m\frac{\frac1{p_j}}{\frac1{r_j}-\frac1{p_j}}.
\end{equation*}
For scalar weights the sum can be replaced by a maximum, and this is sharp \cite[Proposition 2.14]{Nie1}. We show that the same is true for matrix weights.

For $\alpha\geq0$ we also consider the fractional operator
\begin{equation*}
M_{\alpha,\vec{W},\vec{r}}(f_1,\ldots,f_m)(x):=\sup_{Q\ni x}|Q|^\alpha\prod_{j=1}^m\big\langle|W_j(x)f_j|\big\rangle_{r_j,Q},
\end{equation*}
so that $M_{0,\vec{W},\vec{r}}=M_{\vec{W},\vec{r}}$.

\begin{theorem}
\label{t:max}
Let $r_1,\ldots,r_m\in(0,\infty)$ and $p_1,\ldots,p_m\in(0,\infty]$ with $r_j<p_j$ for all $j\in\{1,\ldots,m\}$.
\begin{enumerate}
\item[(i)] Let $\vec{W}\in A_{\vec{p},(\vec{r},\infty)}$. Then
\begin{equation*}
\|M_{\vec{W},\vec{r}}(f_1,\ldots,f_m)\|_{L^p(\mathbf{R}^d)}\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}^{\max_{j=1,\ldots,m}\frac{\frac1{r_j}}{\frac1{r_j}-\frac1{p_j}}}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}.
\end{equation*}
\item[(ii)] Let $0\leq\alpha\leq\frac1p$, define $q,s\in(0,\infty]$ by $\frac1q:=\frac1p-\alpha$ and $\frac1s:=\alpha$, and let $\vec{W}\in A_{\vec{p},(\vec{r},s)}$. Then
\begin{equation*}
\|M_{\alpha,\vec{W},\vec{r}}(f_1,\ldots,f_m)\|_{L^q(\mathbf{R}^d)}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}^{\gamma}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}
\end{equation*}
with
\begin{equation*}
\gamma:=\max_{\emptyset\neq S\subseteq\{1,\ldots,m\}}\frac{\sum_{j\in S}\frac1{r_j}-\alpha}{\sum_{j\in S}\big(\frac1{r_j}-\frac1{p_j}\big)}.
\end{equation*}
\end{enumerate}
In both parts the power of the weight constant is the smallest possible one.
\end{theorem}

Part (i) is the case $\alpha=0$ of part (ii). In part (ii) we have $\frac1p-\frac1s=\frac1q$, so the outer average in the weight constant has the exponent $q$. Let $\vec{r}=(1,\ldots,1)$. For $m=1$ the power is $(1-\alpha)p_1'$, and the estimate is due to Isralowitz and Moen \cite{IM}. For $m\geq2$, $\alpha>0$ and scalar weights Li, Moen and Sun \cite{LMS2} proved the estimate with the power $(1-\alpha)\max_jp_j'$, under the condition that there is an index $i$ with $p_i'=\max_jp_j'$ and $(1-\alpha)p_i'\geq p_j'$ for all $j\neq i$. (Their $\alpha$ is $d$ times ours, and their weight constant is the $q$-th power of ours.) Under this condition their power is $\gamma$, and otherwise $\gamma$ is larger, as we will see at the end of the proof. For example, if $p_1=\cdots=p_m$, then the condition is not satisfied, and $\gamma=\big(1-\frac\alpha m\big)p_1'$. For scalar weights, $\alpha<\frac1p$ and finite $p_1,\ldots,p_m$ the estimate with the power $\gamma$ also follows, without this condition, from the mixed estimates of Zorin-Kranich \cite[Theorem 1.7 and Lemma 1.6]{ZK}, if $\alpha$ is distributed over the functions as in Step 1 of the proof of part (ii) below. For scalar weights, bounds in terms of a multilinear Fujii--Wilson constant, and a bound with the power $\big(1-\frac\alpha m\big)\max_jp_j'$ for $0<\alpha<1$, are proved in \cite[Theorem 1.1 and Corollary 1.2]{ZhL}; this power is larger than $\gamma$ unless $p_1=\cdots=p_m$.

\begin{proof}[Proof of part \textup{(i)}]
Let $s=\infty$ in the definitions of Section \ref{s:classes}. As we have seen there, it suffices to take the supremum over the cubes $Q\in\mathcal{D}$ containing $x$, at the cost of a constant. For such $Q$ and almost every $x\in Q$ we have $|W_j(x)f_j|\leq\|W_j(x)A_{j,Q}\|\|W_j^{-1}A_{j,Q}^{-1}\||W_jf_j|$, and hence
\begin{equation}
\label{e:maxsplit}
\prod_{j=1}^m\big\langle|W_j(x)f_j|\big\rangle_{r_j,Q}\leq\psi_Q(x)\prod_{j=1}^mX_{j,Q},\qquad X_{j,Q}:=\big\langle\|W_j^{-1}A_{j,Q}^{-1}\||W_jf_j|\big\rangle_{r_j,Q}.
\end{equation}
If $p_j=\infty$, then $X_{j,Q}\lesssim\|f_j\|_{L^\infty_{W_j}}$ by \eqref{e:Aj}. In particular, if $p=\infty$ the assertion follows from \eqref{e:psichar}. Let $p<\infty$. For $p_j<\infty$ we put $\theta:=\frac{r_j}{p_j}\in(0,1)$, so that $(1-\theta)t_j=r_j$ and
\begin{equation*}
X_{j,Q}^{p_j}=\bigg(\frac1{|Q|}\int_Q\bigg(\|W_j^{-1}A_{j,Q}^{-1}\|^{t_j}\bigg)^{1-\theta}\big(|W_jf_j|^{p_j}\big)^{\theta}\,\mathrm{d}x\bigg)^{\frac1\theta}.
\end{equation*}
We estimate $\|W_j^{-1}A_{j,Q}^{-1}\|$ by the sum of the $n_j$ functions $|W_j^{-1}A_{j,Q}^{-1}e_i|$, whose averages with exponent $t_j$ are $\simeq1$. As in the proof of Lemma \ref{l:S}, Lemma \ref{l:embed} yields operators $\mathcal{M}^{(j)}$ with $\|\mathcal{M}^{(j)}g\|_{L^1(\mathbf{R}^d)}\lesssim\|g\|_{L^1(\mathbf{R}^d)}$ such that
\begin{equation}
\label{e:Xj}
X_{j,Q}\lesssim\kappa_j(Q)^{\frac{\frac1{p_j}}{\frac1{r_j}-\frac1{p_j}}}\Big(\mathcal{M}^{(j)}\big(|W_jf_j|^{p_j}\big)\Big)^{\frac1{p_j}}\qquad\text{on }Q.
\end{equation}
By Corollary \ref{c:comb} with $a_{m+1}=0$ we have
\begin{equation*}
\prod_{\substack{j=1,\ldots,m\\p_j<\infty}}\kappa_j(Q)^{\frac{\frac1{p_j}}{\frac1{r_j}-\frac1{p_j}}}\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}^{\max_{j=1,\ldots,m}\frac{\frac1{p_j}}{\frac1{r_j}-\frac1{p_j}}}.
\end{equation*}
By H\"{o}lder's inequality with $\sum_{j=1}^m\frac p{p_j}=1$ it follows that
\begin{equation}
\label{e:Xsup}
\bigg\|\sup_{Q\in\mathcal{D}}\one_Q\prod_{j=1}^mX_{j,Q}\bigg\|_{L^p(\mathbf{R}^d)}\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}^{\max_{j=1,\ldots,m}\frac{\frac1{p_j}}{\frac1{r_j}-\frac1{p_j}}}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}.
\end{equation}
Finally, we argue as for the operator $\mathcal{S}_j$ in Lemma \ref{l:S}: we decompose a finite family of cubes in one grid according to the size of $\prod_{j=1}^mX_{j,Q}$ and use Lemma \ref{l:stop} for $l=m+1$ on the maximal cubes. By \eqref{e:maxsplit} this shows that $\|M_{\vec{W},\vec{r}}(f_1,\ldots,f_m)\|_{L^p(\mathbf{R}^d)}$ is at most a constant times $[\vec{W}]_{\vec{p},(\vec{r},\infty)}$ times the left-hand side of \eqref{e:Xsup}. The estimate follows, because
\begin{equation*}
1+\frac{\frac1{p_j}}{\frac1{r_j}-\frac1{p_j}}=\frac{\frac1{r_j}}{\frac1{r_j}-\frac1{p_j}}.
\end{equation*}
If all weights are of the form $w_jI$ with scalar weights $w_j$ and $f_j=g_je_j$, then $M_{\vec{W},\vec{r}}(f_1,\ldots,f_m)$ is $\prod_{j=1}^mw_j$ times the scalar multisublinear maximal function of $g_1,\ldots,g_m$. Hence the power cannot be smaller than the one in \cite[Proposition 2.14]{Nie1}, which is the same.
\end{proof}

\begin{proof}[Proof of part \textup{(ii)}]
We write $\beta_j:=\frac1{r_j}-\frac1{p_j}>0$ and use the definitions of Section \ref{s:classes} with $\frac1s=\alpha$. By homogeneity we may assume that $\|f_j\|_{L^{p_j}_{W_j}}=1$ for all $j$.

\emph{Step 1: auxiliary exponents.} We claim that there are $y_1,\ldots,y_m$ with
\begin{equation*}
0\leq y_j\leq\frac1{p_j},\qquad\sum_{j=1}^my_j=\alpha,\qquad\max_{j=1,\ldots,m}\frac{\frac1{r_j}-y_j}{\beta_j}=\gamma.
\end{equation*}
The function $\Lambda\mapsto\sum_{j=1}^m\min\big(\frac1{r_j},\Lambda\beta_j\big)$ is continuous and nondecreasing. At $\Lambda=1$ its value is $\frac1r-\frac1p\leq\frac1r-\alpha$, and for large $\Lambda$ it is $\frac1r\geq\frac1r-\alpha$. Let $\Lambda$ be the smallest number in $[1,\infty)$ at which its value is $\frac1r-\alpha$, and let $y_j:=\frac1{r_j}-\min\big(\frac1{r_j},\Lambda\beta_j\big)$. Then $y_j\geq0$ and $\sum_{j=1}^my_j=\alpha$, and $\Lambda\geq1$ implies that $y_j\leq\frac1{r_j}-\beta_j=\frac1{p_j}$. For every non-empty $S\subseteq\{1,\ldots,m\}$ we have
\begin{equation*}
\sum_{j\in S}\frac1{r_j}-\alpha\leq\sum_{j\in S}\bigg(\frac1{r_j}-y_j\bigg)\leq\bigg(\max_{j=1,\ldots,m}\frac{\frac1{r_j}-y_j}{\beta_j}\bigg)\sum_{j\in S}\beta_j\leq\Lambda\sum_{j\in S}\beta_j.
\end{equation*}
Hence $\gamma$ is at most the maximum in the claim, which is at most $\Lambda$, and it remains to find a set $S$ for which the first and the last term are equal. If $\alpha>0$, we take the set $S$ of all $j$ with $y_j>0$. It is not empty, and $\frac1{r_j}-y_j=\Lambda\beta_j$ for $j\in S$. If $\alpha=0$, then $\Lambda\beta_j\geq\frac1{r_j}$ for all $j$. Since $\frac1{r_j}\geq\beta_j$ and $\Lambda$ is minimal, there is equality for some $j$, and we take $S=\{j\}$. This proves the claim, and it shows that $\gamma=\Lambda$.

\emph{Step 2: the averages.} As in part (i) it suffices to consider the cubes $Q\in\mathcal{D}$, because $|Q|^\alpha\leq|\widetilde Q|^\alpha$ if $Q\subseteq\widetilde Q$. By \eqref{e:maxsplit}, where $s$ plays no role, we have to estimate the supremum of $\psi_QY_Q\one_Q$ with $Y_Q:=|Q|^\alpha\prod_{j=1}^mX_{j,Q}$. H\"{o}lder's inequality and \eqref{e:Aj} give
\begin{equation*}
X_{j,Q}\lesssim\langle|W_jf_j|\rangle_{p_j,Q}\leq|Q|^{-\frac1{p_j}}.
\end{equation*}
Let $q=\infty$. Then $\alpha=\frac1p$ and $Y_Q\lesssim1$, and by \eqref{e:psichar} the assertion holds with the power $1=\Lambda=\gamma$. Let now $q<\infty$. The proof of \eqref{e:Xj} does not use $s$. If $p_j<\infty$, we raise the last estimate to the power $p_jy_j\in[0,1]$ and \eqref{e:Xj} to the power $1-p_jy_j$. With $G_j:=\mathcal{M}^{(j)}(|W_jf_j|^{p_j})$ it follows that
\begin{equation*}
X_{j,Q}\lesssim|Q|^{-y_j}\,\kappa_j(Q)^{\frac1{\beta_j}\left(\frac1{p_j}-y_j\right)}\,G_j^{\frac1{p_j}-y_j}\qquad\text{on }Q.
\end{equation*}
If $p_j=\infty$, then $y_j=0$ and $X_{j,Q}\lesssim1$. When we multiply these estimates, the powers of $|Q|$ cancel, because $\sum_{j=1}^my_j=\alpha$. Moreover,
\begin{equation*}
\frac{\frac1{p_j}-y_j}{\beta_j}=\frac{\frac1{r_j}-y_j}{\beta_j}-1\leq\gamma-1,
\end{equation*}
so Corollary \ref{c:comb} with $a_{m+1}=0$ bounds the product of the powers of the $\kappa_j(Q)$ by a constant times $[\vec{W}]_{\vec{p},(\vec{r},s)}^{\gamma-1}$. Since $\|G_j\|_{L^1(\mathbf{R}^d)}\lesssim1$ and $\sum_{j=1}^m\big(\frac1{p_j}-y_j\big)=\frac1q$, H\"{o}lder's inequality yields
\begin{equation*}
\bigg\|\sup_{Q\in\mathcal{D}}Y_Q\one_Q\bigg\|_{L^q(\mathbf{R}^d)}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}^{\gamma-1}.
\end{equation*}

\emph{Step 3: the factor $\psi_Q$.} As $\frac1p-\frac1s=\frac1q>0$, we can use Lemma \ref{l:stop} for $l=m+1$. As in part (i) we decompose a finite family $\mathcal{Q}$ of cubes in one grid according to the size of $Y_Q$ and use this lemma on the maximal cubes. This gives
\begin{equation*}
\bigg\|\sup_{Q\in\mathcal{Q}}\psi_QY_Q\one_Q\bigg\|_{L^q(\mathbf{R}^d)}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}\bigg\|\sup_{Q\in\mathcal{Q}}Y_Q\one_Q\bigg\|_{L^q(\mathbf{R}^d)}\lesssim[\vec{W}]_{\vec{p},(\vec{r},s)}^{\gamma},
\end{equation*}
and the estimate is proved.

\emph{Step 4: the power.} The following examples with power weights are variants of those in \cite[Section 5]{LMS2}, see also \cite{LMS1,Nie1}. Let $\emptyset\neq S\subseteq\{1,\ldots,m\}$, let $0<\varepsilon<\frac12$, and let $B$ be the unit ball around $0$. We choose unit vectors $e_j\in\mathbf{C}^{n_j}$ and set
\begin{align*}
W_j(x)&:=|x|^{d(1-\varepsilon)\beta_j}I,&f_j(x)&:=|x|^{-\frac{d(1-\varepsilon)}{r_j}}\one_B(x)e_j&&\text{for }j\in S,\\
W_j(x)&:=I,&f_j(x)&:=|x|^{-\frac{d(1-\varepsilon)}{p_j}}\one_B(x)e_j&&\text{for }j\notin S.
\end{align*}
The implicit constants below do not depend on $\varepsilon$. In all cases $|W_jf_j|=|x|^{-\frac{d(1-\varepsilon)}{p_j}}\one_B$, so $\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\simeq\varepsilon^{-\frac1p}$.

If the distance of a cube $Q$ to $0$ is at least its diameter, then all $W_j$ are comparable to constant matrices on $Q$. Otherwise $Q$ lies in a ball around $0$ with radius $\rho\simeq|Q|^{\frac1d}$, where $\|W_j\|\leq\rho^{d(1-\varepsilon)\beta_j}$ and
\begin{equation*}
\langle\|W_j^{-1}\|\rangle_{\frac1{\beta_j},Q}\lesssim\bigg(\rho^{-d}\int_{\{|x|<\rho\}}|x|^{-d(1-\varepsilon)}\,\mathrm{d}x\bigg)^{\beta_j}\simeq\varepsilon^{-\beta_j}\rho^{-d(1-\varepsilon)\beta_j}\qquad\text{for }j\in S.
\end{equation*}
Hence $[\vec{W}]_{\vec{p},(\vec{r},s)}\lesssim\varepsilon^{-\sum_{j\in S}\beta_j}$.

Let $x\in B\setminus\{0\}$, and let $Q$ be a cube with $|Q|\simeq|x|^d$ that contains the ball around $0$ with radius $|x|$ and its boundary. Integrating over this ball only, we find
\begin{equation*}
\langle|f_j|\rangle_{r_j,Q}\gtrsim\varepsilon^{-\frac1{r_j}}|x|^{-\frac{d(1-\varepsilon)}{r_j}}\quad\text{for }j\in S,\qquad\langle|f_j|\rangle_{r_j,Q}\gtrsim|x|^{-\frac{d(1-\varepsilon)}{p_j}}\quad\text{for }j\notin S.
\end{equation*}
Since $\beta_j-\frac1{r_j}=-\frac1{p_j}$, we obtain
\begin{equation*}
M_{\alpha,\vec{W},\vec{r}}(f_1,\ldots,f_m)(x)\gtrsim\varepsilon^{-\sum_{j\in S}\frac1{r_j}}|x|^{d\alpha-\frac{d(1-\varepsilon)}p}=\varepsilon^{-\sum_{j\in S}\frac1{r_j}}|x|^{-\frac dq+\frac{d\varepsilon}p}\qquad\text{on }B\setminus\{0\},
\end{equation*}
and the norm of the right-hand side in $L^q(B)$ is $\simeq\varepsilon^{-\sum_{j\in S}\frac1{r_j}-\frac1q}$. If the estimate holds with a power $\gamma_0$, which we may assume to be non-negative, then for $\varepsilon\to0$ we get
\begin{equation*}
\sum_{j\in S}\frac1{r_j}+\frac1q\leq\gamma_0\sum_{j\in S}\beta_j+\frac1p,\qquad\text{that is,}\qquad\gamma_0\geq\frac{\sum_{j\in S}\frac1{r_j}-\alpha}{\sum_{j\in S}\beta_j}.
\end{equation*}
Therefore $\gamma_0\geq\gamma$.

Finally, let $\vec{r}=(1,\ldots,1)$, $m\geq2$ and $\alpha>0$, and let $p_i'=\max_jp_j'$. Then $\beta_j=\frac1{p_j'}$, and for $S=\{i\}$ we see that $\gamma\geq(1-\alpha)p_i'$. If there is equality, then $\Lambda\beta_i=1-\alpha<1$, so $\Lambda\beta_j\geq1$ for all $j\neq i$ by the choice of $\Lambda$, and this is the condition $(1-\alpha)p_i'\geq p_j'$. Conversely, under this condition $\Lambda=(1-\alpha)p_i'$.
\end{proof}

The same proof works for convex-set valued functions, because $f_j$ enters only through $|W_jf_j|$. For $\vec{r}=(1,\ldots,1)$, the bound for the convex-set valued maximal operator in \cite[Theorem 5.3]{KN} was deduced from the one for $M_{\vec{W},\vec{r}}$. Hence Theorem \ref{t:max}(i) yields the power $\max(p_1',\ldots,p_m')$ also for this operator, and this answers the question in \cite[Section 1.3]{KN}.

\subsection{Sparse operators}
Recall that a family $\mathcal S$ of cubes is sparse, with the constant $\eta\in(0,1)$, if there are pairwise disjoint measurable sets $E_Q\subseteq Q$, $Q\in\mathcal S$, with $|E_Q|\geq\eta|Q|$. For $\vec{W}$, $\vec{r}$ and $f_1,\ldots,f_m$ as before let
\begin{equation*}
A_{\vec{W},\vec{r},\mathcal S}(f_1,\ldots,f_m)(x):=\sum_{Q\in\mathcal S}\one_Q(x)\prod_{j=1}^m\big\langle|W_j(x)f_j|\big\rangle_{r_j,Q}.
\end{equation*}

\begin{theorem}
\label{t:sparse}
Let $\vec{r},\vec{p}$ and $\vec{W}$ be as in Theorem \ref{t:max}(i) and let $p<\infty$. For every sparse collection $\mathcal S$ we have
\begin{equation*}
\|A_{\vec{W},\vec{r},\mathcal S}(f_1,\ldots,f_m)\|_{L^p(\mathbf{R}^d)}\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}^{\gamma(\vec{p})}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}},
\end{equation*}
where the implicit constant depends in addition on $\eta$, and where
\begin{equation}
\label{e:gammap}
\gamma(\vec{p}):=\max\Bigg(\max(1,p)+\max_{\substack{j=1,\ldots,m\\n_j\geq2}}\frac{\frac1{p_j}}{\frac1{r_j}-\frac1{p_j}},~\frac{\frac1{r_1}}{\frac1{r_1}-\frac1{p_1}},\ldots,\frac{\frac1{r_m}}{\frac1{r_m}-\frac1{p_m}}\Bigg).
\end{equation}
Here the maximum over the indices with $n_j\geq2$ is interpreted as $0$ if there are no such indices. The power $\gamma(\vec{p})$ is the smallest possible one.
\end{theorem}

For $m=1$ corresponding bounds for bilinear forms with averages of convex sets, also in limited ranges, are proved in \cite[Theorem 1.3]{KNV}.

\begin{proof}
\emph{The estimate.} For each $Q\in\mathcal S$ we choose $\widetilde Q\in\mathcal{D}$ with $Q\subseteq\widetilde Q$ and $|\widetilde Q|\leq6^d|Q|$. With $X_{j,\widetilde Q}$ as in \eqref{e:maxsplit} we have
\begin{equation*}
A_{\vec{W},\vec{r},\mathcal S}(f_1,\ldots,f_m)\lesssim\sum_{Q\in\mathcal S}\one_Q\,\psi_{\widetilde Q}\prod_{j=1}^mX_{j,\widetilde Q}.
\end{equation*}
Since $|\widetilde Q|\lesssim|E_Q|$ and $E_Q\subseteq\widetilde Q$, for every family of numbers $Y_R\geq0$, $R\in\mathcal{D}$, we have
\begin{equation}
\label{e:sparsesum}
\sum_{Q\in\mathcal S}|\widetilde Q|Y_{\widetilde Q}\lesssim\sum_{Q\in\mathcal S}\int_{E_Q}Y_{\widetilde Q}\,\mathrm{d}x\leq\int_{\mathbf{R}^d}\sup_{R\in\mathcal{D}}Y_R\one_R\,\mathrm{d}x.
\end{equation}

Let $p\leq1$. By \eqref{e:psichar}, \eqref{e:sparsesum} and \eqref{e:Xsup},
\begin{align*}
\|A_{\vec{W},\vec{r},\mathcal S}(f_1,\ldots,f_m)\|_{L^p(\mathbf{R}^d)}^p&\lesssim\sum_{Q\in\mathcal S}\int_{\widetilde Q}\psi_{\widetilde Q}^p\,\mathrm{d}x\prod_{j=1}^mX_{j,\widetilde Q}^p\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}^p\sum_{Q\in\mathcal S}|\widetilde Q|\prod_{j=1}^mX_{j,\widetilde Q}^p\\
&\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}^p\bigg\|\sup_{R\in\mathcal{D}}\one_R\prod_{j=1}^mX_{j,R}\bigg\|_{L^p(\mathbf{R}^d)}^p.
\end{align*}
This gives the assertion, because for $p\leq1$ the number $\gamma(\vec{p})$ is the maximum of the numbers $\frac{t_j}{r_j}$.

Let $p>1$ and let $g\geq0$ with $\|g\|_{L^{p'}(\mathbf{R}^d)}=1$. As in the proof of Proposition \ref{p:new}, $\psi_Q$ is at most a constant times the sum of the functions $|\mathbf{W}\mathbf{A}_Qe_i|$, where the $\mathbf{A}_Qe_i$ are elementary tensors and where the averages of these functions with exponent $p$ are $\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}$. We apply Lemma \ref{l:embed} to the weights $|\mathbf{W} u|^p$ for elementary tensors $u$, with $\theta:=\frac1{p'}$ and $K(Q):=\kappa_{m+1}(Q)^p$. This yields an operator $\mathcal{M}^{(m+1)}$, bounded on $L^1(\mathbf{R}^d)$ with a constant that does not depend on $\vec{W}$, such that
\begin{equation*}
\langle\psi_Qg\rangle_{1,Q}\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}\,\kappa_{m+1}(Q)^{p-1}\Big(\mathcal{M}^{(m+1)}\big(g^{p'}\big)\Big)^{\frac1{p'}}\qquad\text{on }Q\in\mathcal{D}.
\end{equation*}
We combine this with \eqref{e:Xj}. By Corollary \ref{c:comb}, applied with $a_{m+1}=p-1$ and $a_j=\frac{t_j}{p_j}$,
\begin{equation*}
[\vec{W}]_{\vec{p},(\vec{r},\infty)}\,\kappa_{m+1}(Q)^{p-1}\prod_{\substack{j=1,\ldots,m\\p_j<\infty}}\kappa_j(Q)^{\frac{\frac1{p_j}}{\frac1{r_j}-\frac1{p_j}}}\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}^{\gamma(\vec{p})}.
\end{equation*}
Hence \eqref{e:sparsesum} and H\"{o}lder's inequality with $\frac1{p'}+\sum_{j=1}^m\frac1{p_j}=1$ show that
\begin{align*}
\int_{\mathbf{R}^d}A_{\vec{W},\vec{r},\mathcal S}(f_1,\ldots,f_m)g\,\mathrm{d}x&\lesssim\sum_{Q\in\mathcal S}|\widetilde Q|\langle\psi_{\widetilde Q}g\rangle_{1,\widetilde Q}\prod_{j=1}^mX_{j,\widetilde Q}\\
&\lesssim[\vec{W}]_{\vec{p},(\vec{r},\infty)}^{\gamma(\vec{p})}\Big\|\mathcal{M}^{(m+1)}\big(g^{p'}\big)\Big\|_{L^1(\mathbf{R}^d)}^{\frac1{p'}}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}.
\end{align*}
Taking the supremum over $g$ finishes the proof of the estimate.

\emph{Optimality.} We use the examples of Section \ref{s:proofii} for $s=\infty$. The weights and the functions $f_1,\ldots,f_m$ there depend only on $\vec{p}$ and $\vec{r}$, and they satisfy $[\vec{W}]_{\vec{p},(\vec{r},s)}\lesssim t$ and \eqref{e:fnorm}. As $\mathcal S$ we take the cubes of the tree, which is a sparse collection. Let $i\in\{1,\ldots,m\}$. If $p_i=\infty$, then the numbers that belong to $i$ in \eqref{e:gammap} are $0$ and $1$. So it suffices to prove that the power is at least
\begin{equation*}
\frac{\frac1{r_i}}{\frac1{r_i}-\frac1{p_i}}\text{ if }p_i<\infty,\qquad p\text{ if }p>1,\qquad p+\frac{\frac1{p_i}}{\frac1{r_i}-\frac1{p_i}}\text{ if }p>1,~p_i<\infty\text{ and }n_i\geq2,
\end{equation*}
and we may assume that $i=1$.

For the first number we take the example of Subsection \ref{ss:ex1}. Let $P$ have generation $k\leq N-M$ and let $x\in E_P$. By \eqref{e:zavg} with $T=W_1(x)$, already the term that belongs to $P$ is at least a constant times $M^{\frac1{r_1}}\Lambda^{\frac kp}$. Hence the norm of $A_{\vec{W},\vec{r},\mathcal S}(f_1,\ldots,f_m)$ is at least a constant times $M^{\frac1{r_1}}N^{\frac1p}$, where $M^{\frac1{r_1}}$ is at least $t$ to the first number.

For the second number we take the example of Subsection \ref{ss:ex2}. For $x\in L_i$ with $M\leq i\leq N$ we sum over the cubes of generation $k\in\{i-M,\ldots,i-1\}$ containing $x$. By \eqref{e:zavg} the sum is at least a constant times
\begin{equation*}
\sum_{k=i-M}^{i-1}b_i\,b_k^{-1}\Lambda^{\frac kp}=\Lambda^{\frac ip}\sum_{k=i-M}^{i-1}\Lambda^{-\frac{i-k}{Mp}}\gtrsim M\Lambda^{\frac ip},
\end{equation*}
and $M\geq t^p$.

For the third number we take the example of Subsection \ref{ss:ex3}. Let $x\in E_Q$, where $Q$ has generation $i$ with $M_{m+1}\leq i\leq N-M_1$. We proved that \eqref{e:zavg} holds with the vector $z=M_1^{\frac1{p_1}}\Lambda^{\frac k{p_1}}a_k(x_{\widetilde{P'}}\oplus0)$ if $x\in P'\in\{P^+,P^-\}$ and $P$ has generation $k<i$. With $T=W_1(x)$, and since $|W_1(x)(x_{\widetilde{P'}}\oplus0)|\gtrsim\beta_kb_i$ by \eqref{e:opposite}, the sum over the generations $k\in\{i-M_{m+1},\ldots,i-1\}$ is at least a constant times
\begin{equation*}
\sum_{k=i-M_{m+1}}^{i-1}M_1^{\frac1{p_1}}\Lambda^{\frac kp}a_k\beta_kb_i=M_1^{\frac1{p_1}}\Lambda^{\frac ip}\sum_{k=i-M_{m+1}}^{i-1}\Lambda^{-\frac{i-k}{M_{m+1}p}}\gtrsim M_{m+1}M_1^{\frac1{p_1}}\Lambda^{\frac ip}.
\end{equation*}
As $M_{m+1}M_1^{\frac1{p_1}}$ is at least $t$ to the third number, this finishes the proof.
\end{proof}

\subsection{Calder\'{o}n--Zygmund operators}
Let $T$ be an $m$-linear Calder\'{o}n--Zygmund operator, and let $\widetilde T$ be its extension to vector valued functions, both as in Subsection \ref{sec:main}. Let $f_1,\ldots,f_m$ be bounded functions with compact support, and let $Q_0$ be a cube that contains their supports. By \cite[Theorem 6.8]{KN}, $\widetilde T(f_1,\ldots,f_m)$ is dominated almost everywhere on $Q_0$ by a sparse operator that acts on convex sets. This implies the pointwise estimate
\begin{equation*}
|\mathbf{W}(x)\widetilde T(f_1,\ldots,f_m)(x)|\lesssim A_{\vec{W},(1,\ldots,1),\mathcal S}(f_1,\ldots,f_m)(x)
\end{equation*}
for almost every $x\in Q_0$ and some sparse collection $\mathcal S$ that depends on $f_1,\ldots,f_m$ and $Q_0$, but whose sparseness constant does not. Since $Q_0$ can be arbitrarily large, Theorem \ref{t:sparse} gives part (i) of the following result, where the extension to all functions is as in the proof of \cite[Corollary 6.10]{KN}.

\begin{theorem}
\label{t:czo}
Let $p_1,\ldots,p_m\in(1,\infty]$ with $p<\infty$, and let $\gamma(\vec{p})$ be the number in \eqref{e:gammap} for $\vec{r}=(1,\ldots,1)$, that is,
\begin{equation*}
\gamma(\vec{p})=\max\bigg(\max(1,p)+\max_{\substack{j=1,\ldots,m\\n_j\geq2}}\frac{p_j'}{p_j},~p_1',\ldots,p_m'\bigg).
\end{equation*}
\begin{enumerate}
\item[(i)] If $T$ is as above, then for all $\vec{W}\in A_{\vec{p},((1,\ldots,1),\infty)}$
\begin{equation*}
\|\widetilde T(f_1,\ldots,f_m)\|_{L^p_{\mathbf{W}}}\lesssim_T[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}^{\gamma(\vec{p})}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}.
\end{equation*}
\item[(ii)] There is an $i\in\{1,\ldots,m\}$ such that the power $\gamma(\vec{p})$ in (i) is the smallest possible one for the operator
\begin{equation*}
R_i(f_1,\ldots,f_m)(x):=\operatorname{p.v.}\int_{(\mathbf{R}^d)^m}\frac{(x-y_i)_1}{\Big(\sum_{j=1}^m|x-y_j|^2\Big)^{\frac{md+1}2}}\prod_{j=1}^mf_j(y_j)\,\mathrm{d}y_1\cdots\mathrm{d}y_m,
\end{equation*}
where $(x-y_i)_1$ is the first coordinate of $x-y_i$.
\end{enumerate}
\end{theorem}

In \cite[Theorem C]{KN} the power is $\max(1,p)+\sum_{j=1}^m\frac{p_j'}{p_j}$. For $m=1$ the operator in (ii) is a multiple of the first Riesz transform, which is the Hilbert transform if $d=1$, and the power is $p+\frac{p'}p$ if $n_1\geq2$. In terms of the usual matrix $A_p$ characteristic, which is the $p$-th power of ours, this is the power $1+\frac1{p(p-1)}$. The upper bound in this case is due to Nazarov, Petermichl, Treil and Volberg \cite{NPTV} for $p=2$, where the power is $\frac32$, and to Cruz-Uribe, Isralowitz and Moen \cite[Corollary 1.16]{CIM} for all $p\in(1,\infty)$. For the Hilbert transform it was shown in \cite{DPTV} for $p=2$ and in \cite{JQWX} for all $p$ that it cannot be improved; for other convolution operators see \cite{BYY}. In our proof of part (ii) the weights are a variant of those in \cite{DPTV,JQWX}, but we do not use dyadic operators, and a monotone function controls the signs, as in \cite{BYY}. For other operators the best bound can depend on the size of the matrices. For scalar martingale multipliers, $p=2$ and real matrix weights with dyadic $A_2$ characteristic $Q$, Domelevo and Petermichl \cite{DoPe} showed that the best bound is comparable to $Q\sqrt{1+\log Q}$ for $2\times2$ matrices and to $Q^{\frac32}$ for $3\times3$ and larger matrices.

\begin{proof}[Proof of Theorem \ref{t:czo}(ii)]
The kernel of $R_i$ is of the form $K(x-y_1,\ldots,x-y_m)$ with an odd function $K$ on $(\mathbf{R}^d)^m$ that is homogeneous of degree $-md$ and smooth away from the origin. Its Fourier transform is homogeneous of degree $0$ and smooth away from the origin, so by the theorem of Coifman and Meyer on multilinear multipliers $R_i$ is an $m$-linear Calder\'{o}n--Zygmund operator, see \cite{GT}. If there is a $j$ with $n_j\geq2$, we choose $i$ among these indices such that $\frac{p_i'}{p_i}$ is maximal, and otherwise $i$ is arbitrary. We have to show that the power is at least
\begin{equation*}
p_a'\text{ for }a\in\{1,\ldots,m\}\text{ with }p_a<\infty,\qquad p\text{ if }p>1,\qquad p+\frac{p_i'}{p_i}\text{ if }p>1,~p_i<\infty\text{ and }n_i\geq2.
\end{equation*}
We denote the extension of $R_i$ by $\widetilde{R}_i$, and $e_j\in\mathbf{C}^{n_j}$ are unit vectors. At first let $d=1$.

\emph{The first number.} Let $0<\varepsilon\leq\frac12$. We take
\begin{equation*}
W_a(x):=|x|^{\frac{1-\varepsilon}{p_a'}}I,\qquad f_a(x):=x^{-(1-\varepsilon)}\one_{(0,1)}(x)e_a,
\end{equation*}
and $W_j(x):=I$, $f_j(x):=x^{-\frac{1-\varepsilon}{p_j}}\one_{(0,1)}(x)e_j$ for $j\neq a$. For an interval $Q$ whose distance to $0$ is at least its length, $\|W_a(x)W_a(y)^{-1}\|\lesssim1$ for $x,y\in Q$. Any other interval $Q$ is contained in $(-2|Q|,2|Q|)$, and an integration of powers shows that $[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}\lesssim\varepsilon^{-\frac1{p_a'}}$. Moreover, $\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}=\varepsilon^{-\frac1p}$. Let $x\in(-1,0)$. Then $x-y_i<0$ for all $y_i>0$, so there are no cancellations, and by restricting the integral to $0<y_1,\ldots,y_m<|x|$ we get
\begin{equation*}
|\widetilde{R}_i(f_1,\ldots,f_m)(x)|\gtrsim|x|^{-m}\int_0^{|x|}y^{-(1-\varepsilon)}\,\mathrm{d}y\prod_{j\neq a}\int_0^{|x|}y^{-\frac{1-\varepsilon}{p_j}}\,\mathrm{d}y\gtrsim\frac1\varepsilon|x|^{-(1-\varepsilon)-(1-\varepsilon)\sum_{j\neq a}\frac1{p_j}}.
\end{equation*}
Multiplying with $|x|^{\frac{1-\varepsilon}{p_a'}}$ we obtain $\frac1\varepsilon|x|^{-\frac{1-\varepsilon}p}$, whose norm in $L^p((-1,0))$ is $\varepsilon^{-1-\frac1p}$. Thus the operator norm is $\gtrsim\varepsilon^{-1}$, and the claim follows as $\varepsilon\to0$.

\emph{The second number.} Let $p>1$. We take $W_1(x):=|x|^{-\frac{1-\varepsilon}p}I$, $W_j(x):=I$ for $j\geq2$, and
\begin{align*}
f_1(x)&:=x^{(1-\varepsilon)\left(\frac1p-\frac1{p_1}\right)}\one_{(0,1)}(x)e_1,\qquad f_j(x):=x^{-\frac{1-\varepsilon}{p_j}}\one_{(0,1)}(x)e_j,\\
g(x)&:=|x|^{-(1-\varepsilon)}\one_{(-1,0)}(x)\,e_1\otimes\cdots\otimes e_m.
\end{align*}
As before, $[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}\lesssim\varepsilon^{-\frac1p}$, and $\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\,\||\mathbf{W}^{-1}g|\|_{L^{p'}(\mathbf{R})}=\varepsilon^{-\frac1p-\frac1{p'}}=\varepsilon^{-1}$. Let $x\in(-\frac14,0)$. For each $k\geq1$ with $2^{-k}\geq|x|$ we restrict the integral to $y_1,\ldots,y_m\in(2^{-k},2^{-k+1})$. There the kernel has absolute value $\gtrsim2^{km}$, and the product of the functions $|f_j(y_j)|$ is $\simeq1$, because the powers add up to $0$. Therefore $|\widetilde{R}_i(f_1,\ldots,f_m)(x)|\gtrsim\log\frac1{|x|}$, and
\begin{equation*}
\bigg|\int_{\mathbf{R}}\big\langle\widetilde{R}_i(f_1,\ldots,f_m),g\big\rangle\,\mathrm{d}x\bigg|\gtrsim\int_0^{\frac14}x^{-(1-\varepsilon)}\log\frac1x\,\mathrm{d}x\gtrsim\varepsilon^{-2}.
\end{equation*}
By duality the operator norm is $\gtrsim\varepsilon^{-1}$, and this proves the claim.

\emph{The third number.} We may assume that $i=1$. We use the weights of Subsection \ref{ss:ex3} for $d=1$, $s=\infty$ and $\vec{r}=(1,\ldots,1)$, where $[\vec{W}]_{\vec{p},(\vec{r},s)}\lesssim t$ by Lemma \ref{l:exchar}. For the subintervals of $P$ in the construction of the tree we now make a definite choice: $P^-$ is the first and $P^+$ is the last of the dyadic subintervals of $P$ of length $2^{-\ell}|P|$ that are contained in the concentric interval of length $\frac12|P|$. Let $S_P$ be the concentric subinterval of $P$ of length $\frac18|P|$. Since $\ell\geq3$, for a cube $P$ of generation $k<N$ it lies between $P^-$ and $P^+$, and the mutual distances are at least a constant times $|P|$. In particular $S_P\subseteq E_P$. Let $S$ be the union of all $S_P$, and for $x\in S_P$ put $\rho(x):=\rho_P$. We claim that
\begin{equation}
\label{e:monotone}
x,y\in S,~x<y\qquad\Longrightarrow\qquad\rho(x)\leq\rho(y).
\end{equation}
To see this, let $P$ be the smallest cube of the tree that contains $x$ and $y$, and let $k$ be its generation. Either $x,y\in S_P$, or $x$ and $y$ lie in two different ones of the sets $P^-,S_P,P^+$. By \eqref{e:rho} the function $\rho$ is at most $\rho_P-\frac23\beta_{k+1}$ on $S\cap P^-$ and at least $\rho_P+\frac23\beta_{k+1}$ on $S\cap P^+$, and it is equal to $\rho_P$ on $S_P$. Since $P^-,S_P,P^+$ are ordered from left to right, \eqref{e:monotone} follows.

We replace the functions $f_1,\ldots,f_m$ of Subsection \ref{ss:ex3} by $f_1\one_S,\ldots,f_m\one_S$, for which \eqref{e:fnorm} remains true, and we put
\begin{equation*}
g:=\Lambda^{\frac k{p'}}b_k\,(y_P\oplus0)\otimes e_2\otimes\cdots\otimes e_m\qquad\text{on }S_P\text{ if }P\text{ has generation }k,
\end{equation*}
and $g:=0$ outside of $S$. As $W_1^{-1}(\hat y_P\oplus0)=b_k^{-1}(\hat y_P\oplus0)$ on $E_P$, we have $|\mathbf{W}^{-1}g|\simeq\Lambda^{\frac k{p'}}$ on $S_P$, so $\||\mathbf{W}^{-1}g|\|_{L^{p'}(\mathbf{R})}\lesssim N^{\frac1{p'}}$. Let $F_1:=M_1^{-\frac1{p_1'}}\Lambda^{\frac k{p_1}}a_k$, $F_j:=\Lambda^{\frac k{p_j}}$ for $j\geq2$, and $G:=\Lambda^{\frac k{p'}}b_k$ on $S_P$ for $P$ of generation $k$. If $x\in S_Q$ and $y_1\in S_{Q'}$, then
\begin{equation*}
\langle x_{Q'},y_Q\rangle=\rho_{Q'}-\rho_Q=\rho(y_1)-\rho(x).
\end{equation*}
This vanishes if $Q=Q'$, and by \eqref{e:monotone} it has the same sign as $y_1-x$ otherwise. Hence there are neither singularities nor cancellations, and
\begin{multline*}
-\int_{\mathbf{R}}\big\langle\widetilde{R}_1(f_1\one_S,\ldots,f_m\one_S),g\big\rangle\,\mathrm{d}x\\
=\int_S\int_{S^m}\frac{|x-y_1||\rho(x)-\rho(y_1)|}{\Big(\sum_{j=1}^m|x-y_j|^2\Big)^{\frac{m+1}2}}G(x)\prod_{j=1}^mF_j(y_j)\,\mathrm{d}y_1\cdots\mathrm{d}y_m\,\mathrm{d}x.
\end{multline*}
All integrands are non-negative. We keep only the parts with $x\in P^-$, $y_1\in P^+$ and $y_2,\ldots,y_m\in S_P$ for some $P$. These parts are disjoint for different $P$. If $P$ has generation $k$, then $|x-y_1|\simeq|P|$ and $|\rho(x)-\rho(y_1)|\simeq\beta_k$ there, so the right-hand side is at least a constant times
\begin{equation}
\label{e:pairing}
\sum_{k=0}^{N-1}\beta_k\sum_{P\text{ of generation }k}|P|\langle G\one_{S\cap P^-}\rangle_{1,P}\langle F_1\one_{S\cap P^+}\rangle_{1,P}\prod_{j=2}^m\langle F_j\one_{S_P}\rangle_{1,P}.
\end{equation}
If $k\leq\frac N2$, then the generations up to $k+M_1$ and $k+M_{m+1}$ are present in $P$, and by \eqref{e:meas}
\begin{align*}
\langle F_1\one_{S\cap P^+}\rangle_{1,P}&\gtrsim\sum_{i=1}^{M_1}\Lambda^{-i}M_1^{-\frac1{p_1'}}\Lambda^{\frac{k+i}{p_1}}a_{k+i}=M_1^{-\frac1{p_1'}}\Lambda^{\frac k{p_1}}a_k\sum_{i=1}^{M_1}\Lambda^{-\frac i{M_1p_1'}}\gtrsim M_1^{\frac1{p_1}}\Lambda^{\frac k{p_1}}a_k,\\
\langle G\one_{S\cap P^-}\rangle_{1,P}&\gtrsim\sum_{i=1}^{M_{m+1}}\Lambda^{-i}\Lambda^{\frac{k+i}{p'}}b_{k+i}=\Lambda^{\frac k{p'}}b_k\sum_{i=1}^{M_{m+1}}\Lambda^{-\frac i{M_{m+1}p}}\gtrsim M_{m+1}\Lambda^{\frac k{p'}}b_k.
\end{align*}
Since $\beta_ka_kb_k=1$, since $\frac1{p'}+\sum_{j=1}^m\frac1{p_j}=1$, and since the cubes of generation $k$ have total measure $\Lambda^{-k}$, each $k\leq\frac N2$ contributes at least a constant times $M_{m+1}M_1^{\frac1{p_1}}$ to \eqref{e:pairing}. Thus \eqref{e:pairing} is $\gtrsim NM_{m+1}M_1^{\frac1{p_1}}$. The product of the norms of $f_1\one_S,\ldots,f_m\one_S$ and of $\mathbf{W}^{-1}g$ is $\lesssim N^{\frac1p+\frac1{p'}}=N$. By duality the operator norm of $\widetilde{R}_1$ is at least a constant times
\begin{equation*}
M_{m+1}M_1^{\frac1{p_1}}\geq t^{p+\frac{p_1'}{p_1}},
\end{equation*}
and this finishes the proof for $d=1$.

\emph{Higher dimensions.} Let $d>1$, and suppose that the estimate in (i) holds for $R_i$ on $\mathbf{R}^d$ with a number $\gamma>0$ in place of $\gamma(\vec{p})$. We show that it also holds with the power $\gamma$ for the operator $R_i$ on $\mathbf{R}$, which we denote by $R_i^1$ here, and for bounded functions $f_1,\ldots,f_m$ with compact support. By what we have proved this implies $\gamma\geq\gamma(\vec{p})$. Indeed, the functions in the third example are of this kind, and in the first two examples we can multiply $f_1,\ldots,f_m$ by $\one_{(\delta,1)}$ and let $\delta\to0$, because the integrals that define $\widetilde{R}_i^1(f_1,\ldots,f_m)$ on $(-1,0)$ have integrands of constant sign.

Let $\vec{W}$ be a tuple of matrix weights on $\mathbf{R}$ in the class $A_{\vec{p},((1,\ldots,1),\infty)}$, and let $f_j:\mathbf{R}\to\mathbf{C}^{n_j}$ be bounded with compact support. We write $x=(x_1,x')$ with $x_1\in\mathbf{R}$ and $x'\in\mathbf{R}^{d-1}$, and for $N\geq1$ we put
\begin{equation*}
W_j^\circ(x):=W_j(x_1),\qquad f_j^N(x):=f_j(x_1)\one_{\{|x'|\leq N\}}(x).
\end{equation*}
The average over a cube of a function of $x_1$ is its average over an interval, so the weight constant of $\vec{W}^\circ$ is the one of $\vec{W}$. Moreover, $\prod_{j=1}^m\|f_j^N\|_{L^{p_j}_{W_j^\circ}}=cN^{\frac{d-1}p}\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}$ with a constant $c>0$ that depends only on $d$ and $p$. Next, there is a constant $c_0>0$ with
\begin{equation}
\label{e:intout}
\int_{(\mathbf{R}^{d-1})^m}\frac{u_i}{\big(|u|^2+|v|^2\big)^{\frac{md+1}2}}\,\mathrm{d}v=c_0\,\frac{u_i}{|u|^{m+1}}\qquad\text{for }u\in\mathbf{R}^m\setminus\{0\},
\end{equation}
as one sees from the substitution $v=|u|v'$. We claim that for almost every $x_1\in\mathbf{R}$
\begin{equation}
\label{e:dimlim}
\lim_{N\to\infty}\widetilde{R}_i(f_1^N,\ldots,f_m^N)(x_1,Nz)=c_0\widetilde{R}_i^1(f_1,\ldots,f_m)(x_1)\qquad\text{for all }z\in\mathbf{R}^{d-1},~|z|\leq\tfrac12.
\end{equation}
Fix such a $z$ and let $x'=Nz$. If $|y_j'|>N$ for some $j$, then $|x'-y_j'|\geq\frac N2$, and
\begin{equation*}
\int_{\{|v|\geq\frac N2\}}\frac{\mathrm{d}v}{|v|^{md+1}}\simeq N^{m(d-1)-md-1}=N^{-m-1}.
\end{equation*}
So we make an error that tends to $0$ as $N\to\infty$ if we replace $f_j^N(y_j)$ by $f_j(y_{j,1})$ for all $j$. Then we can integrate over $y_1',\ldots,y_m'$. If the principal value is defined by the truncation $|u|^2+|v|^2>\varepsilon^2$, where $u_j=x_1-y_{j,1}$ and $v_j=x'-y_j'$, then the integral over $v$ differs from $c_0u_i|u|^{-m-1}\one_{\{|u|>\varepsilon\}}$ by $\varepsilon^{-m}\Phi(\varepsilon^{-1}u)$, where $\Phi$ is a bounded odd function on $\mathbf{R}^m$ that vanishes for $|u|>1$. Let $x_1$ be a Lebesgue point of $f_1,\ldots,f_m$. Since these functions are bounded and $\int_{\mathbf{R}^m}\Phi\,\mathrm{d}u=0$, the contribution of $\Phi$ tends to $0$ as $\varepsilon\to0$. This proves \eqref{e:dimlim}.

Now we apply the estimate for $R_i$ on $\mathbf{R}^d$ to $\vec{W}^\circ$ and $f_1^N,\ldots,f_m^N$, restrict the norm on the left-hand side to $\{|x'|\leq\frac N2\}$, substitute $x'=Nz$ and divide by $N^{\frac{d-1}p}$. By \eqref{e:dimlim} and Fatou's lemma we obtain as $N\to\infty$
\begin{equation*}
\|\widetilde{R}_i^1(f_1,\ldots,f_m)\|_{L^p_{\mathbf{W}}}\leq C\,[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}^\gamma\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}},
\end{equation*}
where $C$ does not depend on $\vec{W}$ and $f_1,\ldots,f_m$. This is the claim.
\end{proof}

\subsection{Non-degenerate operators}
\label{ss:nondeg}
Theorem \ref{t:czo}(ii) is a statement about one operator. We now show that $\gamma(\vec{p})$ is the best power for \emph{every} operator that is non-degenerate in the sense of \eqref{nondeg}, except for one case in which only one matrix has a size larger than one, and this size is two. The kernel need not be of convolution type.

\begin{theorem}
\label{t:nondeg}
Let $T$ be a non-degenerate $m$-linear Calder\'{o}n--Zygmund operator on $\mathbf{R}^d$, and let $p_1,\ldots,p_m\in(1,\infty]$ with $p<\infty$. If $p>1$, suppose that it is not the case that one of the numbers $n_1,\ldots,n_m$ is $2$ and all others are $1$. Then the power $\gamma(\vec{p})$ in Theorem \ref{t:czo}(i) is the smallest possible one for $T$, also if the estimate is only required for bounded functions $f_1,\ldots,f_m$ with compact support.
\end{theorem}

In particular, for $m\geq2$ and $n_1,\ldots,n_m\geq2$ this is true for all $\vec{p}$, and for $m=1$ it is true if $n_1\neq2$. In the remaining case the answer depends on the symmetry of the kernel. The weights in the proofs have the form $(U^*D^2U)^{\frac12}$ with unipotent matrices $U$ and diagonal matrices $D$. Such weights were used in \cite{BYY} for convolution operators and, for matrices of size two, in \cite{DoPe}.

\begin{theorem}
\label{t:size2}
Let $p>1$, and let $n_i=2$ for one $i$ and $n_j=1$ for all $j\neq i$.
\begin{enumerate}
\item[(i)] Let $T$ be a non-degenerate $m$-linear Calder\'{o}n--Zygmund operator with kernel $K$. Suppose that there is a $c\in(0,1)$ such that for all $z\in\mathbf{R}^d$ and $\rho>0$ there are $z'$ and $y_j^\circ$, $j\neq i$, in the ball with centre $z$ and radius $c^{-1}\rho$ with $|z-z'|\geq\rho$ and
\begin{equation}
\label{e:nonsym}
|K(z',y^\circ|z)-K(z,y^\circ|z')|\geq c\rho^{-md},
\end{equation}
where $K(x,y^\circ|y_i)$ is the value of $K$ at the point $x$, $y_i$ and $y_j=y_j^\circ$ for $j\neq i$. Then the conclusion of Theorem \ref{t:nondeg} is true.
\item[(ii)] Without this assumption it is not true in general. Let $m=1$, $n_1=2$ and $p\in(1,\infty)$, and let $T$ be the Ahlfors--Beurling operator \eqref{e:AB}. Then there is a constant $C$ such that for all matrix weights $W\in A_{p,(1,\infty)}$ of size two and all $f\in L^p_W$
\begin{equation*}
\|\widetilde Tf\|_{L^p_W}\leq C\,[W]_{p,(1,\infty)}^{\max(p,p')}\big(\log(e+[W]_{p,(1,\infty)})\big)^{\frac12}\|f\|_{L^p_W},
\end{equation*}
whereas $\gamma(\vec{p})=p+\frac{p'}p>\max(p,p')$.
\end{enumerate}
\end{theorem}

The power $\max(p,p')$ is the best one for scalar weights. So for the Ahlfors--Beurling operator the matrix $A_p$ conjecture is true for matrices of size two, up to the square root of a logarithm, and by Theorem \ref{t:nondeg} it is false for matrices of larger size. Part (ii) follows from the estimate of Domelevo and Petermichl \cite{DoPe} for martingale multipliers, $p=2$ and real matrices of size two, from the representation of $T$ as an average of such operators, which is due to Dragi\v cevi\'c and Volberg \cite{DV}, and from Theorem \ref{t:main}. For $p=2$ and real matrix weights the estimate in (ii) also holds for all Calder\'{o}n--Zygmund operators with an even kernel of smoothness larger than $\frac12$ that have the weak boundedness property and satisfy $T1=T^*1=0$. This follows from \cite{DoPe} and from a theorem of Pott and Stoica \cite[Theorem 7.1]{PoSt2}, which controls these operators by scalar martingale multipliers; see also \cite{PoSt}.

For $m=1$ the condition \eqref{e:nonsym} says that the antisymmetric part of the kernel is non-degenerate. For $m=1$ and operators of convolution type with H\"older continuous kernels Theorem \ref{t:nondeg} with $n_1\geq3$ and Theorem \ref{t:size2}(i) are due to Bu, Yang and Yuan \cite{BYY}. That a third direction helps if the kernel is even is an idea of \cite{BYY}. Here we use it in another way: the two cubes $P^+$ and $P^-$ in the construction of Subsection \ref{ss:tree} are treated differently, such that only one of the two interactions between them remains, and the sign of this interaction can be prescribed. If no matrix has a size larger than two, but at least two of them have size two, then a second weight takes over the role of the third direction.

For $p=2$ the logarithm in Theorem \ref{t:size2}(ii) cannot be omitted.

\begin{theorem}
\label{t:log}
Let $T$ be a linear Calder\'{o}n--Zygmund operator on $\mathbf{R}^d$ with kernel $K$. Suppose that there is a $c_0\in(0,1)$ such that for all $z\in\mathbf{R}^d$ and $\rho>0$ there is a $z'$ with $\rho\leq|z-z'|\leq c_0^{-1}\rho$ and
\begin{equation}
\label{e:symnd}
|K(z',z)+K(z,z')|\geq c_0\rho^{-d}.
\end{equation}
Then there is a $c>0$ such that for all large $t$ there are a matrix weight $W$ of size two with $[W]_{2,(1,\infty)}\leq t$ and a bounded function $f\neq0$ with compact support with
\begin{equation*}
\|\widetilde Tf\|_{L^2_W}\geq c\,t^2(\log t)^{\frac12}\|f\|_{L^2_W}.
\end{equation*}
\end{theorem}

For symmetric kernels \eqref{e:symnd} means that $T$ is non-degenerate. So the estimate for $N_2$ in Theorem \ref{thmAB} follows from Theorem \ref{t:size2}(ii) and Theorem \ref{t:log}. The other claims there follow from Theorem \ref{t:czo}(i) and Theorem \ref{t:nondeg} with $m=1$ and $n_1\neq2$. For the alternating martingale multiplier the lower bound is due to Domelevo and Petermichl \cite{DoPe}. We transfer their weights and test functions to our tree of cubes, and we choose the positions of the cubes at random.

For $p\neq2$ the bound $[W]^{\max(p,p')}$ without an additional factor is not true either.

\begin{theorem}
\label{t:loglog}
Let $T$ be a non-degenerate linear Calder\'{o}n--Zygmund operator on $\mathbf{R}^d$, and let $p\in(1,\infty)$, $p\neq2$. There is a $c>0$ such that for all large $t$ there are a matrix weight $W$ of size two with $[W]_{p,(1,\infty)}\leq t$ and a bounded function $f\neq0$ with compact support with
\begin{equation*}
\|\widetilde Tf\|_{L^p_W}\geq c\,t^{\max(p,p')}(\log\log t)^{\frac1{\max(p,p')}}\|f\|_{L^p_W}.
\end{equation*}
\end{theorem}

So for the Ahlfors--Beurling operator and matrices of size two the power $\max(p,p')$ is never sufficient without an additional factor, and for $p\neq2$ this factor is between $(\log\log t)^{\frac1{\max(p,p')}}$ and $(\log t)^{\frac12}$, where $t=[W]_{p,(1,\infty)}$.

There are similar examples in the multilinear case.

\begin{theorem}
\label{t:multex}
Let $m\geq2$. There is a non-degenerate $m$-linear Calder\'{o}n--Zygmund operator $T$ on $\mathbf{R}$ with the following property. Let $n_1=2$, $n_2=\cdots=n_m=1$, and let $p_1,\ldots,p_m\in(1,\infty]$ with $p<\infty$. Then there is a constant $C$ such that for all $\vec{W}\in A_{\vec{p},((1,\ldots,1),\infty)}$ and all bounded functions $f_1,\ldots,f_m$ with compact support
\begin{equation*}
\|\widetilde T(f_1,\ldots,f_m)\|_{L^p_{\mathbf{W}}}\leq C\,t^{\beta(\vec{p})}\big(\log(e+t)\big)^4\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}},\qquad t:=[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)},
\end{equation*}
where $\beta(\vec{p}):=\max\big(\max(2,p)+\max(2,p_1')-2,\,2p_2',\ldots,2p_m'\big)$.
\end{theorem}

If $p_1\in(1,\infty)$ and $p_2=\cdots=p_m=\infty$, then $\beta(\vec{p})=\max(p,p')$. This is the best power for scalar weights, by the first two numbers in the proof of Theorem \ref{t:nondeg}, whereas $\gamma(\vec{p})=p+\frac{p'}p$ is larger. So also for $m\geq2$ the conclusion of Theorem \ref{t:nondeg} fails in general if one matrix has size two and all other weights are scalar.

We begin with the cubes and the kernel. Let $K$ be the kernel of $T$. In this subsection $c,C>0$ are constants that depend only on $d,m,\vec{p}$ and $T$, and $c_\ell,C_\ell>0$ may also depend on the number $\ell$ in Subsection \ref{ss:tree}, but none of them depends on the numbers $t$, $M$, $M_1$, $M_{m+1}$ below. By the size and regularity estimates of $K$ and by \eqref{nondeg} there is a number $D\geq8\sqrt d$, depending only on $d,m$ and $T$, such that the following holds for all $z\in\mathbf{R}^d$ and $\sigma>0$. If $z'$ is the point in \eqref{nondeg} for $z$ and $\rho=D\sigma$, then
\begin{equation}
\label{e:nd1}
\begin{aligned}
|K(x,y_1,\ldots,y_m)-K(z',z,\ldots,z)|&\leq\tfrac14|K(z',z,\ldots,z)|&&\text{if }|x-z'|,|y_j-z|\leq4\sqrt d\,\sigma,\\
|K(x,y_1,\ldots,y_m)-K(z,z',\ldots,z')|&\leq\tfrac14|K(z,z',\ldots,z')|&&\text{if }|x-z|,|y_j-z'|\leq4\sqrt d\,\sigma,
\end{aligned}
\end{equation}
where $j$ runs through $1,\ldots,m$; compare \eqref{Kconst}. The numbers $|K(z',z,\ldots,z)|$ and $|K(z,z',\ldots,z')|$ are at least $c\sigma^{-md}$. We fix $D$.

Let $P$ be a cube with side length $2^\ell\sigma$, where $\ell$ is large. Let $P^+$ be a dyadic subcube of $P$ with side length $\sigma$ whose closure contains the centre of $P$, let $z_P$ be the centre of $P^+$, and let $z_P'$ be the point $z'$ for $z=z_P$ and $\sigma$. We choose further dyadic subcubes of $P$ with side length $\sigma$: $P^-$ contains $z_P'$, $R_P\neq P^+$ has a common boundary point with $P^+$, and $S_P$ has at least the distance $\sigma$ from $P^+$, $P^-$ and $R_P$. As $\ell$ is large, we can choose all these cubes in the cube with the same centre as $P$ and half its side length. The distance of $P^-$ to $P^+\cup R_P$ is at least $\sigma$, because $|z_P-z_P'|\geq D\sigma$. We put
\begin{equation*}
\kappa_P:=K(z_P',z_P,\ldots,z_P).
\end{equation*}
With these cubes $P^+$ and $P^-$ we construct a tree as in Subsection \ref{ss:tree}, with $\Lambda=2^{d\ell-1}$. We also need a chain of cubes, in which every cube $P$ of generation $k<N$ contains only the cube $P^+$ of generation $k+1$. Then we put $\Lambda:=2^{d\ell}$ and $E_P:=P\setminus P^+$, and \eqref{e:meas} and Lemma \ref{l:cubes} remain true with the same proof. In both cases we put $R_P^j:=R_P$ for $2\leq j\leq m$; only in the proof of Theorem \ref{t:size2}(i) we use other cubes $R_P^j$ in $E_P$, which also have the side length $\sigma$ and lie in the cube with the same centre as $P$ and half its side length. Let
\begin{equation*}
F_j:=\Lambda^{\frac k{p_j}}\quad\text{on }R_P^j\text{ for all cubes }P\text{ of generation }k,\qquad F_j:=0\quad\text{elsewhere},\qquad2\leq j\leq m,
\end{equation*}
and we write $\mathrm{d}\bar y:=\mathrm{d}y_2\cdots\mathrm{d}y_m$ and $\frac1{\bar p}:=\sum_{j=2}^m\frac1{p_j}$. For $m=1$ integrals with respect to $\bar y$ are omitted, and $\frac1{\bar p}=0$.

\begin{lemma}
\label{l:ndker}
Let $\ell$ be large enough, depending only on $d,m,\vec{p}$ and $T$. Let $P$ be a cube of generation $k<N$ with side length $2^\ell\sigma$, and let $x$ and $y_1$ be points of $P$ with $|x-y_1|\geq\sigma$.
\begin{enumerate}
\item[(i)] We have
\begin{equation*}
\int_{(\mathbf{R}^d)^{m-1}}|K(x,y_1,\ldots,y_m)|\prod_{j=2}^mF_j(y_j)\,\mathrm{d}\bar y\leq C\sigma^{-d}\Lambda^{\frac k{\bar p}}.
\end{equation*}
\item[(ii)] Let $2\leq j\leq m$. The part of this integral in which $y_j\in R_Q^j$ for some $Q\subsetneq P$ is at most $C\Lambda^{-1/p_j'}\sigma^{-d}\Lambda^{\frac k{\bar p}}$. For $i\geq1$ the part in which $|x-y_j|\geq2^{i\ell-2}\sigma$ is at most $C2^{-id\ell}\sigma^{-d}\Lambda^{\frac k{\bar p}}$.
\item[(iii)] Let $R_P^j=R_P$ for all $j$. If $x\in P^-$ and $y_1\in P^+$, then
\begin{equation*}
\bigg|\int_{(\mathbf{R}^d)^{m-1}}K(x,y_1,\ldots,y_m)\prod_{j=2}^mF_j(y_j)\,\mathrm{d}\bar y-\kappa_P\sigma^{(m-1)d}\Lambda^{\frac k{\bar p}}\bigg|\leq\tfrac12|\kappa_P|\sigma^{(m-1)d}\Lambda^{\frac k{\bar p}}.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
For $m=1$ part (i) is the size estimate of $K$, part (ii) is void, and (iii) follows from \eqref{e:nd1}. Let $m\geq2$. We consider the tree; for the chain the argument is the same. In $P$ there are $2^i$ cubes $Q$ of generation $k+i$, and $|R_Q^j|=2^{-d\ell}|Q|$. So the sets $R_Q^j$ for these $Q$ have together the measure $\Lambda^{-i}\sigma^d$, and the integral of $F_j$ over their union is $\sigma^d\Lambda^{\frac k{p_j}}\Lambda^{-\frac i{p_j'}}$. Summing over $i\geq1$ we get
\begin{equation}
\label{e:ndmass}
\sum_{Q\subsetneq P}\int_{R_Q^j}F_j\,\mathrm{d}y\leq2\Lambda^{-\frac1{p_j'}}\sigma^d\Lambda^{\frac k{p_j}},
\end{equation}
if $\ell$ is so large that $\Lambda^{1/p_j'}\geq2$. We claim that
\begin{equation}
\label{e:ndball}
\int_{B(x,r)}F_j\,\mathrm{d}y\leq Cr^d\Lambda^{\frac k{p_j}}\qquad\text{for }x\in P,~r\geq\sigma.
\end{equation}
On the sets $R_Q^j$ with $Q$ of generation at most $k$ we have $F_j\leq\Lambda^{\frac k{p_j}}$, and for the $Q\subsetneq P$ we use \eqref{e:ndmass}. Let $\widetilde P\neq P$ be another cube of generation $k$ for which $B(x,r)$ intersects a set $R_Q^j$ with $Q\subsetneq\widetilde P$. This set is contained in the cube with the same centre as $\widetilde P$ and half its side length, so $r$ is at least a quarter of the side length of $\widetilde P$, and $\widetilde P\subseteq B(x,Cr)$. By \eqref{e:ndmass} the contribution of $\widetilde P$ is at most $C|\widetilde P|\Lambda^{\frac k{p_j}}$. Summing over these disjoint cubes $\widetilde P$ we obtain \eqref{e:ndball}.

Since $|x-y_1|\geq\sigma$, we have $|K(x,y_1,\ldots,y_m)|\leq C\big(\sigma+\sum_{j=2}^m|x-y_j|\big)^{-md}$. We decompose the integral in (i) into the parts where $\sigma+\max_{j\geq2}|x-y_j|$ is comparable to $2^h\sigma$, $h\geq0$. By \eqref{e:ndball} it is at most
\begin{equation*}
C\sum_{h=0}^\infty(2^h\sigma)^{-md}\prod_{j=2}^m\Big((2^h\sigma)^d\Lambda^{\frac k{p_j}}\Big)\leq C\sigma^{-d}\Lambda^{\frac k{\bar p}},
\end{equation*}
and this is (i). If we integrate only over the set where $|x-y_j|\geq2^{i\ell-2}\sigma$, then only the $h\geq i\ell-C$ occur, and we get the additional factor $2^{-id\ell}$. If we integrate only over the set where $y_j$ lies in a set $R_Q^j$ with $Q\subsetneq P$, then by \eqref{e:ndmass} we get the additional factor $\Lambda^{-1/p_j'}$. This proves (ii).

Let now $x\in P^-$ and $y_1\in P^+$. If $y_j\in R_P$ for all $j\geq2$, then \eqref{e:nd1} can be applied, and this part of the integral differs from $\kappa_P\sigma^{(m-1)d}\Lambda^{\frac k{\bar p}}$ by at most a quarter of the absolute value of this number. For the remaining part there is a $j\geq2$ such that $y_j\in R_Q$ with $Q\subsetneq P$, or $y_j\notin P$. In the second case $|x-y_j|\geq2^{\ell-2}\sigma$. Hence by (ii) the remaining part is at most $C\big(2^{-d\ell}+\sum_{j=2}^m\Lambda^{-1/p_j'}\big)\sigma^{-d}\Lambda^{\frac k{\bar p}}$. Since $|\kappa_P|\sigma^{(m-1)d}\geq c\sigma^{-d}$, this is at most $\frac14|\kappa_P|\sigma^{(m-1)d}\Lambda^{\frac k{\bar p}}$ if $\ell$ is large.
\end{proof}

\begin{proof}[Proof of Theorem \ref{t:nondeg}]
Suppose that the estimate in Theorem \ref{t:czo}(i) holds for $T$ and bounded functions with compact support, with a number $\gamma>0$ in place of $\gamma(\vec{p})$. As in the proof of Theorem \ref{t:czo}(ii) we have to show that $\gamma$ is at least
\begin{equation*}
p_a'\text{ if }p_a<\infty,\qquad p\text{ if }p>1,\qquad p+\frac{p_a'}{p_a}\text{ if }p>1,~p_a<\infty,
\end{equation*}
where in the last case we assume that $n_a\geq3$, or that $n_a\geq2$ and $n_j\geq2$ for some $j\neq a$. Under the assumptions of the theorem this implies $\gamma\geq\gamma(\vec{p})$, where for $p\leq1$ we use that $1+\frac{p_a'}{p_a}=p_a'$. By symmetry it is enough to consider $a=1$. In each case the weights are constant on the sets $E_P$, and on $\mathbf{R}^d\setminus P_0$ they have the values that they have on $E_{P_0}$. Except for the last part of the proof, where $W_2$ is not constant either, we have $W_j:=I$ for $j\geq2$. By $e_j\in\mathbf{C}^{n_j}$ we denote unit vectors. The number $\ell$ is fixed so large that Lemma \ref{l:ndker} and the estimates below hold.

\emph{The first number.} We use a chain. Let $t$ be large, let $M\geq2$ be the smallest integer with $M\geq t^{p_1'}$, let $N:=2M$, and for a cube $P$ of generation $k$ let
\begin{equation*}
a_k:=\Lambda^{\left(1-\frac1M\right)\frac k{p_1'}},\qquad W_1:=a_k^{-1}I\text{ on }E_P,\qquad f_1:=\Lambda^{\frac k{p_1}}a_ke_1\text{ on }S_P,\qquad f_j:=F_je_j,~j\geq2,
\end{equation*}
and $f_1:=0$ outside of the sets $S_P$. For $x\in E_Q$ and $y\in E_{Q'}$, where $Q,Q'\subseteq P$ have the generations $k+i$ and $k+i'$, we have $\|W_1(x)W_1(y)^{-1}\|\leq\Lambda^{\left(1-\frac1M\right)\frac{i'}{p_1'}}$. The average of the $p_1'$-th power over $y\in P$ is at most $\sum_{i'}\Lambda^{-\frac{i'}M}\leq C_\ell M$, and Lemma \ref{l:cubes} gives $[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}\leq C_\ell t$. Moreover, $\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\leq C_\ell M^{\frac1p}$.

Let $P$ be the cube of generation $k\leq M$, with side length $2^\ell\sigma$, and let $x\in P^-$. The support of $f_1$ has a positive distance from $P^-$, so $\widetilde T(f_1,\ldots,f_m)(x)$ is given by an absolutely convergent integral (for bounded functions this follows by approximation). For the part with $y_1\in P^+$ we use Lemma \ref{l:ndker}(iii). Since
\begin{equation*}
\int_{P^+}|f_1|\,\mathrm{d}y_1=\sum_{i=1}^{N-k}\Lambda^{-i}\sigma^d\Lambda^{\frac{k+i}{p_1}}a_{k+i}=\sigma^d\Lambda^{\frac k{p_1}}a_k\sum_{i=1}^{N-k}\Lambda^{-\frac i{Mp_1'}}\geq c_\ell M\sigma^d\Lambda^{\frac k{p_1}}a_k,
\end{equation*}
its absolute value is at least $c_\ell M\Lambda^{\frac kp}a_k$. If $y_1\in S_Q$, where $Q\supseteq P$ has the generation $i\leq k$, then Lemma \ref{l:ndker}(i) for the cube $Q$ shows that the contribution of $S_Q$ is at most $C\Lambda^{\frac ip}a_i$. The sum of these numbers over $i\leq k$ is at most $C_\ell\Lambda^{\frac kp}a_k$. As $x\in E_P$, it follows that $|\mathbf{W}(x)\widetilde T(f_1,\ldots,f_m)(x)|\geq(c_\ell M-C_\ell)\Lambda^{\frac kp}$ for $x\in P^-$. The cubes $P^-$ have the measure $\Lambda^{-k-1}$, so the norm of $\widetilde T(f_1,\ldots,f_m)$ in $L^p_{\mathbf{W}}$ is at least $c_\ell M^{1+\frac1p}$ for large $t$. Hence $M\leq C_\ell't^\gamma$ with a constant $C_\ell'$, and $\gamma\geq p_1'$.

\emph{The second number.} Let $p>1$. We use a chain again. Let $M\geq2$ be the smallest integer with $M\geq t^p$, let $N:=2M$, and let $\kappa_P':=K(z_P,z_P',\ldots,z_P')$. For $P$ of generation $k$ let
\begin{equation*}
b_k:=\Lambda^{\left(1-\frac1M\right)\frac kp},\quad W_1:=b_kI\text{ on }E_P,\quad f_1:=\frac{\overline{\kappa_P'}}{|\kappa_P'|}\Lambda^{\frac k{p_1}}b_k^{-1}e_1,~f_j:=\Lambda^{\frac k{p_j}}e_j~(j\geq2)\text{ on }P^-,
\end{equation*}
and $g:=\Lambda^{\frac k{p'}}b_k\,e_1\otimes\cdots\otimes e_m$ on $S_P$; elsewhere these functions are $0$. As before, $[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}\leq C_\ell t$, and $\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\,\||\mathbf{W}^{-1}g|\|_{L^{p'}(\mathbf{R}^d)}\leq C_\ell M^{\frac1p+\frac1{p'}}=C_\ell M$. Let $x\in S_Q$, where $Q$ has the generation $i$. We split the integral for $\widetilde T(f_1,\ldots,f_m)(x)$ according to the generations $k_1,\ldots,k_m$ of the cubes $P$ with $y_j\in P^-$. Let $k$ be their minimum, let $P$ be the cube of generation $k$ and $2^\ell\sigma$ its side length. We have
\begin{equation*}
\int_{\{\text{generation }k_j\}}|f_j|\,\mathrm{d}y\leq\sigma^d\Lambda^{\frac k{p_j}}\Lambda^{-\frac{k_j-k}{p_j'}}\cdot\begin{cases}b_k^{-1}&\text{if }j=1,\\1&\text{if }j\geq2.\end{cases}
\end{equation*}
If $k<i$ and $k_1=\cdots=k_m=k$, then $x\in P^+$, and by \eqref{e:nd1} the real part of the inner product of this part of the integral with $e_1\otimes\cdots\otimes e_m$ is at least $\frac34|\kappa_P'|\sigma^{md}\Lambda^{\frac kp}b_k^{-1}\geq c\Lambda^{\frac k{Mp}}$. If $k<i$ and the $k_j$ are not all equal, then $|K|\leq C\sigma^{-md}$, because $|x-y_j|\geq\sigma$ for a $j$ with $k_j=k$, and the sum of these parts for fixed $k$ is at most $C\sum_{j=1}^m\Lambda^{-1/p_j'}\Lambda^{\frac k{Mp}}$, which is small compared with the previous number if $\ell$ is large. If $k\geq i$, then all $y_j$ belong to $Q$, and their distance from $x$ is at least $2^{-\ell}$ times the side length of $Q$, and in the same way the sum of all these parts is at most $C\Lambda^{\frac i{Mp}}$. Altogether
\begin{equation*}
\operatorname{Re}\big\langle\widetilde T(f_1,\ldots,f_m)(x),e_1\otimes\cdots\otimes e_m\big\rangle\geq c\sum_{k=0}^{i-1}\Lambda^{\frac k{Mp}}-C\Lambda^{\frac i{Mp}}.
\end{equation*}
The integral of $|g|$ over $S_Q$ is $\Lambda^{-1}\Lambda^{-\frac i{Mp}}$. Hence
\begin{equation*}
\operatorname{Re}\int_{\mathbf{R}^d}\big\langle\widetilde T(f_1,\ldots,f_m),g\big\rangle\,\mathrm{d}x\geq\Lambda^{-1}\sum_{i=0}^{2M}\bigg(c\sum_{k=0}^{i-1}\Lambda^{-\frac{i-k}{Mp}}-C\bigg)\geq c_\ell M^2-C_\ell M.
\end{equation*}
By duality the operator norm is at least $c_\ell M$ for large $t$, and so $\gamma\geq p$.

\emph{The third number for matrices of size at least three.} Let $p>1$, $p_1<\infty$ and $n_1\geq3$. We use the tree. Let $M_1,M_{m+1}\geq2$ be the smallest integers with $M_1\geq t^{p_1'}$ and $M_{m+1}\geq t^p$, let $N:=2\max(M_1,M_{m+1})$, and
\begin{equation*}
a_k:=\Lambda^{\left(1-\frac1{M_1}\right)\frac k{p_1'}},\qquad b_k:=\Lambda^{\left(1-\frac1{M_{m+1}}\right)\frac kp},\qquad\delta_k:=(a_kb_k)^{-\frac12}.
\end{equation*}
If $\ell$ is large, then $\sum_{i\geq k}\delta_i\leq2\delta_k$ for all $k$, and $\delta_{k+1}\leq\Lambda^{-\varepsilon}\delta_k$ with $\varepsilon:=\frac14\big(\frac1{p_1'}+\frac1p\big)>0$. For $u,v,w\in\mathbf{C}$ let
\begin{equation*}
U(u,v,w):=\begin{pmatrix}1&0&0\\u&1&0\\w&v&1\end{pmatrix},\qquad U(u,v,w)\,U(u',v',w')=U(u+u',v+v',w+w'+vu').
\end{equation*}
To the cubes of the tree we assign matrices $U_P$ of this form by $U_{P_0}:=I$ and, if $P$ has generation $k<N$,
\begin{equation*}
U_{P^+}:=U(\delta_{k+1},0,0)\,U_P,\qquad U_{P^-}:=U(0,-s_P\delta_{k+1},0)\,U_P,\qquad s_P:=\frac{\overline{\kappa_P}}{|\kappa_P|}.
\end{equation*}
We identify $\mathbf{C}^{n_1}$ with $\mathbf{C}^3\oplus\mathbf{C}^{n_1-3}$. For $P$ of generation $k$ we put on $E_P$
\begin{equation*}
W_1:=\big(U_P^*D_k^2U_P\big)^{\frac12}\oplus\Big(\frac{b_k}{a_k}\Big)^{\frac12}I,\qquad D_k:=\operatorname{diag}\Big(M_1^{\frac1{p_1'}}a_k^{-1},\Big(\frac{b_k}{a_k}\Big)^{\frac12},b_k\Big).
\end{equation*}

\emph{The matrices $U_QU_{Q'}^{-1}$.} Let $P$ have generation $k$. If $Q\subseteq P$, then $U_Q=U(u,v,w)U_P$ with $|u|,|v|\leq2\delta_{k+1}$ and $|w|\leq4\delta_{k+1}^2$, because $U(u,v,w)$ is a product of matrices $U(\delta_i,0,0)$ and $U(0,-s\delta_i,0)$ with $|s|=1$ and different $i\geq k+1$. So for $Q,Q'\subseteq P$ we have $U_QU_{Q'}^{-1}=U(u,v,w)$ with
\begin{equation}
\label{e:ndU}
|u|,|v|\leq C\delta_{k+1},\qquad|w|\leq C\delta_{k+1}^2.
\end{equation}
Let $w(Q,Q')$ be the entry $w$ of $U_QU_{Q'}^{-1}$. Since
\begin{equation*}
U(0,-s_P\delta_{k+1},0)\,U(\delta_{k+1},0,0)^{-1}=U(-\delta_{k+1},-s_P\delta_{k+1},s_P\delta_{k+1}^2),
\end{equation*}
and since the product in the other order, $U(\delta_{k+1},0,0)\,U(0,-s_P\delta_{k+1},0)^{-1}$, is equal to $U(\delta_{k+1},s_P\delta_{k+1},0)$, the estimates for the subcubes of $P^+$ and $P^-$ give
\begin{equation}
\label{e:ndw}
\begin{aligned}
|w(Q,Q')-s_P\delta_{k+1}^2|&\leq C\delta_{k+1}\delta_{k+2}&&\text{if }Q\subseteq P^-,~Q'\subseteq P^+,\\
|w(Q,Q')|&\leq C\delta_{k+1}\delta_{k+2}&&\text{if }Q\subseteq P^+,~Q'\subseteq P^-.
\end{aligned}
\end{equation}

\emph{The weight constant.} We show that $[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}\leq C_\ell t$. Let $x\in E_Q$ and $y\in E_{Q'}$, where $Q,Q'\subseteq P$ have the generations $k+i$ and $k+i'$. On $\mathbf{C}^3$ we have $W_1(x)=V(x)D_{k+i}U_Q$ with a unitary matrix $V(x)$, and so $\|W_1(x)W_1(y)^{-1}\|$ is at most the sum of the absolute values of the entries of $D_{k+i}U_QU_{Q'}^{-1}D_{k+i'}^{-1}$ and of $\big(\frac{b_{k+i}a_{k+i'}}{a_{k+i}b_{k+i'}}\big)^{1/2}$. Let $\alpha_i:=\frac{a_{k+i}}{a_k}\geq1$ and $\beta_i:=\frac{b_{k+i}}{b_k}\geq1$; these numbers do not depend on $k$. By \eqref{e:ndU} and since $\delta_{k+1}^2a_kb_k\leq1$, the three entries on the diagonal are at most $\alpha_{i'}$, $(\alpha_{i'}\beta_i)^{1/2}$ and $\beta_i$, and the entries below the diagonal are at most
\begin{equation*}
CM_1^{-\frac1{p_1'}}\alpha_{i'}\beta_i^{\frac12},\qquad C\alpha_{i'}^{\frac12}\beta_i,\qquad CM_1^{-\frac1{p_1'}}\alpha_{i'}\beta_i.
\end{equation*}
By \eqref{e:meas} we have for the averages with respect to $y\in P$ with the exponent $p_1'$ and with respect to $x\in P$ with the exponent $p$
\begin{align*}
\Big(\sum_{i'}\Lambda^{-i'}\alpha_{i'}^{p_1'}\Big)^{\frac1{p_1'}}&\leq C_\ell M_1^{\frac1{p_1'}}\leq C_\ell t,&\Big(\sum_{i'}\Lambda^{-i'}\alpha_{i'}^{\frac{p_1'}2}\Big)^{\frac1{p_1'}}&\leq C,\\
\Big(\sum_i\Lambda^{-i}\beta_i^p\Big)^{\frac1p}&\leq C_\ell M_{m+1}^{\frac1p}\leq C_\ell t,&\Big(\sum_i\Lambda^{-i}\beta_i^{\frac p2}\Big)^{\frac1p}&\leq C.
\end{align*}
Therefore the average in Lemma \ref{l:cubes} is at most $C_\ell t$. If $i,i'\leq1$, then all entries are at most $C_\ell$. So Lemma \ref{l:cubes} gives the claim.

\emph{The functions.} Let $v_1,v_2,v_3$ be the standard basis of $\mathbf{C}^3$. For $P$ of generation $k$ let
\begin{equation*}
F:=M_1^{-\frac1{p_1'}}\Lambda^{\frac k{p_1}}a_k,\qquad G:=\Lambda^{\frac k{p'}}b_k,\qquad f_1:=F\,(U_P^{-1}v_1\oplus0),\qquad g:=G\,(U_P^*v_3\oplus0)\otimes e_2\otimes\cdots\otimes e_m
\end{equation*}
on $S_P$, let these functions be $0$ outside of the sets $S_P$, and let $f_j:=F_je_j$ for $j\geq2$. On $S_P$ we have $|W_1f_1|=F|D_kv_1|=\Lambda^{\frac k{p_1}}$ and $|\mathbf{W}^{-1}g|=G|D_k^{-1}v_3|=\Lambda^{\frac k{p'}}$. Hence
\begin{equation}
\label{e:ndnorm}
\prod_{j=1}^m\|f_j\|_{L^{p_j}_{W_j}}\,\||\mathbf{W}^{-1}g|\|_{L^{p'}(\mathbf{R}^d)}\leq C_\ell N^{\frac1p+\frac1{p'}}=C_\ell N.
\end{equation}

\emph{The pairing.} For $x\in S_Q$ and $y_1\in S_{Q'}$ the inner product of $U_{Q'}^{-1}v_1$ and $U_Q^*v_3$ is $\langle U_QU_{Q'}^{-1}v_1,v_3\rangle=w(Q,Q')$. This is $0$ if $Q=Q'$; so on $S_Q$ the function $\widetilde T(f_1\one_{S_Q},f_2,\ldots,f_m)$ is orthogonal to $g$. Hence only pairs with $Q\neq Q'$ contribute, for which $S_Q$ and $S_{Q'}$ have a positive distance, and
\begin{equation*}
\int_{\mathbf{R}^d}\big\langle\widetilde T(f_1,\ldots,f_m),g\big\rangle\,\mathrm{d}x=\sum_{Q\neq Q'}w(Q,Q')\int_{S_Q}\int_{S_{Q'}}G(x)F(y_1)H(x,y_1)\,\mathrm{d}y_1\,\mathrm{d}x
\end{equation*}
with
\begin{equation*}
H(x,y_1):=\int_{(\mathbf{R}^d)^{m-1}}K(x,y_1,\ldots,y_m)\prod_{j=2}^mF_j(y_j)\,\mathrm{d}\bar y.
\end{equation*}
For $Q\neq Q'$ let $P$ be the smallest cube of the tree that contains both cubes, let $k$ be its generation and $2^\ell\sigma$ its side length. We put
\begin{equation*}
m_P:=\delta_{k+1}^2\,\sigma^{-d}\Lambda^{\frac k{\bar p}}\int_{P^-}G\,\mathrm{d}x\int_{P^+}F\,\mathrm{d}y_1.
\end{equation*}
The integrals of $F$ over $P^+$ and $P^-$ are equal, and the same is true for $G$. There are three cases.

If $Q\subseteq P^-$ and $Q'\subseteq P^+$, then we use the first line of \eqref{e:ndw} and Lemma \ref{l:ndker}(iii) for the main term, and Lemma \ref{l:ndker}(i) for the error. As $s_P\kappa_P=|\kappa_P|\geq c\sigma^{-md}$, the real part of the sum over all these pairs is at least $(c-C\delta_{k+1}^{-1}\delta_{k+2})m_P$. If $Q\subseteq P^+$ and $Q'\subseteq P^-$, then by the second line of \eqref{e:ndw} and by Lemma \ref{l:ndker}(i) the sum over these pairs is at most $C\delta_{k+1}^{-1}\delta_{k+2}m_P$. Since $\delta_{k+1}^{-1}\delta_{k+2}\leq\Lambda^{-\varepsilon}$, the real part of the sum over the pairs of the first two kinds is at least $cm_P$, if $\ell$ is large. From now on $\ell$ is fixed.

In the third case one of the cubes $Q,Q'$ is $P$, and the other one is contained in $P^+$ or $P^-$. By \eqref{e:ndU} and Lemma \ref{l:ndker}(i) the sum over these pairs is at most
\begin{equation*}
C\delta_{k+1}^2\sigma^{-d}\Lambda^{\frac k{\bar p}}\bigg(\int_{S_P}G\,\mathrm{d}x\int_{P^+\cup P^-}F\,\mathrm{d}y_1+\int_{P^+\cup P^-}G\,\mathrm{d}x\int_{S_P}F\,\mathrm{d}y_1\bigg).
\end{equation*}
As in \eqref{e:ndmass} we compute
\begin{equation*}
\int_{P^+}F\,\mathrm{d}y_1=\frac12\sum_{i=1}^{N-k}\Lambda^{-\frac i{M_1p_1'}}\int_{S_P}F\,\mathrm{d}y_1,\qquad\int_{P^-}G\,\mathrm{d}x=\frac12\sum_{i=1}^{N-k}\Lambda^{-\frac i{M_{m+1}p}}\int_{S_P}G\,\mathrm{d}x.
\end{equation*}
These two sums are at most $C_\ell M_1$ and $C_\ell M_{m+1}$, and for $k\leq\frac N2$ they are at least $c_\ell M_1$ and $c_\ell M_{m+1}$. Let $Z:=M_{m+1}M_1^{1/p_1}$. We have $\delta_{k+1}^2\geq c_\ell(a_kb_k)^{-1}$, and for the cubes $P$ of generation $k$
\begin{equation*}
\sum_P(a_kb_k)^{-1}\sigma^{-d}\Lambda^{\frac k{\bar p}}\int_{S_P}G\,\mathrm{d}x\int_{S_P}F\,\mathrm{d}y_1=M_1^{-\frac1{p_1'}}\sum_P\sigma^d\Lambda^{k\left(\frac1{p'}+\frac1p\right)}=2^{-d\ell}M_1^{-\frac1{p_1'}},
\end{equation*}
because $\sigma^d=2^{-d\ell}|P|$ and $\sum_P|P|=\Lambda^{-k}$. Therefore the sum of $m_P$ over the cubes of generation $k\leq\frac N2$ is at least $c_\ell Z$, and the sum of the terms of the third kind over the cubes of any generation is at most $C_\ell\big(\frac1{M_1}+\frac1{M_{m+1}}\big)Z$. Adding up the generations we obtain
\begin{equation*}
\operatorname{Re}\int_{\mathbf{R}^d}\big\langle\widetilde T(f_1,\ldots,f_m),g\big\rangle\,\mathrm{d}x\geq c_\ell NZ-C_\ell\Big(\frac1{M_1}+\frac1{M_{m+1}}\Big)NZ\geq c_\ell NZ
\end{equation*}
for large $t$, with a smaller constant $c_\ell$ in the last estimate. By duality and \eqref{e:ndnorm} the operator norm is at least $c_\ell Z\geq c_\ell t^{p+p_1'/p_1}$, while $[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}\leq C_\ell t$. Hence $\gamma\geq p+\frac{p_1'}{p_1}$.

\emph{The third number for matrices of size two.} Let $p>1$, $p_1<\infty$, $n_1\geq2$ and $n_j\geq2$ for another index $j$. By symmetry we may assume that $j=2$. We use the tree with $M_1,M_{m+1},N,a_k,b_k,s_P$ as before, and we put
\begin{equation*}
b_k'':=\Lambda^{\frac k{2p}},\qquad b_k':=\frac{b_k}{b_k''},\qquad\delta_k':=\frac1{a_kb_k'},\qquad\delta_k'':=\frac1{b_k''}.
\end{equation*}
Since $M_{m+1}\geq2$, the numbers $b_k'$ do not decrease in $k$. With $\varepsilon:=\min\big(\frac1{2p_1'},\frac1{2p}\big)$ we have $\delta_{k+1}'\leq\Lambda^{-\varepsilon}\delta_k'$ and $\delta_{k+1}''\leq\Lambda^{-\varepsilon}\delta_k''$, and if $\ell$ is large, then $\sum_{i\geq k}\delta_i'\leq2\delta_k'$ and $\sum_{i\geq k}\delta_i''\leq2\delta_k''$. To the cubes of the tree we assign numbers $u_P',u_P''\in\mathbf{C}$ by $u_{P_0}':=u_{P_0}'':=0$ and, if $P$ has generation $k<N$,
\begin{equation*}
u_{P^+}':=u_P'-s_P\delta_{k+1}',\qquad u_{P^-}':=u_P',\qquad u_{P^+}'':=u_P'',\qquad u_{P^-}'':=u_P''+\delta_{k+1}''.
\end{equation*}
Let $V(u):=\begin{pmatrix}1&0\\u&1\end{pmatrix}$, so that $V(u)V(u')=V(u+u')$. For $P$ of generation $k$ we put on $E_P$
\begin{align*}
W_1&:=\big(V(u_P')^*(D_k')^2V(u_P')\big)^{\frac12}\oplus b_k'I,&D_k'&:=\operatorname{diag}\big(M_1^{\frac1{p_1'}}a_k^{-1},b_k'\big),\\
W_2&:=\big(V(u_P'')^*(D_k'')^2V(u_P'')\big)^{\frac12}\oplus b_k''I,&D_k''&:=\operatorname{diag}(1,b_k''),
\end{align*}
where $\mathbf{C}^{n_1}=\mathbf{C}^2\oplus\mathbf{C}^{n_1-2}$ and $\mathbf{C}^{n_2}=\mathbf{C}^2\oplus\mathbf{C}^{n_2-2}$, and $W_j:=I$ for $j\geq3$. On $\mathbf{R}^d\setminus P_0$ the weights have the values that they have on $E_{P_0}$.

If $P$ has generation $k$ and $Q,Q'\subseteq P$, then $|u_Q'-u_{Q'}'|\leq4\delta_{k+1}'$ and $|u_Q''-u_{Q'}''|\leq4\delta_{k+1}''$, and
\begin{equation}
\label{e:nduu}
\begin{aligned}
|u_Q'-u_{Q'}'-s_P\delta_{k+1}'|&\leq4\delta_{k+2}'&&\text{if }Q\subseteq P^-,~Q'\subseteq P^+,\\
|u_Q''-u_P''-\delta_{k+1}''|&\leq2\delta_{k+2}''&&\text{if }Q\subseteq P^-,\\
|u_Q''-u_P''|&\leq2\delta_{k+2}''&&\text{if }Q\subseteq P^+.
\end{aligned}
\end{equation}

We estimate the weight constant. Lemma \ref{l:cubes} is also true, with the same proof, if two weights are not constant and the norms of $W_1(x)W_1(y)^{-1}$ are replaced by the products of the respective norms for $W_1$ and $W_2$, where the averages over $y$ are taken separately. Let $x\in E_Q$ and $y\in E_{Q'}$, where $Q,Q'\subseteq P$ have the generations $k+i$ and $k+i'$, let $\alpha_i,\beta_i$ be as before, $\beta_i':=\frac{b_{k+i}'}{b_k'}\geq1$ and $\beta_i'':=\frac{b_{k+i}''}{b_k''}\geq1$. As before we find
\begin{equation*}
\|W_1(x)W_1(y)^{-1}\|\leq C\big(\alpha_{i'}+\beta_i'+M_1^{-1/p_1'}\alpha_{i'}\beta_i'\big),\qquad\|W_2(x)W_2(y)^{-1}\|\leq C\beta_i''.
\end{equation*}
The average of the first number over $y\in P$ with the exponent $p_1'$ is at most $C_\ell\big(M_1^{1/p_1'}+\beta_i'\big)$. We multiply this with $C\beta_i''$ and take the average over $x\in P$ with the exponent $p$. Since $\beta_i'\beta_i''=\beta_i$ and $\sum_i\Lambda^{-i}(\beta_i'')^p\leq C$, the result is at most $C_\ell\big(M_1^{1/p_1'}+M_{m+1}^{1/p}\big)\leq C_\ell t$. Hence $[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}\leq C_\ell t$.

Let $F$ and $G$ be as before, let $v_1,v_2$ be the standard basis of $\mathbf{C}^2$, and for $P$ of generation $k$ let
\begin{align*}
f_1&:=F\,(V(u_P')^{-1}v_1\oplus0)\quad\text{on }S_P,\qquad f_2:=F_2\,(V(u_P'')^{-1}v_1\oplus0)\quad\text{on }R_P,\\
g&:=G\,(V(u_P')^*v_2\oplus0)\otimes(V(u_P'')^*v_2\oplus0)\otimes e_3\otimes\cdots\otimes e_m\quad\text{on }S_P,
\end{align*}
let $f_1$ and $g$ vanish outside of the sets $S_P$, and let $f_j:=F_je_j$ for $j\geq3$. Then $|W_1f_1|=\Lambda^{\frac k{p_1}}$ on $S_P$, $|W_2f_2|=\Lambda^{\frac k{p_2}}$ on $R_P$ and $|\mathbf{W}^{-1}g|=G(b_k'b_k'')^{-1}=\Lambda^{\frac k{p'}}$ on $S_P$, so that \eqref{e:ndnorm} remains true. For $x\in S_Q$, $y_1\in S_{Q'}$ and $y_2\in R_{Q''}$ the inner product of the vectors in these functions is $(u_Q'-u_{Q'}')(u_Q''-u_{Q''}'')$. Hence
\begin{equation*}
\int_{\mathbf{R}^d}\big\langle\widetilde T(f_1,\ldots,f_m),g\big\rangle\,\mathrm{d}x=\sum_{Q\neq Q'}(u_Q'-u_{Q'}')\int_{S_Q}\int_{S_{Q'}}G(x)F(y_1)H(x,y_1)\,\mathrm{d}y_1\,\mathrm{d}x,
\end{equation*}
where now for $x\in S_Q$
\begin{equation*}
H(x,y_1):=\sum_{Q''}\,(u_Q''-u_{Q''}'')\int_{\{y_2\in R_{Q''}\}}K(x,y_1,\ldots,y_m)\prod_{j=2}^mF_j(y_j)\,\mathrm{d}\bar y.
\end{equation*}
For $Q\neq Q'$ let $P$, $k$ and $\sigma$ be as before. We claim that for $x\in S_Q$ and $y_1\in S_{Q'}$
\begin{equation}
\label{e:ndH}
\begin{aligned}
|H(x,y_1)|&\leq C\delta_{k+1}''\sigma^{-d}\Lambda^{\frac k{\bar p}}&&\text{in all cases},\\
\operatorname{Re}\big(s_PH(x,y_1)\big)&\geq c\,\delta_{k+1}''\sigma^{-d}\Lambda^{\frac k{\bar p}}&&\text{if }Q\subseteq P^-,~Q'\subseteq P^+,\\
|H(x,y_1)|&\leq\tau_\ell\,\delta_{k+1}''\sigma^{-d}\Lambda^{\frac k{\bar p}}&&\text{if }Q\subseteq P^+,~Q'\subseteq P^-,
\end{aligned}
\end{equation}
where $\tau_\ell$ depends only on $d,m,\vec{p},T,\ell$ and tends to $0$ as $\ell\to\infty$. To see this, consider first the cubes $Q''\not\subseteq P$. Let $i\geq1$ be the smallest number such that $Q''$ is contained in the cube of generation $k-i$ that contains $P$. Then $|u_Q''-u_{Q''}''|\leq4\delta_{k-i+1}''=4\Lambda^{\frac i{2p}}\delta_{k+1}''\leq4\cdot2^{\frac{id\ell}2}\delta_{k+1}''$. The point $x$ lies in the cube of generation $k-i+1$ that contains $P$, namely in the cube with the same centre and half the side length, and $y_2$ lies outside of this cube of generation $k-i+1$, whose side length is $2^{i\ell}\sigma$. So $|x-y_2|\geq2^{i\ell-2}\sigma$, and by Lemma \ref{l:ndker}(ii) the sum over all these $Q''$ is at most $C\sum_{i\geq1}2^{-\frac{id\ell}2}\delta_{k+1}''\sigma^{-d}\Lambda^{\frac k{\bar p}}$. For $Q''\subseteq P$ we have $|u_Q''-u_{Q''}''|\leq4\delta_{k+1}''$. Therefore the first estimate follows from Lemma \ref{l:ndker}(i), and by Lemma \ref{l:ndker}(ii) the sum over the cubes $Q''\subsetneq P$ is at most $C\Lambda^{-1/p_2'}\delta_{k+1}''\sigma^{-d}\Lambda^{\frac k{\bar p}}$. It remains to consider $Q''=P$. If $Q\subseteq P^+$, then $|u_Q''-u_P''|\leq2\delta_{k+2}''\leq2\Lambda^{-\varepsilon}\delta_{k+1}''$, and the third estimate follows. If $Q\subseteq P^-$ and $Q'\subseteq P^+$, then $u_Q''-u_P''$ differs from $\delta_{k+1}''$ by at most $2\Lambda^{-\varepsilon}\delta_{k+1}''$, and as in the proof of Lemma \ref{l:ndker}(iii) the integral over $\{y_2\in R_P\}$ differs from $\kappa_P\sigma^{(m-1)d}\Lambda^{\frac k{\bar p}}$ by at most half of the absolute value of this number. As $s_P\kappa_P=|\kappa_P|\geq c\sigma^{-md}$, this proves the second estimate, if $\ell$ is large.

We have $\delta_k'\delta_k''=(a_kb_k)^{-1}=\delta_k^2$. So with the same numbers $m_P$ as before, the real part of the sum over the pairs with $Q\subseteq P^-$, $Q'\subseteq P^+$ is at least $(c-C\Lambda^{-\varepsilon})m_P$ by \eqref{e:nduu} and \eqref{e:ndH}, the sum over the pairs with $Q\subseteq P^+$, $Q'\subseteq P^-$ is at most $C\tau_\ell m_P$, and for the pairs in which one of the cubes is $P$ we get the same bound as before. The rest of the proof does not change, and we obtain $\gamma\geq p+\frac{p_1'}{p_1}$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{t:size2}\textup{(i)}]
By symmetry let $i=1$. We may assume that $p_1<\infty$, since otherwise $\gamma(\vec{p})=\max(p,p_1',\ldots,p_m')$, and the first two numbers in the previous proof are sufficient. So we have to show that $\gamma\geq p+\frac{p_1'}{p_1}$. For $z=z_P$ and $\rho=D\sigma$ let $z_P'$ and $y_{P,j}^\circ$ be the points $z'$ and $y_j^\circ$ in \eqref{e:nonsym}, and
\begin{equation*}
\kappa_P:=K(z_P',z_P,y_{P,2}^\circ,\ldots,y_{P,m}^\circ),\qquad\kappa_P^*:=K(z_P,z_P',y_{P,2}^\circ,\ldots,y_{P,m}^\circ),\qquad s_P:=\frac{\overline{\kappa_P-\kappa_P^*}}{|\kappa_P-\kappa_P^*|}.
\end{equation*}
Then $|\kappa_P-\kappa_P^*|\geq c\sigma^{-md}$. As before we can choose $D$ so large that $K$ differs from $\kappa_P$, and from $\kappa_P^*$, by at most $\frac18|\kappa_P-\kappa_P^*|$ at all points whose components have at most the distance $4\sqrt d\,\sigma$ from those in the definition of the respective number. We construct the tree with these points $z_P'$, and for $2\leq j\leq m$ we let $R_P^j$ be a dyadic subcube of $P$ with side length $\sigma$ that does not intersect $P^+\cup P^-$ and whose points have at most the distance $4\sqrt d\,\sigma$ from $y_{P,j}^\circ$. The cube $S_P$ is chosen as before, and all these cubes lie in the cube with the same centre as $P$ and half its side length, if $\ell$ is large. Parts (i) and (ii) of Lemma \ref{l:ndker} hold for these cubes, and as in the proof of (iii) we get
\begin{equation}
\label{e:ndHs}
\bigg|\int_{(\mathbf{R}^d)^{m-1}}K(x,y_1,\ldots,y_m)\prod_{j=2}^mF_j(y_j)\,\mathrm{d}\bar y-\kappa\,\sigma^{(m-1)d}\Lambda^{\frac k{\bar p}}\bigg|\leq\tfrac14|\kappa_P-\kappa_P^*|\sigma^{(m-1)d}\Lambda^{\frac k{\bar p}},
\end{equation}
where $\kappa=\kappa_P$ if $x\in P^-$, $y_1\in P^+$, and $\kappa=\kappa_P^*$ if $x\in P^+$, $y_1\in P^-$.

Let $M_1,M_{m+1},N,a_k,b_k,F,G$ be as before, and $\delta_k:=(a_kb_k)^{-1}$. We put $u_{P_0}:=0$, $u_{P^+}:=u_P-s_P\delta_{k+1}$ and $u_{P^-}:=u_P$, and on $E_P$
\begin{equation*}
W_1:=\big(V(u_P)^*D_k^2V(u_P)\big)^{\frac12},\qquad D_k:=\operatorname{diag}\big(M_1^{\frac1{p_1'}}a_k^{-1},b_k\big),
\end{equation*}
$f_1:=F\,V(u_P)^{-1}v_1$ and $g:=G\,V(u_P)^*v_2\otimes e_2\otimes\cdots\otimes e_m$ on $S_P$, and $f_j:=F_je_j$ for $j\geq2$. As before, $[\vec{W}]_{\vec{p},((1,\ldots,1),\infty)}\leq C_\ell t$, and \eqref{e:ndnorm} holds. The inner product of the vectors in $f_1$ and $g$ is $u_Q-u_{Q'}$ for $x\in S_Q$ and $y_1\in S_{Q'}$. It differs by at most $4\delta_{k+2}$ from $s_P\delta_{k+1}$ if $Q\subseteq P^-$, $Q'\subseteq P^+$, and from $-s_P\delta_{k+1}$ if $Q\subseteq P^+$, $Q'\subseteq P^-$. The integrals of $F$ over $P^+$ and $P^-$ are equal, and so are those of $G$. By \eqref{e:ndHs} the real part of the sum over the pairs of these two kinds for a fixed cube $P$ is therefore at least
\begin{equation*}
\Big(\operatorname{Re}\big(s_P(\kappa_P-\kappa_P^*)\big)-\tfrac12|\kappa_P-\kappa_P^*|-C\Lambda^{-\varepsilon}\sigma^{-md}\Big)\delta_{k+1}\sigma^{(m-1)d}\Lambda^{\frac k{\bar p}}\int_{P^-}G\,\mathrm{d}x\int_{P^+}F\,\mathrm{d}y_1
\end{equation*}
with an $\varepsilon>0$ that depends only on $\vec{p}$. Here $\operatorname{Re}(s_P(\kappa_P-\kappa_P^*))=|\kappa_P-\kappa_P^*|\geq c\sigma^{-md}$, so for large $\ell$ this is at least $cm_P$, where $m_P$ is defined as before with $\delta_{k+1}$ in place of $\delta_{k+1}^2$. The other pairs are estimated as before, and the claim follows.
\end{proof}

\begin{proof}[Proof of Theorem \ref{t:size2}\textup{(ii)}]
\emph{Step 1: martingale multipliers.} Let $Q_0\subseteq\mathbf{R}^2$ be a square, whose sides need not be parallel to the axes. We divide it into two congruent rectangles by a line orthogonal to a given side, each of them into two squares by a line orthogonal to the first one, and so on. The rectangles that we get in the $k$-th step have the measure $2^{-k}|Q_0|$, where $Q_0$ itself is the rectangle of the step $k=0$. For each of them let $D_Rf:=\sum_{R'}\langle f\rangle_{R'}\one_{R'}-\langle f\rangle_R\one_R$, where the sum is over the two halves $R'$ of $R$ in the next step, and let
\begin{equation*}
Sf:=\sum_R\varepsilon_RD_Rf,\qquad\varepsilon_R\in[-1,1],
\end{equation*}
where only finitely many generations occur. We claim that for all matrix weights $W$ of size two
\begin{equation}
\label{e:mart}
\|\widetilde Sf\|_{L^2_W(Q_0)}\leq CQ\big(\log(e+Q)\big)^{\frac12}\|f\|_{L^2_W(Q_0)},\qquad Q:=\sup_R\operatorname{tr}\big(\langle W^2\rangle_R\langle W^{-2}\rangle_R\big),
\end{equation}
with an absolute constant $C$. If the values of $W$ are real, then this is \cite[Theorem 1]{DoPe}: it is stated there for the dyadic subintervals of $[0,1)$, and there is a map from $[0,1)$ onto $Q_0$ that preserves the measure up to a factor and maps the dyadic intervals of the $k$-th generation onto the rectangles $R$ of the $k$-th step, up to null sets. Moreover $\operatorname{tr}(AB)$ is comparable to $\|A^{\frac12}B^{\frac12}\|^2$ for positive definite matrices of size two, and complex valued functions $f$ can be split into their real and imaginary parts.

Let now $W$ have complex values. We can write
\begin{equation*}
W^2=U^*D^2U,\qquad U=\begin{pmatrix}1&0\\-b&1\end{pmatrix},\qquad D=\operatorname{diag}(\alpha,\beta)
\end{equation*}
with functions $\alpha,\beta>0$ and a complex valued function $b$. Then $|W\xi|=|DU\xi|$ for all $\xi\in\mathbf{C}^2$, so the norm of $\widetilde S$ on $L^2_W(Q_0)$ is the norm on $L^2(Q_0)$ of the operator
\begin{equation*}
DU\widetilde SU^{-1}D^{-1}=\begin{pmatrix}\alpha S\alpha^{-1}&0\\-\beta(bS-Sb)\alpha^{-1}&\beta S\beta^{-1}\end{pmatrix},
\end{equation*}
where functions act by multiplication. Let $W_1$ and $W_2$ be the real matrix weights that we obtain if we replace $b$ by its real and by its imaginary part. As $b$ enters linearly, the norm of $\widetilde S$ on $L^2_W(Q_0)$ is at most three times the sum of the norms on $L^2_{W_1}(Q_0)$ and $L^2_{W_2}(Q_0)$. On the other hand,
\begin{equation*}
\operatorname{tr}\big(W(x)^2W(y)^{-2}\big)=\frac{\alpha(x)^2}{\alpha(y)^2}+\frac{\beta(x)^2}{\beta(y)^2}+\frac{\beta(x)^2|b(x)-b(y)|^2}{\alpha(y)^2},
\end{equation*}
and we get the number $Q$ if we average over $x,y\in R$ and take the supremum over $R$. Hence the numbers $Q$ of $W_1$ and $W_2$ are at most the one of $W$, and \eqref{e:mart} follows.

\emph{Step 2: averages.} We average over translations, dilations and rotations as in \cite{DV}, and we include the computation for the operators from Step 1. Let $h:=\one_{[0,\frac12)}-\one_{[\frac12,1)}$, and for $u\in\mathbf{R}$ let
\begin{equation*}
\psi(u):=\int_{\mathbf{R}}h(v+u)h(v)\,\mathrm{d}v=\begin{cases}1-3|u|&\text{if }|u|\leq\frac12,\\|u|-1&\text{if }\frac12\leq|u|\leq1,\\0&\text{if }|u|\geq1,\end{cases}
\end{equation*}
$\theta(u):=\max(1-|u|,0)$, and $k(u_1,u_2):=\psi(u_1)\theta(u_2)$. Let $n\in\mathbf{N}$, $\vartheta\in[0,2\pi)$ and $s\in[1,2)$. For $|j|\leq n$ we consider the squares with side length $2^js$ of the standard grid, translate them by $\omega\in[0,2^ns)^2$ and rotate them by the angle $\vartheta$. For each such square $R$ let $D_R$ be the operator from Step 1 for the division of $R$ into two rectangles by a line that is orthogonal to the direction $e^{\mathrm{i}\vartheta}$. For $\vartheta=0$ and $R=[0,\rho)^2$ the kernel of $D_R$ is $\rho^{-2}h(\rho^{-1}x_1)h(\rho^{-1}y_1)$ on $R\times R$. Therefore the average over $\omega$ of the sum of all $D_R$ is the convolution with the function $\sum_{|j|\leq n}(2^js)^{-2}k\big((2^js)^{-1}e^{-\mathrm{i}\vartheta}z\big)$. We multiply it by $e^{-2\mathrm{i}\vartheta}$, integrate with respect to $\mathrm{d}\vartheta\,\frac{\mathrm{d}s}s$ and denote the resulting operator by $T_n$. It is the convolution with
\begin{equation*}
K_n(z):=\int_{2^{-n}}^{2^{n+1}}\int_0^{2\pi}e^{-2\mathrm{i}\vartheta}s^{-2}k\big(s^{-1}e^{-\mathrm{i}\vartheta}z\big)\,\mathrm{d}\vartheta\,\frac{\mathrm{d}s}s=\frac{|z|^2}{z^2}\int_{2^{-n}}^{2^{n+1}}s^{-2}a\big(s^{-1}|z|\big)\,\frac{\mathrm{d}s}s,
\end{equation*}
where $a(r):=\int_0^{2\pi}\cos(2\varphi)\,k(re^{\mathrm{i}\varphi})\,\mathrm{d}\varphi$; here we used that $k$ is even in both variables. For $z\neq0$ the numbers $K_n(z)$ converge to
\begin{equation*}
\frac1{z^2}\int_0^\infty a(r)r\,\mathrm{d}r=\frac{c_1}{z^2},\qquad c_1:=\int_{\mathbf{R}^2}\psi(u_1)\theta(u_2)\frac{u_1^2-u_2^2}{u_1^2+u_2^2}\,\mathrm{d}u.
\end{equation*}
We have $c_1<0$. Indeed, $q(u_1):=\int_{\mathbf{R}}\theta(u_2)\frac{u_1^2-u_2^2}{u_1^2+u_2^2}\,\mathrm{d}u_2$ is strictly increasing in $|u_1|$, $\psi$ is positive for $|u_1|<\frac13$ and negative for $\frac13<|u_1|<1$, and $\int_{\mathbf{R}}\psi\,\mathrm{d}u_1=0$. Hence $c_1=\int_{\mathbf{R}}\psi(u_1)\big(q(u_1)-q(\tfrac13)\big)\,\mathrm{d}u_1<0$.

For fixed $\vartheta,s,\omega$ the sum of the operators $D_R$ acts separately on the squares with side length $2^ns$, and there it is an operator as in Step 1, with $\varepsilon_R=1$ for squares and $\varepsilon_R=0$ for the other rectangles. Every rectangle $R$ in Step 1 is contained in a square with sides parallel to the axes and measure at most $C|R|$, so $Q\leq C[W]_{2,(1,\infty)}^2$ in \eqref{e:mart}. Since averages do not increase norms, the operators $\widetilde T_n$ are bounded on $L^2_W$ with norm at most
\begin{equation}
\label{e:beur}
C\,[W]_{2,(1,\infty)}^2\big(\log(e+[W]_{2,(1,\infty)})\big)^{\frac12},
\end{equation}
uniformly in $n$, and for $W=I$ we see that the $T_n$ are uniformly bounded on $L^2(\mathbf{R}^2)$. A subsequence converges weakly to an operator $T_\infty$, for which the same estimates hold. The operators $T_\infty$ and $-\pi c_1T$ have the same kernel and commute with translations. Hence they differ by a multiple of the identity, and as $c_1\neq0$, the operator $\widetilde T$ is bounded on $L^2_W$ with norm at most \eqref{e:beur}, with another constant $C$.

\emph{Step 3: extrapolation.} We apply Theorem \ref{t:main}(i) with $m=1$, $r_1=1$, $s=\infty$ and $q=2$ to a bounded function $f$ with compact support and to $\widetilde Tf$ in place of $h$. In \eqref{e:Gamma} we have $\Gamma(p,2)=\frac12\max(p,p')$. So \eqref{e:beur} gives the estimate in (ii) for these $f$, and they are dense in $L^p_W$. Finally, $p+\frac{p'}p=p+p'-1>\max(p,p')$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{t:log}]
\emph{Step 1: the numbers $a_j$.} We use the following result, see \cite[Lemmas 10 and 12]{DoPe}. Let $C_1\geq1$. For all large $N$ there are numbers $a_j=a_j(\varepsilon_1,\ldots,\varepsilon_j)\in[0,\frac14]$, $0\leq j<N$, for $\varepsilon\in\{-1,1\}^N$, such that with
\begin{equation*}
\lambda_j:=\prod_{i=1}^j(1+\varepsilon_ia_{i-1}),\qquad\mathbf{P}(\{\varepsilon\}):=2^{-N}\lambda_N(\varepsilon),
\end{equation*}
we have for all numbers $\theta_0,\ldots,\theta_{N-1}\in[C_1^{-1},C_1]$ that do not depend on $\varepsilon$
\begin{equation}
\label{e:DPsum}
\sum_\varepsilon\mathbf{P}(\{\varepsilon\})\bigg|\sum_{j=0}^{N-1}\theta_j\lambda_j^{-\frac12}\varepsilon_{j+1}\bigg|^2\geq cN\log N,
\end{equation}
where $c>0$ depends only on $C_1$.

\emph{Step 2: the weights.} As in the proof of Theorem \ref{t:size2}(i) there is a number $D\geq8\sqrt d$ such that $K(x,y)$ differs by at most $\frac18|K(z',z)+K(z,z')|$ from $K(z',z)$ if $|x-z'|,|y-z|\leq4\sqrt d\,\sigma$, and from $K(z,z')$ if $|x-z|,|y-z'|\leq4\sqrt d\,\sigma$, where $z'$ is the point in \eqref{e:symnd} for $z$ and $\rho=D\sigma$. With these points we choose $P^+$ and $P^-$ as above, and we consider the corresponding tree with $\Lambda=2^{d\ell-1}$ and $N$ generations. The constants $c,C$ do not depend on $\ell$ and $N$, the constants $c_\ell,C_\ell$ do not depend on $N$. We call the cubes of generation $N$ final cubes, and $F$ is their union. For two final cubes $Q\neq Q'$ let $K_{Q,Q'}$ be the average of $K$ over $Q\times Q'$. For a cube $P$ of generation $k<N$ let $\bar\kappa_P$ be the average of the numbers $\frac12(K_{Q,Q'}+K_{Q',Q})$ over all final cubes $Q\subseteq P^+$, $Q'\subseteq P^-$. If $\sigma$ is the side length of $P^+$, then
\begin{equation}
\label{e:kbar}
c\sigma^{-d}\leq|\bar\kappa_P|\leq C\sigma^{-d},\qquad|K_{Q,Q'}|+|K_{Q',Q}|\leq C\sigma^{-d},
\end{equation}
and we put $\zeta_P:=\overline{\bar\kappa_P}/|\bar\kappa_P|$.

For each cube $P$ of generation less than $N$ let $\tau_P\in\{-1,1\}$. We put $P^{(1)}:=P^+$, $P^{(-1)}:=P^-$ if $\tau_P=1$, and $P^{(1)}:=P^-$, $P^{(-1)}:=P^+$ if $\tau_P=-1$. Then every $\varepsilon\in\{-1,1\}^N$ defines cubes $P_0\supseteq P_1(\varepsilon)\supseteq\cdots\supseteq P_N(\varepsilon)$ by $P_{j+1}(\varepsilon):=P_j(\varepsilon)^{(\varepsilon_{j+1})}$. Let $s:=1-\frac1N$. We define two densities $v,w>0$ on $P_0$, which are constant on the sets $E_P$, by
\begin{equation*}
v(P_j(\varepsilon)):=\Big(\frac s2\Big)^j,\qquad w(P_j(\varepsilon)):=\Big(\frac s2\Big)^j\lambda_j(\varepsilon),\qquad0\leq j\leq N,
\end{equation*}
where $v(A):=\int_Av\,\mathrm{d}x$. This is consistent, and $v(E_P)=\frac1Nv(P)$, $w(E_P)=\frac1Nw(P)$ if $P$ is not final. The averages of $v$ and $w$ over $P_j(\varepsilon)$ are $v_j:=(s\Lambda)^j$ and $v_j\lambda_j$. Let
\begin{equation*}
\delta_j:=N^{\frac12}v_j^{-1}\lambda_j^{-\frac12},\qquad b:=\sum_{i=0}^{j-1}\varepsilon_{i+1}\zeta_{P_i(\varepsilon)}\delta_i(\varepsilon)\quad\text{on }E_{P_j(\varepsilon)},
\end{equation*}
\begin{equation*}
W:=\big(U^*\operatorname{diag}(v^{-1},w)U\big)^{\frac12},\qquad U:=\begin{pmatrix}1&0\\-b&1\end{pmatrix},\qquad f:=\one_Fv\begin{pmatrix}1\\b\end{pmatrix}.
\end{equation*}
On $\mathbf{R}^d\setminus P_0$ the weight has the value that it has on $E_{P_0}$. We have $\delta_{j+1}\leq4\Lambda^{-1}\delta_j$ for $N\geq2$, since $s\geq\frac12$ and $\lambda_{j+1}\geq\frac34\lambda_j$.

\emph{Step 3: the weight constant.} As in the proof of Theorem \ref{t:size2}(ii),
\begin{equation}
\label{e:trlog}
\operatorname{tr}\big(W(x)^2W(y)^{-2}\big)=\frac{v(y)}{v(x)}+\frac{w(x)}{w(y)}+w(x)v(y)|b(x)-b(y)|^2.
\end{equation}
Let $P=P_j(\varepsilon)$. The sets $E_Q$ of the cubes $Q\subseteq P$ of generation $j+i$ have together at most the measure $\Lambda^{-i}|P|$, and there $v^{-1}\leq2Nv_{j+i}^{-1}$ and $w^{-1}\leq2N(v_{j+i}\lambda_{j+i})^{-1}$. As $v_{j+i}\geq v_j$ and $v_{j+i}\lambda_{j+i}\geq v_j\lambda_j$ for large $\ell$, the averages of $v^{-1}$ and $w^{-1}$ over $P$ are at most $CNv_j^{-1}$ and $CN(v_j\lambda_j)^{-1}$. Moreover, $|b(x)-b(y)|\leq C\delta_j$ for $x,y\in P$, and $v_j^2\lambda_j\delta_j^2=N$. Hence the average of \eqref{e:trlog} over $P\times P$ is at most $CN$. For $x\in E_Q$, $y\in E_{Q'}$ with $Q,Q'\in\{P,P^+,P^-\}$ each term in \eqref{e:trlog} is at most $C_\ell N$, because on these sets $v$ is between $\frac1Nv_j$ and $C_\ell v_j$, and $w$ is between $\frac1{2N}v_j\lambda_j$ and $C_\ell v_j\lambda_j$. For $p=2$ the condition of Lemma \ref{l:cubes} concerns the average of $\|W(x)W(y)^{-1}\|^2$, and this is at most \eqref{e:trlog}. So $[W]_{2,(1,\infty)}\leq C_\ell N^{\frac12}$.

\emph{Step 4: the norms.} Since $U(1,b)^{\mathsf T}=(1,0)^{\mathsf T}$, we have $|Wf|^2=v\one_F$ and $\|f\|_{L^2_W}\leq1$. The second component of $U\widetilde Tf$ is $T(\one_Fbv)-bT(\one_Fv)$. For a final cube $Q$ the function $b$ is constant on $Q$, so for $x\in Q$ this is $-\int_{F\setminus Q}(b(x)-b(y))K(x,y)v(y)\,\mathrm{d}y$. The functions $v,w,b$ are constant on the final cubes; we denote their values by $v_Q,w_Q,b_Q$. By the Cauchy--Schwarz inequality on each $Q$,
\begin{equation}
\label{e:logH}
\|\widetilde Tf\|_{L^2_W}^2\geq\sum_\varepsilon w(P_N(\varepsilon))|H(\varepsilon)|^2,\qquad H(\varepsilon):=\sum_{\varepsilon'\neq\varepsilon}(b_Q-b_{Q'})K_{Q,Q'}v(Q'),
\end{equation}
where $Q:=P_N(\varepsilon)$, $Q':=P_N(\varepsilon')$. Here $w(P_N(\varepsilon))=s^N\mathbf{P}(\{\varepsilon\})$ does not depend on the numbers $\tau_P$. We now let these numbers be independent random signs with the values $\pm1$ with probability $\frac12$, and denote the expectation by $\mathbf{E}$. By \eqref{e:logH} and Jensen's inequality
\begin{equation}
\label{e:logE}
\mathbf{E}\|\widetilde Tf\|_{L^2_W}^2\geq s^N\sum_\varepsilon\mathbf{P}(\{\varepsilon\})|\mathbf{E}H(\varepsilon)|^2.
\end{equation}

\emph{Step 5: the expectation of $H$.} Fix $\varepsilon$, and let $\varepsilon'$ be such that $\varepsilon'_i=\varepsilon_i$ for $i\leq j$ and $\varepsilon'_{j+1}=-\varepsilon_{j+1}$. Then
\begin{equation*}
b_Q-b_{Q'}=2\varepsilon_{j+1}\zeta_{P_j(\varepsilon)}\delta_j(\varepsilon)+\sum_{i=j+1}^{N-1}\varepsilon_{i+1}\zeta_{P_i(\varepsilon)}\delta_i(\varepsilon)-\sum_{i=j+1}^{N-1}\varepsilon'_{i+1}\zeta_{P_i(\varepsilon')}\delta_i(\varepsilon').
\end{equation*}
The cube $P_j(\varepsilon)$ is uniformly distributed among the cubes of generation $j$. Given this cube $P$, the pair $(P_{j+1}(\varepsilon),P_{j+1}(\varepsilon'))$ is $(P^+,P^-)$ or $(P^-,P^+)$ with probability $\frac12$ each, and given this pair, the sequences of the smaller cubes are independent and uniformly distributed. So the joint distribution of all cubes $P_i(\varepsilon)$ and $P_i(\varepsilon')$ depends only on $j$, not on $\varepsilon$ and $\varepsilon'$. This has three consequences.
\begin{itemize}
\item We have $\mathbf{E}(\zeta_{P_j(\varepsilon)}K_{Q,Q'})=\mathbf{E}|\bar\kappa_{P_j(\varepsilon)}|=:\kappa_j$.
\item For $i>j$ the number $\kappa_{i,j}:=\mathbf{E}(\zeta_{P_i(\varepsilon)}K_{Q,Q'})$ depends only on $i$ and $j$.
\item For $i>j$ the number $\mathbf{E}(\zeta_{P_i(\varepsilon')}K_{Q,Q'})$ depends only on $i$ and $j$. If we multiply it by $\varepsilon'_{i+1}\delta_i(\varepsilon')$ and sum over all $\varepsilon'$ of this kind, we get $0$, because $\delta_i(\varepsilon')$ depends only on $\varepsilon'_1,\ldots,\varepsilon'_i$.
\end{itemize}
There are $2^{N-j-1}$ sequences $\varepsilon'$ of this kind, and $v(Q')=(\frac s2)^N$. Hence with $m_j:=\frac12s^N2^{-j}$
\begin{equation*}
\mathbf{E}H(\varepsilon)=\sum_{j=0}^{N-1}\varepsilon_{j+1}\delta_j(\varepsilon)\Big(2m_j\kappa_j+\sum_{i=0}^{j-1}m_i\kappa_{j,i}\Big).
\end{equation*}
The side length $\sigma_j$ of the cubes of generation $j+1$ satisfies $\sigma_j^d=2^{-d\ell}(2\Lambda)^{-j}$, so $m_j\sigma_j^{-d}=\frac12s^{N-j}2^{d\ell}v_j$, where $\frac14\leq s^{N-j}\leq1$. By \eqref{e:kbar} we have $\kappa_j\geq c\sigma_j^{-d}$ and $|\kappa_{j,i}|\leq C\sigma_i^{-d}$, and $v_i\leq(2\Lambda^{-1})^{j-i}v_j$ for $i\leq j$. Therefore the number in brackets is $2^{d\ell}v_j$ times a number whose absolute value is at most $C$ and whose real part $\theta_j$ is at least $c-C\Lambda^{-1}$. We fix $\ell$ so large that this is at least $\frac c2$. As $v_j\delta_j=N^{\frac12}\lambda_j^{-\frac12}$, we obtain
\begin{equation*}
\operatorname{Re}\mathbf{E}H(\varepsilon)=2^{d\ell}N^{\frac12}\sum_{j=0}^{N-1}\theta_j\lambda_j(\varepsilon)^{-\frac12}\varepsilon_{j+1},
\end{equation*}
where the numbers $\theta_j\in[C^{-1},C]$ do not depend on $\varepsilon$. By \eqref{e:logE} and \eqref{e:DPsum}, $\mathbf{E}\|\widetilde Tf\|_{L^2_W}^2\geq cN^2\log N$ for large $N$. So for some choice of the numbers $\tau_P$ we have $\|\widetilde Tf\|_{L^2_W}\geq cN(\log N)^{\frac12}\|f\|_{L^2_W}$. For given $t$ we let $N$ be the integer part of $C_\ell^{-2}t^2$, and the theorem follows.
\end{proof}

\begin{proof}[Proof of Theorem \ref{t:loglog}]
The adjoint $T^*$ is also non-degenerate, $\widetilde{T^*}$ on $L^{p'}_{W^{-1}}$ has the same norm as $\widetilde T$ on $L^p_W$, and $[W^{-1}]_{p',(1,\infty)}\leq C[W]_{p,(1,\infty)}$. So we may assume that $1<p<2$. For this reduction we use that the weights constructed below take only finitely many values. So $L^p_W=L^p$ with equivalent norms, bounded functions with compact support are dense, and a lower bound for the norm of the operator gives a function $f$ as in the theorem, with $\frac c2$ in place of $c$. Let $q:=p'-1$. Then $q>1$, $q(p-1)=1$ and $pq=p'$.

\emph{Step 1: the cubes.} We use $D$, $P^+$, $P^-$ and $\kappa_P=K(z_P',z_P)$ from Subsection \ref{ss:nondeg}, so that $|K(x,y)-\kappa_P|\leq\frac14|\kappa_P|$ for $x\in P^-$, $y\in P^+$. Let $\Lambda:=2^{d\ell}$. The constants $c,C$ depend only on $d,p,T$, and $C_\ell$ also on $\ell$. If $\sigma$ is the side length of $P^\pm$, then $\sigma^{-d}=\Lambda|P|^{-1}$, $c\sigma^{-d}\leq|\kappa_P|\leq C\sigma^{-d}$, and $|K(x,y)|\leq C\sigma^{-d}$ if one of the points $x,y$ is in $P^+$ and the other one in $P^-$.

Let $A$ be a large constant and $N_J:=\lfloor t^p/16\rfloor$, $N_j:=\lceil N_{j+1}^{1/q}\rceil$, where $J$ is chosen such that $N_1$ is between $A$ and a constant that depends only on $A$ and $q$. Since $q>1$, we have $J\geq c\log\log t$ for large $t$. Moreover,
\begin{equation}
\label{e:llN}
(N_j-1)^q\leq N_{j+1}\leq N_j^q .
\end{equation}
Let $n_j:=N_j-1$, $m_1:=0$, $m_{j+1}:=\lceil C_2\log N_j\rceil\leq N_{j+1}$ with a constant $C_2$ that depends only on $q$, $\theta_1:=\frac12$ and $\theta_j:=1-\frac1{N_j}-4N_jt^{-p}\geq\frac12$ for $j\geq2$. The products over $j$ of the numbers $\theta_j$, $j\geq2$, and of $\frac{n_j}{N_j}$ are at least $c$.

We define a tree of cubes. Every cube that is not final contains $P^+$ as a cube of the next generation, and some of them also contain a second cube $B_P\subseteq P^-$ of the next generation. The cubes are arranged in \emph{blocks} of the levels $1,\ldots,J$. A block of level $j$ starts with a cube $Q$ and consists of $Q=Q_1\supsetneq Q_2\supsetneq\cdots\supsetneq Q_{m_j+n_j}$, $Q_{i+1}=Q_i^+$. The cubes $B_{Q_i}$ exist for $i>m_j$ only. They are dyadic cubes with
\begin{equation}
\label{e:llB}
2^{-d}\Lambda^{-1}N_j^{-\frac1p}|P|\leq|B_P|\leq\Lambda^{-1}N_j^{-\frac1p}|P|,\qquad P=Q_i .
\end{equation}
If $j<J$, then $B_P$ is the first cube of a block of level $j+1$; if $j=J$, then $B_P$ is final. The cube $Q_{m_j+n_j}^+$ is the first cube of a block of level $1$. We begin with the unit cube $P_0$ and level $1$, and all cubes of generation $G:=\lfloor c_1t^{p'}\rfloor$ are final, with a small constant $c_1$ depending on $p$. Let $F$ be the union of all final cubes, and let $E_P$ be $P$ without its cubes of the next generation, and $E_P:=P$ if $P$ is final. If $P$ is in a block, we write $w^0_P$ for the number $w(Q)$ of its first cube.

\emph{Step 2: the weights.} Let $v,w>0$ be constant on the sets $E_P$, with $v(P_0)=w(P_0)=1$ and, for $P$ not final and in a block of level $j$,
\begin{equation*}
v(E_P)=t^{-p'}v(P),\quad w(E_P)=t^{-p}w_P^0,\quad v(B_P)=N_j^{-q}v(P),\quad w(B_P)=\theta_jN_j^{-1}w_P^0,
\end{equation*}
where $P^+$ gets the remaining mass. This is possible: $v(P^+)\geq\frac12v(P)$, and as $m_j+n_j\leq2N_j$ we have
\begin{equation}
\label{e:llw}
w(P^+)\geq w_P^0\Big(1-\theta_j-2N_jt^{-p}\Big)\geq\tfrac1{N_j}w_P^0\geq w(B_P)\ (j\geq2),\qquad w(P^+)\geq\tfrac14w_P^0\geq w(B_P)\ (j=1).
\end{equation}
In particular $w(P)\leq3w(P^+)$. For the $P$ for which $B_P$ exists let $\zeta_P:=\overline{\kappa_P}/|\kappa_P|$ and
\begin{equation*}
\delta_P:=t|P|v(P)^{-\frac1{p'}}w(B_P)^{-\frac1p},\qquad u_P:=\frac{v(P)}{|P|}\delta_P=t\Big(\frac{v(P)}{w(B_P)}\Big)^{\frac1p},\qquad b:=\sum_P\zeta_P\delta_P\one_{B_P},
\end{equation*}
\begin{equation*}
W:=\big(U^*\operatorname{diag}(v^{-\frac2{p'}},w^{\frac2p})U\big)^{\frac12},\qquad U:=\begin{pmatrix}1&0\\-b&1\end{pmatrix},\qquad f:=\one_Fv\begin{pmatrix}1\\b\end{pmatrix},
\end{equation*}
where outside of $P_0$ the weight has the value from $E_{P_0}$. We have
\begin{equation}
\label{e:llW}
\|W(x)W(y)^{-1}\|\leq\Big(\frac{v(y)}{v(x)}\Big)^{\frac1{p'}}+\Big(\frac{w(x)}{w(y)}\Big)^{\frac1p}+w(x)^{\frac1p}v(y)^{\frac1{p'}}|b(x)-b(y)|.
\end{equation}

\emph{Step 3: the weight constant.} Let $\lambda(P):=|P|^pv(P)^{1-p}$ and $\lambda'(P):=|P|^{p'}w(P)^{1-p'}$. By \eqref{e:llB}, \eqref{e:llw} and $q(p-1)=1$, $\frac{p'}p=q$,
\begin{equation*}
\lambda(P^+)+\lambda(B_P)\leq C\Lambda^{-p}\lambda(P),\qquad\lambda'(P^+)+\lambda'(B_P)\leq C\Lambda^{-p'}\lambda'(P);
\end{equation*}
for the last term note that $w(P)\leq w_P^0\leq2N_jw(B_P)$. We take $\ell$ so large that these factors are at most $2^{-p'}$. As $p'(p-1)=p$ and $p(p'-1)=p'$, summing over the generations in $P$ we get
\begin{equation}
\label{e:llA}
\int_Pv^{1-p}\,\mathrm{d}x\leq Ct^p\lambda(P),\qquad\int_Pw^{1-p'}\,\mathrm{d}x\leq Ct^{p'}\lambda'(P).
\end{equation}
Let $c_P$ be the value of $b$ on $E_P$. We have $\delta_P^pw(B_P)=t^p\lambda(P)$ and $\delta_P^{p'}v(B_P)=t^{p'}|P|^{p'}(\theta_jw_P^0)^{1-p'}\leq Ct^{p'}\lambda'(P)$. The sets $B_{P'}$ for the cubes $P'$ of one generation are disjoint. So the triangle inequality for the sum over the generations gives
\begin{equation}
\label{e:llO}
\int_P|b-c_P|^pw\,\mathrm{d}x\leq Ct^p\lambda(P),\qquad\int_P|b-c_P|^{p'}v\,\mathrm{d}x\leq Ct^{p'}\lambda'(P).
\end{equation}
By \eqref{e:llA}, \eqref{e:llO} and $\lambda(P)^{\frac1p}v(P)^{\frac1{p'}}=\lambda'(P)^{\frac1{p'}}w(P)^{\frac1p}=|P|$ the average of \eqref{e:llW} over $P$, that is, with the exponent $p'$ in $y$ and then $p$ in $x$, is at most $Ct$ for all cubes $P$ of the tree.

Let now $Q\subseteq P_0$ be an arbitrary cube and $P$ the smallest cube of the tree that contains $Q$. If the side length of $Q$ is at least $2^{-\ell-2}$ times the one of $P$, we compare with $P$. Otherwise $Q$ intersects at most one of $P^+$, $B_P$. If $Q$ intersects $P^+$, then $Q\subseteq E_P\cup E_{P^+}$ as in the proof of Lemma \ref{l:cubes}. There $b$ is constant, the quotient of two values of $v$ is at most $C_\ell t^{p'}$, and the one of two values of $w$ at most $C_\ell t^p$, because the first cube of the next block has at least the mass $N_j^{-1}w_P^0$. So \eqref{e:llW} is at most $C_\ell t$ on $Q$. Let $Q$ intersect $B:=B_P$, let $j$ be the level of $P$, $s:=N_j^{-1}\geq t^{-p}$ and $\varrho:=|Q|/|P|$.

\emph{Case 1: the side length of $Q$ is at least a quarter of the one of $B$.} So $\varrho\geq c_\ell s^{\frac1p}$. Outside of $B$ we have on $Q$ the constant values of $E_P$. Hence, by \eqref{e:llA} for $B$,
\begin{gather*}
v(Q)\leq v(P)\big(s^q+C\varrho t^{-p'}\big),\qquad w(Q)\leq w_P^0\big(s+C\varrho t^{-p}\big),\\
\int_Qv^{1-p}\,\mathrm{d}x\leq Ct^p\lambda(B)+Ct^p\varrho|P|^pv(P)^{1-p},\qquad\int_Qw^{1-p'}\,\mathrm{d}x\leq Ct^{p'}\lambda'(B)+Ct^{p'}\varrho|P|^{p'}(w_P^0)^{1-p'}.
\end{gather*}
Here $\lambda(B)\leq C|P|^pv(P)^{1-p}$ and $\lambda'(B)\leq C|P|^{p'}s^{q}(sw_P^0)^{1-p'}=C|P|^{p'}(w_P^0)^{1-p'}$; more precisely, $\lambda(B)^{\frac1p}=|B|v(B)^{-\frac1{p'}}$ and $\lambda'(B)^{\frac1{p'}}=|B|w(B)^{-\frac1p}$. The product of the averages for the first term in \eqref{e:llW} is at most $C$ times the sum of
\begin{equation*}
t\frac{|B|}{|Q|},\qquad t\frac{|B|}{|Q|}\Big(\frac{\varrho t^{-p'}}{s^q}\Big)^{\frac1{p'}},\qquad t\Big(\frac{s^q}\varrho\Big)^{\frac1{p'}},\qquad t\big(t^{-p'}\big)^{\frac1{p'}},
\end{equation*}
and this is at most $C_\ell t$, because $s^q\geq t^{-p'}$ and $s^{q}\leq s^{\frac1p}$. For the second term we get in the same way
\begin{equation*}
t\frac{|B|}{|Q|},\qquad t\frac{|B|}{|Q|}\Big(\frac{\varrho t^{-p}}s\Big)^{\frac1p},\qquad t\Big(\frac s\varrho\Big)^{\frac1p},\qquad t\big(t^{-p}\big)^{\frac1p},
\end{equation*}
with the same conclusion. For the third term we insert $c_P$ and use $\int_Q|b-c_P|^pw\leq Ct^p\lambda(P)$ and
\begin{equation*}
\int_Q|b-c_P|^{p'}v\,\mathrm{d}x\leq C\delta_P^{p'}v(B)+Ct^{p'}\lambda'(B)\leq Ct^{p'}|P|^{p'}(w_P^0)^{1-p'}.
\end{equation*}
So this term is at most $Ct\varrho^{-1}\big((s^q+\varrho t^{-p'})^{\frac1{p'}}+(s+\varrho t^{-p})^{\frac1p}\big)$. As $\frac q{p'}=\frac1p$, the terms with $s$ are at most $C_\ell t$, and the others are at most $C\varrho^{-\frac1p}+C\varrho^{-\frac1{p'}}\leq C_\ell t$.

\emph{Case 2: the side length of $Q$ is smaller than a quarter of the one of $B$.} Then $Q\subseteq E_P\cup E_B$. With $\frac{|B|}{|P|}\geq c_\ell s^{\frac1p}$ and $s\geq t^{-p}$ one checks that the quotients of the values of $v$ on these two sets are at most $C_\ell t^{p'}$, those of $w$ at most $C_\ell t^p$, and that $w(x)^{\frac1p}v(y)^{\frac1{p'}}\delta_P\leq C_\ell t$ if one of the points is in $E_P$ and the other one in $E_B$, also if $B$ is final. For instance, if $B$ is final and $x\in B$, $y\in E_P$, the last quantity is at most $C(|P|/|B|)^{\frac1p}\leq C_\ell t^{\frac1p}$. So \eqref{e:llW} is at most $C_\ell t$ on $Q$.

The cubes $Q\not\subseteq P_0$ are treated as in Lemma \ref{l:cubes}. Hence $[W]_{p,(1,\infty)}\leq C_\ell t$.

\emph{Step 4: three facts on the tree.} (a) In every generation $v$ loses at most the part $t^{-p'}$ in the sets $E_P$ and the part $N_J^{-q}\leq Ct^{-p'}$ in final cubes $B_P$. So, if $c_1$ is small, the non-final cubes of each generation $g<G$ have together at least the $v$-mass $\frac12$, and $v(P\cap F)\geq\frac12v(P)$ for all cubes $P$.

(b) Let $Q$ be the first cube of a block of level $1$, and let the \emph{cycle} of $Q$ consist of this block and of all blocks of higher levels that follow without another block of level $1$. The first cubes of the blocks of level $j$ in this cycle have together at most the $v$-mass $v(Q)\prod_{i<j}N_i^{1-q}$, so the sum of $v(P)$ over the cubes of these blocks is at most $2N_j\prod_{i<j}N_i^{1-q}v(Q)\leq2N_1v(Q)$ by \eqref{e:llN}. By (a) the sum of $v(P)$ over all non-final cubes of generation less than $\frac G2$ is at least $\frac G5$. Therefore
\begin{equation}
\label{e:llcount}
\sum_Qv(Q)\geq\frac{cG}{JN_1},
\end{equation}
where $Q$ runs through the first cubes of the blocks of level $1$ with generation less than $\frac G2$.

(c) Let $P'\subsetneq P$ be cubes of the tree, let $B_{P'}$ exist, and let $k$ be the difference of the generations. Then
\begin{equation}
\label{e:llrho}
\frac{v(P)}{|P|}\leq C(2\Lambda^{-1})^{\max(1,\frac k2)}\frac{v(P')}{|P'|},\qquad\text{so}\qquad\sum_{P\supsetneq P'}\frac{v(P)}{|P|}\delta_{P'}\leq C\Lambda^{-1}u_{P'} .
\end{equation}
Indeed, if we pass from a cube $R$ to $R^+$, the quotient $|R|/v(R)$ is multiplied by at most $2\Lambda^{-1}$, and if we pass to $B_R$ by at most $\Lambda^{-1}N_j^q$, where $j$ is the level of $R$. In the second case the block of $B_R$ begins with $m_{j+1}\geq C_2\log N_j$ cubes $R'$ without a cube $B_{R'}$, so at least $m_{j+1}$ further steps of the first kind follow before $P'$ is reached. If $C_2$ is large and $\Lambda\geq16$, these compensate the factor $N_j^q$.

\emph{Step 5: the operator.} Since $U(1,b)^{\mathsf T}=(1,0)^{\mathsf T}$, we have $|Wf|^p=v\one_F$, so $\|f\|_{L^p_W}\leq1$. As in the proof of Theorem \ref{t:log}, $|W\widetilde Tf|\geq w^{\frac1p}|h|$ on the final cubes, where for $x$ in a final cube $R$
\begin{equation*}
h(x)=\int_{F\setminus R}(b(x)-b(y))K(x,y)v(y)\,\mathrm{d}y .
\end{equation*}
The set $F\setminus R$ is the union of the sets $F\cap P^+$ for the $P$ with $x\in B_P$ and of the sets $F\cap B_P$ for the $P$ with $x\in P^+$. Let $\mathcal{B}(x)$ be the set of all $P$ with $x\in B_P$, and $S(x):=\sum_{P\in\mathcal{B}(x)}u_P$. We have $b(x)=\sum_{P\in\mathcal{B}(x)}\zeta_P\delta_P$.

Let $P\in\mathcal{B}(x)$ and $y\in F\cap P^+$. Then $b(x)-b(y)=\zeta_P\delta_P+\sum_{P'\in\mathcal{B}(x),P'\subsetneq P}\zeta_{P'}\delta_{P'}-(b(y)-c_P)$. The real part of the integral of $\zeta_P\delta_PK(x,y)v(y)$ over $F\cap P^+$ is at least $\frac34|\kappa_P|\delta_Pv(F\cap P^+)\geq c\Lambda u_P$. By \eqref{e:llO} for $P^+$ and \eqref{e:llw}
\begin{equation*}
\int_{P^+}|b(y)-c_P||K(x,y)|v(y)\,\mathrm{d}y\leq\frac{C\Lambda}{|P|}\,t|P^+|w(P^+)^{-\frac1p}v(P)^{\frac1p}\leq Cu_P .
\end{equation*}
The terms with $P'$ are estimated by \eqref{e:llrho}: for each $P'$ the sum over $P$ is at most $C\Lambda\cdot\Lambda^{-1}u_{P'}$.

Let $x\in P^+$, and let $B_P$ exist. Then $|b(x)-b(y)|\leq|b(x)-c_P|+|b(y)-c_P|$ for $y\in B_P$. Since $v(B_P)\leq v(P)$ and $|b(x)-c_P|\leq\sum\delta_{P'}$ with the sum over all $P'\in\mathcal{B}(x)$, $P'\subsetneq P$, the first part is again estimated by \eqref{e:llrho}. For the second part we use $\int_{B_P}|b-c_P|^{p'}v\leq Ct^{p'}|P|^{p'}(w_P^0)^{1-p'}$, see Case 1, and get, with the level $j$ of $P$,
\begin{equation*}
\int_{B_P}|b(y)-c_P||K(x,y)|v(y)\,\mathrm{d}y\leq C\Lambda t(w_P^0)^{-\frac1p}v(B_P)^{\frac1p}\leq C\Lambda N_j^{-\frac1p-\frac qp}u_P=C\Lambda N_j^{-q}u_P,
\end{equation*}
because $\frac{1+q}p=\frac{p'}p=q$. In one block the numbers $u_P$ are comparable, so the contribution of a block of level $j$ is at most $C\Lambda N_j^{1-q}u_P$ with any $P$ of this block. Suppose that $x$ belongs to a final cube $B_P$ of level $J$. If the block has a level $j\geq2$, its first cube is a set $B_{P_1}\ni x$, and $u_P\leq Cu_{P_1}$ by \eqref{e:llN}. If it has level $1$ and $x$ is contained in its last cube $P_2$ and in $P_2^+$, then the following block is also of level $1$, and by the choice of $\theta_1$ its numbers $u_P^p$ are at least $\frac32$ times those of the given block, if $A$ is large. The last block of level $1$ in such a sequence contains a $P\in\mathcal{B}(x)$. So the sum of all these contributions is at most $C\Lambda A^{1-q}S(x)$. Altogether
\begin{equation*}
|h(x)|\geq c\Lambda S(x)-C\big(1+\Lambda A^{1-q}\big)S(x)\geq c\Lambda S(x),
\end{equation*}
if we choose first $\ell$ and then $A$ large.

\emph{Step 6: conclusion.} Let $Q$ be the first cube of a block of level $1$ with generation less than $\frac G2$, and let $F_Q$ be the union of the final cubes $B_P$ of level $J$ in the cycle of $Q$. These cubes have a generation less than $G$, since a cycle contains at most $\sum_j2N_j\leq t^p$ generations and $p<p'$. In each block of level $j$ the cubes $B_P$ have the part $\theta_j\frac{n_j}{N_j}$ of the $w$-mass of the first cube, so $w(F_Q)\geq cw(Q)$. The sets $F_Q$ are disjoint. For $x\in F_Q$ the set $\mathcal{B}(x)$ contains one cube $P_j$ of each level $j=1,\ldots,J$ in the cycle of $Q$. We have $u_{P_1}^p\geq ct^pN_1\frac{v(Q)}{w(Q)}$, and
\begin{equation*}
\Big(\frac{u_{P_{j+1}}}{u_{P_j}}\Big)^p=\frac{v(P_{j+1})}{v(B_{P_j})}\cdot\frac{N_{j+1}}{\theta_{j+1}N_j^q}\geq\Big(1-CN_{j+1}^{1-q}-2N_{j+1}t^{-p'}\Big)\Big(1-\frac1{N_j}\Big)^q
\end{equation*}
by \eqref{e:llN}, and the product of these factors is at least $c$. So $S(x)\geq cJt(N_1v(Q)/w(Q))^{\frac1p}$ on $F_Q$, and by \eqref{e:llcount}
\begin{equation*}
\|\widetilde Tf\|_{L^p_W}^p\geq c\sum_Qw(F_Q)J^pt^pN_1\frac{v(Q)}{w(Q)}\geq cJ^pt^pN_1\sum_Qv(Q)\geq cJ^{p-1}t^pG\geq cJ^{p-1}t^{p+p'} .
\end{equation*}
As $p+p'=pp'$, this gives $\|\widetilde Tf\|_{L^p_W}\geq cJ^{\frac1{p'}}t^{p'}\|f\|_{L^p_W}$ with $J\geq c\log\log t$. Since $[W]_{p,(1,\infty)}\leq C_\ell t$, the theorem follows if we replace $t$ by $C_\ell^{-1}t$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{t:multex}]
We write $\mathcal{L}:=\log(e+t)$. For an interval $I$ and a density $r\geq0$ let $r(I):=\int_Ir\,\mathrm{d}x$ and $r_I:=|I|^{-1}r(I)$.

\emph{Step 1: the operator.} Let $h$ and $\psi$ be as in the proof of Theorem \ref{t:size2}(ii), and let $D_Qf:=\sum_{Q'}\langle f\rangle_{Q'}\one_{Q'}-\langle f\rangle_Q\one_Q$ for intervals $Q$, where the sum is over the two halves $Q'$ of $Q$. For $n\in\mathbf{N}$ let $T_n(f_1,\ldots,f_m)$ be the integral with respect to $\frac{\mathrm{d}s}s$ over $s\in[1,2)$ of the averages over $x_0\in[0,2^ns)$ of
\begin{equation}
\label{e:Sform}
\sum_{|i|\leq n}\sum_{|Q|=2^is}\langle f_2\rangle_Q\cdots\langle f_m\rangle_Q\,D_Qf_1,
\end{equation}
where $Q$ runs through the intervals of the standard grid with this length, translated by $x_0$. By the Cauchy--Schwarz inequality the pairing of \eqref{e:Sform} with a function $g$ is at most
\begin{equation*}
\int_{\mathbf{R}}\Big(\sum_Q|D_Qf_1|^2\Big)^{\frac12}\Big(\sum_Q|D_Qg|^2\Big)^{\frac12}\prod_{j=2}^mMf_j\,\mathrm{d}x.
\end{equation*}
So the $T_n$ are uniformly bounded from $L^{p_1}\times\cdots\times L^{p_m}$ to $L^p$ if $1<p_1,\ldots,p_m<\infty$ and $p>1$, and a subsequence converges weakly to an operator $T$. As in the proof of Theorem \ref{t:size2}(ii) its kernel is
\begin{equation*}
K(x,y_1,\ldots,y_m)=\int_0^\infty s^{-m}k\Big(\frac{y_1-x}s,\ldots,\frac{y_m-x}s\Big)\frac{\mathrm{d}s}s,
\end{equation*}
where
\begin{equation*}
k(u):=\int_{\mathbf{R}}h(v)h(v+u_1)\prod_{j=2}^m\one_{[0,1)}(v+u_j)\,\mathrm{d}v.
\end{equation*}
The function $k$ is bounded and Lipschitz continuous, and $k(u)=0$ if $|u_j|\geq1$ for some $j$. Hence $K$ is homogeneous of degree $-m$, and it is at most $C\rho^{-m}$ with Lipschitz constant at most $C\rho^{-m-1}$ where $\max_j|x-y_j|\sim\rho$. So $T$ is an $m$-linear Calder\'{o}n--Zygmund operator. If $u_j\in\{0,u_1\}$ for all $j\geq2$, then $k(u)=\psi(u_1)$. Therefore
\begin{equation*}
K(z',z,\ldots,z)=K(z,z',\ldots,z')=|z-z'|^{-m}\int_0^1\psi(r)r^{m-1}\,\mathrm{d}r.
\end{equation*}
This integral is negative, because $r^{m-1}$ is strictly increasing, $\psi$ is positive on $(0,\frac13)$ and negative on $(\frac13,1)$, and $\int_0^1\psi\,\mathrm{d}r=0$. So $T$ is non-degenerate.

\emph{Step 2: reductions.} By Theorem \ref{t:main}(i) it is enough to prove the estimate for $\vec{q}:=(2,\infty,\ldots,\infty)$, where $q=2$ and $\beta(\vec{q})=2$: we have $2\Gamma(\vec{p},\vec{q})=\beta(\vec{p})$ by \eqref{e:Gamma}. As before it is enough to consider the operators \eqref{e:Sform} for fixed $s,x_0,n$, with constants that do not depend on $s,x_0,n$. They act separately on the intervals of length $2^ns$. Let $R_0$ be one of them, and let $\mathcal{D}$ be the family of its dyadic subintervals that occur in \eqref{e:Sform}. We may assume that $\|f_j\|_{L^\infty_{W_j}}\leq1$ for $j\geq2$. With $\sigma_j:=W_j^{-1}$ we then have $|\langle f_2\rangle_Q\cdots\langle f_m\rangle_Q|\leq\zeta_Q:=\prod_{j=2}^m(\sigma_j)_Q$. So we have to prove
\begin{equation}
\label{e:goalm}
\|\widetilde Sf\|_{L^2(\mathcal{W})}\leq Ct^2\mathcal{L}^4\|f\|_{L^2(V^{-1})},\qquad S:=\sum_{Q\in\mathcal{D}}c_QD_Q,\quad|c_Q|\leq\zeta_Q,
\end{equation}
where $\|f\|_{L^2(\mathcal{W})}^2:=\int_{R_0}\langle\mathcal{W}f,f\rangle\,\mathrm{d}x$, $V:=W_1^{-2}$ and $\mathcal{W}:=zV^{-1}$ with $z:=\prod_{j=2}^m\sigma_j^{-2}$. The definition of the weight constant gives
\begin{equation}
\label{e:trm}
\zeta_Q^2\operatorname{tr}\big(\langle\mathcal{W}\rangle_Q\langle V\rangle_Q\big)\leq Ct^2\qquad\text{for all intervals }Q.
\end{equation}
For $R\in\mathcal{D}$ let $S^R:=\sum_{Q\in\mathcal{D},Q\subseteq R}c_QD_Q$. By \cite[Theorem 4.2]{BCTW}, \eqref{e:goalm} follows if
\begin{equation}
\label{e:testm}
\|\widetilde{S^R}(\one_RVe)\|_{L^2(\mathcal{W})}\leq Ct^2\mathcal{L}^4\|\one_Re\|_{L^2(V)}
\end{equation}
for all $R\in\mathcal{D}$ and all unit vectors $e\in\mathbf{C}^2$, and if the same holds with $V$ and $\mathcal{W}$ exchanged. Indeed, the intervals $Q\supsetneq R$ contribute constant vectors on $R$, which are annihilated by the weighted martingale differences in \cite{BCTW}; compare \cite[Lemma 4.4]{BCTW}. For the second condition there, which concerns functions that are constant on the halves of $R$, we use \eqref{e:testm} for the two halves, and by \eqref{e:trm} the term with $Q=R$ is at most $Ct$ times the norm of the function. For more generations the argument is the same, and the third condition follows from \eqref{e:testm} for $R=R_0$. Since $\mathcal{W}=zV^{-1}$ and $V=z\mathcal{W}^{-1}$, the two cases of \eqref{e:testm} are symmetric, and we only prove \eqref{e:testm}.

\emph{Step 3: coordinates.} From here on the plan of the proof is that of the upper bound in \cite[Section 2]{DoPe}, where there are no factors $\zeta_Q$: coordinates that depend on $e$, stopping intervals, and estimates for the blocks between them. Steps 5 and 8 are needed because of these factors. Fix $R$ and $e$, and choose an orthonormal basis of $\mathbf{C}^2$ whose first vector is $e$. As in the proof of Theorem \ref{t:size2}(ii) we write
\begin{equation*}
V^{-1}=U^*\operatorname{diag}(\sigma^{-1},\sigma_*^{-1})U,\quad\mathcal{W}=U^*\operatorname{diag}(\omega_*,\omega)U,\quad U=\begin{pmatrix}1&0\\-b&1\end{pmatrix},\quad\omega_*\sigma=\omega\sigma_*=z.
\end{equation*}
Then $Ve=\sigma(1,b)^{\mathsf T}$ and $\|\one_Re\|_{L^2(V)}^2=\sigma(R)$, and the square of the left-hand side of \eqref{e:testm} is
\begin{equation}
\label{e:twoparts}
\int_R|S^R\sigma|^2\omega_*\,\mathrm{d}x+\int_R|bS^R\sigma-S^R(b\sigma)|^2\omega\,\mathrm{d}x.
\end{equation}
The trace in \eqref{e:trm} is the average over $x,y\in Q$ of $\omega_*(x)\sigma(y)+\omega(x)\sigma_*(y)+\omega(x)\sigma(y)|b(x)-b(y)|^2$. We put
\begin{equation*}
e_I:=\zeta_I\sigma_I,\qquad\mu_I:=\big(\omega(I)\sigma(I)\big)^{\frac12},\qquad d_I:=\zeta_I(\omega_I\sigma_I)^{\frac12},\qquad\kappa(I):=\frac{\sigma(I)}{e_I^2}=\frac{\omega(I)}{d_I^2}.
\end{equation*}
Then \eqref{e:trm} gives for all $c\in\{b_I^\sigma,b_I^\omega\}$, where $b_I^r:=r(I)^{-1}\int_Ibr\,\mathrm{d}x$,
\begin{equation}
\label{e:oscm}
\omega_*(I)\leq Ct^2\kappa(I),\qquad\int_I|b-c|^2\omega\,\mathrm{d}x\leq Ct^2\frac{\omega(I)}{d_I^2}=Ct^2\kappa(I),\qquad\int_I|b-c|^2\sigma\,\mathrm{d}x\leq Ct^2\frac{\sigma(I)}{d_I^2}.
\end{equation}

\emph{Step 4: stopping intervals.} Let $\mathcal{S}\subseteq\mathcal{D}$ be the following family. It contains $R$, and for $I\in\mathcal{S}$ it contains the maximal $J\in\mathcal{D}$, $J\subsetneq I$, for which $r_J>B_1r_I$ for some $r\in\{\sigma,\omega,\sigma_2,\ldots,\sigma_m\}$, or for which the constant value of $\sum_{J\subsetneq Q\subseteq I}c_QD_Qr$ on $J$ has an absolute value larger than $B_2\zeta_Ir_I$ for some $r\in\{\sigma,\omega\}$. These $J$ are called the children of $I$. Let $E_I$ be $I$ without its children, and let $A_I$ be the sum of $c_QD_Q$ over all $Q\in\mathcal{D}$ with $Q\subseteq I$ that are not contained in a child of $I$. Then $S^R=\sum_{I\in\mathcal{S}}A_I$. The function $A_If$ depends only on the averages of $f$ over the children of $I$ and over the halves of those intervals of the last generation of $\mathcal{D}$ that lie in $E_I$, and it is constant on each of these intervals; let $P_If$ be the function of these averages. If $B_1$ is large, depending on $m$, and $B_2$ is large, depending on $B_1$ and $m$, then
\begin{equation}
\label{e:blockm}
|E_I|\geq\tfrac12|I|,\qquad P_Ir\leq Cr_I,\qquad|A_Ir|\leq C\zeta_Ir_I~~(r\in\{\sigma,\omega\}),\qquad\|A_If\|_{L^2}\leq C\zeta_I\|P_If\|_{L^2(I)}.
\end{equation}
For the first estimate, the children of the first kind have at most the measure $\frac{m+1}{B_1}|I|$. If we replace $r$ on them by its averages, we get a function $\tilde r$ with $P_I\tilde r\leq2B_1r_I$ and $\|P_I\tilde r\|_{L^2(I)}^2\leq2B_1r_I^2|I|$, and as $|c_Q|\leq\zeta_Q\leq B_1^{m-1}\zeta_I$ for the $Q$ that occur here, Doob's inequality shows that the children of the second kind have at most the measure $CB_1^{2m-1}B_2^{-2}|I|$. The other estimates follow from the definition.

For $I\in\mathcal{S}$ let $\rho_I:=\sigma(I)/\sigma(E_I)$ and $\rho_I':=\omega(I)/\omega(E_I)$. Since $\omega_*\sigma\prod_{j\geq2}\sigma_j^2=1$, H\"older's inequality gives $|E_I|^{2m}\leq\omega_*(E_I)\sigma(E_I)\prod_{j\geq2}\sigma_j(I)^2$, and hence $\omega_*(E_I)\geq c\rho_I\kappa(I)$. The sets $E_J$ are disjoint, and so by \eqref{e:oscm}
\begin{equation}
\label{e:carlm}
\sum_{J\in\mathcal{S},J\subseteq I}\rho_J\kappa(J)\leq Ct^2\kappa(I),\qquad I\in\mathcal{S}.
\end{equation}
In particular $1\leq\rho_I\leq Ct^2$. In the same way $\omega\sigma_*\prod_{j\geq2}\sigma_j^2=1$ and $\zeta_I^2\omega_I(\sigma_*)_I\leq Ct^2$ give $1\leq\rho_I'\leq Ct^2$. Therefore $\mathcal{S}$ is the union of at most $C\mathcal{L}^2$ families $\mathcal{S}'$ on which $\rho_I\in[R_1,2R_1)$ and $\rho'_I\in[R_2,2R_2)$ with constants $R_1,R_2\in[1,Ct^2]$. For such a family let $L:=C_0t^2R_1^{-1}$, where $C_0$ is so large that $L\geq1$ and
\begin{equation}
\label{e:Lm}
\sum_{J\in\mathcal{S}',J\subseteq I}\kappa(J)\leq L\kappa(I),\qquad I\in\mathcal{S}'.
\end{equation}
Moreover, since the sets $E_J$ are disjoint, we have for all $I_0\in\mathcal{S}'\cup\{R\}$
\begin{equation}
\label{e:packm}
\sum_{J\in\mathcal{S}',J\subseteq I_0}\sigma(J)\leq2R_1\sigma(I_0),\qquad\sum_{J\in\mathcal{S}',J\subseteq I_0}\mu_J\leq2(R_1R_2)^{\frac12}\mu_{I_0}.
\end{equation}
We often use the following remark. For a finite family $\mathcal{K}$ of dyadic intervals let $\mathcal{K}^{(0)}$ be the family of its maximal elements, $\mathcal{K}^{(1)}$ the family of the maximal elements of $\mathcal{K}\setminus\mathcal{K}^{(0)}$, and so on. If $\lambda>0$ is a function on $\mathcal{K}$ and $\sum_{J\in\mathcal{K},J\subseteq I}\lambda(J)\leq A\lambda(I)$ for all $I\in\mathcal{K}$, then
\begin{equation}
\label{e:layer}
\sum_{J\in\mathcal{K}^{(l)}}\lambda(J)\leq Ae^{-l/A}\sum_{J\in\mathcal{K}^{(0)}}\lambda(J),\qquad l\geq0.
\end{equation}
Indeed, if $b_l$ is the sum of $\lambda$ over $\bigcup_{i\geq l}\mathcal{K}^{(i)}$, then $b_l\leq A(b_l-b_{l+1})$, so $b_l\leq(1-\frac1A)^lb_0$, and $b_0\leq A(b_0-b_1)$.

\emph{Step 5: a sum over nested intervals.} Let $\nu_J\geq0$ be numbers for $J\in\mathcal{S}$, or let $\nu$ be a measure on $R$, and let $\nu(I)$ be the sum of the $\nu_J$ with $J\subseteq I$, or the measure of $I$. We claim that if $\nu(I)\leq Ct^2\kappa(I)$ for all $I\in\mathcal{S}$, then
\begin{equation}
\label{e:nested}
\sum_{J\in\mathcal{S}}\nu_J\Big(\sum_{I\in\mathcal{S},I\supseteq J}e_I\Big)^2\leq Ct^4\mathcal{L}^5\sigma(R),\qquad\text{or}\qquad\int_R\Big(\sum_{I\in\mathcal{S}}e_I\one_I\Big)^2\mathrm{d}\nu\leq Ct^4\mathcal{L}^5\sigma(R).
\end{equation}
By the Cauchy--Schwarz inequality we may restrict the sums over $I$ to one family $\mathcal{S}'$, if we prove the estimate with $\mathcal{L}$ in place of $\mathcal{L}^5$. We put $\mathcal{K}_a:=\{I\in\mathcal{S}':2^a\leq e_I<2^{a+1}\}$ for $a\in\mathbf{Z}$ and expand the square. Then the left-hand side is at most
\begin{equation*}
2\sum_{I\in\mathcal{S}'}\sum_{I'\in\mathcal{S}',I'\subseteq I}e_Ie_{I'}\nu(I')\leq8\sum_{a,a'\in\mathbf{Z}}2^{a+a'}\sum_{I\in\mathcal{K}_a}\sum_{I'\in\mathcal{K}_{a'},I'\subseteq I}\nu(I').
\end{equation*}

Let $a'\leq a$ and $I\in\mathcal{K}_a$, and let $\mathcal{K}$ be the family of all $I'\in\mathcal{K}_{a'}$ with $I'\subseteq I$. The sum of $\nu(I')$ over $\mathcal{K}^{(l)}$ is at most $\nu(I)\leq Ct^2\kappa(I)$, and by \eqref{e:Lm} and \eqref{e:layer} it is also at most $Ct^2L^2e^{-l/L}\kappa(I)$. So the sum over $\mathcal{K}$ is at most $Ct^2L\mathcal{L}\kappa(I)\leq Ct^2L\mathcal{L}2^{-2a}\sigma(I)$. If we multiply by $2^{a+a'}$ and sum over $a'\leq a$, $I\in\mathcal{K}_a$ and $a$, then by \eqref{e:packm} we get at most $Ct^2L\mathcal{L}R_1\sigma(R)\leq Ct^4\mathcal{L}\sigma(R)$.

Let $a'=a+i$ with $i\geq1$. Here we use $\nu(I')\leq Ct^2\kappa(I')\leq Ct^22^{-2a'}\sigma(I')$. By \eqref{e:Lm} the assumption of \eqref{e:layer} holds for $\mathcal{K}_a$, $\lambda=\sigma$ and $A=4L$. Let $X_a$ and $Y_a$ be the sums of $\sigma(J)$ over $J\in\mathcal{K}_{a+i}$ and $J\in\mathcal{K}_a$. By \eqref{e:packm} and \eqref{e:layer}
\begin{equation*}
\sum_{I\in\mathcal{K}_a^{(l)}}\sum_{I'\in\mathcal{K}_{a+i},I'\subseteq I}\sigma(I')\leq\min\big(X_a,\,8R_1Le^{-l/(4L)}Y_a\big).
\end{equation*}
The sum over $l$ is at most $CL\mathcal{L}X_a+CLY_a$; we use the first bound for $l\leq4L\log(8R_1L)$. So the terms with $a'=a+i$ are together at most $Ct^22^{-i}L\mathcal{L}\sum_a(X_a+Y_a)\leq Ct^22^{-i}L\mathcal{L}R_1\sigma(R)$, and the sum over $i$ is at most $Ct^4\mathcal{L}\sigma(R)$. This proves \eqref{e:nested}.

\emph{Step 6: the first part and the centred terms.} By \eqref{e:blockm} we have $|S^R\sigma|\leq C\sum_{I\in\mathcal{S}}e_I\one_I$. Because of \eqref{e:oscm} we can apply \eqref{e:nested} to $\nu=\omega_*\,\mathrm{d}x$, and the first integral in \eqref{e:twoparts} is at most $Ct^4\mathcal{L}^5\sigma(R)$.

For the second integral let $H_I:=bA_I\sigma-A_I(b\sigma)$ and $\gamma_I:=\int_IH_I\omega\,\mathrm{d}x$. With $c=b_I^\sigma$ we have $H_I=(b-c)A_I\sigma-A_I((b-c)\sigma)$. By \eqref{e:blockm} and \eqref{e:oscm} the norm of the first term in $L^2(\omega)$ is at most $Ce_It\kappa(I)^{\frac12}=Ct\sigma(I)^{\frac12}$, and for the second term
\begin{equation*}
\int_I|A_I((b-c)\sigma)|^2\omega\,\mathrm{d}x\leq C\omega_I\zeta_I^2\|P_I((b-c)\sigma)\|_{L^2(I)}^2\leq C\omega_I\zeta_I^2\sigma_I\int_I|b-c|^2\sigma\,\mathrm{d}x\leq Ct^2\sigma(I).
\end{equation*}
Hence $\|H_I\|_{L^2(\omega)}\leq Ct\sigma(I)^{\frac12}$ and $|\gamma_I|\leq Ct\mu_I$. On a child $J$ of $I$ we have $H_I=\alpha_{I,J}b+\beta_{I,J}$ with constants and $|\alpha_{I,J}|\leq Ce_I$. Let $H_I^0:=H_I$ on $E_I$, and on each child of $I$ let $H_I^0$ be the average of $H_I$ with respect to $\omega$. Similarly, for $J\in\mathcal{S}$ let $\Delta_J:=b-b_J^\omega$ on $E_J$ and $\Delta_J:=b_{J'}^\omega-b_J^\omega$ on the children $J'$ of $J$. Then $b-b_J^\omega=\sum_{J'\in\mathcal{S},J'\subseteq J}\Delta_{J'}$ on $J$, and we get
\begin{equation*}
\sum_{I\in\mathcal{S}}H_I=\sum_{I\in\mathcal{S}}\Big(H_I^0-\frac{\gamma_I}{\omega(I)}\one_I\Big)+\sum_{J\in\mathcal{S}}\alpha_J\Delta_J+\sum_{I\in\mathcal{S}}\frac{\gamma_I}{\omega(I)}\one_I,\qquad|\alpha_J|\leq C\sum_{I\in\mathcal{S},I\supsetneq J}e_I.
\end{equation*}
In each of the first two sums the terms are orthogonal in $L^2(\omega)$. The square of the norm of the first sum is at most $Ct^2\sum_{I\in\mathcal{S}}\sigma(I)\leq Ct^4\sigma(R)$, because $\rho_I\leq Ct^2$. For the second sum let $\nu_J:=\|\Delta_J\|_{L^2(\omega)}^2$. Then $\nu(I)=\int_I|b-b_I^\omega|^2\omega\,\mathrm{d}x\leq Ct^2\kappa(I)$ by \eqref{e:oscm}, and by \eqref{e:nested} the square of its norm is at most $Ct^4\mathcal{L}^5\sigma(R)$. It remains to show that
\begin{equation}
\label{e:Gm}
\Big\|\sum_{I\in\mathcal{S}}\frac{|\gamma_I|}{\omega(I)}\one_I\Big\|_{L^2(\omega)}^2\leq Ct^4\mathcal{L}^8\sigma(R).
\end{equation}

\emph{Step 7: the numbers $\gamma_I$.} We extend the argument in \cite[Lemma 6]{DoPe}. Let $I\in\mathcal{S}$, and let $\mathcal{H}$ be a family of pairwise disjoint intervals $H\in\mathcal{S}$, $H\subsetneq I$, with union $H^*$. Let $u:=\sigma/\sigma_I$, $v:=\omega/\omega_I$ and
\begin{equation*}
D(I,\mathcal{H}):=\mu_I-\sum_{H\in\mathcal{H}}\mu_H-\int_{I\setminus H^*}(\omega\sigma)^{\frac12}\,\mathrm{d}x\geq0,
\end{equation*}
and for $H\in\mathcal{H}$ let
\begin{equation*}
\vartheta_H:=b_H^\omega-b_H^\sigma,\qquad m_{I,H}:=\min\Big(\frac{\sigma(H)}{\sigma(I)},\frac{\omega(H)}{\omega(I)}\Big).
\end{equation*}
Let $u',v'$ be the functions that are equal to the averages of $u,v$ on each $H$ and to $u,v$ on $I\setminus H^*$. Then
\begin{equation}
\label{e:hell}
\frac1{|I|}\int_I\big|\sqrt{u'}-\sqrt{v'}\big|^2\,\mathrm{d}x=2-\frac2{|I|}\int_I\sqrt{u'v'}\,\mathrm{d}x=\frac{2D(I,\mathcal{H})}{\mu_I}.
\end{equation}
Let $a$ be a function with $|a|\leq1$ that is constant on each $H$, and let $c:=b_I^\sigma$. We claim that
\begin{equation}
\label{e:onestep}
\bigg|\frac1{|I|}\int_I(b-c)(v-u)a\,\mathrm{d}x\bigg|\leq\frac{Ct}{d_I}\Big(\frac{D(I,\mathcal{H})}{\mu_I}\Big)^{\frac12}+\sum_{H\in\mathcal{H}}m_{I,H}|\vartheta_H|.
\end{equation}
On $H$ we have $\int_H(b-c)v\,\mathrm{d}x=|H|v'(b_H^\omega-c)$ and $\int_H(b-c)u\,\mathrm{d}x=|H|u'(b_H^\sigma-c)$. If $v'\geq u'$ on $H$, the difference is $|H|((v'-u')(b_H^\omega-c)+u'\vartheta_H)$, and otherwise it is $|H|((v'-u')(b_H^\sigma-c)+v'\vartheta_H)$. The terms with $\vartheta_H$ give the sum in \eqref{e:onestep}. In the other terms, and on $I\setminus H^*$, we use $|v'-u'|\leq2\max(u',v')^{\frac12}|\sqrt{v'}-\sqrt{u'}|$, the Cauchy--Schwarz inequality, \eqref{e:hell} and $\frac1{|I|}\int_I(u+v)|b-c|^2\,\mathrm{d}x\leq Ct^2d_I^{-2}$, which is \eqref{e:oscm}. This proves \eqref{e:onestep}.

The operators $A_I$ are symmetric with respect to $\int fg\,\mathrm{d}x$, so
\begin{equation*}
\gamma_I=\omega_I\sigma_I\Big(\int_I(b-c)v\,A_I(u-v)\,\mathrm{d}x+\int_I(b-c)(v-u)\,A_Iv\,\mathrm{d}x\Big).
\end{equation*}
By \eqref{e:blockm} the first integral is at most $C\zeta_I\|P_I((b-c)v)\|_{L^2(I)}\|P_I(u-v)\|_{L^2(I)}$. Here the first norm is at most $C|I|^{\frac12}td_I^{-1}$, and since $\int\sqrt{P_IuP_Iv}\geq\int\sqrt{u'v'}$ and $P_Iu,P_Iv\leq C$, the second one is at most $C|I|^{\frac12}(D(I,\mathcal{H})/\mu_I)^{\frac12}$. For the second integral we use \eqref{e:onestep} with $a=A_Iv/(C\zeta_I)$. As $|I|\omega_I\sigma_I\zeta_I=\mu_Id_I$, we obtain
\begin{equation}
\label{e:gammaone}
|\gamma_I|\leq Ct\mu_I\Big(\frac{D(I,\mathcal{H})}{\mu_I}\Big)^{\frac12}+C\mu_Id_I\sum_{H\in\mathcal{H}}m_{I,H}|\vartheta_H|.
\end{equation}

Let now $\mathcal{S}'$ be one of the families of Step 4. For $G\in\mathcal{S}'$ let $\Theta_G:=D(G,\mathcal{H})$, where $\mathcal{H}$ consists of the maximal $H\in\mathcal{S}'$ with $H\subsetneq G$. For $\mathcal{G}\subseteq\mathcal{S}'$ let $D(\mathcal{G})$ be the sum of $\Theta_G$ over $G\in\mathcal{G}$. If all elements of $\mathcal{G}$ are contained in $I\in\mathcal{S}'$, then $D(\mathcal{G})\leq\mu_I$, since the sum over all $G\subseteq I$ telescopes. We claim that for $I\in\mathcal{S}'$
\begin{equation}
\label{e:gammatwo}
|\gamma_I|\leq Ct\mu_I\sum_{j=0}^\infty2^{-j}\Big(\frac{D(\mathcal{C}_j(I))}{\mu_I}\Big)^{\frac12},\qquad\mathcal{C}_j(I):=\{G\in\mathcal{S}':G\subseteq I,~d_G<2^{j+1}d_I\}.
\end{equation}
Let $\mathcal{H}_0:=\{I\}$, and for $j\geq1$ let $\mathcal{H}_j$ be the family of the maximal $G\in\mathcal{S}'$ with $G\subsetneq I$ and $d_G\geq2^jd_I$. Each element of $\mathcal{H}_{j+1}$ is contained in an element of $\mathcal{H}_j$. We apply \eqref{e:gammaone} with $\mathcal{H}=\mathcal{H}_1$. Then we estimate $\vartheta_H$ for $H\in\mathcal{H}_1$, $H\notin\mathcal{H}_2$, by \eqref{e:onestep} for the interval $H$, with $a=1$ and the elements of $\mathcal{H}_2$ in $H$, and so on. As $m_{I,H}m_{H,H'}\leq m_{I,H'}$, we get
\begin{equation*}
|\gamma_I|\leq C\mu_Id_I\sum_{j\geq0}\sum_{H\in\mathcal{H}_j\setminus\mathcal{H}_{j+1}}m_{I,H}\frac t{d_H}\Big(\frac{D_{H,j}}{\mu_H}\Big)^{\frac12},
\end{equation*}
where $m_{I,I}:=1$ and $D_{H,j}$ is the sum of $\Theta_G$ over the $G\in\mathcal{S}'$ with $G\subseteq H$ that are not contained in an element of $\mathcal{H}_{j+1}$. These $G$ belong to $\mathcal{C}_j(I)$. Since $d_H\geq2^jd_I$, $\sum_{H\in\mathcal{H}_j}m_{I,H}\leq1$ and $m_{I,H}\leq\mu_H/\mu_I$, the Cauchy--Schwarz inequality gives \eqref{e:gammatwo}.

\emph{Step 8: a square sum.} We claim that for all $I_0\in\mathcal{S}'$
\begin{equation}
\label{e:sqm}
\sum_{I\in\mathcal{S}',I\subseteq I_0}\frac{|\gamma_I|^2}{\mu_I}\leq Ct^2L\mathcal{L}^2\mu_{I_0}.
\end{equation}
By \eqref{e:gammatwo} and the Cauchy--Schwarz inequality it is enough to show that for all $j\geq0$
\begin{equation}
\label{e:sqj}
\sum_{I\in\mathcal{S}',I\subseteq I_0}D(\mathcal{C}_j(I))\leq C(j+\mathcal{L})L\mathcal{L}\mu_{I_0}.
\end{equation}
For $a\in\mathbf{Z}$ let now $\mathcal{K}_a$ be the family of all $I\in\mathcal{S}'$ with $I\subseteq I_0$ and $2^a\leq d_I<2^{a+1}$. The left-hand side is at most the sum over all integers $i\geq-j-2$ of
\begin{equation*}
Z_i:=\sum_{a\in\mathbf{Z}}\sum_{I\in\mathcal{K}_a}D\big(\{G\in\mathcal{K}_{a-i}:G\subseteq I\}\big).
\end{equation*}
Let $X_a:=D(\mathcal{K}_{a-i})$ and $Y_a:=\sum_{I\in\mathcal{K}_a}\mu_I$. By \eqref{e:Lm} we have $\sum_{J\in\mathcal{K}_a,J\subseteq I}\omega(J)\leq4L\omega(I)$ for $I\in\mathcal{K}_a$. We apply \eqref{e:layer} below each maximal element of $\mathcal{K}_a$ and use the Cauchy--Schwarz inequality for $\mu_J=(\omega(J)\sigma(J))^{\frac12}$. So the sum of $\mu_I$ over $\mathcal{K}_a^{(l)}$ is at most $2L^{\frac12}e^{-l/(8L)}Y_a$, and the part of $Z_i$ with $I\in\mathcal{K}_a^{(l)}$ is at most $\min(X_a,2L^{\frac12}e^{-l/(8L)}Y_a)$. We use the first bound for $l\leq8L\log(2L^{\frac12}(R_1R_2)^{\frac12})$ and get
\begin{equation*}
Z_i\leq C\sum_{a\in\mathbf{Z}}\Big(L\mathcal{L}X_a+L(R_1R_2)^{-\frac12}Y_a\Big)\leq CL\mathcal{L}\mu_{I_0},
\end{equation*}
because $\sum_aX_a\leq\mu_{I_0}$ and by \eqref{e:packm}. For large $i$ we argue as follows. Let $I\in\mathcal{K}_a$, and let $\mathcal{K}$ be the family of the maximal $G\in\mathcal{K}_{a-i}$ with $G\subseteq I$. By \eqref{e:Lm}
\begin{equation*}
\sum_{G\in\mathcal{K}}\omega(G)=\sum_{G\in\mathcal{K}}d_G^2\kappa(G)\leq4\cdot4^{-i}d_I^2L\kappa(I)=4\cdot4^{-i}L\omega(I),
\end{equation*}
hence $D(\{G\in\mathcal{K}_{a-i}:G\subseteq I\})\leq\sum_{G\in\mathcal{K}}\mu_G\leq2\cdot2^{-i}L^{\frac12}\mu_I$, and $Z_i\leq C2^{-i}L^{\frac12}(R_1R_2)^{\frac12}\mu_{I_0}$ by \eqref{e:packm}. We use this for $2^i\geq(R_1R_2)^{\frac12}$. As there are at most $j+C\mathcal{L}$ other values of $i\geq-j-2$, \eqref{e:sqj} follows.

\emph{Step 9: conclusion.} We know that $|\gamma_I|\leq C_1t\mu_I$. We decompose each family $\mathcal{S}'$ into the families on which $\tau<|\gamma_I|/(C_1t\mu_I)\leq2\tau$ for $\tau=2^{-1},2^{-2},\ldots$, as long as $2\tau\geq t^{-2}$, and one family on which this quotient is at most $t^{-2}$. Together these are at most $C\mathcal{L}^3$ families $\mathcal{S}''$, and by the Cauchy--Schwarz inequality it is enough to prove \eqref{e:Gm} for the sum over one of them, with $\mathcal{L}^2$ in place of $\mathcal{L}^8$. The square of the norm is at most
\begin{equation*}
2\sum_{I\in\mathcal{S}''}\frac{|\gamma_I|}{\omega(I)}\sum_{J\in\mathcal{S}'',J\subseteq I}|\gamma_J|.
\end{equation*}
For a family of the first kind $|\gamma_I|\leq Ct\tau\mu_I$, and $|\gamma_J|\leq C(t\tau)^{-1}|\gamma_J|^2\mu_J^{-1}$, so by \eqref{e:sqm} the inner sum is at most $Ct\tau^{-1}L\mathcal{L}^2\mu_I$. For the last family $|\gamma_I|\leq Ct^{-1}\mu_I$, and by \eqref{e:packm} the inner sum is at most $Ct^{-1}(R_1R_2)^{\frac12}\mu_I\leq Ct\mu_I$. As $\mu_I^2/\omega(I)=\sigma(I)$, the whole expression is by \eqref{e:packm} at most
\begin{equation*}
Ct^2L\mathcal{L}^2\sum_{I\in\mathcal{S}'}\sigma(I)\leq Ct^2LR_1\mathcal{L}^2\sigma(R)\leq Ct^4\mathcal{L}^2\sigma(R).
\end{equation*}
This proves \eqref{e:Gm}, hence \eqref{e:testm}, and the theorem.
\end{proof}

\subsection{Proof of Theorem \ref{thmdich}}
Let $c$ be the maximum of the numbers $\frac{p_j'}{p_j}=p_j'-1$ with $n_j\geq2$, or $c:=0$ if there are no such indices, and let $\gamma(\vec{p})=\max(\max(1,p)+c,p_1',\ldots,p_m')\geq\gamma_0$ be the number in Theorem \ref{t:czo}. By part (i) of that theorem the estimate with the power $\gamma(\vec{p})$ holds for all operators under consideration, and by part (ii) and its proof there is one for which no smaller power is possible, also if the estimate is only assumed for bounded functions with compact support. So \eqref{e:dich} holds for all these operators if and only if $\gamma(\vec{p})=\gamma_0$. If $n_1=\cdots=n_m=1$, then $c=0$. Since $p_j'\geq1$, this gives $\gamma(\vec{p})=\gamma_0$, and (i) follows.

In general we have $c=0$ if and only if $p_j=\infty$ for all $j$ with $n_j\geq2$, and then $\gamma(\vec{p})=\gamma_0$ as before. Let $c>0$. If $p\leq1$, then $1+c=p_i'$ for an index $i$, and hence $\gamma(\vec{p})=\gamma_0$. If $p>1$, then $\gamma(\vec{p})=\gamma_0$ means that $p+c\leq p_i'$ for some $i$. This implies $p_i'-1>c$ and hence $n_i=1$, so it is the third condition in (ii). Conversely the third condition implies $\gamma(\vec{p})=\gamma_0$. This proves (ii). If $n_j\geq2$ for all $j$, then the second condition would imply $p=\infty$, and the third one is void. This gives the statement about all operators. By Theorem \ref{t:nondeg} the same is true for each single non-degenerate operator under the assumption in (iii), and for $p\leq1$ the estimate \eqref{e:dich} always holds. This gives (iii) and the last statement.\qed

\subsection{Remarks on extrapolated bounds}
\label{ss:remarks}
Theorem \ref{t:main} gives the best power for extrapolation as a general principle. One may ask when the extrapolated bound is also the best one for the operator with which one started. The results of this section answer this question for the two basic examples.

\begin{remark}
For $s=\infty$ and $\vec{q}=(\infty,\ldots,\infty)$ we have $q\geq p$, and $\Gamma(\vec{p},\vec{q})$ is the maximum of the numbers $\frac{t_j}{r_j}$. This is the sharp power in Theorem \ref{t:max}(i). In this sense, the maximal operator is extremal for extrapolation from the trivial estimate in $L^\infty$, where the power is $1$. For $m=1$ and scalar weights this is observed in \cite[Section 2]{Nie1}.
\end{remark}

\begin{remark}
\label{r:never}
For singular integrals the situation is different. Let $m=1$, $n_1\geq2$, and let $p,q\in(1,\infty)$ with $p\neq q$. If one starts with the sharp power $q+\frac{q'}q$ at $q$, then Theorem \ref{t:main} gives the power
\begin{equation*}
\bigg(q+\frac{q'}q\bigg)\max\bigg(\frac pq,\frac{p'}{q'}\bigg)
\end{equation*}
at $p$, and this is strictly larger than the sharp power $p+\frac{p'}p$. Indeed, for $p>q$ the difference is
\begin{equation*}
p+\frac{pq'}{q^2}-p-\frac{p'}p=\frac p{q(q-1)}-\frac1{p-1}>0,
\end{equation*}
because $p(p-1)>q(q-1)$, and the case $p<q$ follows by exchanging $p,q$ with $p',q'$. Hence for matrix weights there is no exponent from which the sharp bounds for the Hilbert transform follow by extrapolation. For scalar weights the exponent $q=2$ has this property. For the extrapolation theorem of \cite{BCU} and the starting exponent $q=2$ this was observed in \cite{JQWX}.
\end{remark}

\section{Further facts about matrix weights}\label{sec:prelim}
From now on we consider directional spaces, and $\vec q$ no longer denotes a second tuple of exponents. In this section let $t_1,\dots,t_m\in[1,\infty)$ and $q\in(0,\infty)$, and let $\vec W$ be a tuple of matrix weights with
\begin{equation}\label{class}
 [\vec W]:=\sup_Q\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Q\Norm{W_j(x)W_j(y)^{-1}}^{t_j}\ud y\Big)^{q/t_j}\ud x\Big)^{1/q}<\infty .
\end{equation}
For $\frac1{t_j}=\frac1{r_j}-\frac1{p_j}$ and $\frac1q=\frac1p-\frac1s$ this is the constant $[\vec W]_{\vec p,(\vec r,s)}$, and for $\frac1q=\frac1{p^*}-\frac1s$ it is the constant in \eqref{offclass}. If $t_j=\infty$ or $q=\infty$, then we use the same definition with essential suprema, but the results of this section do not apply to these cases. Constants $c,C$ depend only on $d,m,n_j$, the exponents and an upper bound for $[\vec W]$. If this is the case for a constant or an exponent, then we say that it \emph{depends only on the data}. We write $A\eqsim B$ if $cA\le B\le CA$. For $1<b<\infty$ a scalar weight $v$ is in the Muckenhoupt class $A_b$ \emph{in the usual normalisation} if
\[
 \sup_Q\Big(\avint_Qv\Big)\Big(\avint_Qv^{-1/(b-1)}\Big)^{b-1}<\infty .
\]

Let $A_{j,Q}$ be the reducing operator of $W_j^{-1}$ with the exponent $t_j$, as in \eqref{e:Aj}, and let
\[
 X_{j,Q}:=\Norm{W_jA_{j,Q}},\qquad Z_{j,Q}:=\Norm{A_{j,Q}^{-1}W_j^{-1}},\qquad\text{so that}\quad X_{j,Q}Z_{j,Q}\ge1 .
\]
By \eqref{e:Aj} with $B=W_j(x)$ and with $B=A_{j,Q}^{-1}$ we have
\begin{equation}\label{XZ}
 \avint_Q\prod_jX_{j,Q}^q\le C,\qquad\avint_QZ_{j,Q}^{t_j}\le C .
\end{equation}
The product $\prod_jX_{j,Q}$ is the factor $\psi_Q$ in \eqref{e:psi}. Define $q_j>0$ and $a>0$ by
\[
 \frac1{q_j}:=\frac1q+\sum_{l\ne j}\frac1{t_l},\qquad\frac1a:=\sum_{j=1}^m\frac1{t_j} .
\]

\begin{lemma}\label{basic}
Let $Q$ be a cube, and let $B\ne0$ be an $n_j\times n_j$ matrix.
\begin{enumerate}[label=(\roman*)]
\item On $Q$ we have, with $A=A_{j,Q}$, $X=X_{j,Q}$, $Z=Z_{j,Q}$,
\[
 Z^{-1}\Norm{A^{-1}B}\le\Norm{W_jB}\le X\Norm{A^{-1}B},\qquad Z^{-1}\Norm{BA}^{-1}\le\Norm{BW_j^{-1}}^{-1}\le X\Norm{BA}^{-1}.
\]
\item $\avint_QX_{j,Q}^{q_j}\le C$, and $(\avint_Q\Norm{W_jB}^{q_j})^{1/q_j}\eqsim\Norm{A_{j,Q}^{-1}B}$, $(\avint_Q\Norm{BW_j^{-1}}^{t_j})^{1/t_j}\eqsim\Norm{BA_{j,Q}}$.
\item For all nonzero $n_j\times n_j$ matrices $B_j$ the scalar weight $(\prod_j\Norm{W_jB_j})^q$ is in the class $A_{1+q/a}$, and $\Norm{B_jW_j^{-1}}^{t_j}$ is in the class $A_{1+t_j/q_j}$, in the usual normalisation and with constants that depend only on the data. There is $\eta\in(0,1)$, depending only on the data, with $\avint_Q\prod_jX_{j,Q}^{(1+\eta)q}\le C$ and $\avint_QZ_{j,Q}^{(1+\eta)t_j}\le C$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) All four bounds are submultiplicativity of the norm, for instance $\Norm{A^{-1}B}\le\Norm{A^{-1}W_j^{-1}}\Norm{W_jB}$ and $\Norm{BA}\le\Norm{BW_j^{-1}}\Norm{W_jA}$.

(ii) $X_{j,Q}=\prod_lX_{l,Q}\prod_{l\ne j}X_{l,Q}^{-1}\le\prod_lX_{l,Q}\prod_{l\neq j}Z_{l,Q}$, so the first claim follows from H\"older's inequality and \eqref{XZ}. The last equivalence is \eqref{e:Aj}. The upper bound in the other one follows from (i). For the lower bound, (i) gives $\Norm{A^{-1}B}\le\Norm{W_jB}Z$; take the average of a small power and use H\"older's inequality and \eqref{XZ}.

(iii) By (i) and \eqref{XZ}, for every cube $Q$ we have $(\avint_Q\prod_j\Norm{W_jB_j}^q)^{1/q}\le C\prod_j\Norm{A_{j,Q}^{-1}B_j}$ and $(\avint_Q\Norm{W_jB_j}^{-t_j})^{1/t_j}\le C\Norm{A_{j,Q}^{-1}B_j}^{-1}$. By H\"older's inequality this gives the first claim. In the same way the second one follows from (i) and (ii). Now fix $Q$. For $B_j=A_{j,Q}$ and for $B_j=A_{j,Q}^{-1}$, respectively, the last claim follows from the reverse H\"older inequality of Coifman and Fefferman \cite{CF}. That the exponent and the constant in this inequality depend only on $d$ and the constant of the weight is explicit in \cite[Theorem 2.3]{HP}.
\end{proof}

For (ii) and (iii) see also \cite[Proposition 4.8 and Corollary 4.13]{KN}.

\begin{lemma}\label{lem:twosided}
Let $Q$ be a cube, $W_j$ matrix weights, and let $A_j$ be positive definite matrices such that for $Z_j:=\Norm{A_j^{-1}W_j^{-1}}$ and $X_j:=\Norm{W_jA_j}$
\[
 \avint_QZ_j^{(1+\eta)t_j}\le C_0\quad(1\le j\le m),\qquad\avint_Q\prod_jX_j^{(1+\eta)q}\le C_0,
\]
where $\eta>0$, $1\le r_j\le t_j<\infty$ and $0<q<\infty$. Let $s\in(\frac1m,\infty]$, $\frac1\tau:=1-\frac1{ms}$, define $a_j$ and $b$ by $\frac1{a_j}:=\frac1{r_j}-\frac1{(1+\eta)t_j}$ and $\frac1b:=\frac1\tau-\frac1{(1+\eta)mq}$, and suppose that $\frac1b>0$. Then for all $f_j,g_j$, with $\phi_j:=\abs{W_jf_j}$ and $\psi_j:=\abs{W_j^{-1}g_j}$,
\[
 \Big(\avint_Q\prod_j\Big(\avint_Q\abs{\pair{f_j(y),g_j(x)}}^{r_j}\ud y\Big)^{\frac\tau{mr_j}}\ud x\Big)^{1/\tau}\le C\prod_j\Big(\avint_Q\phi_j^{a_j}\Big)^{\frac1{ma_j}}\Big(\avint_Q\prod_j\psi_j^{b/m}\Big)^{1/b},
\]
where $C$ depends only on $C_0$, $m$ and the exponents.
\end{lemma}
\begin{proof}
We have $\abs{\pair{f_j(y),g_j(x)}}\le\phi_j(y)Z_j(y)X_j(x)\psi_j(x)$. Apply H\"older's inequality first in $y$ and then in $x$.
\end{proof}

\section{Directional Banach function spaces}\label{secdir}
\subsection{Setting}
Let $\mathbf X_j$ be a $\C^{n_j}$-directional Banach function space in the sense of Nieraeth \cite{Nie}. This is a complete normed space of measurable functions $\R^d\to\C^{n_j}$ with the ideal property $\Norm{\phi f}_{\mathbf X_j}\le\Norm\phi_\infty\Norm f_{\mathbf X_j}$ for scalar $\phi$, such that $\int\pair{f,g}=0$ for all $f\in\mathbf X_j$ implies $g=0$. Its K\"othe dual $\mathbf X_j'$ is the space of all $g$ with $\Norm g_{\mathbf X_j'}:=\sup\{\int\abs{\pair{f,g}}:\Norm f_{\mathbf X_j}\le1\}<\infty$. We do not assume that $\mathbf X_j$ is K\"othe reflexive, that is, that $\mathbf X_j''=\mathbf X_j$ with equal norms.

\begin{lemma}\label{satur}
For every $\C^n$-directional Banach function space $\mathbf X$ there are countably many sets $E$ with $\one_Ee_i\in\mathbf X$ for $i=1,\dots,n$ whose union is $\R^d$ up to a null set.
\end{lemma}
\begin{proof}
Let $\abs{E_0}>0$. Choose $f^1,\dots,f^l\in\mathbf X$ that are pointwise linearly independent on some $E_1\subseteq E_0$, $\abs{E_1}>0$, with $l$ maximal. If $l<n$, then every $f\in\mathbf X$ is a.e.\ on $E_1$ in the span of $f^1(x),\dots,f^l(x)$, and if $\Pi(x)$ is the orthogonal projection onto this span, then one of the bounded functions $g:=\one_{E_1}(I-\Pi)e_i$ is not zero, which contradicts the non-degeneracy. So $l=n$ and $e_i=\sum_ac_{ia}f^a$ on $E_1$. By the ideal property $\one_Ee_i\in\mathbf X$ for a set $E\subseteq E_1$ of positive measure on which all $c_{ia}$ are bounded. The claim follows by a standard exhaustion argument.
\end{proof}
For $n=1$ see also \cite{LoNi}.

So for these spaces component-wise saturation, which is described in \cite{Nie} as a stronger property than non-degeneracy, is equivalent to it. It also implies the directional saturation property of \cite{Nie}: if $g\ne0$, then $\one_Eg=\sum_i\pair{g,e_i}\one_Ee_i\in\mathbf X$ for a set $E$ of positive measure on which $g$ is bounded and nonzero. Therefore, by the directional Lorentz--Luxemburg theorem \cite[Theorem 3.6]{Nie}, a directional Banach function space is K\"othe reflexive if and only if it has the Fatou property: if $\Norm{f_k}\le1$ and $f_k\to f$ a.e., then $\Norm f\le1$. This also follows from Lemma \ref{bidual}(ii) and Fatou's lemma.

The next two lemmas allow us to replace $\mathbf X$ by $\mathbf X''$ in the proofs.

\begin{lemma}\label{omega}
For every $\C^n$-directional Banach function space $\mathbf X$ there is a measurable function $\omega>0$ with $\int\omega\abs f\le\Norm f_{\mathbf X}$ for all $f\in\mathbf X$.
\end{lemma}
\begin{proof}
By Lemma \ref{satur} $\R^d$ is, up to a null set, the union of countably many disjoint bounded sets $E$ of positive measure with $\one_Ee_i\in\mathbf X$ for all $i$. It is enough to find for every such $E$ a function $\omega_E>0$ on $E$ with $\int_E\omega_E\abs f\le\Norm f_{\mathbf X}$ for all $f\in\mathbf X$; then we multiply these functions by $2^{-1},2^{-2},\dots$ and add them.

\emph{Step 1.} We show that $\sup_{\Norm f_{\mathbf X}\le1}\abs{\{x\in E:\abs{f(x)}>K\}}\to0$ as $K\to\infty$. Otherwise there are $\delta>0$ and $f_k$ with $\Norm{f_k}_{\mathbf X}\le1$ such that $A_k:=\{x\in E:\abs{f_k}>4^k\}$ has measure at least $\delta$ for all $k$. After passing to a subsequence there is one $i$ such that $\abs{\pair{f_k,e_i}}\ge n^{-1/2}\abs{f_k}$ on a subset of $A_k$ of measure at least $\delta/n$, for all $k$ (we renumber the subsequence). Let $u_k:=\one_{A_k}c_kf_k/\abs{f_k}$, where $c_k$ is a measurable function with $\abs{c_k}=1$ and $\pair{u_k,e_i}\ge0$. Then $\abs{u_k}\le1$, $\int\pair{u_k,e_i}\ge n^{-3/2}\delta$, and $\Norm{u_k}_{\mathbf X}\le4^{-k}$ by the ideal property. Let $\delta_K$ be the infimum of $\Norm v_{L^2}$ over all finite convex combinations $v$ of the functions $u_k$, $k\ge K$, and choose such a $v_K$ with $\Norm{v_K}_{L^2}^2\le\delta_K^2+\frac1K$. The numbers $\delta_K$ are increasing and bounded, so the parallelogram identity shows that $(v_K)$ is a Cauchy sequence in $L^2$. Let $u$ be its limit. Then $\int\pair{u,e_i}\ge n^{-3/2}\delta$, so $u\ne0$. By Egorov's theorem a subsequence of $(v_K)$ converges uniformly to $u$ on a set $E_1\subseteq E$ of positive measure on which $u\ne0$. Since $\one_Ee_i\in\mathbf X$ for all $i$, the ideal property gives $\Norm{\one_{E_1}(v_K-u)}_{\mathbf X}\le\sup_{E_1}\abs{v_K-u}\sum_i\Norm{\one_Ee_i}_{\mathbf X}\to0$ along the subsequence. As $\Norm{v_K}_{\mathbf X}\le4^{-K}$, we get $\Norm{\one_{E_1}u}_{\mathbf X}=0$, a contradiction.

\emph{Step 2.} Let $\mathcal C$ be the set of all finite convex combinations $G=\sum_l\lambda_l\abs{f_l}$ with $\Norm{f_l}_{\mathbf X}\le1$. If $c_{l,a}$ are measurable functions with $\abs{c_{l,a}}=1$ and $\pair{c_{l,a}f_l,e_a}=\abs{\pair{f_l,e_a}}$, then $u_a:=\sum_l\lambda_lc_{l,a}f_l$ is in the unit ball of $\mathbf X$, and $G\le\sum_{a=1}^n\abs{u_a}$. So by Step 1 also $\sup_{G\in\mathcal C}\abs{\{x\in E:G(x)>K\}}\to0$ as $K\to\infty$. Let $d_0$ be the infimum of $\int_Ee^{-G}$ over $G\in\mathcal C$, and let $F_i\in\mathcal C$ with $\int_Ee^{-F_i}\to d_0$. Since $\frac12(F_i+F_l)\in\mathcal C$,
\[
 \tfrac12\int_E\big(e^{-F_i/2}-e^{-F_l/2}\big)^2=\tfrac12\int_Ee^{-F_i}+\tfrac12\int_Ee^{-F_l}-\int_Ee^{-(F_i+F_l)/2}\le\tfrac12\int_Ee^{-F_i}+\tfrac12\int_Ee^{-F_l}-d_0\to0 .
\]
So after passing to a subsequence $F_i\to F$ a.e.\ on $E$, and $F<\infty$ a.e.\ on $E$ by what we have just seen. Let $G\in\mathcal C$, $0<t<1$, $k\ge1$ and $G_k:=\min(G,k)$. As $(1-t)F_i+tG\in\mathcal C$ and $e^{-u}\le1-u+\frac12u^2$ for $u\ge0$,
\[
\begin{gathered}
 d_0\le\int_Ee^{-(1-t)F_i-tG}\le\int_Ee^{-(1-t)F_i}\big(1-tG_k+\tfrac12t^2k^2\big),\\
 \int_Ee^{-(1-t)F_i}\le\int_Ee^{-F_i}+\int_EtF_ie^{-(1-t)F_i}\le\int_Ee^{-F_i}+\frac{t\abs E}{1-t}.
\end{gathered}
\]
Hence $t\int_Ee^{-(1-t)F_i}G_k\le\int_Ee^{-F_i}-d_0+\frac{t\abs E}{1-t}+\frac12t^2k^2\abs E$. We let $i\to\infty$, divide by $t$, and let $t\to0$ and then $k\to\infty$. This gives $\int_Ee^{-F}G\le\abs E$ for all $G\in\mathcal C$, and $\omega_E:=e^{-F}/\abs E$ has the required property.
\end{proof}

\begin{lemma}\label{bidual}
Let $\mathbf X$ be a $\C^n$-directional Banach function space.
\begin{enumerate}[label=(\roman*)]
\item $\mathbf X'$ and $\mathbf X''$ are directional Banach function spaces, $\mathbf X\subseteq\mathbf X''$ with $\Norm f_{\mathbf X''}\le\Norm f_{\mathbf X}$, and $\mathbf X'''=\mathbf X'$ with equal norms. So $\mathbf X'$ and $\mathbf X''$ are K\"othe reflexive.
\item Let $\Norm f_{\mathbf X''}\le1$. Then there are $f_k\in\mathbf X$ with $\Norm{f_k}_{\mathbf X}\le1$ and $f_k\to f$ a.e. If $f\in L^\infty_c$, then the $f_k$ can be chosen uniformly bounded and with supports in a fixed bounded set.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If $\Norm g_{\mathbf X'}=0$, then $\pair{f,g}=0$ a.e.\ for all $f\in\mathbf X$, so $g=0$. The ideal property is clear. By Lemma \ref{omega} all $g$ with $\abs g\le\omega$ are in $\mathbf X'$. So if $\int\pair{h,g}=0$ for all $g\in\mathbf X'$, then $h=0$. By Lemma \ref{satur} $\R^d$ is covered, up to a null set, by countably many sets $E$ with $\int_E\abs g\le C_E\Norm g_{\mathbf X'}$ for all $g\in\mathbf X'$. Hence a Cauchy sequence in $\mathbf X'$ has a subsequence that converges a.e., and by Fatou's lemma it converges in $\mathbf X'$. So $\mathbf X'$ is a directional Banach function space, and the same is true for its K\"othe dual $\mathbf X''$. By definition $\Norm f_{\mathbf X''}\le\Norm f_{\mathbf X}$ for $f\in\mathbf X$ and $\Norm g_{\mathbf X'''}\le\Norm g_{\mathbf X'}$ for $g\in\mathbf X'$. The first inequality also shows that $\Norm g_{\mathbf X'}\le\Norm g_{\mathbf X'''}$ for all $g\in\mathbf X'''$.

(ii) We use a separation argument in $L^2$ as in the proof of \cite[Lemma A.3]{Nie}. Let $\mu=w_0\ud x$ be a probability measure on $\R^d$ with a bounded density $w_0>0$, and let $\mathcal C$ be the closure in $L^2(\mu)$ of the convex set of all $h\in L^2(\mu)\cap\mathbf X$ with $\Norm h_{\mathbf X}\le1$. We claim that $\mathcal C$ contains every $f\in L^2(\mu)$ with $\Norm f_{\mathbf X''}\le1$. Otherwise let $f_0\in\mathcal C$ be the point with the smallest distance to such an $f$, and let $g:=w_0\,(f-f_0)$ and $\gamma:=\operatorname{Re}\int\pair{f_0,g}$. Then $\operatorname{Re}\int\pair{h,g}\le\gamma$ for all $h\in\mathcal C$, and $\operatorname{Re}\int\pair{f,g}=\gamma+\int\abs{f-f_0}^2\ud\mu>\gamma$. By the ideal property we may multiply $h$ by scalar functions of absolute value $1$, so $\int\abs{\pair{h,g}}\le\gamma$ for all $h\in L^2(\mu)\cap\mathbf X$ with $\Norm h_{\mathbf X}\le1$, and by truncation and monotone convergence for all $h\in\mathbf X$ with $\Norm h_{\mathbf X}\le1$. This means that $\Norm g_{\mathbf X'}\le\gamma$, and therefore $\int\abs{\pair{f,g}}\le\gamma$, a contradiction.

If $\Norm f_{\mathbf X''}\le1$, then the functions $\one_{\{\abs f\le k\}}f$ are in $\mathcal C$. So there are $f_k$ in the unit ball of $\mathbf X$ with $\Norm{f_k-\one_{\{\abs f\le k\}}f}_{L^2(\mu)}\le2^{-k}$, and it follows that $f_k\to f$ a.e. If $\abs f\le M$ and $f=0$ outside of a bounded set $H$, then we replace $f_k$ by $\one_{H\cap\{\abs{f_k}\le M+1\}}f_k$.
\end{proof}

\subsection{The target space}
Let $\alpha_1,\dots,\alpha_m\in(-1,\infty)$ and $\alpha:=\sum_j\alpha_j$. In addition to $\mathbf X_j$ let $\mathbf Y_j$ be $\C^{n_j}$-directional Banach function spaces. In the \emph{diagonal case} $\mathbf Y_j=\mathbf X_j$ and $\alpha_j=0$; the reader may think of $\mathbf X_j=L^{p_j}_{V_j}$, $\mathbf Y_j=L^{p_j^*}_{V_j}$ in general, with $p_j^*$ as in \eqref{qj}. From now on let
\begin{equation}\label{qj}
 \frac1{p_j^*}:=\frac1{p_j}-\alpha_j\in[0,1],\qquad\frac1{p^*}:=\sum_j\frac1{p_j^*}=\sum_j\frac1{p_j}-\alpha .
\end{equation}
For $m\ge2$ the natural target space of an $m$-linear operator need not be a Banach space; for instance, for $\mathbf Y_j=L^{p_j^*}$ it is $L^{p^*}$. For measurable $h:\R^d\to\bigotimes_j\C^{n_j}$ let
\begin{equation}\label{prodnorm}
 \Norm h_{\mathbf Y}:=\sup\Big\{\Big(\int\abs{\pair{h,g_1\otimes\dots\otimes g_m}}^{1/m}\Big)^m:\ \Norm{g_j}_{\mathbf Y_j'}\le1,\ 1\le j\le m\Big\},
\end{equation}
and let $\mathbf Y$ be the space of all $h$ for which this is finite. For $m=1$ this is $\mathbf Y_1''$.

\begin{lemma}\label{Xtensor}
Let $\mathbf Y$ be the space defined by \eqref{prodnorm}.
\begin{enumerate}[label=(\roman*)]
\item $\mathbf Y$ is a complete quasi-normed space with the ideal property, there are countably many sets $G_1$ with $\one_{G_1}L^\infty\subseteq\mathbf Y$ whose union is $\R^d$ up to a null set, and $\Norm{f_1\otimes\dots\otimes f_m}_{\mathbf Y}\le\prod_j\Norm{f_j}_{\mathbf Y_j}$.
\item If $\mathbf Y_j=L^{p_j}_{V_j}$ with matrix weights $V_j$ and arbitrary exponents $1\le p_j\le\infty$ with $\frac1p:=\sum_j\frac1{p_j}>0$, then $\mathbf Y=L^p_{\mathbf V}$ with equivalent quasi-norms, where $\mathbf V=\bigotimes_jV_j$.
\end{enumerate}
\end{lemma}
By (i), $\mathbf Y$ is a directional quasi-Banach function space over $\bigotimes_j\C^{n_j}$ in the sense of \cite[Definition 3.2]{Nie}; the non-degeneracy follows from the existence of the sets $G_1$ in (i). If $n_1=\dots=n_m=1$, then $\mathbf Y$ is the pointwise product $\prod_j\mathbf Y_j''$, by the duality theorem of Lozanovskii \cite{Loz} for $\prod_j(\mathbf Y_j'')^{1/m}$. If the $\mathbf Y_j$ have the Fatou property, which is part of the definition in \cite{Cao}, then this is the target space there.
\begin{proof}
(i) $\Norm\cdot_{\mathbf Y}^{1/m}$ is subadditive. By Lemmas \ref{bidual}(i) and \ref{satur} for $\mathbf Y_j'$ the sets $G_0$ with $\one_{G_0}e_i\in\mathbf Y_j'$ for all $i,j$ cover $\R^d$ up to a null set, and countably many of them suffice (intersect the sets for different $j$). Testing \eqref{prodnorm} with these functions we get $\int_{G_0}\abs{h_\nu}^{1/m}\le C_{G_0}\Norm h_{\mathbf Y}^{1/m}$. So $\Norm h_{\mathbf Y}=0$ implies $h=0$, a Cauchy sequence converges locally in measure, and by Fatou's lemma also in $\mathbf Y$. If $\one_{G_1}e_i\in\mathbf Y_j$ for all $i,j$ (countably many such sets cover $\R^d$ up to a null set by Lemma \ref{satur}), then $\int_{G_1}\abs{\pair{h,\bigotimes g_j}}^{1/m}\le\Norm h_\infty^{1/m}\prod_j(\int_{G_1}\abs{g_j})^{1/m}\le C_{G_1}\Norm h^{1/m}_\infty$ if $\Norm{g_j}_{\mathbf Y_j'}\le1$, so $\one_{G_1}L^\infty\subseteq\mathbf Y$. The last claim is H\"older's inequality for $\prod_j\abs{\pair{f_j,g_j}}^{1/m}$.

(ii) We have $\pair{h,\bigotimes g_j}=\pair{\mathbf Vh,\bigotimes V_j^{-1}g_j}$ and $\frac1{mp}+\sum_j\frac1{mp_j'}=1$, so H\"older's inequality gives $\Norm h_{\mathbf Y}\le\Norm{\mathbf Vh}_{L^p}$. Conversely let $0<\Norm{\mathbf Vh}_{L^p}<\infty$ (the general case follows by truncation). Choose measurable functions $\xi_j$ with values in the standard basis of $\C^{n_j}$ and $\abs{\pair{\mathbf Vh,\bigotimes\xi_j}}\ge c\abs{\mathbf Vh}$, and put $\phi:=\abs{\mathbf Vh}^p/\Norm{\mathbf Vh}_p^p$ and $g_j:=\phi^{1/p_j'}V_j\xi_j$. Then $\Norm{g_j}_{\mathbf Y_j'}\le1$ and
\[
 \int\abs{\pair{h,\textstyle\bigotimes g_j}}^{1/m}\ge c\int\abs{\mathbf Vh}^{1/m}\phi^{\sum_j1/(mp_j')}=c\int\abs{\mathbf Vh}^{1/m}\phi^{1-1/(mp)}=c\Norm{\mathbf Vh}_{L^p}^{1/m}.\qedhere
\]
\end{proof}

\subsection{Weights for given functions}
Let $\mathcal K$ be the set of all nonempty closed convex sets $K\subseteq\C^{n}$ with $\lambda K=K$ for $\abs\lambda=1$. For a directional space $\mathbf X$ let $\mathbf X[\mathcal K]$ be the set of all measurable $F:\R^d\to\mathcal K$ with $\Norm F_{\mathbf X[\mathcal K]}:=\sup\{\Norm u_{\mathbf X}:u(x)\in F(x)\text{ a.e.}\}<\infty$, the supremum being over measurable selections.

We write $\overline B$ for the closed unit ball of $\C^n$.

\begin{lemma}\label{detlem}
Let $U\subseteq\C^n$ be a nonempty bounded convex set with $\lambda U=U$ for $\abs\lambda=1$, and let $\rho(v):=\sup_{u\in U}\abs{\pair{u,v}}$. There are $u_1,\dots,u_n\in U$ and a positive semidefinite matrix $P$ with
\begin{equation}\label{john}
 \tfrac1n\sum_{l=1}^n\abs{\pair{u_l,\cdot}}\le\rho\le2\sum_{l=1}^n\abs{\pair{u_l,\cdot}}\qquad\text{and}\qquad\tfrac1{\sqrt n}P\overline B\subseteq U\subseteq2\sqrt n\,P\overline B .
\end{equation}
If $U=F(x)$ for a measurable function $F:\R^d\to\mathcal K$ such that the sets $F(x)$ are bounded, then $u_1,\dots,u_n$ and $P$ can be chosen as measurable functions of $x$.
\end{lemma}
\begin{proof}
The assumptions imply that $\sum_lt_lu_l\in U$ if $u_l\in U$ and $\sum_l\abs{t_l}\le1$. Let $k$ be the dimension of the span of $U$. For $u_1,\dots,u_k\in U$ let $D(u_1,\dots,u_k)$ be the absolute value of the determinant of these vectors with respect to an orthonormal basis of the span; so $D^2=\det(\pair{u_a,u_b})_{a,b\le k}$. Choose $u_1,\dots,u_k$ such that $D(u_1,\dots,u_k)$ is at least half of its supremum, and let $u_l:=0$ for $l>k$. By Cramer's rule every $u\in U$ is of the form $u=\sum_{l\le k}c_lu_l$ with $\abs{c_l}\le2$. This gives the estimates for $\rho$. Let $P:=(\sum_lu_lu_l^*)^{1/2}$. Then $P\overline B=\{\sum_lt_lu_l:\sum_l\abs{t_l}^2\le1\}$, and the inclusions follow from $\sum_l\abs{t_l}\le\sqrt n(\sum_l\abs{t_l}^2)^{1/2}$ and $\sum_l\abs{c_l}^2\le4n$.

Let $U=F(x)$. There are measurable functions $h_1,h_2,\dots$ such that $\{h_i(x)\}$ is a dense subset of $F(x)$ for a.e.\ $x$, see \cite{BCU}. So the dimension $k$ and the supremum of $D$ are measurable functions of $x$, and we can choose the first tuple with the required property in a fixed enumeration of all finite tuples of the $h_i$.
\end{proof}

\begin{definition}\label{defdom}
Let $p_j^*$ be as in \eqref{qj}. $(\mathbf X_j,\mathbf Y_j)_{j\le m}$ \emph{admits weights in $A_{\vec p,(\vec r,s)}$ with constant $D$} if for all nonzero $f_j\in\mathbf X_j$ and $g_j\in\mathbf Y_j'$ there is a tuple of matrix weights $\vec W$ of sizes $n_1,\dots,n_m$ with
\begin{equation}\label{dom}
 [\vec W]\le D,\qquad\prod_j\Norm{f_j}_{L^{p_j}_{W_j}}\Norm{g_j}_{L^{(p_j^*)'}_{W_j^{-1}}}\le D\prod_j\Norm{f_j}_{\mathbf X_j}\Norm{g_j}_{\mathbf Y_j'} .
\end{equation}
\end{definition}

A characterisation of this property by a maximal function is given in Section \ref{secjoint}.

\section{The maximal condition}\label{secjoint}
In this section we prove the equivalence of (a)--(d) in Theorem \ref{thmB}, Theorems \ref{thmE}, \ref{thmF}, \ref{thmQ}, \ref{thmR}, \ref{thmnecfam} and \ref{thmEx}, Proposition \ref{propVoff}, and the results on Morrey spaces. We work in a more general setting than in the introduction, which covers Theorem \ref{thmF} and the equivalence of (a), (b) and (c) in Theorem \ref{thmB} at the same time.

\subsection{Exponents and results}
Let $\alpha_j\in(-1,\infty)$, $\alpha=\sum_j\alpha_j$, $\mathbf X_j$ and $\mathbf Y_j$ be as in Section \ref{secdir}. The numbers $\alpha_j$ may have different signs. Fix
\begin{equation}\label{lim}
 r_j\in[1,\infty)\ (1\le j\le m),\qquad s\in(\tfrac1m,\infty],\qquad\alpha_j<\frac1{r_j},\qquad\sum_j\min\Big(1,\frac1{r_j}-\alpha_j\Big)>\frac1s.
\end{equation}
These numbers describe the range; the full range is $r_j=1$, $s=\infty$. Exponents $\vec p$ are called \emph{admissible} if, with $p_j^*,p^*$ from \eqref{qj},
\begin{equation}\label{adm}
 r_j\le p_j\le\infty,\quad0\le\frac1{p_j}-\alpha_j\le1,\quad\frac1{p^*}\ge\frac1s,\qquad\text{and then}\quad\frac1{t_j}:=\frac1{r_j}-\frac1{p_j},\qquad\frac1q:=\frac1{p^*}-\frac1s.
\end{equation}
They are called \emph{strictly admissible} if $r_j<p_j$ for all $j$ and $p^*<s$. Let $\frac1{s_\alpha}:=\frac1s+\alpha$. Then $A_{\vec p,(\vec r,s_\alpha)}$ is the class \eqref{class} with these $q,t_j$, with the usual modification if $q=\infty$ or $t_j=\infty$. For $\alpha=0$ we have $s_\alpha=s$, and for scalar weights this is the class of \cite{LMO,Nie1,Cao}.

Let $\tau\in[1,\infty)$ and $\sigma,\sigma_j\in(0,\infty)$ be defined by
\[
 \frac1\tau:=1-\frac1{ms},\qquad\frac1\sigma:=1+\frac\alpha m,\qquad\frac1{\sigma_j}:=1+\alpha_j .
\]
For $f_j\in\mathbf X_j$ and $g_j\in\mathbf Y_j'$ let
\begin{equation}\label{jointM}
 M_{\vec r,s}(\vec f,\vec g)(z):=\sup_{Q\ni z}\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Q\abs{\pair{f_j(y),g_j(x)}}^{r_j}\ud y\Big)^{\frac\tau{mr_j}}\ud x\Big)^{1/\tau},
\end{equation}
where the supremum is over all cubes containing $z$. We say that $(\mathbf X_j,\mathbf Y_j)_j$ satisfies the \emph{maximal condition} with constant $C_M$ if
\begin{equation}\label{JM}
 \Norm{M_{\vec r,s}(\vec f,\vec g)}_{L^\sigma}\le C_M\prod_j\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m}\qquad(f_j\in\mathbf X_j,\ g_j\in\mathbf Y_j').
\end{equation}
For $\alpha=0$ and $n_1=\dots=n_m=1$ we have $\sigma=1$ and
\[
 M_{\vec r,s}(\vec f,\vec g)=\sup_Q\prod_j\langle\abs{f_j}^{r_j}\rangle_Q^{1/(mr_j)}\Big\langle\prod_j\abs{g_j}^{\tau/m}\Big\rangle_Q^{1/\tau}.
\]
This is the maximal operator in Cao's condition \cite[Theorem 1.1]{Cao}, because $\tau=(ms)'$ and $\prod_j\abs{g_j}^{1/m}$ runs through the K\"othe dual of $(\prod_jX_j)^{1/m}$.

We also assume the following relations between $\mathbf X_j$ and $\mathbf Y_j$, with a constant $c_0$. First,
\begin{equation}\label{rel-b}
 \Norm{\pair{f,g}}_{L^{\sigma_j}}\le c_0\Norm f_{\mathbf X_j}\Norm g_{\mathbf Y_j'}\qquad(f\in\mathbf X_j,\ g\in\mathbf Y_j').
\end{equation}
Second, if $\alpha_j\ge0$,
\begin{equation}\label{rel-a}
 \Norm{hf}_{\mathbf X_j}\le c_0\Norm h_{L^{1/\alpha_j}}\Norm f_{\mathbf Y_j}\qquad(h\in L^{1/\alpha_j},\ f\in\mathbf Y_j),
\end{equation}
and if $\alpha_j<0$,
\begin{equation}\label{rel-d}
 \text{every }f\in\mathbf Y_j''\text{ is of the form }f=hx\text{ with scalar }h\ge0\text{ and }\Norm h_{L^{1/\abs{\alpha_j}}}\Norm x_{\mathbf X_j''}\le c_0\Norm f_{\mathbf Y_j''}.
\end{equation}
For $\alpha_j=0$ and $\mathbf X_j=\mathbf Y_j$ they are trivial. For $\alpha_j>0$ they hold if $\mathbf X_j$ is the product $\mathbf Y_j\cdot L^{1/\alpha_j}$, and for $\alpha_j<0$ they hold if and only if $\mathbf Y_j''$ is the product $\mathbf X_j''\cdot L^{1/\abs{\alpha_j}}$ (for ``only if'' see Lemma \ref{redbid}); in the second case \eqref{rel-b} follows from $\Norm{hx}_{\mathbf Y_j''}\le C\Norm h_{1/\abs{\alpha_j}}\Norm x_{\mathbf X_j''}$ by duality, since $\sigma_j=(1/\abs{\alpha_j})'$. In particular they hold for $\mathbf X_j=L^{p_j}_{V_j}$, $\mathbf Y_j=L^{p_j^*}_{V_j}$ with $\frac1{p_j^*}=\frac1{p_j}-\alpha_j\in[0,1]$. By duality \eqref{rel-a} gives for $\alpha_j\ge0$
\begin{equation}\label{rel-c}
 \Norm{hg}_{\mathbf Y_j'}\le c_0\Norm h_{L^{1/\alpha_j}}\Norm g_{\mathbf X_j'}\qquad(g\in\mathbf X_j').
\end{equation}

\begin{theorem}\label{TJ}
Let $\mathbf X_j,\mathbf Y_j$ be directional Banach function spaces with \eqref{rel-b}, and with \eqref{rel-a} or \eqref{rel-d} according to the sign of $\alpha_j$. The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item $(\mathbf X_j,\mathbf Y_j)_j$ satisfies the maximal condition \eqref{JM}.
\item $(\mathbf X_j,\mathbf Y_j)_j$ admits weights in $A_{\vec p,(\vec r,s_\alpha)}$ for every admissible $\vec p$.
\item $(\mathbf X_j,\mathbf Y_j)_j$ admits weights in $A_{\vec p,(\vec r,s_\alpha)}$ for one strictly admissible $\vec p$.
\end{enumerate}
More precisely, if \eqref{JM} holds with the constant $C_M$, then the weights $\vec W$ in \textup{(b)} can be chosen such that $[\vec W]\le C_0C_M^m$ and that the second inequality in \eqref{dom} holds with $C_0$ in place of $D$, where $C_0$ depends only on $d,m,n_j,c_0$ and the exponents. If $\alpha_j=0$ and $\mathbf X_j=\mathbf Y_j$ with equal norms for all $j$, then the second inequality can be obtained with any given number larger than $2^{2m}$ in place of $D$, with the same $C_0$ in the first one.
\end{theorem}

In the proof we use \eqref{JM} also for products. For $\alpha_j\ge0$ let $L^{1/\alpha_j}\cdot\mathbf Y_j$ be the space of all $hf$ with scalar $h\in L^{1/\alpha_j}$ and $f\in\mathbf Y_j$, with the quasi-norm $\inf\Norm h_{1/\alpha_j}\Norm f_{\mathbf Y_j}$, and similarly for $L^{1/\alpha_j}\cdot\mathbf X_j'$. Consider the pairs of spaces
\begin{equation}\label{pairs}
\begin{aligned}
 \mathcal P_j^0&:=\big(\mathbf X_j,\ L^{1/\alpha_j}\cdot\mathbf X_j'\big),\quad\mathcal P_j^1:=\big(L^{1/\alpha_j}\cdot\mathbf Y_j,\ \mathbf Y_j'\big)&&(\alpha_j\ge0),\\
 \mathcal P_j^0&:=\mathcal P_j^1:=\big(\mathbf X_j,\ \mathbf Y_j'\big)&&(\alpha_j<0).
\end{aligned}
\end{equation}
By \eqref{rel-a} and \eqref{rel-c} we have $L^{1/\alpha_j}\cdot\mathbf Y_j\subseteq\mathbf X_j$ and $L^{1/\alpha_j}\cdot\mathbf X_j'\subseteq\mathbf Y_j'$. So \eqref{JM} implies that there is $C$, depending only on $m$ and $c_0$, such that for every $\iota\in\{0,1\}^m$ and all $(f_j,g_j)$ in the pairs $\mathcal P_j^{\iota_j}$
\begin{equation}\label{JMc}
 \Norm{M_{\vec r,s}(\vec f,\vec g)}_{L^\sigma}\le C\,C_M\prod_j\Norm{f_j}^{1/m}\Norm{g_j}^{1/m},
\end{equation}
with the norms of the respective spaces.

\begin{lemma}\label{redbid}
If $(\mathbf X_j,\mathbf Y_j)_j$ satisfies \eqref{rel-b}, \eqref{rel-a} or \eqref{JM}, then the same is true for $(\mathbf X_j'',\mathbf Y_j'')_j$, with the same constants.
\end{lemma}
\begin{proof}
Recall that $\mathbf X_j'''=\mathbf X_j'$, and $\mathbf Y_j'''=\mathbf Y_j'$. Let $\Norm{f_j}_{\mathbf X_j''}\le1$, and choose $f_{j,k}$ in the unit ball of $\mathbf X_j$ with $f_{j,k}\to f_j$ a.e.\ as $k\to\infty$, see Lemma \ref{bidual}(ii). Then \eqref{rel-b} for $f_j$ follows from Fatou's lemma. By Fatou's lemma, first in $y$ and then in $x$, we have $M_{\vec r,s}(\vec f,\vec g)\le\liminf_kM_{\vec r,s}((f_{1,k},\dots,f_{m,k}),\vec g)$ at every point, and Fatou's lemma in $L^\sigma$ gives \eqref{JM}. Finally let $\Norm f_{\mathbf Y_j''}\le1$, let $f_k$ be in the unit ball of $\mathbf Y_j$ with $f_k\to f$ a.e., and let $g\in\mathbf X_j'$. Then $\int\abs{\pair{hf,g}}\le\liminf_k\int\abs{\pair{hf_k,g}}\le c_0\Norm h_{L^{1/\alpha_j}}\Norm g_{\mathbf X_j'}$, which is \eqref{rel-a} for $\mathbf X_j''$ and $\mathbf Y_j''$.
\end{proof}
\subsection{Matrix weights: proof of Theorem \ref{thmB}, \textup{(a)}--\textup{(d)}}\label{sec:pB}
Theorem \ref{TJ} contains the equivalence of (a), (b) and (c) in Theorem \ref{thmB}. In this subsection we prove the implications (b)$\Rightarrow$(c)$\Rightarrow$(a) in Theorem \ref{TJ}. The proof of (a)$\Rightarrow$(b) is given in Subsections \ref{sec:pTJc}--\ref{sec:pend}. It does not use the results in Subsections \ref{sec:pE}--\ref{sec:nec}. At the end of this subsection we show that (a) and (d) in Theorem \ref{thmB} are equivalent.

\begin{proof}[Proof of the equivalence of \textup{(a)}, \textup{(b)} and \textup{(c)} in Theorem \ref{thmB}]
We use Theorem \ref{TJ} with $\alpha_j=0$ and $\mathbf Y_j=\mathbf X_j$. In this case the relations \eqref{rel-b} and \eqref{rel-a} are trivial, $\sigma=1$, and $\vec p>\vec r$, $p<s$ means that $\vec p$ is strictly admissible. The statements (e) and (f) are considered in Section \ref{sec:riesz}.
\end{proof}

\begin{proof}[Proof of (b)$\Rightarrow$(c)$\Rightarrow$(a) in Theorem \ref{TJ}]
By \eqref{lim} there are strictly admissible exponents, so (b) implies (c). Assume (c), let $f_j,g_j\neq0$, and let $\vec W$ be as in \eqref{dom}. By Lemma \ref{basic}(iii) the assumptions of Lemma \ref{lem:twosided} are satisfied for every cube $Q$ and a small $\eta>0$, where $A_j:=A_{j,Q}$; note that $q$ and the $t_j$ are finite, also if $p_j=\infty$. Let $\frac1\nu:=\sum_j\frac1{m(p_j^*)'}=1-\frac1{mp^*}$. Since $\frac1{r_j}=\frac1{t_j}+\frac1{p_j}$ and $\frac1\tau=\frac1{mq}+\frac1\nu$, we have $a_j<p_j$ and $b<\nu$. With $\Gamma:=\prod_j\psi_j^{1/m}$ the lemma gives
\[
 M_{\vec r,s}(\vec f,\vec g)\le C\prod_jM(\phi_j^{a_j})^{1/(ma_j)}\,M(\Gamma^b)^{1/b}
\]
with the Hardy--Littlewood maximal operator $M$. As $\sum_j\frac1{mp_j}+\frac1\nu=1+\frac\alpha m=\frac1\sigma$ and $\Norm\Gamma_\nu\le\prod_j\Norm{\psi_j}_{(p_j^*)'}^{1/m}$, H\"older's inequality and \eqref{dom} give \eqref{JM}.
\end{proof}

\begin{proof}[Proof of the equivalence of \textup{(a)} and \textup{(d)} in Theorem \ref{thmB}]
Let $\eta$ be the number in the definition of sparse families. If \eqref{introJM} holds, then $\sum_Q\abs Q\,A_Q(\vec f,\vec g)\le\eta^{-1}\sum_Q\int_{E_Q}M_{\vec r,s}(\vec f,\vec g)$, and (d) follows.

Conversely let (d) hold. By monotone convergence and the ideal property we may assume that $f_j$ and $g_j$ are bounded with bounded support. There are finitely many dyadic lattices such that every cube $Q$ is contained in a cube $Q'$ of one of them with $\abs{Q'}\le C\abs Q$. Then $A_Q\le CA_{Q'}$. So it is enough to consider the cubes of one dyadic lattice, and by monotone convergence the dyadic cubes that are contained in a fixed cube $Q_0$, if the constants do not depend on $Q_0$ (each lattice is the union of at most $2^d$ increasing sequences of the families $\{Q:Q\subseteq Q_0\}$).

\emph{Selection.} For a dyadic cube $S\subseteq Q_0$ let $\rho_{j,S}(v):=(\avint_S\abs{\pair{f_j,v}}^{r_j})^{1/r_j}$, $v\in\C^{n_j}$. This is a seminorm, and there is a positive semidefinite matrix $R_{j,S}$ with $\abs{R_{j,S}v}\le\rho_{j,S}(v)\le C\abs{R_{j,S}v}$. Put
\[
 G_S:=\prod_{j=1}^m\abs{R_{j,S}g_j}^{\tau/m},\qquad\text{so that}\qquad A_S^\tau\eqsim\avint_SG_S .
\]
Let $(e_{j,i})_i$ be an orthonormal basis of the range of $R_{j,S}$, let $R_{j,S}^{-1}$ be the inverse of $R_{j,S}$ on this range, and $h_{j,i}:=\abs{\pair{f_j,R_{j,S}^{-1}e_{j,i}}}^{r_j}$. Then $\avint_Sh_{j,i}\le C$. For a large number $K$ let $\operatorname{ch}(S)$ be the family of all maximal dyadic cubes $Q\subsetneq S$ with
\begin{equation}\label{stopS}
 \avint_Qh_{j,i}>K\ \text{ for some }j,i,\qquad\text{or}\qquad\avint_QG_S>K\avint_SG_S .
\end{equation}
By the weak type $(1,1)$ estimate for the dyadic maximal operator their union has measure at most $\frac CK\abs S\le(1-\eta)\abs S$, if $K$ is large, depending only on $d,m,n_j,r_j,\eta$. Let $\mathcal S$ consist of $Q_0$, the cubes in $\operatorname{ch}(Q_0)$, the cubes in $\operatorname{ch}(S)$ for these $S$, and so on. With $E_S:=S\setminus\bigcup\operatorname{ch}(S)$ we see that $\mathcal S$ is sparse.

\emph{Comparison.} Let $Q\subseteq Q_0$ be dyadic, and let $S$ be the smallest cube in $\mathcal S$ that contains $Q$. If $Q\ne S$, then \eqref{stopS} does not hold for $Q$, since otherwise $Q$ would be contained in a cube of $\operatorname{ch}(S)$. If $R_{j,S}v=0$, then $\pair{f_j,v}=0$ a.e.\ on $S$. So for every $v$
\[
 \rho_{j,Q}(v)=\rho_{j,Q}(R_{j,S}^{-1}R_{j,S}v)\le\sum_i\abs{\pair{R_{j,S}v,e_{j,i}}}\Big(\avint_Qh_{j,i}\Big)^{1/r_j}\le CK^{1/r_j}\abs{R_{j,S}v},
\]
and therefore $A_Q^\tau\le C\avint_QG_S\le CK\avint_SG_S\le C'A_S^\tau$. The same is trivial for $Q=S$. Hence
\[
 \sup_{z\in Q\subseteq Q_0}A_Q(\vec f,\vec g)\le C\sup_{z\in S\in\mathcal S}A_S(\vec f,\vec g)\le C\sum_{S\in\mathcal S}A_S(\vec f,\vec g)\one_S(z),
\]
and integration and (d) give \eqref{introJM}.
\end{proof}
\subsection{Families of functions: proofs of Theorems \ref{thmE} and \ref{thmF}}\label{sec:pE}
For general families of functions there is the following statement, in which the assumption concerns matrix weights.

\begin{proposition}\label{propfam}
Let \eqref{lim} hold, let $\vec p$ be admissible, and suppose that for all nonzero $f_j\in\mathbf X_j$ and $g_j\in\mathbf Y_j'$ there is a tuple of matrix weights $\vec W$ such that \eqref{dom} holds with $[\vec W]\le D_1$ and with $D_2$ in place of $D$ in the second inequality. Let $\mathcal F$ be a family of tuples $(h,f_1,\dots,f_m)$ as in Theorem \ref{thmE}, let $\phi:[0,\infty)\to[0,\infty)$ be nondecreasing, and suppose that
\[
 \Norm h_{L^{p^*}_{\mathbf W}}\le\phi([\vec W])\prod_j\Norm{f_j}_{L^{p_j}_{W_j}}
\]
for all tuples of matrix weights $\vec W\in A_{\vec p,(\vec r,s_\alpha)}$ of sizes $n_1,\dots,n_m$ and all $(h,f_1,\dots,f_m)\in\mathcal F$ with $f_j\in L^{p_j}_{W_j}$ for all $j$. Then
\[
 \Norm h_{\mathbf Y}\le D_2\,\phi(D_1)\prod_j\Norm{f_j}_{\mathbf X_j}\qquad\text{for all }(h,f_1,\dots,f_m)\in\mathcal F\text{ with }f_j\in\mathbf X_j .
\]
\end{proposition}
\begin{proof}
Let $f_j\in\mathbf X_j$ and $\Norm{g_j}_{\mathbf Y_j'}\le1$, $g_j\ne0$. If $f_j\ne0$ for all $j$, choose $\vec W$ as in \eqref{dom}. All factors on the left-hand side of \eqref{dom} are positive and therefore finite. We have $\abs{\pair{h,\bigotimes_jg_j}}\le\abs{\mathbf Wh}\prod_j\abs{W_j^{-1}g_j}$ and $\frac1{mp^*}+\sum_j\frac1{m(p_j^*)'}=1$. So H\"older's inequality, the assumption and \eqref{dom} give
\[
 \Big(\int\abs{\pair{h,g_1\otimes\dots\otimes g_m}}^{1/m}\Big)^m\le\Norm h_{L^{p^*}_{\mathbf W}}\prod_j\Norm{g_j}_{L^{(p_j^*)'}_{W_j^{-1}}}\le\phi(D_1)\,D_2\prod_j\Norm{f_j}_{\mathbf X_j} .
\]
Now take the supremum over all $g_j$. If some of the $f_j$ are zero, we apply \eqref{dom} with arbitrary nonzero elements of $\mathbf X_j$ in place of them. Then $f_j\in L^{p_j}_{W_j}$ for all $j$, and the assumption gives $h=0$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thmE} and of the first claim in Theorem \ref{thmF}]
Theorem \ref{thmE} is the case $\alpha_j=0$, $\mathbf Y_j=\mathbf X_j$ of Theorem \ref{thmF}. The condition \eqref{offJM} is \eqref{JM}, and as we have seen, \eqref{offrel} implies \eqref{rel-b} and \eqref{rel-a} or \eqref{rel-d}. So the assumptions of Theorem \ref{TJ} are satisfied, and we can use Proposition \ref{propfam} with $D_1=C_0C_M^m$ and $D_2=C_0$, where $C_0$ depends only on $d$, $m$, $n_j$, the exponents and the constants in \eqref{offrel}. For Theorem \ref{thmE} we can take every $D_2>2^{2m}$, and let $D_2\to2^{2m}$.
\end{proof}
\subsection{Examples: proof of Theorem \ref{thmEx}}\label{sec:ex}
Part (a) is Proposition \ref{prop:nec}. The sufficiency in (b) follows from Proposition \ref{prop:ex} and the example after it, and the necessity for $p_j^-=p_j^+$ is proved in Theorem \ref{thm:ri}. Part (c) is proved in Subsection \ref{sec:var}. We begin with weighted Lebesgue spaces. For scalar weights, $s>1$ and $p_j<\infty$ for all $j$ the next result is contained in \cite[Theorem 1.5]{Cao}.

\begin{proposition}\label{prop:nec}
Let \eqref{introlim} hold, let $\vec p>\vec r$ with $p<s$, and let $W_1,\dots,W_m$ be matrix weights. Then $(L^{p_1}_{W_1},\dots,L^{p_m}_{W_m})$ satisfies \eqref{introJM} if and only if $\vec W\in A_{\vec p,(\vec r,s)}$.
\end{proposition}
\begin{proof}
If $\vec W\in A_{\vec p,(\vec r,s)}$, then (c) in Theorem \ref{thmB} holds with this $\vec W$ for all $f_j,g_j$. Conversely, let \eqref{introJM} hold. Fix a cube $Q$ and sets $H_j\subseteq Q$ of positive measure on which $\Norm{W_j^{\pm1}}$ is bounded. The constants $C,c$ below do not depend on $Q$ and $H_j$. Let $A_j$ be positive definite with $\abs{A_jv}\eqsim(\frac1{\abs Q}\int_{H_j}\abs{W_j^{-1}v}^{t_j})^{1/t_j}$ for all $v$, and put
\[
 \phi_j:=\one_{H_j}\Norm{W_j^{-1}A_j^{-1}}^{t_j/p_j},\qquad\rho_j(v):=\Big(\avint_Q\phi_j^{r_j}\abs{W_j^{-1}v}^{r_j}\Big)^{1/r_j}\qquad(t_j/p_j:=0\text{ if }p_j=\infty).
\]
Then $\Norm{\phi_j}_{L^{p_j}}\le C\abs Q^{1/p_j}$. Since $\Norm{W_j^{-1}A_j^{-1}}\ge\abs{W_j^{-1}v}\,\abs{A_jv}^{-1}$ and $\frac{t_jr_j}{p_j}+r_j=t_j$, we have
\[
 \rho_j(v)^{r_j}\ge\abs{A_jv}^{-t_jr_j/p_j}\,\frac1{\abs Q}\int_{H_j}\abs{W_j^{-1}v}^{t_j}\ge c\,\abs{A_jv}^{r_j} .
\]
There are finitely many functions $f_j$ with $\abs{W_jf_j}\le\phi_j$, their number depending only on $n_j$, such that $\rho_j(v)$ is at most the sum of the corresponding numbers $C(\avint_Q\abs{\pair{f_j,v}}^{r_j})^{1/r_j}$, for all $v$ simultaneously; for instance $f_j=\phi_jW_j^{-1}e_a$ with the standard basis $(e_a)$. We test \eqref{introJM} with these functions and with $g_j=\psi_jW_j\xi_j$, where $\psi_j\ge0$, $\Norm{\psi_j}_{L^{p_j'}}\le1$, $\supp\psi_j\subseteq Q$, and $\xi_j$ is a measurable function with values in the standard basis such that $\abs{A_jW_j\xi_j}\ge c\Norm{A_jW_j}$. We sum over the finitely many choices of the $f_j$. As $M_{\vec r,s}(\vec f,\vec g)\ge(\avint_Q\cdots)^{1/\tau}$ on $Q$, we get
\[
 \abs Q^{1-\frac1\tau}\Big(\int_Q\prod_j\big(\Norm{A_jW_j}\,\psi_j\big)^{\tau/m}\Big)^{1/\tau}\le CC_M\prod_j\abs Q^{\frac1{mp_j}} .
\]
The functions $\prod_j\psi_j^{1/m}$ run through all nonnegative functions $h$ in the unit ball of $L^{(mp)'}(Q)$ (take $\psi_j:=h^{(mp)'/p_j'}$ and note that $\sum_j\frac1{mp_j'}=\frac1{(mp)'}$), and $\frac1\tau-\frac1{(mp)'}=\frac1{mp}-\frac1{ms}=\frac1{mq}$. So by duality
\[
 \Big(\avint_Q\prod_j\Norm{A_jW_j}^q\Big)^{\frac1{mq}}\le CC_M,\qquad\text{since}\quad1-\frac1\tau+\frac1{mq}=\frac1{mp} .
\]
As $\Norm{A_jW_j(x)}\eqsim(\frac1{\abs Q}\int_{H_j}\Norm{W_j(x)W_j(y)^{-1}}^{t_j}\ud y)^{1/t_j}$, the claim follows by monotone convergence with $H_j:=\{y\in Q:\Norm{W_j(y)^{\pm1}}\le k\}$ and $k\to\infty$.
\end{proof}

\begin{proposition}\label{prop:ex}
Let \eqref{introlim} hold, and let $r_j<p_j^-\le p_j^+<\infty$ with $\sum_j\frac1{p_j^+}>\frac1s$. Let $E_j$ be scalar Banach function spaces such that $M_a$ is bounded on $E_j$ for $1\le a<p_j^-$ and on $E_j'$ for $1\le a<(p_j^+)'$. Let $\vec W$ be a tuple of matrix weights that belongs to $A_{\vec p,(\vec r,s)}$ for $\vec p=(p_1^-,\dots,p_m^-)$ and for $\vec p=(p_1^+,\dots,p_m^+)$. Then the spaces
\[
 \mathbf X_j:=\{f:\ \abs{W_jf}\in E_j\},\qquad\Norm f_{\mathbf X_j}:=\Norm{\abs{W_jf}}_{E_j},
\]
are directional Banach function spaces and satisfy \eqref{introJM}. Moreover $\mathbf X=\{h:\abs{\mathbf Wh}\in\prod_jE_j''\}$ with equivalent quasi-norms.
\end{proposition}
\begin{proof}
Clearly $\mathbf X_j'=\{g:\abs{W_j^{-1}g}\in E_j'\}$. Let $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j^-}$ and $\frac1q:=\sum_j\frac1{p_j^+}-\frac1s$. For a cube $Q$ let $A_{j,Q}$ be the reducing operator of $W_j^{-1}$ with the exponent $t_j$. For both classes, with the respective reducing matrices in place of $A_{j,Q}$, we have $\Norm{DA_{j,Q}}\eqsim(\avint_Q\Norm{DW_j^{-1}}^\varepsilon)^{1/\varepsilon}$ for all matrices $D$, with the same small $\varepsilon>0$; the lower bound for the average follows from $\Norm{DA_{j,Q}}\le\Norm{DW_j^{-1}}X_{j,Q}$, Lemma \ref{basic}(ii) and H\"older's inequality. So the reducing matrices with respect to the two classes are equivalent, and Lemma \ref{basic}(iii), applied to the first class for $Z_{j,Q}:=\Norm{A_{j,Q}^{-1}W_j^{-1}}$ and to the second one for $X_{j,Q}:=\Norm{W_jA_{j,Q}}$, gives $\eta>0$ with
\[
 \avint_QZ_{j,Q}^{(1+\eta)t_j}\le C,\qquad\avint_Q\prod_jX_{j,Q}^{(1+\eta)q}\le C .
\]
By H\"older's inequality we may take $\eta$ as small as we like. So Lemma \ref{lem:twosided} applies with $A_j:=A_{j,Q}$. We have $\frac1{a_j}>\frac1{p_j^-}$, and $\frac1b=\frac1m\sum_j\frac1{b_j}$ with
\[
 \frac1{b_j}:=1-\frac1{p_j^+}+\frac\eta{(1+\eta)mq},
\]
because $\frac1\tau=1-\frac1{ms}$. So $1\le a_j<p_j^-$ and $b_j<(p_j^+)'$, and $b_j\ge1$ if $\eta$ is small, depending on the exponents. Let $f_j\in\mathbf X_j$, $g_j\in\mathbf X_j'$, $\phi_j:=\abs{W_jf_j}$ and $\psi_j:=\abs{W_j^{-1}g_j}$. By the lemma and H\"older's inequality $M_{\vec r,s}(\vec f,\vec g)\le C\prod_j(M_{a_j}\phi_j\,M_{b_j}\psi_j)^{1/m}$, and therefore
\[
 \int M_{\vec r,s}(\vec f,\vec g)\le C\prod_j\Big(\int M_{a_j}\phi_j\,M_{b_j}\psi_j\Big)^{1/m}\le C\prod_j\Norm{\phi_j}_{E_j}^{1/m}\Norm{\psi_j}_{E_j'}^{1/m} .
\]
For the last claim let $g_j=W_j\psi_j\xi_j$ with scalar $\psi_j\ge0$ and $\abs{\xi_j}\le1$. Then $\abs{\pair{h,\bigotimes_jg_j}}\le\abs{\mathbf Wh}\prod_j\psi_j$, and for suitable $\xi_j$ with values in the standard basis the reverse inequality holds up to a constant. So $\Norm h_{\mathbf X}$ is equivalent to the norm of the scalar function $\abs{\mathbf Wh}$ in the space $\prod_jE_j''$, by the scalar case that is mentioned after Lemma \ref{Xtensor}.
\end{proof}

The main example is the following. Let the assumptions on $p_j^\pm$ in the proposition hold, and let $E_j$ be rearrangement invariant in the sense of \cite{BeSh}, so that $E_j$ has the Fatou property, with Boyd indices $p_j^-\le p_j^+$ (normalised such that both are $p$ for $L^p$). The decreasing rearrangement of $M_ah$ at $t$ is at most $C(\frac1t\int_0^t(h^*)^a)^{1/a}\le Ct^{-1/a}\int_0^tx^{1/a-1}h^*(x)\ud x$, and the Boyd indices of $E_j'$ are $(p_j^+)'$ and $(p_j^-)'$, so the assumptions on $E_j$ follow from Boyd's theorem \cite[Section III.5]{BeSh}. For Lorentz spaces $E_j=L^{p_j,q_j}$ (with an equivalent norm), $r_j<p_j<\infty$, $1\le q_j\le\infty$ and $p<s$, both indices are $p_j$, and the condition on the weights is $\vec W\in A_{\vec p,(\vec r,s)}$. In this case the functions $\abs{\mathbf Wh}$, $h\in\mathbf X$, are in $L^{p,q_0}$ with $\frac1{q_0}:=\sum_j\frac1{q_j}$.
\subsection{Equal Boyd indices: necessity in Theorem \ref{thmEx}\textup{(b)}}\label{sec:ri}
We first show that the maximal condition is an open condition in $\vec r$ and $s$.

\begin{proposition}\label{prop:open}
Let \eqref{introlim} hold. If \eqref{introJM} holds for $\vec r,s$, then there are $\tilde r_j>r_j$ and $\tilde s<s$ such that \eqref{introJM} also holds for all $\hat r_j\in[r_j,\tilde r_j]$ and all $\hat s\in[\tilde s,s]$ in place of $r_j$ and $s$.
\end{proposition}
\begin{proof}
Fix $\vec u>\vec r$ with $u_j<\infty$ and $u<s$, where $\frac1u:=\sum_j\frac1{u_j}$, and let $\frac1{t_j}:=\frac1{r_j}-\frac1{u_j}$, $\frac1q:=\frac1u-\frac1s$. By Theorem \ref{thmB} there is $D$ such that for all nonzero $f_j\in\mathbf X_j$, $g_j\in\mathbf X_j'$ there is $\vec W$ with
\begin{equation}\label{n:wts}
 [\vec W]_{\vec u,(\vec r,s)}\le D,\qquad\prod_j\Norm{f_j}_{L^{u_j}_{W_j}}\Norm{g_j}_{L^{u_j'}_{W_j^{-1}}}\le D\prod_j\Norm{f_j}_{\mathbf X_j}\Norm{g_j}_{\mathbf X_j'} .
\end{equation}
By Lemma \ref{basic}(iii) there are $\eta>0$ and $D'$, depending only on $D$, the exponents, $d$ and $n_j$, such that $[\vec W]_{\vec u,(\vec r^{\,\prime\prime},s'')}\le D'$ for all these weights, where $\frac1{r_j''}:=\frac1{u_j}+\frac1{(1+\eta)t_j}$ and $\frac1{s''}:=\frac1u-\frac1{(1+\eta)q}$. We have $r_j<r_j''<u_j$, $u<s''<s$, and $\sum_j\frac1{r_j''}>\frac1u>\frac1{s''}$, $\frac1{s''}<\frac1u<m$. So the implication (c)$\Rightarrow$(a) of Theorem \ref{thmB} for $\vec r^{\,\prime\prime},s''$ gives \eqref{introJM} for these exponents. Now let $\tilde r_j:=r_j''$, $\tilde s:=s''$, and note that $M_{\vec{\hat r},\hat s}$ increases if the $\hat r_j$ increase and if $\hat s$ decreases, by H\"older's inequality.
\end{proof}

Let $E$ be a rearrangement invariant Banach function space in the sense of \cite{BeSh}, with Boyd indices $1\le p^-\le p^+\le\infty$, normalised such that both are $p$ for $L^p$.

\begin{lemma}\label{lem:ri}
Let $p^+<P<\infty$. There is $C$ such that for every cube $Q$ and every $\varphi$ with support in $Q$
\[
 \Norm\varphi_E\le C\,\Norm{\one_Q}_E\Big(\avint_Q\abs\varphi^P\Big)^{1/P}.
\]
\end{lemma}
\begin{proof}
Let the average be $1$ and $a:=\abs Q$. The decreasing rearrangement satisfies $\varphi^*(t)\le(a/t)^{1/P}\one_{(0,a)}(t)\le\sum_{k\ge0}2^{(k+1)/P}\one_{(0,2^{-k}a)}(t)$. Let $\overline E$ be the space on $(0,\infty)$ that represents $E$. By the definition of the Boyd indices the norm of $\one_{(0,2^{-k}a)}$ in $\overline E$ is at most $C_\varepsilon2^{-k(1/p^+-\varepsilon)}\Norm{\one_Q}_E$ for every $\varepsilon>0$. If $\frac1P<\frac1{p^+}-\varepsilon$, then the sum converges.
\end{proof}

\begin{theorem}\label{thm:ri}
Let \eqref{introlim} hold, and let $\vec p$ be such that $r_j<p_j<\infty$ and $p<s$. For $1\le j\le m$ let $E_j$ be a rearrangement invariant Banach function space with the Fatou property, both of whose Boyd indices are equal to $p_j$, let $W_j$ be a matrix weight, and $\mathbf X_j:=\{f:\abs{W_jf}\in E_j\}$. Then \eqref{introJM} holds if and only if $\vec W\in A_{\vec p,(\vec r,s)}$. In particular, this is true for the matrix weighted Lorentz spaces $E_j=L^{p_j,q_j}$ (with an equivalent norm), $1\le q_j\le\infty$.
\end{theorem}
\begin{proof}
That the condition is sufficient is Theorem \ref{thmEx}(b). Let \eqref{introJM} hold, and let $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j}$, $\frac1q:=\frac1p-\frac1s$. By Proposition \ref{prop:open} we can choose $\hat r_j>r_j$ and $\hat s<s$ so close to $r_j$ and $s$ that \eqref{introJM} holds for $\vec{\hat r},\hat s$, that $\hat r_j<p_j$, and that the numbers defined by
\begin{equation}\label{n:PP}
 \frac1{P_j}:=\frac1{p_j}-\Big(\frac1{r_j}-\frac1{\hat r_j}\Big),\qquad\frac1{Q_j}:=\frac1{p_j}+\frac1m\Big(\frac1{\hat s}-\frac1s\Big)
\end{equation}
satisfy $1<Q_j<p_j<P_j<\infty$; recall that $p_j>r_j\ge1$. Let $\frac1{\hat\tau}:=1-\frac1{m\hat s}$. We have
\begin{equation}\label{n:id}
 \frac1{\hat r_j}-\frac1{P_j}=\frac1{t_j},\qquad\sum_j\frac1{Q_j}-\frac1{\hat s}=\frac1q .
\end{equation}
Fix a cube $Q$ and sets $H_j\subseteq Q$ of positive measure on which $\Norm{W_j^{\pm1}}$ is bounded. Constants do not depend on $Q$ and $H_j$. Let $A_j$ be positive definite with $\abs{A_jv}\eqsim(\frac1{\abs Q}\int_{H_j}\abs{W_j^{-1}v}^{t_j})^{1/t_j}$, and $\varphi_j:=\one_{H_j}\Norm{W_j^{-1}A_j^{-1}}^{t_j/P_j}$. Then $\avint_Q\varphi_j^{P_j}\le C$, and as in the proof of Proposition \ref{prop:nec}
\[
 \avint_Q\varphi_j^{\hat r_j}\abs{W_j^{-1}v}^{\hat r_j}\ge\abs{A_jv}^{-t_j\hat r_j/P_j}\frac1{\abs Q}\int_{H_j}\abs{W_j^{-1}v}^{t_j}\ge c\abs{A_jv}^{\hat r_j},
\]
because $\Norm{W_j^{-1}A_j^{-1}}\ge\abs{W_j^{-1}v}\,\abs{A_jv}^{-1}$ and $\frac{t_j\hat r_j}{P_j}+\hat r_j=t_j$. We test \eqref{introJM} for $\vec{\hat r},\hat s$ with $f_j=\varphi_jW_j^{-1}e_a$, where $(e_a)$ is the standard basis, and with $g_j=\psi_jW_j\xi_j$, where $\psi_j\ge0$ is supported in $H_j$, $\avint_Q\psi_j^{Q_j'}\le1$, and $\xi_j$ is a measurable function with values in the standard basis such that $\abs{A_jW_j\xi_j}\ge c\Norm{A_jW_j}$. By Lemma \ref{lem:ri} for $E_j$ and for $E_j'$, whose Boyd indices are both $p_j'<Q_j'$,
\[
 \Norm{f_j}_{\mathbf X_j}\Norm{g_j}_{\mathbf X_j'}\le C\Norm{\one_Q}_{E_j}\Norm{\one_Q}_{E_j'}=C\abs Q .
\]
So $\abs Q A_Q\le\int M_{\vec{\hat r},\hat s}(\vec f,\vec g)\le C\abs Q$, and summing over the choices of the basis vectors we get
\[
 \Big(\avint_Q\prod_j\big(\Norm{A_jW_j}\psi_j\big)^{\hat\tau/m}\Big)^{1/\hat\tau}\le C .
\]
Let $\frac1b:=\sum_j\frac1{mQ_j'}$. The functions $\prod_j\psi_j^{1/m}$ run through all $h\ge0$ supported in $H:=\bigcap_jH_j$ with $\avint_Qh^b\le1$: take $\psi_j:=h^{b/Q_j'}$. By \eqref{n:id}, $\frac1{\hat\tau}-\frac1b=\sum_j\frac1{mQ_j}-\frac1{m\hat s}=\frac1{mq}$. So by duality $\frac1{\abs Q}\int_H\prod_j\Norm{A_jW_j}^q\le C$. Since $\Norm{A_jW_j(x)}\eqsim(\frac1{\abs Q}\int_{H_j}\Norm{W_j(x)W_j(y)^{-1}}^{t_j}\ud y)^{1/t_j}$, the claim follows by monotone convergence with $H_j:=\{y\in Q:\Norm{W_j(y)^{\pm1}}\le k\}$, where $k$ is so large that $\abs H>0$, and $k\to\infty$.
\end{proof}

\begin{remark}
Let the Boyd indices $p_j^-\le p_j^+$ of $E_j$ be different, with $r_j<p_j^-$, $p_j^+<\infty$ and $\sum_j\frac1{p_j^-}>\frac1s$. The same proof, with $p_j^+$ in the definition of $P_j$ and $p_j^-$ in that of $Q_j$, shows that \eqref{introJM} implies the condition on $\vec W$ with the exponents $\frac1{t_j}=\frac1{r_j}-\frac1{p_j^+}$ and $\frac1q=\sum_j\frac1{p_j^-}-\frac1s$. By H\"older's inequality this is weaker than the sufficient condition in Theorem \ref{thmEx}(b).
\end{remark}
\subsection{Variable Lebesgue spaces: proof of Theorem \ref{thmEx}\textup{(c)} and Proposition \ref{propVoff}}\label{sec:var}
For scalar functions and $s>1$ Theorem \ref{thmEx}(c) is contained in \cite[Theorem 1.5]{Cao}. For matrix weights and $m=1$ see \cite{CUP,NP}. For the theory of variable Lebesgue spaces we refer to \cite{CUF,DHHR}. Theorem \ref{thmEx}(c) is the case $\alpha_1=\dots=\alpha_m=0$ of Proposition \ref{propVoff}: then \eqref{pvaroff} is \eqref{pvar}, because $r_j\ge1$, and \eqref{offJM} is \eqref{introJM}. So we prove Proposition \ref{propVoff}. The proof of the sufficiency follows the scalar one in \cite[Section 5.3.2]{Cao}, with reducing matrices. We use the notation from there, and $\frac1{t_j(\cdot)}=\frac1{r_j}-\frac1{p_j(\cdot)}$ for $j\le m$; so $\kappa=\sum_{j=1}^{m+1}\frac1{t_j(\cdot)}$, and all these exponents are bounded, and bounded below by a positive number. Let $p_j^{*\prime}(\cdot)$ be the conjugate exponent of $p_j^*(\cdot)$; it is bounded as well. By H\"older's inequality and by factorisation, $\abs f=\abs f^{u(\cdot)/v(\cdot)}\abs f^{\abs{\alpha_j}u(\cdot)}$ for $\frac1{u(\cdot)}=\frac1{v(\cdot)}+\abs{\alpha_j}$, the spaces satisfy \eqref{offrel}; here we use that they have the Fatou property. We write $u(\cdot)\in\mathrm{LH}$ if $u(\cdot)$ is log-H\"older continuous.

\emph{Necessity.} Suppose that \eqref{offJM} holds. Here the log-H\"older continuity is not used. We use that $\mathbf Y_j'=\{g:\abs{W_j^{-1}g}\in L^{p_j^{*\prime}(\cdot)}\}$ with equivalent norms. Fix $Q$ and let $H_j:=\{y\in Q:\Norm{W_j(y)^{\pm1}}\le k\}$, where $k$ is so large that $H:=\bigcap_jH_j$ has positive measure. Constants do not depend on $Q$ and $k$. Let $A_j$ be positive definite with $\abs{A_jv}\eqsim\Norm{\one_{H_j}\abs{W_j^{-1}v}}_{L^{t_j(\cdot)}}$; note that $t_j(\cdot)\ge r_j\ge1$. Let $u_j:=\one_{H_j}\Norm{W_j^{-1}A_j^{-1}}$ and $\varphi_j:=u_j^{t_j(\cdot)/p_j(\cdot)}$. Then $\Norm{u_j}_{L^{t_j(\cdot)}}\le C$, so $\int\varphi_j^{p_j(\cdot)}=\int u_j^{t_j(\cdot)}\le C$ and $\Norm{\varphi_j}_{L^{p_j(\cdot)}}\le C$. If $\abs{A_jv}=1$, then $\abs{W_j^{-1}v}\le u_j$ on $H_j$, and since $\frac{t_jr_j}{p_j}+r_j=t_j$,
\[
 \int_Q\varphi_j^{r_j}\abs{W_j^{-1}v}^{r_j}\ge\int_{H_j}\abs{W_j^{-1}v}^{t_j(\cdot)}\ge c .
\]
By homogeneity the left-hand side is at least $c\abs{A_jv}^{r_j}$ for all $v$. We test \eqref{offJM} with $f_j=\varphi_jW_j^{-1}e_a$ and $g_j=\psi_jW_j\xi_j$ as in the proof of Proposition \ref{prop:nec}, now with $\Norm{\psi_j}_{L^{p_j^{*\prime}(\cdot)}}\le1$, $\psi_j=0$ outside $H_j$. Then $\abs Q^{1/\sigma}A_Q\le C$. Since $\frac1\sigma-\frac1\tau-\sum_j\frac1{mr_j}=\frac\alpha m+\frac1{ms}-\sum_j\frac1{mr_j}=-\frac\kappa m$, this gives
\[
 \Big(\int_Q\big(Uh\big)^\tau\Big)^{1/\tau}\le C\abs Q^{\kappa/m},\qquad U:=\prod_j\Norm{A_jW_j}^{1/m},\quad h:=\prod_j\psi_j^{1/m}.
\]
Let $\frac1{b(\cdot)}:=\sum_j\frac1{mp_j^{*\prime}(\cdot)}=1-\frac1{mp^*(\cdot)}$. For every $h\ge0$ that is supported in $H$ with $\int h^{b(\cdot)}\le1$ we can take $\psi_j:=h^{b(\cdot)/p_j^{*\prime}(\cdot)}$. We have $\frac1\tau-\frac1{b(\cdot)}=\frac1{mt_{m+1}(\cdot)}$. Let $\lambda:=\Norm{\one_HU}_{L^{mt_{m+1}(\cdot)}}$, which is finite and positive, and $h:=\one_H(U/\lambda)^{mt_{m+1}(\cdot)/b(\cdot)}$. Then $\int h^{b(\cdot)}=1$ and $\int_H(Uh)^\tau=\lambda^\tau\int_H(U/\lambda)^{mt_{m+1}(\cdot)}=\lambda^\tau$. So $\lambda\le C\abs Q^{\kappa/m}$, that is, $\Norm{\one_H\prod_j\Norm{A_jW_j}}_{L^{t_{m+1}(\cdot)}}\le C\abs Q^\kappa$. As $\Norm{A_jW_j(x)}$ is comparable to the norm of the function $y\mapsto\one_{H_j}(y)\Norm{W_j(x)W_j(y)^{-1}}$ in $L^{t_j(\cdot)}_y(Q)$, the claim follows by monotone convergence as $k\to\infty$.\qed

\emph{Sufficiency: preparations.} All exponents below are functions $u(\cdot)$ with $\frac1{u(\cdot)}\in\mathrm{LH}$, $0<u^-\le u^+<\infty$. For $u^-<1$ the norm is a quasi-norm, and $\Norm{\abs f^a}_{L^{u(\cdot)/a}}=\Norm f_{L^{u(\cdot)}}^a$ for $a>0$. We use the generalised H\"older inequality and the following well known fact, see \cite[Section 4.5]{DHHR}: with $(\frac1u)_Q:=\avint_Q\frac1{u(\cdot)}$,
\begin{equation}\label{voneQ}
\begin{gathered}
 \Norm{\one_Q}_{L^{u(\cdot)}}\eqsim\abs Q^{(1/u)_Q}\ \text{ for all }Q,\\
 \Norm{\one_Q}_{L^{u(\cdot)}}\eqsim\abs Q^{1/u(x)}\ \text{ if }\abs Q\le1,\ x\in Q,\qquad\Norm{\one_Q}_{L^{u(\cdot)}}\eqsim\abs Q^{1/u_\infty}\ \text{ if }\abs Q\ge1 .
\end{gathered}
\end{equation}

For $a(\cdot)\ge1$ the next lemma is contained in \cite[Theorem 7.3.27]{DHHR}.

\begin{lemma}\label{vMvar}
Let $\frac1{p(\cdot)}\in\mathrm{LH}$, $0<p^-\le p^+<\infty$, $\delta>0$ and $a(\cdot):=\frac{p(\cdot)}{1+\delta}$. Then
\[
 \mathcal M\varphi(x):=\sup_{Q\ni x}\frac{\Norm{\one_Q\varphi}_{L^{a(\cdot)}}}{\Norm{\one_Q}_{L^{a(\cdot)}}}\qquad\text{satisfies}\qquad\Norm{\mathcal M\varphi}_{L^{p(\cdot)}}\le C\Norm\varphi_{L^{p(\cdot)}} .
\]
\end{lemma}
\begin{proof}
Let $\varphi\ge0$ and $\Norm\varphi_{L^{p(\cdot)}}\le c_0$ with a small constant $c_0\le1$, and let $F:=\varphi^{a(\cdot)}$. Then $\int F^{1+\delta}=\int\varphi^{p(\cdot)}\le1$. For $N>0$ let $e_N(x):=(e+\abs x)^{-N}$. We claim that, for a fixed large $N_1$,
\begin{equation}\label{vkey}
 \mathcal M\varphi(x)^{a(x)}\le C\big(M(F+e_{N_1})(x)+e_{N_1}(x)\big).
\end{equation}
This implies the lemma: we take the power $1+\delta$ and integrate, and use that $M$ is bounded on $L^{1+\delta}$ and that $e_{N_1}\in L^{1+\delta}$ if $N_1>d$. Let $x\in Q$, $n:=\Norm{\one_Q\varphi}_{L^{a(\cdot)}}>0$ and $\lambda:=n/\Norm{\one_Q}_{L^{a(\cdot)}}$. So $\int_Q(\varphi/n)^{a(\cdot)}=1$. By H\"older's inequality and \eqref{voneQ} $\lambda\le C\Norm\varphi_{L^{p(\cdot)}}/\Norm{\one_Q}_{L^{p(\cdot)}}$. We use that for $n>0$ and all $y$
\begin{equation}\label{vdec}
 C^{-1}e_N(y)\le n\le Ce_N(y)^{-1}\quad\Longrightarrow\quad n^{a(y)}\eqsim n^{a_\infty},
\end{equation}
with constants that depend on $N$ and $C$.

\emph{Case 1: $\abs Q\le1$.} If $c_0$ is small, then $n\le1$, and $\lambda^{a(x)}\eqsim n^{a(x)}/\abs Q$ by \eqref{voneQ}. Let $K:=2/a^-$ and $N:=2N_1/a^-$. If $n\ge\abs Q^K$, then $n^{a(y)}\eqsim n^{a(x)}$ for $y\in Q$ by the local log-H\"older continuity. If $n\ge e_N(x)$, then the same is true by \eqref{vdec}, because $e_N(y)\eqsim e_N(x)$ for $y\in Q$. In both cases
\[
 \lambda^{a(x)}\le\frac C{\abs Q}n^{a(x)}\int_Q\Big(\frac\varphi n\Big)^{a(y)}\ud y\le C\avint_QF .
\]
If $n<\abs Q^K$ and $n<e_N(x)$, then $\lambda^{a(x)}\le Cn^{a^-}\abs Q^{-1}\le Cn^{a^-/2}\abs Q^{Ka^-/2-1}\le Ce_{N_1}(x)$.

\emph{Case 2: $\abs Q\ge1$.} If $c_0$ is small, then $\lambda\le1$, and $\lambda^{a_\infty}\eqsim n^{a_\infty}/\abs Q$. We show that
\begin{equation}\label{vbig}
 n^{a_\infty}\le C\int_Q(F+e_{N_1}).
\end{equation}
Let $N\ge N_1/a_\infty$ be large, and
$G:=\{y\in Q:e_N(y)\le n\le e_N(y)^{-1}\}$. If $\int_G(\varphi/n)^{a(\cdot)}\ge\frac12$, then \eqref{vbig} follows from \eqref{vdec}. Otherwise $\int_{Q\setminus G}(\varphi/n)^{a(\cdot)}\ge\frac12$. If $n\le1$, then there is $y\in Q$ with $n<e_N(y)$, and since $\abs Q\ge1$ we have $\int_Qe_{N_1}\ge ce_{N_1}(y)\ge cn^{N_1/N}\ge cn^{a_\infty}$. If $1\le n\le n_0$ with a constant $n_0$, then \eqref{vbig} is clear, since $n^{a(y)}\eqsim n^{a_\infty}$ for all $y$. Let $n>n_0$. Then $Q\setminus G$ is contained in the ball $B$ with centre $0$ and radius $n^{1/N}$, and
\[
 cn\le\Norm{\one_B\varphi}_{L^{a(\cdot)}}\le C\Norm\varphi_{L^{p(\cdot)}}(1+\abs B)^{C_1}\le Cn^{C_2/N},
\]
where $C_1$, $C_2$ do not depend on $N$. So we fix $N>C_2$, and then $n_0$, depending on $N$, so large that this is a contradiction. So \eqref{vbig} holds, and $\lambda^{a_\infty}\le C\avint_Q(F+e_{N_1})$. Finally $\lambda^{a(x)}\le C\lambda^{a_\infty}+Ce_{N_1}(x)$: by \eqref{vdec} with $\lambda$ in place of $n$ this is true if $\lambda\ge e_{N_1/a^-}(x)$, and otherwise $\lambda^{a(x)}\le\lambda^{a^-}\le e_{N_1}(x)$.
\end{proof}

\begin{lemma}\label{vRHv}
Let \eqref{pvaroff} hold, let $p_j(\cdot)\in\mathrm{LH}$ and $\vec W\in A_{\vec p(\cdot),(\vec r,s_\alpha)}$. For a cube $Q$ let $A_{j,Q}$ be positive definite with $\abs{A_{j,Q}v}\eqsim\Norm{\one_Q\abs{W_j^{-1}v}}_{L^{t_j(\cdot)}}/\Norm{\one_Q}_{L^{t_j(\cdot)}}$, and $X_j:=\Norm{W_jA_{j,Q}}$, $Z_j:=\Norm{A_{j,Q}^{-1}W_j^{-1}}$. There are $R>1$ and $C$ that do not depend on $Q$ such that
\begin{equation}\label{vRH}
 \Norm{\one_QZ_j}_{L^{Rt_j(\cdot)}}\le C\abs Q^{\frac1R(1/t_j)_Q},\qquad\Norm[\Big]{\one_Q\prod_jX_j}_{L^{Rt_{m+1}(\cdot)}}\le C\abs Q^{\frac1R(1/t_{m+1})_Q}.
\end{equation}
\end{lemma}
\begin{proof}
For $R=1$ this follows from the definitions and \eqref{voneQ}, since $\sum_j(\frac1{t_j})_Q+(\frac1{t_{m+1}})_Q=\kappa$. In the general case we use the reverse H\"older inequality of Cruz-Uribe and Penrod \cite[Theorem 1.1]{CUP}: if $P(\cdot)\in\mathrm{LH}$, $1\le P^-\le P^+<\infty$, and $\omega$ is a scalar weight with
\[
 [\omega]_{P(\cdot)}:=\sup_Q\abs Q^{-1}\Norm{\one_Q\omega}_{L^{P(\cdot)}}\Norm{\one_Q\omega^{-1}}_{L^{P'(\cdot)}}<\infty,
\]
then there are $R>1$ and $C$, which depend only on $d$, $P(\cdot)$ and an upper bound for $[\omega]_{P(\cdot)}$ (both are given explicitly there), with
\begin{equation}\label{vCUPi}
 \abs Q^{-\frac1R(1/P)_Q}\Norm{\one_Q\omega}_{L^{RP(\cdot)}}\le C\abs Q^{-(1/P)_Q}\Norm{\one_Q\omega}_{L^{P(\cdot)}}\qquad\text{for all }Q.
\end{equation}
\emph{The first estimate.} Fix $l$ and $v\ne0$, and let $u:=\abs{W_l^{-1}v}$ and $\frac1{q_l(\cdot)}:=\frac1{t_{m+1}(\cdot)}+\sum_{i\ne l}\frac1{t_i(\cdot)}$. On a cube $Q$ we have $u\le Z_l\abs{A_{l,Q}v}$ and $u^{-1}\le X_l\abs{A_{l,Q}v}^{-1}$, and $X_l\le\prod_iX_i\prod_{i\ne l}Z_i$ because of $X_iZ_i\ge1$. So by H\"older's inequality and \eqref{vRH} for $R=1$
\[
 \Norm{\one_Qu}_{L^{t_l(\cdot)}}\Norm{\one_Qu^{-1}}_{L^{q_l(\cdot)}}\le C\abs Q^\kappa .
\]
Let $\omega:=u^{1/\kappa}$ and $P(\cdot):=\kappa t_l(\cdot)$. Since $\frac1{t_l(\cdot)}+\frac1{q_l(\cdot)}=\kappa$, we have $P(\cdot)\ge1$, $P'(\cdot)=\kappa q_l(\cdot)$ and $[\omega]_{P(\cdot)}\le C$, with a constant that does not depend on $v$. Now \eqref{vCUPi} gives $\Norm{\one_Qu}_{L^{Rt_l(\cdot)}}\le C\abs Q^{-(1-\frac1R)(1/t_l)_Q}\Norm{\one_Qu}_{L^{t_l(\cdot)}}$. For fixed $Q$ we apply this to $v=A_{l,Q}^{-1}e_i$ and sum over the standard basis.

\emph{The second estimate.} For $v_j\in\C^{n_j}\setminus\{0\}$ let $u:=\prod_j\abs{W_jv_j}$ and $\frac1{t_0(\cdot)}:=\sum_j\frac1{t_j(\cdot)}$. On $Q$ we have $u\le\prod_jX_j\abs{A_{j,Q}^{-1}v_j}$ and $u^{-1}\le\prod_jZ_j\abs{A_{j,Q}^{-1}v_j}^{-1}$. So $\Norm{\one_Qu}_{L^{t_{m+1}(\cdot)}}\Norm{\one_Qu^{-1}}_{L^{t_0(\cdot)}}\le C\abs Q^\kappa$, and we apply \eqref{vCUPi} to $\omega:=u^{1/\kappa}$ and $P(\cdot):=\kappa t_{m+1}(\cdot)$, whose conjugate exponent is $\kappa t_0(\cdot)$. For $v_j=A_{j,Q}e_{i_j}$ we sum over all $(i_1,\dots,i_m)$. By H\"older's inequality and \eqref{voneQ} we may decrease $R$, so that the same $R$ works for all estimates.
\end{proof}

\begin{proof}[Proof of Proposition \ref{propVoff}, sufficiency]
Let $R$ be as in Lemma \ref{vRHv}, $R'':=1-\frac1R$, and
\[
 \frac1{a_j(\cdot)}:=\frac1{r_j}-\frac1{Rt_j(\cdot)}=\frac1{p_j(\cdot)}+\frac{R''}{t_j(\cdot)},\qquad\frac1{b_j(\cdot)}:=\frac1{p_j^{*\prime}(\cdot)}+\frac{R''}{mt_{m+1}(\cdot)} .
\]
Then $\sum_j\frac1{mb_j(\cdot)}+\frac1{mRt_{m+1}(\cdot)}=1-\frac1{mp^*(\cdot)}+\frac1{mt_{m+1}(\cdot)}=\frac1\tau$. Let $f_j\in\mathbf X_j$, $g_j\in\mathbf Y_j'$, $\varphi_j:=\abs{W_jf_j}$ and $\psi_j:=\abs{W_j^{-1}g_j}$. For $x,y\in Q$
\[
 \abs{\pair{f_j(y),g_j(x)}}\le\abs{A_{j,Q}^{-1}f_j(y)}\,\abs{A_{j,Q}g_j(x)}\le Z_j(y)\varphi_j(y)\,X_j(x)\psi_j(x) .
\]
By H\"older's inequality, \eqref{vRH} and \eqref{voneQ},
\begin{align*}
 \Big(\avint_Q(Z_j\varphi_j)^{r_j}\Big)^{1/r_j}&\le C\abs Q^{-\frac1{r_j}+\frac1R(1/t_j)_Q}\Norm{\one_Q\varphi_j}_{L^{a_j(\cdot)}}\le C\frac{\Norm{\one_Q\varphi_j}_{L^{a_j(\cdot)}}}{\Norm{\one_Q}_{L^{a_j(\cdot)}}},\\
 \Big(\avint_Q\prod_j(X_j\psi_j)^{\tau/m}\Big)^{1/\tau}&\le C\abs Q^{-\frac1\tau+\frac1{mR}(1/t_{m+1})_Q}\prod_j\Norm{\one_Q\psi_j}_{L^{b_j(\cdot)}}^{1/m}\le C\prod_j\bigg(\frac{\Norm{\one_Q\psi_j}_{L^{b_j(\cdot)}}}{\Norm{\one_Q}_{L^{b_j(\cdot)}}}\bigg)^{1/m}.
\end{align*}
Since $t_j(\cdot)$ and $t_{m+1}(\cdot)$ are bounded, there is $\delta>0$ with $a_j(\cdot)\le p_j(\cdot)/(1+\delta)$ and $b_j(\cdot)\le p_j^{*\prime}(\cdot)/(1+\delta)$, and by H\"older's inequality and \eqref{voneQ} the quotients increase, up to constants, if we replace $a_j(\cdot)$ and $b_j(\cdot)$ by these larger exponents. Let $\mathcal M_j$ and $\mathcal M_j'$ be the operators of Lemma \ref{vMvar} for $p_j(\cdot)$ and for $p_j^{*\prime}(\cdot)$. Then $M_{\vec r,s}(\vec f,\vec g)\le C\prod_j(\mathcal M_j\varphi_j\,\mathcal M_j'\psi_j)^{1/m}$, and
\[
 \Norm{M_{\vec r,s}(\vec f,\vec g)}_{L^\sigma}\le C\prod_j\Norm{\mathcal M_j\varphi_j}_{L^{p_j(\cdot)}}^{1/m}\Norm{\mathcal M_j'\psi_j}_{L^{p_j^{*\prime}(\cdot)}}^{1/m}\le C\prod_j\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m}
\]
by H\"older's inequality, since $\frac1m\sum_j\big(\frac1{p_j(\cdot)}+\frac1{p_j^{*\prime}(\cdot)}\big)=1+\frac\alpha m=\frac1\sigma$.
\end{proof}

\emph{The target space.} As in the last part of the proof of Proposition \ref{prop:ex}, $\mathbf Y$ is the space of all $h$ with $\abs{\mathbf Wh}\in\prod_jL^{p_j^*(\cdot)}$, and this product is $L^{p^*(\cdot)}$ with an equivalent quasi-norm; for $\Norm h_{L^{p^*(\cdot)}}=1$ use the factors $\abs h^{p^*(\cdot)/p_j^*(\cdot)}$.

\subsection{Morrey spaces}\label{sec:morrey}
For $1<p<\infty$ and $0\le\lambda<1$ let $E_{p,\lambda}$ be the space of all scalar functions $h$ with
\[
 \Norm h_{E_{p,\lambda}}:=\sup_Q\Big(\abs Q^{-\lambda}\int_Q\abs h^p\Big)^{1/p}<\infty,\qquad\text{and let}\quad\frac1\rho:=\frac{1-\lambda}p .
\]
So $\rho\ge p$, and $E_{p,0}=L^p$.

For the maximal operator on $E'$ see also \cite[Theorem 3.7]{NieQ}.

\begin{lemma}\label{lem:mor}
$E:=E_{p,\lambda}$ is a Banach function space with the Fatou property. $M_a$ is bounded on $E$ for $1\le a<p$, and on $E'$ for $1\le a<\rho'$.
\end{lemma}
\begin{proof}
If $G$ is contained in a cube $Q_0$, then $\int_Q\one_G\le\min(\abs Q,\abs{Q_0})\le\abs{Q_0}^{1-\lambda}\abs Q^\lambda$, so $\one_G\in E$. The other properties are clear. Let $\Norm h_E\le1$, let $Q$ be a cube, and $1\le a<p$. Then $\Norm{M_a(h\one_{3Q})}_{L^p(Q)}\le C\abs Q^{\lambda/p}$. On $Q$ the function $M_a(h\one_{\R^d\setminus3Q})$ is at most $C\sup_{R\supseteq Q}(\avint_R\abs h^p)^{1/p}\le C\abs Q^{(\lambda-1)/p}$, because a cube $R$ that meets both $Q$ and $\R^d\setminus3Q$ satisfies $Q\subseteq3R$, and its norm in $L^p(Q)$ is also at most $C\abs Q^{\lambda/p}$. This proves the first claim.

A \emph{block} is a function $\beta\ge0$ that vanishes outside of a cube $Q$ and satisfies $\Norm\beta_{L^{p'}}\le\abs Q^{-\lambda/p}$. Let $B$ be the space of all $g$ with $\abs g\le\sum_kc_k\beta_k$ for blocks $\beta_k$ and numbers $c_k\ge0$ with $\sum_kc_k<\infty$, and let $\Norm g_B$ be the infimum of these sums. By H\"older's inequality $\int\abs{fg}\le\Norm f_E\Norm g_B$. Since $\one_G\in E$ for bounded sets $G$, it follows that $\Norm\cdot_B$ is a norm and that the sums $\sum_kc_k\beta_k$ are finite a.e. If $\sum_i\Norm{g_i}_B<\infty$, then we can add the sums that majorise the $\abs{g_i}$, so $B$ is complete. Bounded functions with bounded support are in $B$, and $\sup_\beta\int\abs f\beta=\Norm f_E$, where the supremum is over all blocks. So $B$ is a Banach function space with $B'=E$ and equal norms. So $E'=B''$. Let $1\le a<\rho'$; then $a<p'$, since $\rho'\le p'$. Let $\beta$ be a block with cube $Q$. The norm of $M_a\beta$ in $L^{p'}(3Q)$ is at most $C\abs Q^{-\lambda/p}$. For $i\ge1$ we have on $3^{i+1}Q\setminus3^iQ$
\[
 M_a\beta\le C\,3^{-id/a}\abs Q^{-1/a}\Norm\beta_{L^a}\le C\,3^{-id/a}\abs Q^{-1/p'-\lambda/p},
\]
and the norm in $L^{p'}$ of this function on $3^{i+1}Q$ is at most
\[
 C\,3^{id(1/p'-1/a)}\abs Q^{-\lambda/p}\le C\,3^{id(1/\rho'-1/a)}\abs{3^{i+1}Q}^{-\lambda/p},\qquad\text{because}\quad\frac1{p'}+\frac\lambda p=\frac1{\rho'} .
\] As $\frac1{\rho'}<\frac1a$, we can sum over $i$ and get $\Norm{M_a\beta}_B\le C$. By Minkowski's inequality and monotone convergence $M_a(\sum_kc_k\beta_k)\le\sum_kc_kM_a\beta_k$, so $M_a$ is bounded on $B$. Let $\Norm g_{E'}\le1$. By Lemma \ref{bidual}(ii) there are $g_i$ in the unit ball of $B$ with $g_i\to g$ a.e. Then $M_ag\le\liminf_iM_ag_i$ by Fatou's lemma, and hence $\int\abs f\,M_ag\le\liminf_i\int\abs f\,M_ag_i\le C\Norm f_E$ for $f\in E$.
\end{proof}

\begin{proposition}\label{prop:morrey}
Let \eqref{introlim} hold, let $r_j<p_j<\infty$ and $0\le\lambda_j<1$, let $\frac1{\rho_j}:=\frac{1-\lambda_j}{p_j}$, and suppose that $\sum_j\frac1{\rho_j}>\frac1s$. For matrix weights $W_1,\dots,W_m$ let $\mathbf X_j:=\{f:\abs{W_jf}\in E_{p_j,\lambda_j}\}$.
\begin{enumerate}[label=(\alph*)]
\item If $\vec W$ belongs to $A_{\vec p,(\vec r,s)}$ and to $A_{\vec\rho,(\vec r,s)}$, then \eqref{introJM} holds.
\item Let $W_j(x)=\abs x^{d\delta_j}I$ with $\delta_j\in\R$. Then \eqref{introJM} holds if and only if
\begin{equation}\label{morpw}
 \sum_{j=1}^m\delta_j>\frac1s-\sum_{j=1}^m\frac1{\rho_j}\qquad\text{and}\qquad\delta_j<\frac1{r_j}-\frac1{\rho_j}\quad(1\le j\le m).
\end{equation}
\end{enumerate}
\end{proposition}
If $\vec W\in A_{\vec p,(\vec r,s)}$, then by Lemma \ref{basic}(iii) the condition in (a) is satisfied if the $\lambda_j$ are small enough, depending on $\vec W$. By (b) for $\lambda_j=0$, with $\rho_j$ in place of $p_j$, and by Proposition \ref{prop:nec} the condition \eqref{morpw} means that $\vec W\in A_{\vec\rho,(\vec r,s)}$. So for these weights the condition $\vec W\in A_{\vec p,(\vec r,s)}$ in (a) is not needed. For scalar functions and $s>1$ part (b) is stated in \cite[Theorem 1.5]{Cao}. Our proof does not use a description of the product of the spaces $\mathbf X_j$. For $m=1$ in the full range and scalar functions the sufficiency in (b) is contained in \cite[Theorem 5.19]{NieM}, and more general scalar weights are considered in \cite[Section 3.3]{NieQ}. For $m=1$ and matrix weights these spaces were considered in \cite[Section 8.2]{Nie} under the assumption that the relevant maximal operators are bounded; part (a) gives a sufficient condition on the weights.
\begin{proof}
For all matrix weights $W_j$ the spaces $\mathbf X_j$ are directional Banach function spaces with the Fatou property, and $\mathbf X_j'=\{g:\abs{W_j^{-1}g}\in E_{p_j,\lambda_j}'\}$ with equal norms. This follows from Lemma \ref{lem:mor}, since $\one_Ge\in\mathbf X_j$ for $e\in\C^{n_j}$ if $G$ is bounded and $\Norm{W_j}$ is bounded on $G$.

(a) is Proposition \ref{prop:ex} with $E_j=E_{p_j,\lambda_j}$, $p_j^-=p_j$ and $p_j^+=\rho_j$, by Lemma \ref{lem:mor}.

(b) \emph{Sufficiency.} Let \eqref{morpw} hold, let $f_j\in\mathbf X_j$ and $g_j\in\mathbf X_j'$ have norm $1$, and put $\phi_j:=\abs x^{d\delta_j}\abs{f_j}$, $\psi_j:=\abs x^{-d\delta_j}\abs{g_j}$. So $\phi_j$ and $\psi_j$ have norm $1$ in $E_j:=E_{p_j,\lambda_j}$ and in $E_j'$. Choose $0\le a_j<\frac1{\rho_j}$ with $\sum_ja_j=\frac1s$, and let $\frac1{\tau_j}:=1-a_j$. Then $1\le\tau_j<\rho_j'$ and $\sum_j\frac1{m\tau_j}=\frac1\tau$, so H\"older's inequality gives
\begin{equation}\label{mor1}
 A_Q(\vec f,\vec g)\le\prod_j\Big(\avint_Q\abs{f_j}^{r_j}\Big)^{\frac1{mr_j}}\Big(\avint_Q\prod_j\abs{g_j}^{\tau/m}\Big)^{1/\tau}\le\prod_j\Big(\avint_Q\abs{f_j}^{r_j}\Big)^{\frac1{mr_j}}\Big(\avint_Q\abs{g_j}^{\tau_j}\Big)^{\frac1{m\tau_j}} .
\end{equation}
If the diameter of $Q$ is at most half of its distance to $0$, then $\abs x$ is comparable to a constant on $Q$, and $A_Q(\vec f,\vec g)\le C\prod_j(M_{r_j}\phi_j\,M_{\tau_j}\psi_j)^{1/m}$ on $Q$. The integral of the right-hand side is at most $C\prod_j(\int M_{r_j}\phi_j\,M_{\tau_j}\psi_j)^{1/m}\le C$ by Lemma \ref{lem:mor}. Every other cube $Q$ is contained in a ball $B_k:=\{\abs x<2^k\}$, $k\in\mathbf Z$, with $\abs{B_k}\le C\abs Q$. With $A_{B_k}$ defined as $A_Q$ it remains to show that $\sum_k2^{kd}A_{B_k}(\vec f,\vec g)\le C$.

Let $D_i:=B_i\setminus B_{i-1}$ and
\[
 x_{j,i}:=2^{-id\lambda_j/p_j}\Norm{\phi_j}_{L^{p_j}(D_i)},\qquad y_{j,i}:=2^{id(a_j-1/\rho_j)}\Norm{\psi_j}_{L^{\tau_j}(D_i)} .
\]
By H\"older's inequality $\Norm{f_j}_{L^{r_j}(D_i)}\le C\,2^{id\varepsilon_j}x_{j,i}$ with $\varepsilon_j:=\frac1{r_j}-\frac1{\rho_j}-\delta_j>0$. So
\[
 \Big(\avint_{B_k}\abs{f_j}^{r_j}\Big)^{1/r_j}\le C\,2^{-kd(\delta_j+1/\rho_j)}\,\overline x_{j,k},\qquad\overline x_{j,k}:=\sum_{i\le k}2^{-(k-i)d\varepsilon_j}x_{j,i} .
\]
We also have $\Norm{g_j}_{L^{\tau_j}(D_i)}\le C\,2^{id(\delta_j+1/\rho_j-a_j)}y_{j,i}$. We use the triangle inequality in $L^\tau$ and then H\"older's inequality on every $D_i$, as in \eqref{mor1}. With $\varepsilon:=\sum_j(\delta_j+\frac1{\rho_j})-\frac1s>0$ and $1-\frac1\tau=\frac1{ms}$ we get
\[
\begin{aligned}
 2^{kd}A_{B_k}(\vec f,\vec g)&\le C\,2^{kd(1-\frac1\tau)}\prod_j\big(2^{-kd(\delta_j+1/\rho_j)}\overline x_{j,k}\big)^{\frac1m}\sum_{i\le k}\prod_j\Norm{g_j}_{L^{\tau_j}(D_i)}^{\frac1m}\\
 &\le C\sum_{i\le k}2^{-(k-i)d\varepsilon/m}\prod_j\big(\overline x_{j,k}\,y_{j,i}\big)^{\frac1m}.
\end{aligned}
\]
We sum over $k$ and use H\"older's inequality for sums. So it is enough to bound, for every $j$, the sum over $i\le k$ of $2^{-(k-i)d\varepsilon/m}\,\overline x_{j,k}\,y_{j,i}$, and by the definition of $\overline x_{j,k}$ this follows from
\begin{equation}\label{mor2}
 \sum_{i\in\mathbf Z}x_{j,i+l}\,y_{j,i}\le C\qquad\text{for all }l\in\mathbf Z,\text{ with $C$ independent of }l .
\end{equation}
We omit $j$. By Lemma \ref{lem:mor} $M_\tau\psi$ (with $\tau=\tau_j$) is in $E'$, so $\psi\in L^\tau(D_i)$ for all $i$. The sum in \eqref{mor2} is $\int\psi h$ with
\[
 h:=\sum_ix_{i+l}\,2^{id(a-1/\rho)}\,\one_{D_i}\Big(\frac\psi{\Norm\psi_{L^\tau(D_i)}}\Big)^{\tau-1},
\]
where the $i$-th term is $0$ if $\psi=0$ a.e.\ on $D_i$. We show that $\Norm h_E\le C$. The norm of $h$ in $L^{1/a}(D_i)$ is at most $x_{i+l}2^{id(a-1/\rho)}$, and $a<\frac1\rho\le\frac1p$. Hence
\begin{equation}\label{mor3}
 \Norm h_{L^p(H)}\le\abs H^{\frac1p-a}\,2^{id(a-\frac1\rho)}x_{i+l}\qquad\text{for measurable }H\subseteq D_i .
\end{equation}
Moreover $x_i\le C$ for all $i$, because $\Norm\phi_E=1$. Let $Q$ be a cube. If its diameter is at most half of its distance to $0$, then it meets at most $C$ of the sets $D_i$, and $\abs Q\le C2^{id}$ for these $i$. So \eqref{mor3} gives $\Norm h_{L^p(Q)}\le C\abs Q^{\frac1p-\frac1\rho}=C\abs Q^{\lambda/p}$. Otherwise $Q\subseteq B_k$ with $\abs{B_k}\le C\abs Q$, and by \eqref{mor3} with $H=D_i$
\[
 \int_Q\abs h^p\le C\sum_{i\le k}2^{id\lambda}x_{i+l}^p .
\]
If $\lambda>0$, then this is at most $C2^{kd\lambda}\le C\abs Q^\lambda$. If $\lambda=0$, then it is at most $C\sum_i\int_{D_i}\phi^p\le C$. This proves \eqref{mor2}.

\emph{Necessity.} Let \eqref{introJM} hold. By Proposition \ref{prop:open} it also holds for some $\tilde r_j>r_j$, $\tilde s<s$ in place of $r_j,s$. Let $G$ be a cube with positive distance to $0$ that is contained in the unit ball, let $Q$ be the cube with centre $0$ and side length $2$, and let $e_j\in\C^{n_j}$ be unit vectors.

Suppose that the second condition in \eqref{morpw} fails for some $j$, say $j=1$. Then $\kappa:=\frac1{\tilde r_1}-\delta_1<\frac1{\rho_1}$. Let $f_1:=\abs x^{-d/\tilde r_1}\one_{\{\abs x<1\}}e_1$, $g_1:=\one_Ge_1$, and $f_j:=g_j:=\one_Ge_j$ for $j\ge2$. Then $\abs{W_1f_1}=\abs x^{-d\kappa}\one_{\{\abs x<1\}}$ is in $E_{p_1,\lambda_1}$, since $\kappa p_1<1-\lambda_1$, and the other functions are in the respective spaces. But $\int_Q\abs{f_1}^{\tilde r_1}=\infty$, so $A_Q(\vec f,\vec g)=\infty$ for the exponents $\tilde r_j,\tilde s$, a contradiction.

Suppose that the first condition fails. Then $\sum_j(1-\frac1{\rho_j}-\delta_j)>m-\frac1{\tilde s}$. So there are $\gamma_j<1-\frac1{\rho_j}-\delta_j$ with $\sum_j\gamma_j=m-\frac1{\tilde s}=\frac m{\tilde\tau}$, where $\frac1{\tilde\tau}:=1-\frac1{m\tilde s}$. Let $g_j:=\abs x^{-d\gamma_j}\one_{\{\abs x<1\}}e_j$ and $f_j:=\one_Ge_j$. For $\Norm f_{\mathbf X_j}\le1$ H\"older's inequality on the sets $D_i$, $i\le0$, gives
\[
 \int\abs{\pair{f,g_j}}\le C\sum_{i\le0}2^{-id(\gamma_j+\delta_j)}\,2^{id\lambda_j/p_j}\,2^{id/p_j'}=C\sum_{i\le0}2^{id(1-\frac1{\rho_j}-\delta_j-\gamma_j)}<\infty .
\]
So $g_j\in\mathbf X_j'$. But $A_Q(\vec f,\vec g)^{\tilde\tau}\ge c\int_{\{\abs x<1\}}\prod_j\abs x^{-d\gamma_j\tilde\tau/m}\ud x=c\int_{\{\abs x<1\}}\abs x^{-d}\ud x=\infty$ for the exponents $\tilde r_j,\tilde s$, a contradiction.
\end{proof}

\subsection{Necessity of the maximal condition: proof of Theorem \ref{thmnecfam}}\label{sec:nec}
We prove Theorem \ref{thmnecfam} and the last claim in Theorem \ref{thmF} together. Let \eqref{offlim} hold with $\alpha\le0$; the case of Theorem \ref{thmnecfam} is $\alpha_j=0$ and $\mathbf Y_j=\mathbf X_j$ for all $j$. Fix a strictly admissible $\vec p$, that is, \eqref{admC} holds with $p_j>r_j$ and $p^*<s$. Then $p^*<\infty$, but some of the $p_j$ may be infinite. Let $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j}$, $\frac1q:=\frac1{p^*}-\frac1s$ and $\frac1\sigma:=1+\frac\alpha m$. We test with operators that are built from sparse families. Let $\mathcal S$ be a finite sparse family of cubes of one dyadic lattice. For $Q\in\mathcal S$ and $x\in Q$ let $i_Q(x)$ be the number of the cubes $R\in\mathcal S$ with $x\in R\subsetneq Q$. We consider the operators
\begin{equation}\label{TSop}
 T(h_1,\dots,h_m):=\sum_{Q\in\mathcal S}\varepsilon_Q\lambda_Q\Big(\prod_{j=1}^m\avint_Qh_j\varphi_{j,Q}\Big)(1+i_Q)^{2m}\,\psi_Q\one_Q
\end{equation}
with $\varepsilon_Q\in\{-1,1\}$, bounded functions $\varphi_{j,Q},\psi_Q$ on $Q$ such that $\langle\varphi_{j,Q}\rangle_{r_j',Q}\le1$ and $\langle\psi_Q\rangle_{s,Q}\le1$, and numbers $\lambda_Q>0$ such that
\begin{equation}\label{lamQ}
 \lambda_Q=1\ \text{ for all }Q\in\mathcal S\quad\text{if }\alpha=0,\qquad\sum_{Q\in\mathcal S}\abs Q\,\lambda_Q^{1/\abs\alpha}\le1\quad\text{if }\alpha<0 .
\end{equation}
The factor $(1+i_Q)^{2m}$ does not affect the weighted bounds, and it will allow us to sum over all cubes that contain a given point.

\begin{lemma}\label{lem:TSbd}
For every $t$ there is $C(t)$, depending only on $t$, $d$, $m$, $n_j$, $\eta$ and the exponents, such that every operator $T$ in \eqref{TSop} satisfies
\[
 \Norm{\widetilde T(f_1,\dots,f_m)}_{L^{p^*}_{\mathbf W}}\le C(t)\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{W_j}}\qquad(f_j\in L^\infty_c)
\]
for all tuples of matrix weights $\vec W$ of sizes $n_1,\dots,n_m$ with $[\vec W]_{\vec p,(\vec r,s_\alpha)}\le t$.
\end{lemma}
\begin{proof}
Let $A_{j,Q}$, $X_{j,Q}$ and $Z_{j,Q}$ be as in Section \ref{sec:prelim}. By Lemma \ref{basic}(iii) there is $\delta>0$, depending on $t$, with $\langle\prod_jX_{j,Q}\rangle_{(1+\delta)q,Q}\le C$ and $\langle Z_{j,Q}\rangle_{(1+\delta)t_j,Q}\le C$ for all cubes $Q$. The vector $\avint_Qf_j\varphi_{j,Q}$ is $A_{j,Q}$ times the average of $A_{j,Q}^{-1}f_j\varphi_{j,Q}$, and $\abs{A_{j,Q}^{-1}f_j}\le Z_{j,Q}\abs{W_jf_j}$. So H\"older's inequality gives
\[
 \Big|W_j(x)\avint_Qf_j\varphi_{j,Q}\Big|\le X_{j,Q}(x)\,\langle A_{j,Q}^{-1}f_j\rangle_{r_j,Q}\le C\,X_{j,Q}(x)\,\langle W_jf_j\rangle_{\tilde p_j,Q},
\]
where $\frac1{\tilde p_j}:=\frac1{r_j}-\frac1{(1+\delta)t_j}>\frac1{p_j}$. We multiply these estimates, use that the norm of a tensor product of vectors is the product of the norms, and find on $Q$
\[
 \Big|\mathbf W\bigotimes_{j=1}^m\avint_Qf_j\varphi_{j,Q}\Big|\le C\Big(\prod_{j=1}^mX_{j,Q}\Big)\prod_{j=1}^m\langle W_jf_j\rangle_{\tilde p_j,Q} .
\]
Since $\mathcal S$ is sparse, $\abs{\{x\in Q:i_Q(x)\ge i\}}\le Ce^{-ci}\abs Q$ for all $i$. Hence $\langle(1+i_Q)^{2m}\rangle_{a,Q}\le C_a$ for all $a<\infty$, and $\langle(1+i_Q)^{2m}\psi_Q\rangle_{\tilde s,Q}\le C_{\tilde s}$ for every $\tilde s<s$. Let $p^*\le1$ and choose $\tilde s<s$ so close to $s$ that $\frac1{p^*}\ge\frac1{\tilde s}+\frac1{(1+\delta)q}$. Then
\begin{align*}
 \Norm{\widetilde T(\vec f)}_{L^{p^*}_{\mathbf W}}^{p^*}&\le C\sum_{Q\in\mathcal S}\abs Q\,\lambda_Q^{p^*}\Big(\prod_j\langle W_jf_j\rangle_{\tilde p_j,Q}^{p^*}\Big)\langle(1+i_Q)^{2m}\psi_Q\rangle_{\tilde s,Q}^{p^*}\,\Big\langle\prod_jX_{j,Q}\Big\rangle_{(1+\delta)q,Q}^{p^*}\\
 &\le C\sum_{Q\in\mathcal S}\abs Q\,\lambda_Q^{p^*}\prod_j\langle W_jf_j\rangle_{\tilde p_j,Q}^{p^*} .
\end{align*}
As $\frac1{p^*}=\abs\alpha+\sum_j\frac1{p_j}$, this is at most $C\prod_j\Norm{W_jf_j}_{L^{p_j}}^{p^*}$ by H\"older's inequality for sums and \eqref{lamQ}, because $\mathcal S$ is sparse and $\tilde p_j<p_j$; if $p_j=\infty$, then we use $\langle W_jf_j\rangle_{\tilde p_j,Q}\le\Norm{W_jf_j}_{L^\infty}$. For $p^*>1$ we test $\abs{\mathbf W\widetilde T(\vec f)}$ with nonnegative $g\in L^{(p^*)'}$, and use $\avint_Q(1+i_Q)^{2m}\abs{\psi_Q}\big(\prod_jX_{j,Q}\big)g\le C\langle g\rangle_{a,Q}$ with some $a<(p^*)'$.
\end{proof}

\begin{lemma}\label{lem:TSlow}
Let $\mathcal S$ be as above and $f_j\in\mathbf X_j\cap L^\infty_c$. Suppose that $\Norm{\widetilde T(\vec f)}_{\mathbf Y}\le D\prod_j\Norm{f_j}_{\mathbf X_j}$ for all operators $T$ in \eqref{TSop}. Then for all $g_j\in\mathbf Y_j'$
\[
 \Big(\sum_{Q\in\mathcal S}\abs Q\,A_Q(\vec f,\vec g)^\sigma\Big)^{1/\sigma}\le C\,D^{1/m}\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m},
\]
where $C$ depends only on $m$ and the $n_j$.
\end{lemma}
\begin{proof}
For $Q\in\mathcal S$ let $K_{j,Q}\subseteq\C^{n_j}$ be the set of all vectors $\avint_Qf_j\varphi$ with bounded $\varphi$ and $\langle\varphi\rangle_{r_j',Q}\le1$, and let
\[
 \rho_{j,Q}(v):=\Big(\avint_Q\abs{\pair{f_j(y),v}}^{r_j}\ud y\Big)^{1/r_j}=\sup_{u\in K_{j,Q}}\abs{\pair{u,v}} .
\]
By Lemma \ref{detlem} there are $u_{j,Q,1},\dots,u_{j,Q,n_j}\in K_{j,Q}$ with $\rho_{j,Q}(v)\le2\sum_l\abs{\pair{u_{j,Q,l},v}}$ for all $v$. Let $u_{j,Q,l}=\avint_Qf_j\varphi_{j,Q,l}$, and let $F_Q(x):=\prod_j\rho_{j,Q}(g_j(x))$. Then $A_Q(\vec f,\vec g)=(\avint_QF_Q^{\tau/m})^{1/\tau}$ with $\frac1\tau+\frac1{ms}=1$. By duality there are bounded functions $\psi_Q\ge0$ with $\langle\psi_Q\rangle_{s,Q}\le1$ and
\begin{equation}\label{psiQ}
 A_Q(\vec f,\vec g)\le2\avint_Q(\psi_QF_Q)^{1/m};
\end{equation}
if $A_Q(\vec f,\vec g)=\infty$ for some $Q$, then for this $Q$ we choose $\psi_Q$ such that the right-hand side is larger than a given number. Let $\lambda_Q$ satisfy \eqref{lamQ}. For $\vec l=(l_1,\dots,l_m)$ let $T_{\vec l}$ be the operator \eqref{TSop} with $\varphi_{j,Q}:=\varphi_{j,Q,l_j}$ and these $\psi_Q$ and $\lambda_Q$. Then
\[
 \pair{\widetilde{T_{\vec l}}(\vec f),g_1\otimes\dots\otimes g_m}=\sum_{Q\in\mathcal S}\varepsilon_Q\lambda_Q(1+i_Q)^{2m}\psi_Q\one_QF_{Q,\vec l}\,,\qquad F_{Q,\vec l}:=\prod_j\pair{u_{j,Q,l_j},g_j},
\]
and $F_Q\le C\sum_{\vec l}\abs{F_{Q,\vec l}}$. For fixed $x$ the numbers $i_Q(x)$, $x\in Q\in\mathcal S$, are different from each other, because these cubes are nested. So $\sum_{Q\ni x}(1+i_Q(x))^{-2}\le2$. If $\Sigma$ denotes the sum of the numbers $\lambda_Q^{1/m}\abs Q\avint_Q(\psi_QF_Q)^{1/m}$ over $Q\in\mathcal S$, then
\begin{align*}
 \Sigma=\int\sum_{Q\in\mathcal S}\one_Q(\lambda_Q\psi_QF_Q)^{1/m}&\le2\int\sup_{Q\in\mathcal S}\one_Q\big((1+i_Q)^{2m}\lambda_Q\psi_QF_Q\big)^{1/m}\\
 &\le C\sum_{\vec l}\int\Big(\sum_{Q\in\mathcal S}\one_Q\abs{(1+i_Q)^{2m}\lambda_Q\psi_QF_{Q,\vec l}}^2\Big)^{1/(2m)} .
\end{align*}
By Khintchine's inequality for the exponent $\frac1m$ the last integral is at most $C$ times the mean over independent random signs $\varepsilon_Q$ of
\[
 \int\abs{\pair{\widetilde{T_{\vec l}}(\vec f),g_1\otimes\dots\otimes g_m}}^{1/m}\le\Norm{\widetilde{T_{\vec l}}(\vec f)}_{\mathbf Y}^{1/m}\prod_j\Norm{g_j}_{\mathbf Y_j'}^{1/m}.
\]
So $\Sigma\le CD^{1/m}\prod_j\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m}$. In particular no $A_Q(\vec f,\vec g)$ is infinite, and by \eqref{psiQ} the sum $\sum_{Q\in\mathcal S}\abs Q\,\lambda_Q^{1/m}A_Q(\vec f,\vec g)$ has the same bound. For $\alpha=0$ this is the claim. For $\alpha<0$ we take the supremum over all $\lambda_Q$ with \eqref{lamQ}. Since $\frac{\abs\alpha}m+\frac1\sigma=1$, the claim follows by duality for sums.
\end{proof}

\begin{proposition}\label{prop:TSnec}
Let $\mathbf X_j,\mathbf Y_j$ be directional Banach function spaces over $\C^{n_j}$. Suppose that there is a constant $D$ such that
\[
 \Norm{\widetilde T(\vec f)}_{\mathbf Y}\le D\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}\qquad\text{for all }f_j\in\mathbf X_j\cap L^\infty_c
\]
and all operators $T$ of the form \eqref{TSop}, for all $\mathcal S$. Then \eqref{offJM} holds.
\end{proposition}
\begin{proof}
By Lemma \ref{lem:TSlow}
\[
 \Big(\sum_{Q\in\mathcal S}\abs Q\,A_Q(\vec f,\vec g)^\sigma\Big)^{1/\sigma}\le C\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m}
\]
for finite sparse families of cubes of one dyadic lattice, for $f_j\in\mathbf X_j\cap L^\infty_c$ and then for all $f_j\in\mathbf X_j$ by monotone convergence. The proof of (d)$\Rightarrow$(a) in Theorem \ref{thmB} only uses sparse families $\mathcal S$ of cubes of finitely many dyadic lattices, and it shows that for bounded $f_j,g_j$ with bounded support the supremum of $A_Q(\vec f,\vec g)$ over the cubes $Q\ni z$ in question is at most $C\sup_{z\in S\in\mathcal S}A_S(\vec f,\vec g)$. The $L^\sigma$ norm of this supremum is at most $(\sum_{S\in\mathcal S}\abs S\,A_S(\vec f,\vec g)^\sigma)^{1/\sigma}$, and this is the limit of the sums over finite subfamilies. So we obtain \eqref{offJM}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thmnecfam} and of the second claim in Theorem \ref{thmF}]
Let $\mathcal F$ be the family of all tuples $(\widetilde T(\vec f),f_1,\dots,f_m)$ with $T$ as in \eqref{TSop}, for all $\mathcal S$, and $f_j\in L^\infty_c$. Let $\phi(t)$ be the smallest number that can be taken as $C(t)$ in Lemma \ref{lem:TSbd} for all these operators and all matrix weights with constant at most $t$, or $0$ if there are no such weights. Then $\phi$ is finite and nondecreasing, and $\mathcal F$ satisfies the weighted estimate with this $\phi$. By assumption there is $C$ with $\Norm h_{\mathbf Y}\le C\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $(h,f_1,\dots,f_m)\in\mathcal F$ with $f_j\in\mathbf X_j$. This is the hypothesis of Proposition \ref{prop:TSnec}, and \eqref{offJM} follows. For $\alpha_j=0$ and $\mathbf Y_j=\mathbf X_j$ this is \eqref{introJM}.
\end{proof}

\subsection{Preparations for the proof of \textup{(a)}$\Rightarrow$\textup{(b)} in Theorem \ref{TJ}}\label{sec:pTJc}
This proof takes up the subsections up to Subsection \ref{sec:pend}. By Lemma \ref{redbid}, and because the norms of $\mathbf X_j''$ and $\mathbf Y_j'''=\mathbf Y_j'$ are not larger than those of $\mathbf X_j$ and $\mathbf Y_j'$, it is enough to consider $(\mathbf X_j'',\mathbf Y_j'')_j$. So we assume from now on that $\mathbf X_j''=\mathbf X_j$ and $\mathbf Y_j''=\mathbf Y_j$ with equal norms, and that \eqref{JMc}, \eqref{rel-b}, and \eqref{rel-d} if $\alpha_j<0$ hold. As in Cao's proof for scalar functions \cite[Section 3]{Cao}, the weights are obtained from a fixed point of a relation which is convex in logarithmic coordinates. For matrices we use convexity with respect to geometric means of matrices, and we replace the use of products of Banach function spaces by a factorisation lemma of Lozanovskii type (Lemma \ref{loz}) and by Lemma \ref{minimax}. Both are proved by means of extremal problems. In the sequel $\vec p$ is admissible and $C$ depends only on $d,m,n_j,c_0$ and the exponents; the dependence on $C_M$ is always indicated. Put
\begin{equation}\label{theta}
 \theta_j:=\frac{\sigma_j}{p_j}\in[0,1],\qquad\text{so that}\quad1-\theta_j=\frac{\sigma_j}{(p_j^*)'},
\end{equation}
because $\frac1{p_j}+\frac1{(p_j^*)'}=1+\alpha_j$. The following identities will be used:
\begin{equation}\label{ids}
 \frac1{t_j}+\frac1{p_j}=\frac1{r_j},\qquad\frac1q+\sum_j\frac1{(p_j^*)'}=m-\frac1s=\frac m\tau,\qquad\sum_j\frac1{(p_j^*)'}+\sum_j\frac1{p_j}=m+\alpha=\frac m\sigma .
\end{equation}

We proceed as follows. Pointwise the unknown weights are described by pairs of matrix functions $P_j$, $R_j$ with $f_j\in P_j\overline B$ and $g_j\in R_j\overline B$, where $\overline B$ is the closed unit ball. For two such tuples $a,a'$ we consider the relation $\mathcal C_Q(a,a')\le C_*$ in \eqref{rel}. It is defined in such a way that a tuple $a$ with $\mathcal C_Q(a,a)\le C_*$ for all $Q$ yields the required weights. Proposition \ref{onestep} says that for every $a$ there is $a'$ with $\mathcal C_Q(a,a')\le C_*$ for all $Q$ in a given finite family. This is where the maximal condition is used. Since the relation is preserved by geometric means, a fixed point is then obtained from iterated geometric means of the iterates, in the spirit of the Rubio de Francia algorithm.

\subsection{Geometric means of matrices}
Let $\mathbb P_n$ be the set of positive definite $n\times n$ matrices with the metric $\operatorname{dist}(A,B):=\Norm{\log(A^{-1/2}BA^{-1/2})}_{HS}$. For $0\le t\le1$ let $A\#_tB:=A^{1/2}(A^{-1/2}BA^{-1/2})^tA^{1/2}$ be the weighted geometric mean. In the theory of matrix weights such means were used by Bownik and Cruz-Uribe \cite{BCU} for the converse direction of the Jones factorisation. We use some well known facts, see \cite[Chapters 4 and 6]{Bh}. The mean $\#_t$ is monotone in both variables and homogeneous, $(A\#_tB)^{-1}=A^{-1}\#_tB^{-1}$, and
\begin{equation}\label{geo1}
 \pair{(A\#_tB)v,v}\le\pair{Av,v}^{1-t}\pair{Bv,v}^t ;
\end{equation}
with $X:=A^{-1/2}BA^{-1/2}$ and $w:=A^{1/2}v$ this is Jensen's inequality $\pair{X^tw,w}\le\pair{Xw,w}^t\abs w^{2(1-t)}$.
The metric is complete, $\operatorname{dist}(A,A\#_tB)=t\operatorname{dist}(A,B)$, and
\begin{gather}
 \operatorname{dist}(A\#_tB,A'\#_tB')\le(1-t)\operatorname{dist}(A,A')+t\operatorname{dist}(B,B'),\label{geo3}\\
 \operatorname{dist}(C,A\#_{1/2}B)^2\le\tfrac12\operatorname{dist}(C,A)^2+\tfrac12\operatorname{dist}(C,B)^2-\tfrac14\operatorname{dist}(A,B)^2 .\label{semi}
\end{gather}
We call a set \emph{convex with respect to geometric means} if it contains $A\#_tB$ for all $0\le t\le1$ whenever it contains $A$ and $B$, and we use the same words for a function $\varphi$ with $\varphi(A\#_tB)\le(1-t)\varphi(A)+t\varphi(B)$. For positive numbers this is convexity in the variable $\log A$. In the rest of this section, convexity in $\mathbb P_n$ and in the space $\mathcal X$ defined below is always meant in this sense.

We describe an invertible matrix $P$ through the set $P\overline B$, $\overline B$ the closed unit ball, and through $PP^*\in\mathbb P_n$. All expressions below depend only on $PP^*$, and we choose $P$ positive definite unless stated otherwise. Note that $\Norm{P_1^{-1}P_2}^2$ is the smallest $c$ with $P_2P_2^*\le cP_1P_1^*$. So by monotonicity and homogeneity $\log\Norm{P_1^{-1}P_2}$ is convex in $(P_1P_1^*,P_2P_2^*)\in\mathbb P_n\times\mathbb P_n$, and it is Lipschitz.

For a directional space $\mathbf X$ and a measurable $P$ with values in the matrices we write $P\in\mathbf X[\mathcal K]$ if $\Norm P_{\mathbf X}:=\sup\{\Norm{Pu}_{\mathbf X}:\abs u\le1\}<\infty$, the supremum being over measurable $u:\R^d\to\overline B$. If $PP^*=P_0P_0^*\#_tP_1P_1^*$, then \eqref{geo1} for the support functions $\abs{P^*v}$ gives $\abs{P^*v}\le(1-t)\abs{P_0^*v}+t\abs{P_1^*v}$, so, using duality for the norms,
\begin{equation}\label{geo2}
 P\overline B\subseteq(1-t)P_0\overline B+tP_1\overline B,\qquad\Norm P_{\mathbf X}\le(1-t)\Norm{P_0}_{\mathbf X}+t\Norm{P_1}_{\mathbf X}.
\end{equation}
Similarly, if $PP^*=P_0P_0^*+P_1P_1^*$, then $P_0\overline B\cup P_1\overline B\subseteq P\overline B\subseteq P_0\overline B+P_1\overline B$, so $\Norm P_{\mathbf X}\le\Norm{P_0}_{\mathbf X}+\Norm{P_1}_{\mathbf X}$. We call this $P$ the \emph{sum} of $P_0$ and $P_1$.

For matrix functions $P_j,R_j$ let $M_{\vec r,s}(\vec P,\vec R)$ be defined by \eqref{jointM} with $\Norm{P_j(y)^*R_j(x)}$ in place of $\abs{\pair{f_j(y),g_j(x)}}$. Since $\Norm{P_j(y)^*R_j(x)}\le\sum_{a,b}\abs{\pair{P_j(y)e_a,R_j(x)e_b}}$, \eqref{JMc} gives
\begin{equation}\label{JMbody}
 \Norm{M_{\vec r,s}(\vec P,\vec R)}_{L^\sigma}\le C\,C_M
\end{equation}
if for every $j$ the columns of $P_j$ and of $R_j$ are in the first and in the second space of one of the pairs $\mathcal P_j^0,\mathcal P_j^1$, respectively, with quasi-norms at most $C$.

Let nonzero $f_j\in\mathbf X_j$ and $g_j\in\mathbf Y_j'$ be given. By homogeneity we may assume that all norms are equal to $1-\varepsilon_0$, where $\varepsilon_0\in(0,\frac12]$; the constants $C$ do not depend on $\varepsilon_0$. By Lemmas \ref{bidual}(i) and \ref{satur} there are $\mathbb P_{n_j}$-valued functions in $\mathbf X_j[\mathcal K]$, $\mathbf X_j'[\mathcal K]$, $\mathbf Y_j[\mathcal K]$ and $\mathbf Y'_j[\mathcal K]$. Hence there are $\mathbb P_{n_j}$-valued $P_j^0,R_j^0$ with
\begin{equation}\label{start}
 f_j\in P_j^0\overline B,\quad g_j\in R_j^0\overline B\ \text{ a.e.},\qquad\Norm{P_j^0}_{\mathbf X_j}\le1,\quad\Norm{R_j^0}_{\mathbf Y_j'}\le1;
\end{equation}
take $P^0_j(P^0_j)^*:=f_jf_j^*+\varepsilon E_jE_j^*$ with a fixed $\mathbb P_{n_j}$-valued $E_j\in\mathbf X_j[\mathcal K]$ and small $\varepsilon>0$, and similarly for $R_j^0$. There are also $\mathbb P_{n_j}$-valued functions whose columns are in the spaces that occur in \eqref{pairs}, for instance products of the functions above with a positive function in $L^{1/\alpha_j}$. Since $M_{\vec r,s}$ is finite a.e.\ in \eqref{JMbody}, we can use such functions for the other indices and see that $\Norm P^{r_j}$ is locally integrable if the columns of $P$ are in the first space of $\mathcal P_j^0$ or $\mathcal P_j^1$.

\subsection{Factorisation}
Choose a bounded function $\kappa>0$ with $\int\kappa\leq1$ and
\begin{equation}\label{kappa}
 \int\kappa\,\Norm{(P_j^0)^{-1}P}\le C\Norm P_{\mathbf X_j},\qquad\int\kappa\,\Norm{(R_j^0)^{-1}R}\le C\Norm R_{\mathbf Y_j'}\qquad(1\le j\le m)
\end{equation}
for all $P,R$. This is possible: if $E'_j\in\mathbf X_j'[\mathcal K]$ is $\mathbb P_{n_j}$-valued, then $\Norm{(P_j^0)^{-1}P}\le\Norm{(E_j'^*P_j^0)^{-1}}\Norm{E_j'^*P}$ and $\int\Norm{E_j'^*P}\le C\Norm P_{\mathbf X_j}$, and similarly for $R$ with a function in $\mathbf Y_j[\mathcal K]$.

For $n_j=1$ the next lemma is the factorisation theorem of Lozanovskii \cite{Loz} for the densities $\nu$ that we need; for matrices we obtain the factorisation by maximising a determinant, as Lewis \cite[Theorem 1.1]{Lew} did for norms of linear operators between finite dimensional spaces.

\begin{lemma}\label{loz}
Let $\nu\ge0$, $\int\nu=1$ and $\nu\le k\kappa$ for some $k<\infty$. For $\mathbf X=\mathbf X_j$ (or $\mathbf X=\mathbf Y_j'$) there is a measurable $P$ with values in the positive semidefinite matrices, invertible a.e.\ on $\{\nu>0\}$, such that $\Norm P_{\mathbf X}\le1$ and
\[
 \int\nu\,\abs{P^{-1}h}\le n_j\Norm h_{\mathbf X}\quad\text{for all }h\in\mathbf X;\qquad\text{so}\quad U:=\nu\,(P^*)^{-1}\ \text{ satisfies }\ \Norm U_{\mathbf X'}\le n_j .
\]
Here the integral is over $\{\nu>0\}$, and $U:=0$ on $\{\nu=0\}$.
\end{lemma}
\begin{proof}
(For $\mathbf X=\mathbf Y_j'$ replace $P_j^0$ by $R_j^0$ in this proof.) Let $D(P):=\int\nu\log\det P$ and let $P$ run through the positive semidefinite functions with $\Norm P_{\mathbf X}\le1$. By \eqref{kappa}, $\nu\le k\kappa$ and $\log\det((P^0_j)^{-1}P)\le n_j\log^+\Norm{(P_j^0)^{-1}P}$, the numbers $D(P)-D(P_j^0)$ (defined by the integral of the difference) are bounded above. Only these differences are used below. The function $P_j^0$ is admissible, so the supremum is not $-\infty$. Let $(P_i)$ be a maximising sequence with $D(P_i)>-\infty$ for all $i$; so $P_i$ is invertible a.e.\ on $\{\nu>0\}$. We show that a subsequence converges a.e.\ on $\{\nu>0\}$, because $\log\det$ is strictly concave in the usual sense. For $A,B\in\mathbb P_{n_j}$ let
\[
 \Delta(A,B):=\log\det\tfrac12(A+B)-\tfrac12\log\det A-\tfrac12\log\det B=\sum_l\log\cosh(\tfrac12\log\lambda_l),
\]
where $\lambda_l$ are the eigenvalues of $A^{-1/2}BA^{-1/2}$. So $\Delta\ge0$ and $\operatorname{dist}(A,B)\le C(\Delta(A,B)+\Delta(A,B)^{1/2})$. The functions $\frac12(P_i+P_l)$ are also admissible, and therefore $\int\nu\,\Delta(P_i,P_l)\to0$ as $i,l\to\infty$. After passing to a subsequence we have $\int\nu\,\Delta(P_i,P_{i+1})\le4^{-i}$. Then $\sum_i\operatorname{dist}(P_i,P_{i+1})<\infty$ a.e.\ on $\{\nu>0\}$, so $P_i$ converges there to a function $P$ with values in $\mathbb P_{n_j}$. We put $P:=0$ on $\{\nu=0\}$. The ideal property and the Fatou property, which holds since $\mathbf X''=\mathbf X$, give $\Norm P_{\mathbf X}\le1$. The positive parts of $\log\det((P_j^0)^{-1}P_i)$ are uniformly integrable with respect to $\nu$, because $\int\kappa\Norm{(P_j^0)^{-1}P_i}\le C$. So Fatou's lemma shows that $P$ is a maximiser.

Let $\Norm h_{\mathbf X}\le1$, $\phi:=\abs{P^{-1}h}$, let $u$ be a measurable unit vector field with $P^{-1}h=\phi u$ on $\{\nu>0\}$, and for $0<\varepsilon<1$ put $P_\varepsilon:=(1-\varepsilon)P+\varepsilon\,h\otimes u^*$. Then $P_\varepsilon\overline B\subseteq(1-\varepsilon)P\overline B+\varepsilon\{ch:\abs c\le1\}$, so $\Norm{P_\varepsilon}_{\mathbf X}\le1$, and passing to $(P_\varepsilon P_\varepsilon^*)^{1/2}$ we see that $D(P_\varepsilon)\le D(P)$, with $\abs{\det P_\varepsilon}$ in $D(P_\varepsilon)$. But $\abs{\det P_\varepsilon}=(1-\varepsilon)^{n_j}(1+\frac\varepsilon{1-\varepsilon}\phi)\det P$. Hence $\int\nu\log(1+\frac\varepsilon{1-\varepsilon}\phi)\le-n_j\log(1-\varepsilon)$. Divide by $\varepsilon$ and let $\varepsilon\to0$; Fatou's lemma gives $\int\nu\phi\le n_j$. Finally $\abs{\pair{h,Uv}}\le\nu\abs{P^{-1}h}$ for $\abs v\le1$.
\end{proof}

\subsection{A convex relation}
Let $\mu:=\kappa\ud x$. In this subsection we identify $P_j$ and $R_j$ with $P_jP_j^*$ and $R_jR_j^*$: distances and means are always those of the matrices $P_jP_j^*$, $R_jR_j^*$. Let $\mathcal X$ be the space of all $a=(P_1,\dots,P_m,R_1,\dots,R_m)$ of measurable functions with values in $\prod_j(\mathbb P_{n_j}\times\mathbb P_{n_j})$ whose distance to $a^0:=(P_j^0,R_j^0)_j$ is square integrable with respect to $\mu$; here the distance of two tuples of matrices is the square root of the sum of the squares of the distances of their components. With the $L^2(\mu)$-distance, which we also denote by $\operatorname{dist}$, $\mathcal X$ is a complete metric space. We define $a\#_ta'$ pointwise and in every component. By integration \eqref{geo3}, \eqref{semi} and the identity before them remain true in $\mathcal X$, and in $\mathcal X\times\mathcal X$ with the distance $(\operatorname{dist}(a,b)^2+\operatorname{dist}(a',b')^2)^{1/2}$. Let
\[
 \mathcal G:=\big\{a:\ \Norm{P_j^{-1}P_j^0}\le1,\ \Norm{R_j^{-1}R_j^0}\le1\text{ a.e.},\ \Norm{P_j}_{\mathbf X_j}\le2,\ \Norm{R_j}_{\mathbf Y_j'}\le2\ (1\le j\le m)\big\}.
\]
Since $\Norm{P_j^{-1}P_j^0}\le1$ on $\mathcal G$, we have $\operatorname{dist}(P_j^0P_j^{0*},P_jP_j^*)\le C\log\Norm{(P^0_j)^{-1}P_j}$ there. Since $\log^2t\le Ct$ for $t\ge1$, \eqref{kappa} shows that $\mathcal G$ is a bounded subset of $\mathcal X$ (the same holds for $R_j$). It is convex by \eqref{geo2} and the convexity of $\log\Norm{P_j^{-1}P_j^0}$, and closed by the Fatou property. Let $\mathcal D$ be the union of $3^d$ dyadic lattices such that every cube $Q$ is contained in some $Q'\in\mathcal D$ with $\ell(Q')\le6\ell(Q)$. For $a=(P_j,R_j)_j$ and $a'=(P_j',R_j')_j$ in $\mathcal G$ put
\begin{gather}
 \Phi_j(x,y):=(1-\theta_j)\log\Norm{P'_j(x)^{-1}P_j(y)}+\theta_j\log\Norm{R'_j(y)^{-1}R_j(x)},\nonumber\\
 \mathcal C_Q(a,a'):=\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Qe^{t_j\Phi_j(x,y)}\ud y\Big)^{q/t_j}\ud x\Big)^{1/q},\label{rel}
\end{gather}
with essential suprema if $t_j=\infty$ or $q=\infty$. For a finite set $\mathcal D'\subseteq\mathcal D$ and a constant $C_*$ let $\mathcal L_{\mathcal D'}$ be the set of all $(a,a')\in\mathcal G\times\mathcal G$ such that $\mathcal C_Q(a,a')\le C_*$ for all $Q\in\mathcal D'$. By the convexity of $\log\Norm{P_1^{-1}P_2}$ and H\"older's inequality $\log\mathcal C_Q$ is convex in $(a,a')$. So $\mathcal L_{\mathcal D'}$ is convex, and it is closed by Fatou's lemma.

\begin{proposition}\label{onestep}
There is $C_0$, depending only on $d,m,n_j,c_0$ and the exponents, such that with $C_*:=C_0C_M^m$ for every finite $\mathcal D'\subseteq\mathcal D$ and every $a\in\mathcal G$ there is $a'\in\mathcal G$ with $(a,a')\in\mathcal L_{\mathcal D'}$.
\end{proposition}

The parallelogram inequality \eqref{semi} yields the following lemma, which we use in place of weak compactness. It is a special case of a theorem of Monod \cite[Theorem 14]{Mon}, and we include a short proof.

\begin{lemma}\label{compact}
Let $\mathcal F$ be a family of bounded, closed and convex subsets of $\mathcal X$ or of $\mathcal X\times\mathcal X$ such that every finite subfamily has nonempty intersection. Then $\bigcap\mathcal F\neq\varnothing$. The same is true for bounded, closed and convex subsets of a Hilbert space.
\end{lemma}
\begin{proof}
We may assume that $\mathcal F$ is closed under finite intersections. Fix a point $o$, let $\delta_F$ be the distance of $o$ to $F\in\mathcal F$, and $\delta:=\sup_F\delta_F$. This is finite: if $F_0\in\mathcal F$ is fixed, then $\delta_F\le\delta_{F\cap F_0}\le\sup_{x\in F_0}\operatorname{dist}(o,x)$ for all $F$. If $x,x'\in F$ have distance at most $\lambda$ to $o$, then $x\#_{1/2}x'\in F$, and \eqref{semi} gives
\[
 \tfrac14\operatorname{dist}(x,x')^2\le\lambda^2-\delta_F^2 .
\]
Choose $F_1\supseteq F_2\supseteq\dots$ in $\mathcal F$ with $\delta_{F_i}\to\delta$, and $x_i\in F_i$ with $\operatorname{dist}(o,x_i)\le\delta+\frac1i$. By the last inequality $(x_i)$ is a Cauchy sequence. Let $x$ be its limit. For $F\in\mathcal F$ choose $x_i'\in F\cap F_i$ with $\operatorname{dist}(o,x_i')\le\delta+\frac1i$. The same inequality, applied to $x_i,x_i'\in F_i$, gives $\operatorname{dist}(x_i,x_i')\to0$. So $x\in F$, because $F$ is closed. In a Hilbert space the same proof works with $\frac12(x+x')$ and the parallelogram identity.
\end{proof}

The next lemma is of minimax type. Such lemmas are a classical tool in the theory of weights, see \cite[Section VI.3 and Appendix A.2]{GCRF}. We give a short proof by means of an extremal problem and Jensen's inequality.

\begin{lemma}\label{minimax}
Let $\mathcal G_1$ be a nonempty, closed and convex subset of $\mathcal X$ or of a Hilbert space, $\mathcal N$ a convex set, and let $\mathcal J:\mathcal G_1\times\mathcal N\to(-\infty,\infty]$ be convex and lower semicontinuous in the first and concave in the second variable. Suppose that the sets $\{b\in\mathcal G_1:\mathcal J(b,\nu)\le\lambda\}$, $\nu\in\mathcal N$, $\lambda\in\R$, are bounded. If $\inf_{b\in\mathcal G_1}\mathcal J(b,\nu)\le c$ for all $\nu\in\mathcal N$, then there is $b\in\mathcal G_1$ with $\mathcal J(b,\nu)\le c+1$ for all $\nu\in\mathcal N$.
\end{lemma}
\begin{proof}
By Lemma \ref{compact} it is enough to find $b$ for finitely many $\nu_1,\dots,\nu_k\in\mathcal N$. Let $N:=1+2\log k$ and
\[
 F(b):=\sum_{i=1}^ke^{N\mathcal J(b,\nu_i)}\qquad(b\in\mathcal G_1).
\]
If $\lambda_i>0$ and $\sum_i\lambda_i=1$, then there is $b_1\in\mathcal G_1$ with
\begin{equation}\label{mmcomp}
 \sum_i\lambda_i\,\mathcal J(b_1,\nu_i)\le\mathcal J\Big(b_1,\sum_i\lambda_i\nu_i\Big)\le c+\tfrac12 .
\end{equation}
In particular all $\mathcal J(b_1,\nu_i)$ are finite, and so $F$ is not identically $\infty$. The function $F$ is convex and lower semicontinuous, and the sets $\{F\le\lambda\}$ are bounded. So by Lemma \ref{compact} there is $b\in\mathcal G_1$ at which $F$ attains its minimum. Let $\lambda_i:=e^{N\mathcal J(b,\nu_i)}/F(b)$, and let $b_1$ be as in \eqref{mmcomp} for these $\lambda_i$. For $0<t<1$ let $b_t$ be the point $b\#_tb_1$, and $(1-t)b+tb_1$ in a Hilbert space. By convexity
\[
 F(b)\le F(b_t)\le\sum_ie^{N(1-t)\mathcal J(b,\nu_i)+Nt\mathcal J(b_1,\nu_i)} .
\]
There is equality for $t=0$. So the derivative of the right-hand side at $t=0$ is not negative, that is,
\[
 \sum_i\lambda_i\,\mathcal J(b,\nu_i)\le\sum_i\lambda_i\,\mathcal J(b_1,\nu_i)\le c+\tfrac12 .
\]
Since $N\mathcal J(b,\nu_i)=\log F(b)+\log\lambda_i$ and $\sum_i\lambda_i\log\frac1{\lambda_i}\le\log k$ by Jensen's inequality, the left-hand side is at least $\frac1N(\log F(b)-\log k)$. Hence for all $i$
\[
 \mathcal J(b,\nu_i)\le\tfrac1N\log F(b)\le c+\tfrac12+\tfrac1N\log k\le c+1 .\qedhere
\]
\end{proof}

We also use Jensen's inequality in the following form. For a cube $Q$, a function $\psi$ on $Q$, $\beta>0$ and a function $\phi\ge0$ on $Q$ with $\int_Q\phi=\lambda>0$
\begin{equation}\label{gibbs}
 \int_Q\phi\,\psi-\beta\int_Q\phi\log\frac{\abs Q\phi}\lambda\le\lambda\,\beta\log\avint_Qe^{\psi/\beta},
\end{equation}
with equality if $e^{\psi/\beta}$ is integrable on $Q$ and $\phi$ is a multiple of it. Indeed, after division by $\lambda\beta$ the left-hand side is the integral of $\log\big(\frac{\lambda}{\abs Q\phi}e^{\psi/\beta}\big)$ over $\{\phi>0\}$ with respect to the probability measure $\frac\phi\lambda\ud x$, and Jensen's inequality for the logarithm applies.

\begin{proof}[Proof of Proposition \ref{onestep}]
Let $a=(P_j,R_j)_j\in\mathcal G$ and $\mathcal D'$ be fixed.

\emph{Step 1: linearisation.} Let $H_k$ be the set of all $x$ with $\abs x\le k$, $\kappa(x)\ge\frac1k$, at which the norms of $P_j,R_j,P_j^0,R_j^0$ and of their inverses are at most $k$. These sets are increasing in $k$, and their union is $\R^d$ up to a null set. Let $\mathcal N$ be the set of all families $(\phi_Q)_{Q\in\mathcal D'}$ of bounded functions $\phi_Q(x,y_1,\dots,y_m)\ge0$ which for some $k$ are supported in $(Q\cap H_k)^{1+m}$, with $\sum_Q\int\phi_Q=1$. We write $\lambda_Q:=\int\phi_Q$, $\phi_Q^x$ for the marginal of $\phi_Q$ in the variable $x$, $\phi_Q^{(j)}$ for the marginal in $y_j$ and $\phi_Q^{x,j}$ for the marginal in $(x,y_j)$. Let
\begin{align*}
 \mathcal J(a',(\phi_Q)):=\sum_{Q\in\mathcal D'}\Big[\int\phi_Q\sum_j\Phi_j(x,y_j)&-\frac1q\int\phi_Q^x\log\frac{\abs Q\,\phi_Q^x}{\lambda_Q}\\
 &-\sum_j\frac1{t_j}\int\phi_Q^{x,j}(x,y)\log\frac{\abs Q\,\phi_Q^{x,j}(x,y)}{\phi_Q^x(x)}\ud(x,y)\Big].
\end{align*}
Here the integrands with a logarithm are $0$ where the density in front of the logarithm is $0$. The function $\mathcal J$ is concave in $(\phi_Q)$, since $(u,v)\mapsto u\log\frac uv$ is convex and homogeneous. It is convex in $a'\in\mathcal G$. It is finite and continuous in $a'$, because $\Phi_j$ is bounded on $H_k\times H_k$ for $a'=a^0$, $\log\Norm{P_1^{-1}P_2}$ is Lipschitz, the marginals of $\phi_Q$ are bounded by multiples of $\kappa$, and $L^2(\mu)\subseteq L^1(\mu)$. By \eqref{gibbs}, first in $y_j$ for fixed $x$ and then in $x$, the supremum of $\mathcal J(a',\cdot)$ over all families that are concentrated on one cube $Q$ is $\log\mathcal C_Q(a,a')$: use densities which are, for fixed $x$, products over $j$ of truncations of multiples of $e^{t_j\Phi_j(x,\cdot)}$, and monotone convergence (for a density $c\one_Ee^{t_j\Phi_j(x,\cdot)}$ equality holds in \eqref{gibbs} for the function that is $-\infty$ outside $E$); if $t_j=\infty$ or $q=\infty$ use normalised indicators of sets where the respective function is almost maximal. (To have bounded densities, restrict $x$ to the set where the normalising integrals, respectively the measures of these sets, are at least $\delta$, and let $\delta\to0$.) So by Lemma \ref{minimax} it is enough to show
\begin{equation}\label{claimJ}
 \inf_{a'\in\mathcal G}\mathcal J(a',(\phi_Q))\le C+m\log C_M\qquad\text{for every }(\phi_Q)\in\mathcal N .
\end{equation}

\emph{Step 2: choice of $a'$.} Fix $(\phi_Q)\in\mathcal N$, and put $\nu:=\sum_Q\phi_Q^x$ and $\nu_j:=\sum_Q\phi_Q^{(j)}$. These functions have integral $1$ and are bounded by multiples of $\kappa$. We claim that for every $j$ there are matrix functions $\overline P_j,\overline R_j,U_j,V_j$ and $\xi_j,\xi_j'\ge0$ such that $\Norm{\overline P_j}_{\mathbf X_j}\le1$, $\Norm{\overline R_j}_{\mathbf Y_j'}\le1$, the columns of $V_j$ are in the second space of $\mathcal P_j^0$ and the columns of $U_j$ in the first space of $\mathcal P_j^1$ with norms at most $C$, and
\begin{gather}
 \int\xi_j\le C,\quad\int\xi'_j\le C,\nonumber\\
 (\overline P_j^*)^{-1}=\nu^{-1-\alpha_j}\Big(\frac{\xi_j}\nu\Big)^{\alpha_j^-}V_j\ \text{ on }\{\nu>0\},\qquad(\overline R_j^*)^{-1}=\nu_j^{-1-\alpha_j}\Big(\frac{\xi_j'}{\nu_j}\Big)^{\alpha_j^-}U_j\ \text{ on }\{\nu_j>0\},\label{UV}
\end{gather}
where $\alpha_j^-:=\max(-\alpha_j,0)$, and all matrices in \eqref{UV} are invertible.

\emph{The case $\alpha_j\ge0$.} Let $\overline P_j$ be the function of Lemma \ref{loz} for $\nu$ and $\mathbf X_j$, and $\overline R_j$ the one for $\nu_j$ and $\mathbf Y_j'$, and define $V_j$ and $U_j$ by \eqref{UV} ($:=0$ where $\nu=0$, respectively $\nu_j=0$); $\xi_j,\xi_j'$ do not occur. By Lemma \ref{loz}, $V_j=\nu^{\alpha_j}\cdot\nu(\overline P_j^*)^{-1}$ with $\Norm{\nu(\overline P_j^*)^{-1}}_{\mathbf X_j'}\le n_j$ and $\Norm{\nu^{\alpha_j}}_{1/\alpha_j}=1$, so the columns of $V_j$ are in $L^{1/\alpha_j}\cdot\mathbf X_j'$ with norms at most $n_j$. In the same way, since $\mathbf Y_j''=\mathbf Y_j$, the columns of $U_j=\nu_j^{\alpha_j}\cdot\nu_j(\overline R_j^*)^{-1}$ are in $L^{1/\alpha_j}\cdot\mathbf Y_j$.

\emph{The case $\alpha_j<0$.} Let $\nu_*$ be $\nu$ or $\nu_j$, and let $R$ be the function of Lemma \ref{loz} for $\nu_*$ and $\mathbf Y_j'$. Then $\nu_*(R^*)^{-1}\in\mathbf Y_j''[\mathcal K]=\mathbf Y_j[\mathcal K]$ with norm at most $n_j$. We apply \eqref{rel-d} to its columns and get $\nu_*(R^*)^{-1}e_a=h_ax_a$ with $\Norm{h_a}_{1/\abs{\alpha_j}}\le C$ and $\Norm{x_a}_{\mathbf X_j}\le\frac1{n_j}$. With $h:=\max_ah_a$ and the matrix function $P$ with columns $Pe_a:=\frac{h_a}hx_a$ (and $Pe_a:=0$ where $h=0$) we obtain
\[
 \nu_*(R^*)^{-1}=h\,P,\qquad\Norm P_{\mathbf X_j}\le1,\qquad\Norm R_{\mathbf Y_j'}\le1,\qquad\int h^{1/\abs{\alpha_j}}\le C .
\]
On $\{\nu_*>0\}$ we have $h>0$, $P$ is invertible, and
\[
 (P^*)^{-1}=\nu_*^{-1}h\,R,\qquad(R^*)^{-1}=\nu_*^{-1}h\,P,\qquad\nu_*^{-1}h=\nu_*^{-1-\alpha_j}\Big(\frac{h^{1/\abs{\alpha_j}}}{\nu_*}\Big)^{\abs{\alpha_j}} .
\]
For $\nu_*=\nu$ put $\overline P_j:=P$, $V_j:=R$, $\xi_j:=h^{1/\abs{\alpha_j}}$; for $\nu_*=\nu_j$ put $\overline R_j:=R$, $U_j:=P$, $\xi'_j:=h^{1/\abs{\alpha_j}}$. This proves the claim.

Let $P_j'$ be the sum of $\overline P_j$ and $P_j^0$, and $R_j'$ the sum of $\overline R_j$ and $R_j^0$. Then $a':=(P_j',R'_j)_j\in\mathcal G$. The matrices $U_j(y)$ are invertible only if $\nu_j(y)>0$. Therefore let $\widetilde U_j\widetilde U_j^*:=U_jU_j^*+\widehat E_j\widehat E_j^*$, where $\widehat E_j$ is a fixed $\mathbb P_{n_j}$-valued function whose columns are in the unit ball of the first space of $\mathcal P_j^1$. The columns of $\widetilde U_j$ are of the form $U_jv_1+\widehat E_jv_2$ with $\abs{v_1},\abs{v_2}\le1$, so their quasi-norms in this space are at most $C$.

For a cube $S$ let $K_{j,S}$ and $L_{j,S}$ be positive definite matrices with
\[
 \abs{K_{j,S}^*v}\eqsim\Big(\avint_S\abs{P_j^*v}^{r_j}\Big)^{1/r_j},\qquad\abs{L_{j,S}^*v}\eqsim\Big(\avint_S\abs{\widetilde U_j^*v}^{r_j}\Big)^{1/r_j}\qquad\text{for all }v,
\]
and put
\begin{gather*}
 h_{j,S}(y):=\Norm{K_{j,S}^{-1}P_j(y)}^{1-\theta_j}\,\Norm{L_{j,S}^{-1}\widetilde U_j(y)}^{\theta_j},\\
 Z_S(x):=\prod_j\Norm{K_{j,S}^*V_j(x)}^{1-\theta_j}\,\Norm{L_{j,S}^*R_j(x)}^{\theta_j},\qquad\mathcal E_S:=\Big(\avint_SZ_S^{\tau/m}\Big)^{1/\tau}.
\end{gather*}
By H\"older's inequality $\avint_Sh_{j,S}^{r_j}\le C$. For $\iota\in\{0,1\}^m$ let $w_\iota:=\prod_{j:\iota_j=0}(1-\theta_j)\prod_{j:\iota_j=1}\theta_j$, so that $\sum_\iota w_\iota=1$, and let $M_\iota$ be the function $M_{\vec r,s}$ for the pairs $(P_j,V_j)$ if $\iota_j=0$ and $(\widetilde U_j,R_j)$ if $\iota_j=1$. Since $\prod_ja_j^{1-\theta_j}b_j^{\theta_j}=\prod_\iota\big(\prod_{\iota_j=0}a_j\prod_{\iota_j=1}b_j\big)^{w_\iota}$ for $a_j,b_j\ge0$, the choice of $K_{j,S},L_{j,S}$ and H\"older's inequality give
\begin{equation}\label{ES}
 \mathcal E_S\le C\inf_SM_*,\qquad M_*:=\prod_\iota M_\iota^{w_\iota},\qquad\Norm{M_*}_{L^\sigma}\le\prod_\iota\Norm{M_\iota}_{L^\sigma}^{w_\iota}\le C\,C_M .
\end{equation}
The last inequality is \eqref{JMbody}: for $\iota_j=0$ the columns of $(P_j,V_j)$ are in the spaces of $\mathcal P_j^0$, and for $\iota_j=1$ those of $(\widetilde U_j,R_j)$ are in the spaces of $\mathcal P_j^1$. (If $w_\iota=0$, the factor is omitted, and factors with exponent $0$ are always understood to be $1$.)
For every $S$ and $x,y$ with $\nu(x)>0$, $\nu_j(y)>0$ we have
\begin{align*}
 \Norm{P_j'(x)^{-1}P_j(y)}&\le\Norm{\overline P_j(x)^{-1}K_{j,S}}\Norm{K_{j,S}^{-1}P_j(y)}\\
 &=\nu(x)^{-1-\alpha_j}\Big(\frac{\xi_j(x)}{\nu(x)}\Big)^{\alpha_j^-}\Norm{K_{j,S}^*V_j(x)}\,\Norm{K_{j,S}^{-1}P_j(y)},\\
 \Norm{R_j'(y)^{-1}R_j(x)}&\le\Norm{\overline R_j(y)^{-1}(L_{j,S}^*)^{-1}}\Norm{L_{j,S}^*R_j(x)}\\
 &\le\nu_j(y)^{-1-\alpha_j}\Big(\frac{\xi_j'(y)}{\nu_j(y)}\Big)^{\alpha_j^-}\Norm{L_{j,S}^{-1}\widetilde U_j(y)}\,\Norm{L_{j,S}^*R_j(x)} .
\end{align*}
By \eqref{theta}, $(1-\theta_j)(1+\alpha_j)=\frac1{(p_j^*)'}$ and $\theta_j(1+\alpha_j)=\frac1{p_j}$. Hence
\begin{equation}\label{Ups}
\begin{aligned}
 \sum_j\Phi_j(x,y_j)\le{}&\log Z_S(x)-\sum_j\frac1{(p_j^*)'}\log\nu(x)+\sum_j\Big(\log h_{j,S}(y_j)-\frac1{p_j}\log\nu_j(y_j)\Big)\\
 &+\sum_j\alpha_j^-\Big((1-\theta_j)\log\frac{\xi_j(x)}{\nu(x)}+\theta_j\log\frac{\xi_j'(y_j)}{\nu_j(y_j)}\Big).
\end{aligned}
\end{equation}
When we integrate \eqref{Ups} against $\phi_Q$, we may treat the terms on the right-hand side separately, since each of them has an integrable positive part: $\phi_Q$ is bounded with bounded support, $Z_S^{\tau/m}$ and $h_{j,S}^{r_j}$ are integrable on $S$, $-\phi_Q^x\log\nu\le-\phi_Q^x\log \phi_Q^x$ and $\nu\log^+\frac{\xi_j}\nu\le\xi_j$, and similarly for $\nu_j$ and $\xi_j'$. The last sum contributes at most a constant to $\mathcal J(a',(\phi_Q))$. Indeed, it does not depend on $S$, so the sum over $Q$ produces exactly the marginals of $\sum_Q\phi_Q$, which are the probability densities $\nu$ and $\nu_j$; and by Jensen's inequality, with integrals over $\{\nu>0\}$ and $\{\nu_j>0\}$, $\int\nu\log\frac{\xi_j}\nu\le\log\int\xi_j\le C$ and $\int\nu_j\log\frac{\xi_j'}{\nu_j}\le\log\int\xi_j'\le C$ with $C\ge0$. We omit it from now on. (The sets $\{\nu=0\}$ and $\{\nu_j=0\}$ are irrelevant, since $\phi_Q$ vanishes there.)

\emph{Step 3: stopping cubes.} In each of the $3^d$ lattices start with the maximal cubes of $\mathcal D'$. Given a selected cube $S$ select the maximal cubes $S'\subseteq S$ of the same lattice in $\mathcal D'$ with
\[
 \avint_{S'}h_{j,S}^{r_j}>A\ \text{ for some }j,\qquad\text{or}\qquad\avint_{S'}Z_S^{\tau/m}>A\avint_SZ_S^{\tau/m}.
\]
If $A$ is large, depending only on $d,m,n_j$ and the exponents, then the family $\mathcal S$ of all selected cubes is sparse in each lattice: $\abs S\le2\abs{E(S)}$ with disjoint $E(S)\subseteq S$. We assign every $Q\in\mathcal D'$ to one lattice that contains it, and let $S(Q)$ be the minimal selected cube of this lattice that contains $Q$. Then, with $S=S(Q)$,
\begin{equation}\label{nonstop}
 \avint_Qh_{j,S}^{r_j}\le C,\qquad\avint_QZ_S^{\tau/m}\le C\,\mathcal E_S^\tau .
\end{equation}
For $S\in\mathcal S$ let $\lambda_S$, $\phi_S^x$ and $\phi_S^{(j)}$ be the sums of $\lambda_Q$, $\phi_Q^x$ and $\phi_Q^{(j)}$ over all $Q$ with $S(Q)=S$. So $\sum_S\lambda_S=1$, $\phi_S^x\le\nu$ and $\phi_S^{(j)}\le\nu_j$.

\emph{Step 4: estimate for one $S$.} We estimate the sum of the terms of $\mathcal J$ with $S(Q)=S$, using \eqref{Ups} with this $S$.

\emph{The variable $x$.} Put $\beta_0:=\sum_j\frac1{(p_j^*)'}$, so that $\frac1q+\beta_0=\frac m\tau$ by \eqref{ids}. Since $\nu\ge \phi_S^x$, the terms that contain $x$ only are at most
\[
 \sum_{S(Q)=S}\Big[\int\phi_Q^x\log Z_S-\frac1q\int\phi_Q^x\log\frac{\abs Q\phi_Q^x}{\lambda_Q}\Big]-\beta_0\int\phi_S^x\log\frac{\abs S\phi_S^x}{\lambda_S}+\beta_0\lambda_S\log\frac{\abs S}{\lambda_S}.
\]
Write $\log Z_S=\frac\tau{mq}\log Z_S+\frac{\beta_0\tau}m\log Z_S$. By \eqref{gibbs} on $Q$ with $\psi=\frac\tau{mq}\log Z_S$, $\beta=\frac1q$, and by \eqref{nonstop},
\[
 \int\phi_Q^x\,\frac\tau{mq}\log Z_S-\frac1q\int\phi_Q^x\log\frac{\abs Q\phi_Q^x}{\lambda_Q}\le\frac{\lambda_Q}q\log\avint_QZ_S^{\tau/m}\le\frac{\lambda_Q}q\big(C+\tau\log\mathcal E_S\big).
\]
By \eqref{gibbs} on $S$ with $\psi=\frac{\beta_0\tau}m\log Z_S$, $\beta=\beta_0$,
\[
 \int\phi_S^x\,\frac{\beta_0\tau}m\log Z_S-\beta_0\int\phi_S^x\log\frac{\abs S\phi_S^x}{\lambda_S}\le\lambda_S\,\beta_0\,\tau\log\mathcal E_S .
\]
(If $\frac1q=0$ or $\beta_0=0$, the respective part is absent.) As $(\frac1q+\beta_0)\tau=m$, the terms with $x$ are at most $\lambda_S(C+m\log\mathcal E_S+\beta_0\log\frac{\abs S}{\lambda_S})$.

\emph{The variables $y_j$.} By Jensen's inequality for the convex function $u\log u$, applied for fixed $y$ to the average in $x$ with the weight $\phi_Q^x/\lambda_Q$,
\[
 \int\phi_Q^{x,j}\log\frac{\abs Q\phi_Q^{x,j}}{\phi_Q^x}\ge\int\phi_Q^{(j)}\log\frac{\abs Q\phi_Q^{(j)}}{\lambda_Q}.
\]
So the terms that contain $y_j$ are at most
\[
 \sum_{S(Q)=S}\Big[\int\phi_Q^{(j)}\log h_{j,S}-\frac1{t_j}\int\phi_Q^{(j)}\log\frac{\abs Q\phi_Q^{(j)}}{\lambda_Q}\Big]-\frac1{p_j}\int\phi_S^{(j)}\log\frac{\abs S\phi_S^{(j)}}{\lambda_S}+\frac{\lambda_S}{p_j}\log\frac{\abs S}{\lambda_S}.
\]
We split $\log h_{j,S}=\frac{r_j}{t_j}\log h_{j,S}+\frac{r_j}{p_j}\log h_{j,S}$, see \eqref{ids}, and use \eqref{gibbs} on $Q$ and on $S$ and \eqref{nonstop} in the same way. So these terms are at most $\lambda_S(C+\frac1{p_j}\log\frac{\abs S}{\lambda_S})$.

\emph{Step 5: summation.} By \eqref{ids}, $\beta_0+\sum_j\frac1{p_j}=\frac m\sigma$. Altogether, by Jensen's inequality and $\sum_S\lambda_S=1$,
\[
 \mathcal J(a',(\phi_Q))\le\sum_{S\in\mathcal S}\lambda_S\Big(C+\frac m\sigma\log\frac{\abs S\,\mathcal E_S^{\sigma}}{\lambda_S}\Big)\le C+\frac m\sigma\log\sum_{S\in\mathcal S}\abs S\,\mathcal E_S^\sigma .
\]
(The sums run over the $S$ with $\lambda_S>0$. For these $0<\mathcal E_S<\infty$, because $V_j$ and $R_j$ are invertible on $\{\nu>0\}$ and $M_*<\infty$ a.e.) By sparseness in each of the $3^d$ lattices, \eqref{ES} and \eqref{JMbody}, $\sum_S\abs S\mathcal E_S^\sigma\le C\int M_*^\sigma\le C\,C_M^\sigma$. This proves \eqref{claimJ}.
\end{proof}

\subsection{The fixed point and the weights}\label{sec:pend}
\emph{Fixed point.} Fix $\mathcal D'$. By Proposition \ref{onestep} there is a sequence $a_1,a_2,\dots$ in $\mathcal G$, starting with $a_1:=a^0$, with $(a_i,a_{i+1})\in\mathcal L_{\mathcal D'}$ for all $i$. In the Rubio de Francia algorithm one would now sum up the iterates with weights $2^{-i}$. Cao \cite[Section 3.3]{Cao} uses arithmetic means of the logarithms of the iterates. Here we use geometric means of matrices. For $0<\varepsilon<1$ let
\[
 G_1(x_1):=x_1,\qquad G_N(x_1,\dots,x_N):=x_1\#_{1-\varepsilon}G_{N-1}(x_2,\dots,x_N)\quad(N\ge2),
\]
and put $b_N:=G_N(a_1,\dots,a_N)$, $c_N:=G_N(a_2,\dots,a_{N+1})$. Since $\mathcal L_{\mathcal D'}$ is convex and contains all pairs $(a_i,a_{i+1})$, induction on $N$ gives $(b_N,c_N)\in\mathcal L_{\mathcal D'}$. Let $\Lambda$ be the diameter of $\mathcal G$, and let $N\ge2$ and $e:=G_{N-1}(a_2,\dots,a_N)$. Then $b_N=a_1\#_{1-\varepsilon}e$, so $\operatorname{dist}(b_N,e)=\varepsilon\operatorname{dist}(a_1,e)\le\varepsilon\Lambda$. The mean $c_N$ is obtained from $e$ by replacing the last entry $a_N$ by $a_N\#_{1-\varepsilon}a_{N+1}$. By \eqref{geo3} each of the $N-2$ other steps reduces the distance by the factor $1-\varepsilon$. Hence
\[
 \operatorname{dist}(b_N,c_N)\le\varepsilon\Lambda+(1-\varepsilon)^{N-1}\Lambda .
\]
If we first choose $\varepsilon$ small and then $N$ large, the right-hand side is as small as we like. So for every $\lambda>0$ the set of all $(b,c)\in\mathcal L_{\mathcal D'}$ with $\operatorname{dist}(b,c)\le\lambda$ is nonempty. These sets are bounded and closed, and by \eqref{geo3} they are convex. By Lemma \ref{compact} their intersection is not empty, that is, there is $a\in\mathcal G$ with $(a,a)\in\mathcal L_{\mathcal D'}$. The set $\mathcal G_{\mathcal D'}$ of all these $a$ is also bounded, closed and convex, and it decreases if $\mathcal D'$ increases. By Lemma \ref{compact} again there is $a=(P_j,R_j)_j\in\mathcal G$ with $\mathcal C_Q(a,a)\le C_*$ for all $Q\in\mathcal D$.

\emph{The weights.} Let $W_j$ be the positive definite matrix function with $W_j^2=(P_jP_j^*)^{-1}\#_{\theta_j}(R_jR_j^*)$. By \eqref{geo1}, applied also to the inverses, and by monotonicity and homogeneity of $\#_{\theta_j}$,
\begin{gather*}
 \abs{W_jv}\le\abs{P_j^{-1}v}^{1-\theta_j}\abs{R_j^*v}^{\theta_j},\qquad\abs{W_j^{-1}v}\le\abs{P_j^*v}^{1-\theta_j}\abs{R_j^{-1}v}^{\theta_j},\\
 \Norm{W_j(x)W_j(y)^{-1}}\le\Norm{P_j(x)^{-1}P_j(y)}^{1-\theta_j}\,\Norm{R_j(y)^{-1}R_j(x)}^{\theta_j}.
\end{gather*}
The right-hand side of the last line is $e^{\Phi_j(x,y)}$ for $a'=a$. So the constant in \eqref{class} is at most $C_*$ if only the cubes $Q\in\mathcal D$ are considered, and since every cube is contained in some $Q\in\mathcal D$ of comparable size, $[\vec W]\le C\,C_*=C\,C_M^m$.

\emph{Norms.} Let $\phi_j:=\Norm{R_j^*P_j}$. As $f_j\in P_j^0\overline B\subseteq P_j\overline B$ and $g_j\in R_j\overline B$, we have $\abs{W_jf_j}\le\phi_j^{\theta_j}$ and $\abs{W_j^{-1}g_j}\le\phi_j^{1-\theta_j}$. By \eqref{rel-b}, applied to the columns of $P_j$ and $R_j$, $\Norm{\phi_j}_{L^{\sigma_j}}\le C$. By \eqref{theta}, $\theta_jp_j=\sigma_j$ if $p_j<\infty$ and $(1-\theta_j)(p_j^*)'=\sigma_j$ if $(p_j^*)'<\infty$, so $\Norm{f_j}_{L^{p_j}_{W_j}}\le C$ and $\Norm{g_j}_{L^{(p_j^*)'}_{W_j^{-1}}}\le C$. (If $p_j=\infty$, then $\theta_j=0$; if $(p_j^*)'=\infty$, then $\theta_j=1$.) Since $\Norm{f_j}_{\mathbf X_j}=\Norm{g_j}_{\mathbf Y_j'}=1-\varepsilon_0\ge\frac12$, this is the second inequality in \eqref{dom} with $C$ in place of $D$, and we have seen that $[\vec W]\le C\,C_M^m$. Let $\alpha_j=0$ and $\mathbf X_j=\mathbf Y_j$ with equal norms for all $j$. Then $\sigma_j=1$. There are measurable functions $u,v$ with values in $\overline B$ and $\phi_j=\abs{\pair{P_ju,R_jv}}$, so $\int\phi_j\le\Norm{P_j}_{\mathbf X_j}\Norm{R_j}_{\mathbf X_j'}\le4$ by the definition of $\mathcal G$. Hence $\Norm{f_j}_{L^{p_j}_{W_j}}\Norm{g_j}_{L^{p_j'}_{W_j^{-1}}}\le4^{1/p_j}\,4^{1/p_j'}=4$, and the second inequality in \eqref{dom} holds with $2^{2m}(1-\varepsilon_0)^{-2m}$ in place of $D$. This proves (a)$\Rightarrow$(b) and completes the proof of Theorem \ref{TJ}, and with it that of the equivalence of (a)--(d) in Theorem \ref{thmB}.\qed

\subsection{Exponents below one: proof of Theorem \ref{thmQ}}\label{sec:pQ}
We explain which changes are necessary in the previous proofs. We may replace the quasi-norm of $\mathbf X_j$ by the equivalent one of $(\mathbf X_j^{(a)})^{(a)}$, so that
\begin{equation}\label{abidual}
 \Norm f_{\mathbf X_j}=\sup\Big\{\Big(\int\abs{\pair{f,g}}^a\Big)^{1/a}:\ \Norm g_{\mathbf X_j^{(a)}}\le1\Big\},
\end{equation}
and the definition of $\mathbf X_j^{(a)}$ is the same formula with the roles of the spaces exchanged. It follows that $\Norm\cdot_{\mathbf X_j}^a$ is subadditive, and that $\mathbf X_j$ and $\mathbf X_j^{(a)}$ have the Fatou property. The number $a$ has the role of $\sigma$ and of all $\sigma_j$, and $\mathbf X_j^{(a)}$ the one of $\mathbf Y_j'$. For $\vec p\ge\vec r$ with $p\le s$ we put
\[
 \theta_j:=\frac a{p_j}\in[0,1],\qquad1-\theta_j=\frac a{u_j},\qquad\frac1{t_j}:=\frac1{r_j}-\frac1{p_j},\qquad\frac1q:=\frac1p-\frac1s .
\]
In place of \eqref{ids} we have
\begin{equation}\label{idsQ}
 \frac1{t_j}+\frac1{p_j}=\frac1{r_j},\qquad\frac1q+\sum_j\frac1{u_j}=\frac ma-\frac1s=\frac m\tau,\qquad\sum_j\frac1{u_j}+\sum_j\frac1{p_j}=\frac ma .
\end{equation}
The numbers $r_j,t_j,q,\tau$ can be smaller than $1$. For a quasi-norm $\rho(v)=(\avint_S\abs{B^*v}^r)^{1/r}$ on $\C^n$ with $r<1$ there is also a positive definite matrix $K$ with $\abs{K^*v}\eqsim\rho(v)$, with constants that depend only on $n$ and $r$, because the convex hull of the unit ball of $\rho$ is contained in a multiple of this ball. Therefore the results of Section \ref{sec:prelim} hold for all $t_j\in(0,\infty)$, and Lemma \ref{lem:twosided} holds for all $r_j>0$ and $\tau>0$.

\emph{Proof of the first implication in \textup{(a)}.} If there are weights for one $\vec p$ as in (a), then we repeat the proof of (c)$\Rightarrow$(a) in Theorem \ref{TJ}. It uses only Lemmas \ref{basic} and \ref{lem:twosided} and H\"older's inequality, now with the last identity in \eqref{idsQ}. So \eqref{JMQ} holds. By \eqref{limQ} there are exponents $\vec p>\vec r$ with $p<s$.

\emph{Matrix functions.} For a matrix function $P$ and $\mathbf Z\in\{\mathbf X_j,\mathbf X_j^{(a)}\}$ let $\Norm P_{\mathbf Z}$ be the supremum of $\Norm{Pu}_{\mathbf Z}$ over all measurable $u$ with $\abs u\le1$. By \eqref{abidual}
\begin{equation}\label{Pnorm}
 \Norm P_{\mathbf Z}^a=\sup\Big\{\int\abs{P^*g}^a:\ \Norm g_{\mathbf Z^{(a)}}\le1\Big\}.
\end{equation}
So if $\abs{P^*v}^a\le\lambda_0\abs{P_0^*v}^a+\lambda_1\abs{P_1^*v}^a$ for all $v$, then $\Norm P_{\mathbf Z}^a\le\lambda_0\Norm{P_0}_{\mathbf Z}^a+\lambda_1\Norm{P_1}_{\mathbf Z}^a$. For $PP^*=P_0P_0^*\#_tP_1P_1^*$ we have $\abs{P^*v}\le\abs{P_0^*v}^{1-t}\abs{P_1^*v}^t$ by \eqref{geo1}, and we can take $\lambda_0=1-t$, $\lambda_1=t$; this replaces \eqref{geo2}. For the sum of $P_0$ and $P_1$ we can take $\lambda_0=\lambda_1=1$. We also need the following replacement for the usual convex combinations.

\begin{lemma}\label{amean}
Let $P$ be an invertible and $B$ an arbitrary $n\times n$ matrix, let $d_1,\dots,d_n$ be the singular values of $P^{-1}B$, and $0<\varepsilon<1$. There is a matrix $G$ with
\[
 \abs{G^*v}^a\le(1-\varepsilon)\abs{P^*v}^a+\varepsilon\abs{B^*v}^a\quad\text{for all }v\in\C^n,\qquad\abs{\det G}=\abs{\det P}\prod_{i=1}^n\big(1-\varepsilon+\varepsilon d_i^a\big)^{1/a}.
\]
\end{lemma}
\begin{proof}
Let $U$ be a unitary matrix with $P^{-1}BB^*(P^{-1})^*=U\operatorname{diag}(d_1^2,\dots,d_n^2)U^*$, let $c_i:=(1-\varepsilon+\varepsilon d_i^a)^{1/a}$ and $G:=PU\operatorname{diag}(c_1,\dots,c_n)$. With $w:=U^*P^*v$ we have $\abs{P^*v}^2=\sum_i\abs{w_i}^2$, $\abs{B^*v}^2=\sum_id_i^2\abs{w_i}^2$ and $\abs{G^*v}^2=\sum_ic_i^2\abs{w_i}^2$. The function $\Phi(x,y):=((1-\varepsilon)x^{a/2}+\varepsilon y^{a/2})^{2/a}$ on $[0,\infty)^2$ is homogeneous of degree one and superadditive, by the reverse Minkowski inequality for the exponent $\frac a2<1$. Since $c_i^2\abs{w_i}^2=\Phi(\abs{w_i}^2,d_i^2\abs{w_i}^2)$, we get $\abs{G^*v}^2\le\Phi(\abs{P^*v}^2,\abs{B^*v}^2)$.
\end{proof}

If the matrices depend measurably on $x$, then $G$ can be chosen measurable.

\begin{lemma}\label{lozQ}
Let $\mathbf Z\in\{\mathbf X_j,\mathbf X_j^{(a)}\}$, let $\kappa>0$ be a bounded function with $\int\kappa\le1$, and let $P^0$ be a $\mathbb P_{n_j}$-valued function with $\Norm{P^0}_{\mathbf Z}\le1$ and $\int\kappa\Norm{(P^0)^{-1}P}^a\le C\Norm P_{\mathbf Z}^a$ for all $P$. Let $\nu\ge0$, $\int\nu=1$ and $\nu\le k\kappa$ for some $k<\infty$. Then there is a measurable $P$ with values in the positive semidefinite matrices, invertible a.e.\ on $\{\nu>0\}$, such that $\Norm P_{\mathbf Z}\le1$ and
\[
 \int\nu\,\abs{P^{-1}h}^a\le n_j\Norm h_{\mathbf Z}^a\quad\text{for all }h\in\mathbf Z;\qquad\text{so}\quad U:=\nu^{1/a}(P^*)^{-1}\ \text{ satisfies }\ \Norm U_{\mathbf Z^{(a)}}\le n_j^{1/a}.
\]
\end{lemma}
\begin{proof}
We follow the proof of Lemma \ref{loz} and maximise $D(P):=\int\nu\log\abs{\det P}$ over $\Norm P_{\mathbf Z}\le1$. The differences $D(P)-D(P^0)$ are bounded above, and the positive parts of the integrands are uniformly integrable, because $\log^+u=o(u^a)$ for $u\to\infty$. Let $(P_i)$ be a maximising sequence with positive definite values on $\{\nu>0\}$. We apply Lemma \ref{amean} with $\varepsilon=\frac12$ to $P_i$ and $P_l$ on $\{\nu>0\}$, and put $G:=0$ on $\{\nu=0\}$. By \eqref{Pnorm} the resulting function $G$ is admissible, and
\[
 \log\abs{\det G}-\tfrac12\log\det P_i-\tfrac12\log\det P_l=\frac1a\sum_\iota\log\cosh\Big(\frac a2\log d_\iota\Big)=:\Delta_a(P_i,P_l)\ge0,
\]
where $d_\iota$ are the singular values of $P_i^{-1}P_l$. So $\int\nu\Delta_a(P_i,P_l)\to0$ as $i,l\to\infty$. Moreover $\operatorname{dist}(P_iP_i^*,P_lP_l^*)\le c_a(\Delta_a(P_i,P_l)+\Delta_a(P_i,P_l)^{1/2})$, where $c_a$ depends only on $a$ and $n_j$. As before a subsequence converges a.e.\ on $\{\nu>0\}$, and the limit is a maximiser $P$, with $P:=0$ on $\{\nu=0\}$.

Let $\Norm h_{\mathbf Z}\le1$ and $\phi:=\abs{P^{-1}h}$. In the same way we apply Lemma \ref{amean} to $P$ and $B:=h\otimes e_1^*$. Then $\abs{B^*v}=\abs{\pair{h,v}}$, and the singular values of $P^{-1}B$ are $\phi,0,\dots,0$. The function $G$ is admissible by \eqref{Pnorm}, so $D(G)\le D(P)$, that is, $\int\nu\log(1+\frac\varepsilon{1-\varepsilon}\phi^a)\le-n_j\log(1-\varepsilon)$. We divide by $\varepsilon$ and let $\varepsilon\to0$. The last claim follows from $\abs{\pair{h,Uv}}^a\le\nu\abs{P^{-1}h}^a$ for $\abs v\le1$.
\end{proof}

\emph{Proof of the second implication in \textup{(a)}.} Let \eqref{JMQ} hold, and let $\vec p\ge\vec r$ with $p\le s$. The proof of Proposition \ref{onestep} and Subsection \ref{sec:pend} remain valid with the following changes.

(1) All pairs of spaces in \eqref{pairs} are replaced by $(\mathbf X_j,\mathbf X_j^{(a)})$, and then \eqref{JMbody} with $\sigma=a$ follows from \eqref{JMQ}. In \eqref{start} we have $R_j^0$ with $\Norm{R_j^0}_{\mathbf X_j^{(a)}}\le1$; such functions exist by the assumption on the sets $E$ and by the estimate for sums. The function $\kappa$ is chosen such that
\[
 \int\kappa\Norm{(P_j^0)^{-1}P}^a\le C\Norm P_{\mathbf X_j}^a,\qquad\int\kappa\Norm{(R_j^0)^{-1}R}^a\le C\Norm R_{\mathbf X_j^{(a)}}^a ;
\]
this is possible as in \eqref{kappa}, with matrix functions in $\mathbf X_j^{(a)}$ and in $\mathbf X_j$ in place of $E_j'$. In the definition of $\mathcal G$ we require $\Norm{P_j}_{\mathbf X_j}^a\le2$ and $\Norm{R_j}_{\mathbf X_j^{(a)}}^a\le2$. This set is convex by the estimate that replaces \eqref{geo2}, it is closed by Fatou's lemma, and it is bounded because $\log^2u\le Cu^a$ for $u\ge1$.

(2) In Step 2 of the proof of Proposition \ref{onestep} let $\overline P_j$ be the function of Lemma \ref{lozQ} for $\nu$ and $\mathbf X_j$, and $\overline R_j$ the one for $\nu_j$ and $\mathbf X_j^{(a)}$. With $V_j:=\nu^{1/a}(\overline P_j^*)^{-1}$ and $U_j:=\nu_j^{1/a}(\overline R_j^*)^{-1}$ we have
\[
 (\overline P_j^*)^{-1}=\nu^{-1/a}V_j\ \text{ on }\{\nu>0\},\qquad(\overline R_j^*)^{-1}=\nu_j^{-1/a}U_j\ \text{ on }\{\nu_j>0\}
\]
in place of \eqref{UV}, and the columns of $V_j$ and $U_j$ are in $\mathbf X_j^{(a)}$ and in $(\mathbf X_j^{(a)})^{(a)}=\mathbf X_j$, with quasi-norms at most $C$. The functions $\xi_j,\xi_j'$ do not occur. The sums $P_j'$ and $R_j'$ belong to $\mathcal G$. Since $\frac{1-\theta_j}a=\frac1{u_j}$ and $\frac{\theta_j}a=\frac1{p_j}$, we get \eqref{Ups} without the last sum and with $\frac1{u_j}$ in place of $\frac1{(p_j^*)'}$.

(3) Steps 3--5 use only $r_j,\tau>0$, \eqref{gibbs} with positive numbers $\beta$, and the identities, for which we now use \eqref{idsQ}, with $\sigma=a$. The construction of the fixed point does not change.

(4) The weights are defined by the same formula. For $\phi_j:=\Norm{R_j^*P_j}$ we have $\int\phi_j^a\le C$ by the definition of $\mathbf X_j^{(a)}$, applied to the columns, and $\abs{W_jf_j}\le\phi_j^{\theta_j}$, $\abs{W_j^{-1}g_j}\le\phi_j^{1-\theta_j}$. As $\theta_jp_j=a$ if $p_j<\infty$ and $(1-\theta_j)u_j=a$ if $u_j<\infty$ (otherwise $\theta_j=0$, respectively $\theta_j=1$), the norms of $f_j$ in $L^{p_j}_{W_j}$ and of $g_j$ in $L^{u_j}_{W_j^{-1}}$ are at most $C$. This proves (a), and it shows that the weights can be chosen such that the first inequality in (a) holds with $C_0C_M^m$ and the second one with $C_0$ in place of $D$.

\emph{Proof of \textup{(b)}.} Let $f_j\in\mathbf X_j$ and $\Norm{g_j}_{\mathbf X_j^{(a)}}\le1$ be nonzero, and let $\vec W$ be the weights that we have just constructed. Since $\abs{\pair{h,\bigotimes_jg_j}}\le\abs{\mathbf Wh}\prod_j\abs{W_j^{-1}g_j}$ and $\frac1p+\sum_j\frac1{u_j}=\frac ma$, H\"older's inequality and the hypothesis give
\[
 \Big(\int\abs{\pair{h,g_1\otimes\dots\otimes g_m}}^{\frac am}\Big)^{\frac ma}\le\Norm h_{L^p_{\mathbf W}}\prod_j\Norm{g_j}_{L^{u_j}_{W_j^{-1}}}\le\phi\big(C_0C_M^m\big)\,C_0\prod_j\Norm{f_j}_{\mathbf X_j} .
\]
If some $f_j$ is zero, we argue as in the proof of Proposition \ref{propfam}.

\emph{Proof of \textup{(c)}.} The space $L^{p_j(\cdot)}$ is $a$-convex, because $p_j(\cdot)\ge a$, and $\mathbf X_j^{(a)}=\{g:\abs{W_j^{-1}g}\in L^{u_j(\cdot)}\}$ with $\frac1{u_j(\cdot)}:=\frac1a-\frac1{p_j(\cdot)}$. The exponents $u_j(\cdot)$ are bounded, because $\inf p_j(\cdot)>r_j\ge a$. We repeat the proof of Proposition \ref{propVoff} in Subsection \ref{sec:var} with $\alpha=0$, with $u_j(\cdot)$ in place of $p_j^{*\prime}(\cdot)$ and with $\sigma=a$. The powers of $\abs Q$ agree, since $\frac1a-\frac1\tau-\sum_j\frac1{mr_j}=-\frac\kappa m$ for $\kappa=\sum_j\frac1{r_j}-\frac1s$. In the necessity part we have $\frac1{b(\cdot)}=\sum_j\frac1{mu_j(\cdot)}=\frac1a-\frac1{mp(\cdot)}$ and $\frac1\tau-\frac1{b(\cdot)}=\frac1{mt_{m+1}(\cdot)}$, and in the sufficiency part $\frac1{b_j(\cdot)}=\frac1{u_j(\cdot)}+\frac{R''}{mt_{m+1}(\cdot)}$ and $\sum_j\frac1{mb_j(\cdot)}+\frac1{mRt_{m+1}(\cdot)}=\frac1\tau$. The inequality $r_j\ge1$ is only used there for the matrices $A_j$ and $A_{j,Q}$, and these exist by the argument given above, because $v\mapsto\Norm{\one_E\abs{W_j^{-1}v}}_{L^{t_j(\cdot)}}$ is a quasi-norm whose constant depends only on $\inf t_j(\cdot)\ge r_j$.

For the target space let $\xi_j$ be measurable functions with values in the standard basis of $\C^{n_j}$ and $\abs{\pair{\mathbf Wh,\bigotimes_j\xi_j}}\ge c\abs{\mathbf Wh}$. If $\abs{\mathbf Wh}$ has the norm $1$ in $L^{p(\cdot)}$ (the general case follows by homogeneity and truncation), we take $\varphi:=\abs{\mathbf Wh}^{p(\cdot)}$ and $g_j:=\varphi^{1/u_j(\cdot)}W_j\xi_j$. Then $\int\varphi=1$ and
\[
 \int\abs{\pair{h,\textstyle\bigotimes_jg_j}}^{\frac am}\ge c\int\varphi^{\frac am\left(\frac1{p(\cdot)}+\sum_j\frac1{u_j(\cdot)}\right)}=c\int\varphi=c,
\]
and the reverse inequality is H\"older's inequality.

\emph{Proof of \textup{(d)}.} We follow Subsection \ref{sec:nec}. There the test functions are values of multilinear operators, and this needs $r_j\ge1$. For families of functions we can choose them directly. Replacing the quasi-norms of $\mathbf X_j$ by equivalent ones changes only the constants, so we assume \eqref{abidual}. The numbers $t_j$ and $q$ are positive and finite. Let $\mathcal S$ be a finite family of cubes $Q$ of one dyadic lattice that is sparse with $\eta=\frac12$, let $i_Q$ be as in Subsection \ref{sec:nec}, and let $N\ge\frac{2m}a$ be a fixed integer. Let $f_j\in\mathbf X_j$ be bounded with bounded support, and for $Q\in\mathcal S$ and $v\in\C^{n_j}$ let $\rho_{j,Q}(v):=(\avint_Q\abs{\pair{f_j,v}}^{r_j})^{1/r_j}$. The set $N_{j,Q}$ of all $v$ with $\rho_{j,Q}(v)=0$ is a subspace, and $\rho_{j,Q}(v+v')=\rho_{j,Q}(v)$ for $v'\in N_{j,Q}$. So as above, applied on the orthogonal complement of $N_{j,Q}$, and with $R_{j,Q}:=0$ on $N_{j,Q}$, there is a positive semidefinite matrix $R_{j,Q}$ with $\abs{R_{j,Q}v}\le\rho_{j,Q}(v)\le C\abs{R_{j,Q}v}$, and the vectors $u_{j,Q,l}:=R_{j,Q}e_l$, $1\le l\le n_j$, satisfy
\begin{equation}\label{uQ}
 \abs{\pair{u_{j,Q,l},v}}\le\rho_{j,Q}(v)\le C\sum_{i=1}^{n_j}\abs{\pair{u_{j,Q,i},v}}\qquad\text{for all }v\in\C^{n_j}.
\end{equation}
Let $\mathcal F$ be the family of all tuples $(h,f_1,\dots,f_m)$ with
\begin{equation}\label{hQ}
 h:=\sum_{Q\in\mathcal S}\varepsilon_Q(1+i_Q)^N\psi_Q\one_Q\,u_{1,Q,l_1}\otimes\dots\otimes u_{m,Q,l_m},
\end{equation}
for all $\mathcal S$ and $f_j$ as above, all $\varepsilon_Q\in\{-1,1\}$ and $1\le l_j\le n_j$, and all bounded functions $\psi_Q\ge0$ on $Q$ with $\langle\psi_Q\rangle_{s,Q}\le1$.

\emph{Step 1: the weighted estimate.} Let $\vec W\in A_{\vec p,(\vec r,s)}$, and let $A_{j,Q}$, $X_{j,Q}$, $Z_{j,Q}$ be as in Section \ref{sec:prelim}. By \eqref{uQ} we have for $x\in Q$
\begin{align*}
 \abs{W_j(x)u_{j,Q,l}}&=\sup_{\abs v\le1}\abs{\pair{u_{j,Q,l},W_j(x)v}}\le\sup_{\abs v\le1}\rho_{j,Q}(W_j(x)v)\\
 &\le\langle W_j(x)f_j\rangle_{r_j,Q}\le X_{j,Q}(x)\,\langle A_{j,Q}^{-1}f_j\rangle_{r_j,Q},
\end{align*}
and $\langle A_{j,Q}^{-1}f_j\rangle_{r_j,Q}\le C\langle W_jf_j\rangle_{\tilde p_j,Q}$ with some $\tilde p_j<p_j$, as in the proof of Lemma \ref{lem:TSbd}. The rest of that proof, with $\alpha=0$ and $\lambda_Q=1$, uses neither $r_j\ge1$ nor $s>\frac1m$. The power $2m$ of $1+i_Q$ can be replaced by $N$. So $\mathcal F$ satisfies the weighted estimate for $\vec p$, where $\phi(t)$ is the smallest constant that is possible for all $\vec W$ with $[\vec W]_{\vec p,(\vec r,s)}\le t$, or $0$ if there are no such weights.

\emph{Step 2: sums over sparse families.} By assumption there is $D$ with $\Norm h_{\mathbf X}\le D\prod_j\Norm{f_j}_{\mathbf X_j}$ for all elements of $\mathcal F$. Let $g_j\in\mathbf X_j^{(a)}$ be bounded with bounded support, and let $F_Q(x):=\prod_j\rho_{j,Q}(g_j(x))$ for $x\in Q\in\mathcal S$. Then $A_Q:=A_Q(\vec f,\vec g)=\langle F_Q\rangle_{\tau/m,Q}^{1/m}$, and this is finite. Let $\psi_Q:=1$ if $s=\infty$, and $\psi_Q:=A_Q^{-\tau/s}F_Q^{\tau/(ms)}$ if $s<\infty$ and $A_Q>0$; if $A_Q=0$, let $\psi_Q:=0$. As $\frac ma=\frac1s+\frac m\tau$, we have $\langle\psi_Q\rangle_{s,Q}\le1$ and $\avint_Q(\psi_QF_Q)^{\frac am}=A_Q^a$. For the functions $h_{\vec l}$ in \eqref{hQ} with these $\psi_Q$ and $\vec l=(l_1,\dots,l_m)$ we have
\[
 \pair{h_{\vec l},g_1\otimes\dots\otimes g_m}=\sum_{Q\in\mathcal S}\varepsilon_Q(1+i_Q)^N\psi_Q\one_QF_{Q,\vec l}\,,\qquad F_{Q,\vec l}:=\prod_j\pair{u_{j,Q,l_j},g_j},
\]
and $F_Q\le C\sum_{\vec l}\abs{F_{Q,\vec l}}$ by \eqref{uQ}. For fixed $x$ the numbers $i_Q(x)$, $x\in Q\in\mathcal S$, are different, and $\frac{Na}m\ge2$. So Khintchine's inequality for the exponent $\frac am$ and the definition \eqref{targetQ} give
\begin{align*}
 \sum_{Q\in\mathcal S}\abs QA_Q^a&=\int\sum_{Q\in\mathcal S}\one_Q(\psi_QF_Q)^{\frac am}\le2\int\sup_{Q\in\mathcal S}\one_Q\big((1+i_Q)^N\psi_QF_Q\big)^{\frac am}\\
 &\le C\sum_{\vec l}\int\Big(\sum_{Q\in\mathcal S}\one_Q\abs{(1+i_Q)^N\psi_QF_{Q,\vec l}}^2\Big)^{\frac a{2m}}\le C\sum_{\vec l}\E\int\abs{\pair{h_{\vec l},g_1\otimes\dots\otimes g_m}}^{\frac am}\\
 &\le C\Big(D\prod_j\Norm{f_j}_{\mathbf X_j}\Norm{g_j}_{\mathbf X_j^{(a)}}\Big)^{\frac am},
\end{align*}
where $\E$ is the mean over independent random signs $\varepsilon_Q$.

\emph{Step 3: the maximal function.} By monotone convergence and the ideal property it is enough to prove \eqref{JMQ} for bounded $f_j,g_j$ with bounded support. The selection of the family $\mathcal S$ and the comparison in the proof of (d)$\Rightarrow$(a) in Subsection \ref{sec:pB}, with $\eta=\frac12$, hold for all $r_j,\tau>0$, because they only use the matrices $R_{j,S}$ and that $\rho_{j,Q}$ is a quasi-seminorm with constants that depend only on $r_j$. Hence the following holds. Let $Q_0$ be a fixed cube of one of finitely many dyadic lattices, and restrict the supremum in the definition of $M_{\vec r,s}(\vec f,\vec g)$ to the cubes $Q'$ that are contained in a cube $Q\subseteq Q_0$ of this lattice with $\abs Q\le C\abs{Q'}$. Then it is at most $C\sup_{S\in\mathcal S}A_S(\vec f,\vec g)\one_S$ for a sparse family $\mathcal S$ of cubes of this lattice. Here $C$ does not depend on $Q_0$, and the $a$-th power of the $L^a$ quasi-norm of this function is at most $\sum_{S\in\mathcal S}\abs S\,A_S(\vec f,\vec g)^a$. By Step 2 for finite subfamilies and monotone convergence for increasing $Q_0$ this proves \eqref{JMQ}.\qed

\subsection{Spaces without convexity: proof of Theorem \ref{thmR}}\label{sec:pR}
(a) Suppose that extrapolation from $\vec q$ is possible, and let $h,f_1,\dots,f_m$ satisfy the estimate for $\vec p$ and $\phi$. By Theorem \ref{t:main}(i), with the roles of $\vec p$ and $\vec q$ exchanged, they satisfy the estimate for $\vec q$ and an increasing function that depends only on $\phi$, $\vec p$, $\vec q$, $\vec r$, $s$, $d$ and the $n_j$. This implies the claim.

(b) By (a) it is enough to consider the given $\vec p$. Let $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j}$ and $\frac1q:=\frac1p-\frac1s$. We choose $\eta>0$ with
\begin{equation}\label{etaR}
 \delta_j+\eta<\frac1{t_j}\quad(1\le j\le m),\qquad\delta-m\eta>-\frac1q .
\end{equation}
For $k\in\Z$ let $W_j:=w_jI$ with
\[
 w_j(x):=\abs x^{d\delta_j}\min\Big(\frac{\abs x}{2^k},\frac{2^k}{\abs x}\Big)^{d\eta},\qquad w:=\prod_{j=1}^mw_j .
\]
We claim that $[\vec W]_{\vec p,(\vec r,s)}\le C$ with a constant that does not depend on $k$. These functions are radial, and their values at two points $x,y$ with $\frac{\abs x}4\le\abs y\le4\abs x$ are comparable. So the averages in the constant are bounded for cubes $Q$ whose distance to the origin is at least their diameter. Every other cube is contained in a ball $B$ with centre $0$, some radius $R$ and $\abs B\le C\abs Q$. For $\abs x\le R$ we have by \eqref{etaR}, with a small $\varepsilon>0$ that does not depend on $k$ and $R$,
\[
 w(x)^q\le C\,w(Re_1)^q\Big(\frac{\abs x}R\Big)^{-d(1-\varepsilon)},\qquad w_j(x)^{-t_j}\le C\,w_j(Re_1)^{-t_j}\Big(\frac{\abs x}R\Big)^{-d(1-\varepsilon)},
\]
because the exponents of $\abs x$ in $w$ are $d(\delta\pm m\eta)$, and those in $w_j$ are $d(\delta_j\pm\eta)$. Here $e_1$ is a unit vector. Integrating over $B$ we see that $\langle w\rangle_{q,B}\prod_j\langle w_j^{-1}\rangle_{t_j,B}\le C$, and this proves the claim.

Let now $h,f_1,\dots,f_m$ satisfy the weighted estimate with $\phi$, and let $b_k:=2^{kd\delta}\Norm{\one_{R_k}h}_{L^p}$ and $b_l^j:=2^{ld\delta_j}\Norm{\one_{R_l}f_j}_{L^{p_j}}$. On $R_k$ we have $w\ge c2^{kd\delta}$, and on $R_l$ we have $w_j\le C2^{ld\delta_j}2^{-d\eta\abs{k-l}}$. So the estimate for these weights gives
\[
 b_k\le C\phi(C)\prod_{j=1}^m\Big(\sum_{l\in\Z}\big(2^{-d\eta\abs{k-l}}b_l^j\big)^{p_j}\Big)^{1/p_j}\le C'\phi(C)\prod_{j=1}^m\sup_{l\in\Z}2^{-\frac{d\eta}2\abs{k-l}}b_l^j .
\]
This holds for all $k$, where $C'$ does not depend on $k$. By monotonicity and \eqref{Yshift} $\Norm h_{\mathbf X}\le C''\phi(C)\prod_j\Norm{f_j}_{\mathbf X_j}$.

(c) \emph{A finite set.} For $n\in\N$ let $\Omega_n$ be the family of all subsets of $\{1,\dots,2n\}$ with $n$ elements, and let $G_i:=\{\omega\in\Omega_n:i\in\omega\}$, $1\le i\le2n$. Every $\omega$ belongs to $n$ of these $2n$ sets. If $I\subseteq\{1,\dots,2n\}$ has at most $n$ elements, then there is $\omega\in\Omega_n$ with $\omega\cap I=\varnothing$, so the sets $G_i$, $i\in I$, do not cover $\Omega_n$, whereas any $n+1$ of the sets $G_i$ cover it. For $G\subseteq\Omega_n$ let $(n+1)\mu_n(G)$ be the smallest number of sets $G_i$ that cover $G$. Then $\mu_n$ is monotone and subadditive, $\mu_n(\Omega_n)=1$ and $\mu_n(G_i)=\frac1{n+1}$. For $b:\Omega_n\to[0,\infty]$ let
\[
 \Norm b_n:=\sup_{\lambda>0}\lambda\,\mu_n(\{\omega:b(\omega)>\lambda\}).
\]
This is a monotone quasi-norm with $\Norm{b+b'}_n\le2(\Norm b_n+\Norm{b'}_n)$, because $\{b+b'>\lambda\}\subseteq\{b>\frac\lambda2\}\cup\{b'>\frac\lambda2\}$.

\emph{The sequence space.} We choose different integers $k_\omega$ for all $\omega\in\bigcup_n\Omega_n$ such that $\abs{k_\omega-k_{\omega'}}\ge n$ for all different $\omega,\omega'$ with $\omega\in\Omega_n$ and $\omega'\in\Omega_{n'}$, $n'\le n$, and put
\[
 \Norm b_Y:=\sup_{n\in\N}\Norm{\widehat b}_n,\qquad\widehat b(\omega):=\sup_{l\in\Z}\frac{b_l}{1+\abs{k_\omega-l}}\quad\Big(\omega\in\bigcup_n\Omega_n\Big),
\]
where $\Norm{\widehat b}_n$ is the quasi-norm of the restriction of $\widehat b$ to $\Omega_n$. Since the operation $b\mapsto\widehat b$ is monotone and subadditive, this is a monotone quasi-norm. If $b\ne0$, then $\widehat b>0$ everywhere, so $\Norm b_Y>0$, and $\Norm b_Y\le\sup_lb_l$. If $b_k=\infty$ for some $k$, then $\widehat b=\infty$ everywhere, so $\Norm b_Y=\infty$. If a sequence of elements $\beta^\nu$ increases to $b$, then $\Norm{\beta^\nu}_Y$ increases to $\Norm b_Y$, because $\Omega_n$ is finite and all operations here are suprema. For $m=1$ and $Y_1=Y$ the second condition in \eqref{Yshift} is trivial. The first one holds because of
\[
 (1+\abs{k_\omega-l})\,2^{-\varepsilon\abs{k-l}}\le(1+\abs{k_\omega-k})(1+\abs{k-l})\,2^{-\varepsilon\abs{k-l}}\le C_\varepsilon(1+\abs{k_\omega-k}).
\]
Let $\mathbf X_1=\mathbf X$ be the space in (b) for this $Y$. It has the ideal property and the Fatou property, and $\Norm{\one_{R_k}f}_{L^{p_1}}\le C_k\Norm f_{\mathbf X_1}$ for all $k$. Hence a Cauchy sequence converges in measure on every annulus, and by the Fatou property it converges in $\mathbf X_1$. So $\mathbf X_1$ is complete.

\emph{No convexity.} Fix $n$. For $1\le i\le2n$ let $b^i$ be the sequence with $b^i_{k_\omega}:=1$ for $\omega\in G_i$ and $b^i_l:=0$ for all other $l$. By the choice of the numbers $k_\omega$ we have $\widehat{b^i}\le1$ on $G_i$ and $\widehat{b^i}\le\frac1{n+1}$ on all other elements of $\bigcup_{n'}\Omega_{n'}$. Since $\mu_n(G_i)=\frac1{n+1}$, we get $\Norm{b^i}_Y\le\frac1{n+1}$. Let
\[
 f_i:=\sum_{k\in\Z}b^i_k\,2^{-kd\delta_1}\abs{R_k}^{-1/p_1}\one_{R_k}e_1,\qquad\text{so that}\qquad\Norm{f_i}_{\mathbf X_1}=\Norm{b^i}_Y\le\frac1{n+1}.
\]
Every $\omega\in\Omega_n$ belongs to $n$ of the sets $G_i$. So for $a>0$ the sequence of the function $F:=(\sum_{i=1}^{2n}\abs{f_i}^a)^{1/a}e_1$ is equal to $n^{1/a}$ at all $k_\omega$, $\omega\in\Omega_n$, and as $\mu_n(\Omega_n)=1$ we have $\Norm F_{\mathbf X_1}\ge n^{1/a}$. But $(\sum_{i=1}^{2n}\Norm{f_i}_{\mathbf X_1}^a)^{1/a}\le\frac{(2n)^{1/a}}{n+1}$. For $n\to\infty$ we see that $\mathbf X_1$ is not $a$-convex.\qed

\section{Singular integrals and the maximal condition}\label{sec:riesz}
In this section we prove that (a), (e) and (f) in Theorem \ref{thmB} are equivalent if $\vec r=(1,\dots,1)$ and $s=\infty$.

To prove (a)$\Rightarrow$(e) let $T$ be an $m$-linear Calder\'on--Zygmund operator, and fix $\vec p$ with $1<p_j<\infty$ for all $j$. By Theorem \ref{t:czo}(i) the family of all $(\widetilde T(\vec f),f_1,\dots,f_m)$ with $f_j\in L^\infty_c$ satisfies the hypothesis of Theorem \ref{thmE} for this $\vec p$, with a function $\phi(t)=Ct^{\gamma(\vec p)}$. So (e) follows from Theorem \ref{thmE}. The implication (e)$\Rightarrow$(f) is trivial, since $R_1^{(m)}$ is a non-degenerate Calder\'on--Zygmund operator.
In the rest of this section we assume (f) and prove (a). We follow the plan of Cao \cite[Sections 5.1 and 5.2]{Cao} for scalar functions and the Riesz transforms: a square function estimate for the operator, the passage from a cube to a translated cube and back, an iteration that improves the estimate, and the step from one variable to all variables. For vector valued functions Lemma \ref{minimax} takes the place of factorisations in products of Banach function spaces. Let $T$ be the operator in (f) and $K$ its kernel. Constants $C,c>0$ depend only on $d,m,n_j$, the operator $T$ and the constant in (f).

We may assume that $\mathbf X_j''=\mathbf X_j$ with equal norms. To see this, let $f_j\in\mathbf X_j''\cap L^\infty_c$ with $\Norm{f_j}_{\mathbf X_j''}\le1$. By Lemma \ref{bidual}(ii) there are uniformly bounded $f_{j,k}$ in the unit ball of $\mathbf X_j$ with supports in a fixed bounded set and $f_{j,k}\to f_j$ a.e. So $f_{j,k}\to f_j$ in $L^{2m}$. The operator $T$ is bounded from $L^{2m}\times\dots\times L^{2m}$ to $L^2$, see \cite[(5.1)]{COY} with trivial weights, and therefore $\widetilde T(f_{1,k},\dots,f_{m,k})$ converges to $\widetilde T(\vec f)$ in $L^2$, and a.e.\ along a subsequence. By Fatou's lemma in \eqref{introtarget} $\Norm{\widetilde T(\vec f)}_{\mathbf X}\le C$. The target space $\mathbf X$ is the same for the spaces $\mathbf X_j$ and $\mathbf X_j''$, so (f) holds for the spaces $\mathbf X_j''$, and (a) for these spaces implies (a) for the spaces $\mathbf X_j$.

\emph{Notation.} Let $\mathcal S$ be a finite family of cubes from one dyadic lattice, such that for every $Q\in\mathcal S$ the set $E_Q:=Q\setminus\bigcup\{P\in\mathcal S:P\subsetneq Q\}$ has measure at least $\frac12\abs Q$. For $x\in Q\in\mathcal S$ let $N_Q(x):=\#\{P\in\mathcal S:x\in P\subseteq Q\}$. If $x\in E_P$ and $P\subseteq Q$, then $N_Q(x)=\ell(Q,P):=\#\{S\in\mathcal S:P\subseteq S\subseteq Q\}$. Since $\sum_{P\in\mathcal S,P\subseteq Q}\abs P\le2\abs Q$, we have $\avint_QN_Q\le2$. We fix $a:=\frac35$ and put
\[
 c_Q:=c_0\one_QN_Q^{-a},\qquad\text{where }c_0>0\text{ is such that}\quad\sum_{Q\in\mathcal S}c_Q^2\le1 ;
\]
this is possible since for fixed $x$ the numbers $N_Q(x)$, $x\in Q\in\mathcal S$, are $1,2,\dots,k$ for some $k$. By a \emph{convex-set valued function} in $\mathbf X_j$ we mean an element $F$ of $\mathbf X_j[\mathcal K]$, and $\rho_F(x,v):=\sup_{u\in F(x)}\abs{\pair{u,v}}$. For the Minkowski sum we have $\rho_{F+F'}=\rho_F+\rho_{F'}$. For a convex-set valued function $F$ in $\mathbf X_j$ let
\[
 \rho_Q[F](v):=\avint_Q\rho_F(y,v)\ud y,\qquad\rho_Q^c[F](v):=\avint_Qc_Q(y)\rho_F(y,v)\ud y .
\]
These are seminorms in $v\in\C^{n_j}$. By Lemma \ref{detlem} a convex-set valued function $F$ with bounded values has measurable selections $u_1,\dots,u_{n_j}$ with $\rho_F\le2\sum_l\abs{\pair{u_l,\cdot}}$. The lemma also applies to every seminorm $\rho$ on $\C^n$, with the set $U$ of all $u$ such that $\abs{\pair{u,v}}\le\rho(v)$ for all $v$, because $\rho(v)=\sup_{u\in U}\abs{\pair{u,v}}$. So estimates for functions $f_j$, $g_j$ imply the same estimates for convex-set valued functions, up to constants. (The sets $F(x)$ are bounded a.e., because $\int\sup_{u\in F}\abs{\pair{u,g}}<\infty$ for all $g\in\mathbf X_j'$ and because of Lemma \ref{satur} for $\mathbf X_j'$.) By monotone convergence it is enough to prove the estimates for convex-set valued functions that are bounded and have bounded support; they then hold for all convex-set valued functions, with $0\cdot\infty:=0$. We also use Lemma \ref{minimax} in a Hilbert space, for functions $\mathcal J$ with values in $[0,\infty]$ that are affine in the second variable.

$F_j$ and $G_j$ always denote convex-set valued functions in $\mathbf X_j$ and $\mathbf X_j'$ with norm at most $1$, and $\rho(G_j(x)):=\sup_{g\in G_j(x)}\rho(g)$ for a seminorm $\rho$.

\emph{Step 1: Hilbert space valued extension.} Let $0<q\le1$, let $\mathcal H$ be a Hilbert space and let $U:L^\infty(\R^d;\C^n)\to L^q(\R^d;\mathcal H)$ be linear with norm at most $1$. We claim that
\begin{equation}\label{hilb}
 \Norm{\Big(\sum_i\abs{Ua_i}^2\Big)^{1/2}}_{L^q}\le C(q,n)\,\Norm{\Big(\sum_i\abs{a_i}^2\Big)^{1/2}}_{L^\infty}
\end{equation}
for finite sequences $(a_i)$. By approximation we may assume that all functions $a_i$ are measurable with respect to a finite $\sigma$-algebra. For functions with this property let $K_0$ be the best constant, for sequences of arbitrary finite length. It is finite, because the space of these functions is finite dimensional, and we have to bound it independently of the $\sigma$-algebra. Let the right-hand norm be $1$, and let $\Gamma:=\sum_i\gamma_ia_i$ with independent random signs $\gamma_i=\pm1$ on a probability space $\Omega$ with expectation $\E$. For $\lambda>0$ write $\Gamma=\Gamma_1+\Gamma_2$ with $\Gamma_1:=\one_{\{\abs\Gamma\le\lambda\}}\Gamma$. Then $\Norm{U\Gamma_1}_{L^q}\le\lambda$ on $\Omega$, and the norm of $\Gamma_2$ in $L^\infty(\R^d;L^2(\Omega;\C^n))$ is at most $\varepsilon(\lambda):=\sqrt3/\lambda$, because $\E\abs{\Gamma(x)}^4\le3$ by Khintchine's inequality. The components of $\Gamma_2(x,\cdot)$, $x\in\R^d$, span a finite dimensional subspace of $L^2(\Omega)$. With an orthonormal basis $(\varphi_k)$ of it we have $\Gamma_2=\sum_k\varphi_kb_k$ with functions $b_k:\R^d\to\C^n$ that are measurable with respect to the same $\sigma$-algebra, $\sum_k\abs{b_k}^2=\E\abs{\Gamma_2}^2\le\varepsilon(\lambda)^2$ and $\E\abs{U\Gamma_2}^2=\sum_k\abs{Ub_k}^2$. So we can apply the definition of $K_0$ to $(b_k)$. Using Khintchine's inequality for functions with values in $\mathcal H$ we get
\[
 \int\Big(\sum_i\abs{Ua_i}^2\Big)^{q/2}\le C\,\E\int\abs{U\Gamma}^q\le C\lambda^q+C\int\big(\E\abs{U\Gamma_2}^2\big)^{q/2}\le C\lambda^q+C\varepsilon(\lambda)^qK_0^q .
\]
So $K_0^q\le C\lambda^q+C\varepsilon(\lambda)^qK_0^q$, and the claim follows if $\lambda$ is large. (This inequality is well known; we have included the proof by truncation for completeness.)

\emph{Step 2: the basic estimate.} Let $\varepsilon\in(0,1)$ be a small number, depending only on $m$ and the $n_j$, which is chosen below. For $Q\in\mathcal S$ let $z_Q$ be the centre of $Q$, let $z_Q'$ be the point in \eqref{nondeg} for $z=z_Q$ and $\rho=A_0\ell(Q)$, and let $Q':=Q+z_Q'-z_Q$. Here $A_0\ge4\sqrt d$ is a constant such that
\begin{equation}\label{Kconst}
 \abs{K(x,\vec y)-K(z_Q',z_Q,\dots,z_Q)}\le\varepsilon\,\abs{K(z_Q',z_Q,\dots,z_Q)}\qquad(x\in Q',\ y_1,\dots,y_m\in Q),
\end{equation}
and such that the same holds if the roles of $Q,z_Q$ and $Q',z_Q'$ are exchanged. Such a constant exists: if we change the variables one after the other, then the size and regularity estimates of $K$ show that the left-hand side is at most $\eta(A_0)(A_0\ell(Q))^{-md}$ with $\eta(A_0)\to0$ as $A_0\to\infty$, and \eqref{nondeg} gives $\abs{K(z_Q',z_Q,\dots,z_Q)}\ge c_K(A_0\ell(Q))^{-md}$. The constant $A_0$ is fixed from now on. We have $Q\cap Q'=\varnothing$, and $Q$ and $Q'$ are contained in a ball of radius $C\ell(Q)$. For $Q\in\mathcal S$ let $\alpha_Q\ge0$ be functions that vanish outside of $Q$, with $\sum_Q\alpha_Q^2\le1$, and put $\rho_{j,Q}(v):=\avint_Q\alpha_Q(y)\rho_{F_j}(y,v)\ud y$. We claim that
\begin{equation}\label{kbasic}
 \int\Big(\sum_{Q\in\mathcal S}\one_{Q'}\prod_{j=1}^m\rho_{j,Q}(G_j)^2\Big)^{\frac1{2m}}\le C .
\end{equation}
The same holds if the roles of $Q$ and $Q'$ are exchanged.

It is enough to consider functions $g_j$ in place of $G_j$, and $F_j=P_j\overline B$ with a positive semidefinite matrix function $P_j$ that is bounded and has bounded support (by Lemma \ref{detlem}). By (f) and the definition of $\mathbf X$ the $m$-linear map $(a_1,\dots,a_m)\mapsto\pair{\widetilde T(P_1a_1,\dots,P_ma_m),g_1\otimes\dots\otimes g_m}$ is bounded from $\prod_jL^\infty(\R^d;\C^{n_j})$ to $L^{1/m}$. We apply \eqref{hilb} with $q=\frac1m$ successively in the variables $a_1,\dots,a_m$, with $\mathcal H=\C,\ell^2,\ell^2(\ell^2),\dots$, and restrict the resulting sum over all $m$-tuples of indices to the diagonal. This gives
\begin{equation}\label{diag}
 \int\Big(\sum_i\abs{\pair{\widetilde T(P_1a_{1,i},\dots,P_ma_{m,i}),g_1\otimes\dots\otimes g_m}}^2\Big)^{\frac1{2m}}\le C\qquad\text{if }\ \sum_i\abs{a_{j,i}}^2\le1\ (1\le j\le m).
\end{equation}
For every $Q$ and every $j$ we choose functions $a_{j,Q,l}$ with values in $\overline B$, $1\le l\le n_j$, such that $\rho_{j,Q}\le C_1\sum_l\abs{\pair{\avint_Q\alpha_QP_ja_{j,Q,l},\cdot}}$, where $C_1$ depends only on the $n_j$, by Lemma \ref{detlem} for the set $U$ of all vectors $\avint_Q\alpha_QP_ju$ with measurable $u:\R^d\to\overline B$. Fix $Q$ and $\vec l=(l_1,\dots,l_m)$, and put $\kappa_Q:=K(z_Q',z_Q,\dots,z_Q)$. The cubes $Q$ and $Q'$ have positive distance, and the functions $P_j\alpha_Qa_{j,Q,l_j}$ are bounded and vanish outside of $Q$. So the kernel representation of $T$, which extends from $C_c^\infty$ to such functions by approximation in $L^{2m}$, gives for a.e.\ $x\in Q'$
\[
 \pair{\widetilde T(P_1\alpha_Qa_{1,Q,l_1},\dots,P_m\alpha_Qa_{m,Q,l_m})(x),\textstyle\bigotimes_jg_j(x)}=\kappa_Q\abs Q^m\Big(\prod_j\pair{\avint_Q\alpha_QP_ja_{j,Q,l_j},g_j(x)}+E_{\vec l}(x)\Big),
\]
and by \eqref{Kconst} and $\abs{\pair{P_j(y)a_{j,Q,l_j}(y),v}}\le\rho_{F_j}(y,v)$ we have
\[
 \abs{E_{\vec l}(x)}\le\varepsilon\prod_j\avint_Q\alpha_Q(y)\abs{\pair{P_j(y)a_{j,Q,l_j}(y),g_j(x)}}\ud y\le\varepsilon\prod_j\rho_{j,Q}(g_j(x)) .
\]
We multiply the inequalities for the $\rho_{j,Q}(g_j(x))$ and sum over the $n_1\cdots n_m$ tuples $\vec l$. If $\varepsilon C_1^mn_1\cdots n_m\le\frac12$, then the sum of the error terms is at most $\frac12\prod_j\rho_{j,Q}(g_j(x))$, which is finite, and we can subtract it. As $\abs{\kappa_Q}\abs Q^m\ge c$, we get for all $Q\in\mathcal S$ and a.e.\ $x\in Q'$
\begin{equation}\label{absorb}
 \prod_j\rho_{j,Q}(g_j(x))\le C\sum_{\vec l}\abs{\pair{\widetilde T(P_1\alpha_Qa_{1,Q,l_1},\dots,P_m\alpha_Qa_{m,Q,l_m})(x),\textstyle\bigotimes_jg_j(x)}} .
\end{equation}
For fixed $\vec l$ we apply \eqref{diag} to the functions $\alpha_Qa_{j,Q,l_j}$, $Q\in\mathcal S$, and \eqref{kbasic} follows from \eqref{absorb}. If $Q$ and $Q'$ are exchanged, then $\alpha_Q$ vanishes outside of $Q'$, the averages are taken over $Q'$, and $\kappa_Q$ is replaced by $K(z_Q,z_Q',\dots,z_Q')$. By the second inequality in \eqref{nondeg} the proof is the same.

\emph{Step 3: majorants.} Let $\rho_{j,Q}$, $1\le j\le m$, $Q\in\mathcal S$, be seminorms on $\C^{n_j}$, let $\beta_Q\ge0$ be measurable functions, and let $\Lambda>0$. Suppose that
\begin{equation}\label{majhyp}
 \int\sum_Q\beta_Q\prod_j\rho_{j,Q}(G_j)^{1/m}\le\Lambda\qquad\text{for all }G_1,\dots,G_m .
\end{equation}
Then there are measurable functions $t_{j,Q}:\R^d\to[0,\infty)$ with $\prod_jt_{j,Q}\ge\beta_Q^m$ such that the convex-set valued functions $F_j^*$ with
\[
 \rho_{F_j^*}(x,v)=\sum_Qt_{j,Q}(x)\,\rho_{j,Q}(v)
\]
satisfy $\Norm{F_j^*}_{\mathbf X_j}\le C\Lambda$. To see this, we may assume $\rho_{j,Q}\ne0$ for all $j,Q$. (If $\rho_{i,Q}=0$ for some $i$, then we can choose $t_{j,Q}$ as small as we like for $j\ne i$ and $t_{i,Q}$ large.) By \eqref{john} we replace $\rho_{j,Q}(G_j(x))$ by the equivalent quantity $\mu_{j,Q}(G_j):=\sum_l\rho_{G_j}(x,u_{j,Q,l})$, which is additive in $G_j$. For $\theta=(\theta_{j,Q})$ in the convex set $\Theta$ defined by $\theta_{j,Q}\ge0$ and $\prod_j\theta_{j,Q}\ge\beta_Q^{m/2}$ let
\[
 \mathcal J(\theta,\vec G):=\sum_j\int\sum_Q\theta_{j,Q}^2\,\mu_{j,Q}(G_j) .
\]
This is convex and lower semicontinuous in $\theta$ and affine in $\vec G$. By the inequality between arithmetic and geometric means, which is sharp for a suitable $\theta$, we have $\inf_\theta\mathcal J(\theta,\vec G)=m\int\sum_Q\beta_Q\prod_j\mu_{j,Q}(G_j)^{1/m}\le C\Lambda$. Fix $\vec G^0$ such that all $\mu_{j,Q}(G_j^0)$ are positive a.e.\ (Lemma \ref{satur}). The functions $\vec G=\frac12(\vec G^0+\vec G^1)$ form a convex set, and for these $\vec G$ and all $\lambda$ the sets $\{\theta\in\Theta:\mathcal J(\theta,\vec G)\le\lambda\}$ are bounded, closed and convex in a weighted space $L^2$. The weight depends only on $\vec G^0$, and $\mathcal J(\theta,\vec G)=\infty$ for these $\vec G$ if $\theta\in\Theta$ is not in this space. Lemma \ref{minimax}, applied to $\frac1\Lambda\mathcal J$ on the intersection of $\Theta$ with this space, gives one $\theta\in\Theta$ with $\mathcal J(\theta,\vec G)\le C\Lambda$ for all $\vec G$, and $t_{j,Q}:=\theta_{j,Q}^2$ has the required properties, since $\mathbf X_j''=\mathbf X_j$.

\emph{Step 4: the estimate \eqref{kbasic} with $Q$ in place of $Q'$.} We show that
\begin{equation}\label{kback}
 \int\Big(\sum_{Q\in\mathcal S}\one_Q\prod_j\rho_Q^c[F_j](G_j)^2\Big)^{\frac1{2m}}\le C .
\end{equation}
For $x\in Q'$ let $N'_Q(x):=\#\{P\in\mathcal S:x\in P',\ \ell(P)\le\ell(Q)\}$. If $x\in P'$, then the distance of $x$ to $P$ is at most $C\ell(P)$. So for fixed $x$ at most $C$ of the cubes $P\in\mathcal S$ with $x\in P'$ have the same side length. Since $N_Q'(x)$ depends only on $\ell(Q)$ and is strictly increasing in $\ell(Q)$, every value is attained by at most $C$ of the numbers $N_Q'(x)$, $x\in Q'$. Moreover $\avint_{Q'}N_Q'\le C$, because the cubes $P$ with $\ell(P)\le\ell(Q)$ and $P'\cap Q'\ne\varnothing$ are contained in a bounded number of cubes $R$ of the lattice with side length $\ell(Q)$, and $\sum_{P\in\mathcal S,P\subseteq R}\abs P\le2\abs R$ for each of them. Let $\delta:=1-\frac1{4m}$. By H\"older's inequality for sums and \eqref{kbasic} with $\alpha_Q=c_Q$, \eqref{majhyp} holds for $\rho_{j,Q}:=\rho_Q^c[F_j]$, $\beta_Q:=\one_{Q'}(N'_Q)^{-\delta}$ and $\Lambda=C$, because $\delta\frac{2m}{2m-1}>1$. Let $t_{j,Q}$ and $F_j^*$ be as in Step 3, and $\alpha'_Q:=c_0\one_{Q'}(N'_Q)^{-a}$; we may decrease $c_0$ such that also $\sum_Q(\alpha_Q')^2\le1$. Then $\avint_{Q'}\alpha_Q'\rho_{F_j^*}(x,v)\ud x\ge\xi_{j,Q}\,\rho_{j,Q}(v)$ with $\xi_{j,Q}:=\avint_{Q'}\alpha_Q't_{j,Q}$, and H\"older's and Jensen's inequalities give
\[
 \prod_j\xi_{j,Q}\ge\Big(\avint_{Q'}\alpha_Q'\prod_jt_{j,Q}^{1/m}\Big)^m\ge\Big(c_0\avint_{Q'}(N_Q')^{-a-\delta}\Big)^m\ge c .
\]
So \eqref{kback} follows from \eqref{kbasic} for the convex-set valued functions $F_j^*$, with $Q$ and $Q'$ exchanged.

\emph{Step 5: estimates with powers of $N_Q$.} We show that for every $\alpha\in\R$
\begin{equation}\label{kalpha}
 \int\sum_{Q\in\mathcal S}N_Q^\alpha\,\one_Q\prod_j\rho_Q^c[F_j](G_j)^{1/m}\le C_\alpha .
\end{equation}
For $\alpha=-\delta$ this follows from \eqref{kback} and H\"older's inequality. Let \eqref{kalpha} hold for some $\alpha\ge-\delta$, and let $t_{j,Q}$, $F_j^*$ be as in Step 3 for $\rho_{j,Q}:=\rho_Q^c[F_j]$ and $\beta_Q:=\one_QN_Q^\alpha$. Write $b_Q(\vec v):=\prod_j\rho_Q^c[F_j](v_j)^{1/m}$. Since $c_Q=c_0$ and $N_P=\ell(P,Q)$ on $E_Q$ for $P\supseteq Q$, H\"older's inequality (for integrals and for sums) gives
\[
\begin{aligned}
 \prod_j\rho_Q^c[F_j^*](v_j)^{1/m}&\ge\avint_Qc_Q\prod_j\rho_{F_j^*}(\cdot,v_j)^{1/m}\ge\avint_Qc_Q\sum_{P}\prod_j\big(t_{j,P}\,\rho_P^c[F_j](v_j)\big)^{1/m}\\
 &\ge c\sum_{P\supseteq Q}\ell(P,Q)^\alpha\,b_P(\vec v).
\end{aligned}
\]
By Lemma \ref{detlem} it is enough to prove \eqref{kalpha} for functions $g_j$ in place of $G_j$. We take $v_j:=g_j(x)$, which does not depend on the cubes, and use \eqref{kalpha} with $-\delta$ in place of $\alpha$ for the convex-set valued functions $F_j^*$. As $\ell(P,Q)=N_P(x)-N_Q(x)+1$ if $x\in Q\subseteq P$, this yields
\[
 C\ge\int\sum_P\one_P\,b_P(\vec g)\sum_{Q\subseteq P}\one_QN_Q^{-\delta}\,\ell(P,Q)^\alpha\ge c\int\sum_PN_P^{1+\alpha-\delta}\,\one_P\,b_P(\vec g) .
\]
So \eqref{kalpha} holds with $\alpha+1-\delta$ in place of $\alpha$, and after finitely many steps for every $\alpha$.

\emph{Step 6: averages without the factor $c_Q$ in one variable.} We show that for $1\le i\le m$
\begin{equation}\label{kone}
 \int\sum_{Q\in\mathcal S}\one_Q\Big(\rho_Q[F_i](G_i)\prod_{j\ne i}\rho_Q^c[F_j](G_j)\Big)^{1/m}\le C .
\end{equation}
(For $m=1$ products over $j\ne i$ are $1$, and $\omega^{2-2m}:=1$ below.) Fix $F_j$ for $j\ne i$ and all $G_j$, and let $\tau_Q:=\one_QN_Q^{2m}\prod_{j\ne i}\rho_Q^c[F_j](G_j)$. By Lemma \ref{detlem} we may replace $G_i$ by a function $g$. For a convex-set valued function $F$ in $\mathbf X_i$ with norm at most $1$ let $h_F:=\sum_Q\tau_Q\,\rho_Q^c[F](g)$, which is additive in $F$. By \eqref{kalpha} with $\alpha=2$ we have $\int h_F^{1/m}\le C$, and therefore
\[
 \inf\Big\{\int h_F\,\omega^{2-2m}:\ \omega\ge0,\ \int\omega^2\le1\Big\}=\Big(\int h_F^{1/m}\Big)^m\le C .
\]
The integral on the left is convex and lower semicontinuous in $\omega$ and affine in $F$. So Lemma \ref{minimax} gives one function $\omega$ with $\int h_F\omega^{2-2m}\le C$ for all $F$. It depends on $g$ and on $F_j,G_j$ for $j\ne i$, but not on $F$, and the same is true for the seminorms and convex-set valued functions that we define now. Consider the seminorms $\lambda_Q(w):=\avint_Q\tau_Q\,\omega^{2-2m}\abs{\pair{g,w}}$ on $\C^{n_i}$. They are finite: if $F=H\overline B$ with a $\mathbb P_{n_i}$-valued function $H$ of norm at most $1$, then $\rho_Q^c[F]$ is a norm on $\C^{n_i}$, and $\int h_F\omega^{2-2m}\le C$. For $\sigma\in\R$ let $G^\sigma$ be the convex-set valued function with
\[
 \rho_{G^\sigma}(y,w)=\sum_{Q\in\mathcal S}\one_Q(y)\,N_Q(y)^\sigma\,\lambda_Q(w).
\]
By Fubini's theorem $\int h_f\omega^{2-2m}=c_0\int\rho_{G^{-a}}(y,f(y))\ud y$ for functions $f$, so $\Norm{G^{-a}}_{\mathbf X_i'}\le C$. We claim that
\begin{equation}\label{ksigma}
 \Norm{G^\sigma}_{\mathbf X_i'}\le C\quad\Longrightarrow\quad\Norm{G^{\sigma+1-a}}_{\mathbf X_i'}\le C'.
\end{equation}
Let $f\in\mathbf X_i$, $\Norm f_{\mathbf X_i}\le1$, and put
\[
 b_P:=\sum_{Q\supseteq P}\ell(Q,P)^\sigma\avint_Pc_P(y)\,\lambda_Q(f(y))\ud y,\qquad\beta:=\sum_{P\in\mathcal S}\abs{E_P}\,b_P .
\]
Then $\int\rho_{G^{\sigma+1-a}}(y,f(y))\ud y\le C\beta$, because $\sum_{y\in P\subseteq Q}\ell(Q,P)^\sigma N_P(y)^{-a}\ge cN_Q(y)^{\sigma+1-a}$. So we have to bound $\beta$, and we may assume $\beta>0$. (All sums are finite, and by truncation of $f$ we may assume $\beta<\infty$.) Let $\psi:=\beta^{-1}\sum_P\one_{E_P}b_P$; this is a probability density. Let $\kappa$ be as in \eqref{kappa}, for some fixed $\mathbb P_{n_j}$-valued functions $P_j^0,R_j^0$ with norms at most $1$ (in the diagonal case). Suppose first that $\psi\le k\kappa$ for some $k$, and that $\Norm{P_j^0}\le k$ on the sets $E_P$. For $j\ne i$ Lemma \ref{loz} gives $P_j$ with $\Norm{P_j}_{\mathbf X_j}\le1$ and $\Norm{\psi(P_j^*)^{-1}}_{\mathbf X_j'}\le n_j$. We apply \eqref{kalpha} with $\alpha=0$ to the convex-set valued functions $P_j\overline B$ and $\psi(P_j^*)^{-1}\overline B$ for $j\ne i$, and to $f$ and $G^\sigma$ for $j=i$. On $E_P$ we have $\rho_{G^\sigma}(x,w)=\sum_{Q\supseteq P}\ell(Q,P)^\sigma\lambda_Q(w)$, so that $\rho^c_P[f](G^\sigma(x))\ge c\,b_P$ by \eqref{john}. Hence
\[
 C\ge\sum_P\int_{E_P}\Big(b_P\,\psi^{m-1}\prod_{j\ne i}\eta_{j,P}\Big)^{1/m}\ge\beta^{-\frac{m-1}m}\sum_Pb_P\int_{E_P}\prod_{j\ne i}\eta_{j,P}^{1/m}
\]
with
\[
 \eta_{j,P}(x):=c\avint_{E_P}\Norm{P_j(z)^*(P_j(x)^*)^{-1}}\ud z .
\]
Let $b_P>0$. Then $\psi$ is a positive constant on $E_P$, so $\kappa$ is bounded below there, and by \eqref{kappa} the functions $P_j$ are integrable on $E_P$, and they are invertible a.e.\ there. So there is an invertible matrix $D_j$ with $\abs{D_j^*v}\eqsim\avint_{E_P}\abs{P_j(z)^*v}\ud z$. Then $\eta_{j,P}(x)\ge c\,\Norm{D_j^*(P_j(x)^*)^{-1}}\ge c\,\Norm{P_j(x)^*(D_j^*)^{-1}}^{-1}$, and Jensen's inequality gives
\[
 \avint_{E_P}\prod_{j\ne i}\eta_{j,P}^{1/m}\ge c\prod_{j\ne i}\Big(\avint_{E_P}\Norm{P_j(x)^*(D_j^*)^{-1}}\ud x\Big)^{-1/m}\ge c .
\]
So $C\ge c\beta^{1/m}$, which is the claim. In general replace the sets $E_P$ in the definitions of $\beta$ and $\psi$ and in the last argument by $E_P\cap\{\kappa\ge\frac1k,\ \Norm{P_j^0}\le k\text{ for all }j\}$ with $k$ so large that this set has measure at least $\frac12\abs{E_P}$ for all $P\in\mathcal S$; this changes $\beta$ at most by a factor $2$. Then $\psi\le k'\kappa$ for some $k'$, and the constants depend neither on $k$ nor on $k'$. This proves \eqref{ksigma}.

We apply \eqref{ksigma} twice, starting with $\sigma=-a$. As $-a+2(1-a)=\frac15>0$, we get $\Norm{G^0}_{\mathbf X_i'}\le C$. By Fubini's theorem this means that $\int\sum_Q\tau_Q\,\rho_Q[F_i](g)\,\omega^{2-2m}\le C$, and H\"older's inequality gives $\int(\sum_Q\tau_Q\rho_Q[F_i](g))^{1/m}\le C$. Because of the factor $N_Q^{2m}$ in $\tau_Q$ and H\"older's inequality for sums we obtain \eqref{kone}.

\emph{Step 7: averages without the factor $c_Q$ in all variables.} For $J\subseteq\{1,\dots,m\}$ let $\rho_Q^J[F_j]:=\rho_Q^c[F_j]$ if $j\in J$ and $\rho_Q^J[F_j]:=\rho_Q[F_j]$ if $j\notin J$, and let $A_J$ be the smallest constant with
\[
 \int\sum_{Q\in\mathcal S}\one_Q\prod_j\rho_Q^J[F_j](G_j)^{1/m}\le A_J^{1/m}\qquad\text{for all }F_j,G_j .
\]
Since $\mathcal S$ is finite, $\rho_Q[F_j]\le C_{\mathcal S}\rho^c_Q[F_j]$, so $A_J<\infty$ by \eqref{kalpha}. By \eqref{kalpha} and \eqref{kone}, $A_J\le C$ if $\#J\ge m-1$. Let $\#J\le m-2$, fix $F_1,\dots,F_m$, and let $t_{j,Q}$, $F_j^*$ be as in Step 3 for $\rho_{j,Q}:=\rho_Q^J[F_j]$, $\beta_Q:=\one_Q$ and $\Lambda=A_J^{1/m}$; we may assume $A_J>0$. As in Step 4 we have $\rho_Q^c[F_i^*]\ge\xi_{i,Q}\,\rho_Q^J[F_i]$ with $\prod_i\xi_{i,Q}\ge c$. Therefore
\[
 \prod_j\rho_Q^J[F_j](v_j)\le C\prod_{i=1}^m\Big(\rho_Q^c[F_i^*](v_i)\prod_{j\ne i}\rho_Q^J[F_j](v_j)\Big)^{1/m}.
\]
The $i$-th factor on the right is the product in the definition of $A_{J\cup\{i\}}$, with $F_i^*$ in place of $F_i$, and $\Norm{F_i^*}_{\mathbf X_i}\le CA_J^{1/m}$. By H\"older's inequality
\[
 A_J^{1/m}\le C\prod_{i=1}^m\big(A_{J\cup\{i\}}\,A_J^{1/m}\big)^{1/m^2},\qquad\text{so}\quad A_J\le C\,A_J^{\frac{\#J+1}m}\prod_{i\notin J}A_{J\cup\{i\}}^{1/m}.
\]
Since $\#J+1<m$ and $A_J<\infty$, induction on $m-\#J$ gives $A_J\le C$ for all $J$. For $J=\varnothing$ this says that
\begin{equation}\label{kfull}
 \int\sum_{Q\in\mathcal S}\one_Q\prod_j\rho_Q[F_j](G_j)^{1/m}\le C .
\end{equation}

\emph{Step 8: conclusion.} Let $f_j\in\mathbf X_j$, $g_j\in\mathbf X_j'$ have norm $1$. Since $\tau=1$, \eqref{kfull} gives $\sum_{Q\in\mathcal S}\abs Q\,A_Q(\vec f,\vec g)\le C$ for all finite families $\mathcal S$ as above. By monotone convergence this holds for all families of cubes $Q$ of one dyadic lattice with $\abs{E_Q}\ge\frac12\abs Q$, because this property is inherited by finite subfamilies. In the proof of (d)$\Rightarrow$(a) in Subsection \ref{sec:pB}, with $\eta=\frac12$, the estimate (d) is used only for such families. This gives (a), and the proof of the equivalence is complete.\qed

\section{Bounds for operators on directional spaces}
\label{s:opsdir}
In this section we combine Theorem \ref{thmE} with the matrix weighted bounds from Section \ref{s:appl}. This gives the extension of the operators to directional spaces. The power of the constant $C_M$ in Theorem \ref{thm:opsdir} follows directly from \eqref{introJM} and the domination by convex bodies in \cite{KN}. In Subsection \ref{sec:fracint} we apply Theorems \ref{t:off} and \ref{thmF} to multilinear fractional integrals.

\begin{proposition}\label{prop:extop}
Let \eqref{introlim} hold, let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces that satisfy \eqref{introJM}, and let $\vec p$ be such that $r_j\le p_j<\infty$ for all $j$ and $p\le s$. Let $T$ be an $m$-linear operator on scalar functions in $L^\infty_c$, and suppose that there is a nondecreasing function $\phi:[0,\infty)\to[0,\infty)$ with
\begin{equation}\label{extop}
 \Norm{\widetilde T(f_1,\dots,f_m)}_{L^p_{\mathbf W}}\le\phi\big([\vec W]_{\vec p,(\vec r,s)}\big)\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{W_j}}\qquad(f_j\in L^\infty_c)
\end{equation}
for all tuples of matrix weights $\vec W\in A_{\vec p,(\vec r,s)}$ of sizes $n_1,\dots,n_m$. Then $T$ extends to a bounded operator from $\mathbf X_1\times\dots\times\mathbf X_m$ to $\mathbf X$, in the sense defined before Theorem \ref{thmops}, and
\[
 \Norm{\widetilde T(f_1,\dots,f_m)}_{\mathbf X}\le2^{2m}\,\phi\big(C_0\,C_M^m\big)\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}\qquad(f_j\in\mathbf X_j)
\]
with the constant $C_0$ from Theorem \ref{thmE}. If $f_j\in\mathbf X_j$ for all $j$, then $\widetilde T(f_1,\dots,f_m)$ is also the value of the continuous extension of $\widetilde T$ to $L^{p_1}_{W_1}\times\dots\times L^{p_m}_{W_m}$, for every $\vec W\in A_{\vec p,(\vec r,s)}$ with $f_j\in L^{p_j}_{W_j}$ for all $j$.
\end{proposition}
\begin{proof}
Let $f_j\in\mathbf X_j$. By Theorem \ref{TJ} there is $\vec W\in A_{\vec p,(\vec r,s)}$ with $f_j\in L^{p_j}_{W_j}$ for all $j$; if $f_j=0$ for some $j$, then we apply the theorem with another element of $\mathbf X_j$ in place of $f_j$. Let $\vec W$ be any such tuple, and let $E_N$ be as in the definition before Theorem \ref{thmops}. By dominated convergence $\one_{E_N}f_j\to f_j$ in $L^{p_j}_{W_j}$ for $N\to\infty$. So by \eqref{extop} and the linearity in each variable the functions $\widetilde T(\one_{E_N}f_1,\dots,\one_{E_N}f_m)$ converge in $L^p_{\mathbf W}$. Since $\mathbf W$ is invertible a.e., they also converge in measure on bounded sets. These functions do not depend on $\vec W$. Hence their limit $\widetilde T(\vec f)$ does not depend on $\vec W$ either, and \eqref{extop} holds for it, for all $\vec W\in A_{\vec p,(\vec r,s)}$ with $f_j\in L^{p_j}_{W_j}$ for all $j$. So the family of all tuples $(\widetilde T(\vec f),f_1,\dots,f_m)$ with $f_j\in\mathbf X_j$ satisfies the hypothesis of Theorem \ref{thmE}, and the bound follows.

It remains to show that $\widetilde T$ is linear in each variable, for example in the first one. Let $f_1=g+ch$ with $g,h\in\mathbf X_1$ and $c\in\C$, and let $E_N'$ be the set of all $x\in E_N$ with $\abs{g(x)}\le N$ and $\abs{h(x)}\le N$. The argument above shows that we can use $E_N'$ in place of $E_N$ in the definition of $\widetilde T(f_1,f_2,\dots,f_m)$, $\widetilde T(g,f_2,\dots,f_m)$ and $\widetilde T(h,f_2,\dots,f_m)$, although the weights for these three tuples may be different. As $\widetilde T$ is linear on $L^\infty_c$, the claim follows for $N\to\infty$.
\end{proof}

The next theorem contains Theorem \ref{thmops}. We say that $T$ is bounded on the spaces with norm at most $K$ if $T$ extends to a bounded operator from $\mathbf X_1\times\dots\times\mathbf X_m$ to $\mathbf X$ and if $\Norm{\widetilde T(\vec f)}_{\mathbf X}\le K\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $f_j\in\mathbf X_j$.

\begin{theorem}\label{thm:opsdir}
Let $\vec r=(1,\dots,1)$ and $s=\infty$, let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces that satisfy \eqref{introJM} with the constant $C_M$, and let $T$ be an $m$-linear Calder\'on--Zygmund operator. Then $T$ is bounded on the spaces with norm at most $C\,C_M^m$, where $C$ depends on $T$, $m$, $d$ and the $n_j$, but not on the spaces $\mathbf X_j$.
\end{theorem}
\begin{proof}
By Theorem \ref{t:czo}(i) the hypothesis \eqref{extop} is satisfied, for instance for $p_1=\dots=p_m=2m$. So $T$ extends to a bounded operator by Proposition \ref{prop:extop}, and we have to estimate its norm.

Let $f_j\in\mathbf X_j\cap L^\infty_c$ and $\Norm{g_j}_{\mathbf X_j'}\le1$, and let $Q_0$ be a cube that contains the supports of the $f_j$. For a cube $Q$ let $\langle\!\langle f_j\rangle\!\rangle_Q$ be the set of all vectors $\avint_Qf_j\varphi$ with measurable $\varphi$, $\abs\varphi\le1$. By \cite[Theorem 6.8]{KN} there is a sparse family $\mathcal S$ of cubes, whose sparseness constant $\eta$ depends only on $d$, $m$ and the $n_j$, such that for a.e.\ $x\in Q_0$ the vector $\widetilde T(\vec f)(x)$ is in $C$ times the sum over $Q\in\mathcal S$, $Q\ni x$, of the closed convex hulls of the sets of all $u_1\otimes\dots\otimes u_m$ with $u_j\in\langle\!\langle f_j\rangle\!\rangle_Q$. For such $u_j$ we have $\abs{\pair{u_j,g_j(x)}}\le\avint_Q\abs{\pair{f_j(y),g_j(x)}}\ud y$. As $\frac1m\le1$, it follows that
\[
 \abs{\pair{\widetilde T(\vec f)(x),g_1(x)\otimes\dots\otimes g_m(x)}}^{\frac1m}\le C\sum_{Q\in\mathcal S}\one_Q(x)\prod_{j=1}^m\Big(\avint_Q\abs{\pair{f_j(y),g_j(x)}}\ud y\Big)^{\frac1m}\qquad\text{for a.e. }x\in Q_0 .
\]
For $\vec r=(1,\dots,1)$ and $s=\infty$ we have $\tau=1$ in \eqref{intromax}. So the integral of the right-hand side is
\[
 C\sum_{Q\in\mathcal S}\abs Q\,A_Q(\vec f,\vec g)\le\frac C\eta\sum_{Q\in\mathcal S}\int_{E_Q}M_{\vec r,s}(\vec f,\vec g)\le\frac C\eta\int_{\R^d}M_{\vec r,s}(\vec f,\vec g)\le\frac C\eta\,C_M\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{\frac1m}.
\]
The constants do not depend on $Q_0$. We let $Q_0$ increase to $\R^d$, take the supremum over the $g_j$, and get $\Norm{\widetilde T(\vec f)}_{\mathbf X}\le C\,C_M^m\prod_j\Norm{f_j}_{\mathbf X_j}$ for $f_j\in\mathbf X_j\cap L^\infty_c$. For general $f_j\in\mathbf X_j$ the functions $\widetilde T(\one_{E_N}f_1,\dots,\one_{E_N}f_m)$ converge in measure on bounded sets to $\widetilde T(\vec f)$, so a subsequence converges a.e. The estimate for them carries over to the limit by Fatou's lemma in \eqref{introtarget}.
\end{proof}

For $m=1$ the bound is linear in $C_M$. If one inserts the weighted bounds of Theorem \ref{t:czo} in Proposition \ref{prop:extop}, one only gets the power $C_M^{m\gamma(\vec p)}$.

If we insert the examples from Theorem \ref{thmEx}, then we obtain the following bounds, in which the target spaces are explicit.

\begin{corollary}\label{cor:opsex}
Let $\vec r=(1,\dots,1)$, $s=\infty$, and let $T$ be an $m$-linear Calder\'on--Zygmund operator.
\begin{enumerate}[label=(\alph*)]
\item Let $1<p_j<\infty$ for all $j$, let $1\le q_j\le\infty$ and $\frac1{q_0}:=\sum_j\frac1{q_j}$, and let $\vec W\in A_{\vec p,(\vec r,s)}$. Then
\[
 \Norm{\abs{\mathbf W\widetilde T(\vec f)}}_{L^{p,q_0}}\le C\prod_{j=1}^m\Norm{\abs{W_jf_j}}_{L^{p_j,q_j}}
\]
for all $f_j$ for which the right-hand side is finite.
\item Let $p_1(\cdot),\dots,p_m(\cdot)$ be log-H\"older continuous functions with \eqref{pvar}, and let $\vec W\in A_{\vec p(\cdot),(\vec r,s)}$. Then
\[
 \Norm{\abs{\mathbf W\widetilde T(\vec f)}}_{L^{p(\cdot)}}\le C\prod_{j=1}^m\Norm{\abs{W_jf_j}}_{L^{p_j(\cdot)}}
\]
for all $f_j$ for which the right-hand side is finite.
\end{enumerate}
\end{corollary}
\begin{proof}
By Theorem \ref{thmEx} the spaces $\mathbf X_j=\{f:\abs{W_jf}\in L^{p_j,q_j}\}$ in (a) and $\mathbf X_j=\{f:\abs{W_jf}\in L^{p_j(\cdot)}\}$ in (b) satisfy \eqref{introJM}. The target spaces are described after Proposition \ref{prop:ex} and at the end of Subsection \ref{sec:var}.
\end{proof}

In the same way Proposition \ref{prop:morrey} gives bounds on Morrey spaces with matrix weights.

\subsection{Fractional integrals}\label{sec:fracint}
We now apply the off-diagonal theorems. For $0<\beta<md$ and scalar functions let
\[
 I_\beta(h_1,\dots,h_m)(x):=\int_{\R^{md}}\Big(\sum_{j=1}^m\abs{x-y_j}^2\Big)^{\frac{\beta-md}2}\prod_{j=1}^mh_j(y_j)\ud y_1\cdots\ud y_m,
\]
whenever the integral converges absolutely. If $f_j:\R^d\to\C^{n_j}$, then $\widetilde I_\beta(\vec f)$ is defined in the same way with $f_1(y_1)\otimes\dots\otimes f_m(y_m)$ in place of the product.

\begin{theorem}\label{thm:fracint}
Let $0<\beta<md$, $\alpha:=\frac\beta d$, $\vec r=(1,\dots,1)$, $s=\infty$ and $\frac1{s_\alpha}=\alpha$.
\begin{enumerate}[label=(\alph*)]
\item Let $1<p_j\le\infty$ for all $j$ and $\frac1{p^*}:=\sum_j\frac1{p_j}-\alpha>0$, and let $\vec W\in A_{\vec p,(\vec r,s_\alpha)}$ be a tuple of matrix weights. If $f_j\in L^{p_j}_{W_j}$ for all $j$, then the integral $\widetilde I_\beta(\vec f)(x)$ converges absolutely for a.e.\ $x$, and
\[
 \Norm{\widetilde I_\beta(\vec f)}_{L^{p^*}_{\mathbf W}}\le C\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{W_j}},
\]
where $C$ depends only on $d$, $m$, $n_j$, $\beta$, $\vec p$ and an upper bound for $[\vec W]_{\vec p,(\vec r,s_\alpha)}$.
\item Let $\alpha_1,\dots,\alpha_m\in[0,1)$ with $\sum_j\alpha_j=\alpha$, and let $\mathbf X_j,\mathbf Y_j$ be directional Banach function spaces that satisfy \eqref{offrel} and \eqref{offJM}, and let $\mathbf Y$ be the space defined by \eqref{introtarget} with $\mathbf Y_j$ in place of $\mathbf X_j$. If $f_j\in\mathbf X_j$ for all $j$, then the integral $\widetilde I_\beta(\vec f)(x)$ converges absolutely for a.e.\ $x$, and $\Norm{\widetilde I_\beta(\vec f)}_{\mathbf Y}\le C\prod_j\Norm{f_j}_{\mathbf X_j}$, where $C$ does not depend on $\vec f$.
\end{enumerate}
\end{theorem}

By Proposition \ref{propVoff}, part (b) of the theorem contains bounds on matrix weighted variable Lebesgue spaces: if $\vec p(\cdot)$ is log-H\"older continuous with \eqref{pvaroff} for some $\alpha_j$ as in (b) and $\vec W\in A_{\vec p(\cdot),(\vec r,s_\alpha)}$, then $\Norm{\abs{\mathbf W\widetilde I_\beta(\vec f)}}_{L^{p^*(\cdot)}}\le C\prod_j\Norm{\abs{W_jf_j}}_{L^{p_j(\cdot)}}$. For scalar weights and finite exponents (a) is due to Moen \cite{Moe}. For $m=1$ and matrix weights see \cite{IM,CULM,YYZ}; in \cite{YYZ} the best power of the weight constant is found.

\begin{proof}
\emph{Step 1: one tuple of exponents.} Choose $\vec u$ with $1<u_j<\infty$ and $\alpha<\sum_j\frac1{u_j}<\min(m,1+\alpha)$, and let $\frac1{u^*}:=\sum_j\frac1{u_j}-\alpha$, so that $1<u^*<\infty$. Let $\vec W\in A_{\vec u,(\vec r,s_\alpha)}$. We show the estimate in (a) for $\vec u$ and $f_j\in L^\infty_c\cap L^{u_j}_{W_j}$; for such functions the integral converges absolutely for every $x$, because its kernel is locally integrable in $(y_1,\dots,y_m)$. For $x,y_1,\dots,y_m\in\R^d$, not all equal, let $\theta:=(\sum_j\abs{x-y_j}^2)^{1/2}$. The cube with centre $x$ and side length $2\theta$ contains all $y_j$, and it is contained in some $Q\in\mathcal D$ with $\abs Q\le(12\,\theta)^d$. Hence $\theta^{\beta-md}\le C\abs Q^{\alpha-m}$, and since $\mathbf W$ is a tensor product,
\[
 \abs{\mathbf W(x)\widetilde I_\beta(\vec f)(x)}\le C\sum_{Q\in\mathcal D,\,Q\ni x}\abs Q^\alpha\prod_{j=1}^m\avint_Q\abs{W_j(x)f_j(y)}\ud y .
\]
We use Lemma \ref{basic} with $t_j=u_j'$ and $q=u^*$. Let $h_j:=\abs{W_jf_j}$. Then $\abs{W_j(x)f_j(y)}\le X_{j,Q}(x)Z_{j,Q}(y)h_j(y)$ for $x,y\in Q$. Let $0\le h_{m+1}\in L^{u_{m+1}}$ with $u_{m+1}:=(u^*)'$. With $\eta$ as in Lemma \ref{basic}(iii) let
\[
 \frac1{\rho_j}:=1-\frac1{(1+\eta)u_j'}>\frac1{u_j}\quad(j\le m),\qquad\frac1{\rho_{m+1}}:=1-\frac1{(1+\eta)u^*}>\frac1{u_{m+1}} .
\]
By H\"older's inequality in $y$ and in $x$ and by that lemma
\begin{equation}\label{fracdy}
 \int_{\R^d}\abs{\mathbf W\widetilde I_\beta(\vec f)}\,h_{m+1}\le C\sum_{Q\in\mathcal D}\abs Q^{1+\alpha}\prod_{j=1}^{m+1}a_j(Q),\qquad a_j(Q):=\langle h_j\rangle_{\rho_j,Q} .
\end{equation}
It is enough to consider one of the grids. Fix $N\in\N$ and consider first the cubes $Q$ of this grid that are contained in a cube $Q_0$ of the grid with side length in $[2^N,2^{N+1})$. We may assume that $a_j(Q_0)>0$ for all $j$. Let $\mathcal S$ be the smallest family that contains $Q_0$ and, with every $P\in\mathcal S$, the maximal dyadic cubes $P'\subsetneq P$ with $a_j(P')>A\,a_j(P)$ for some $j$. For a large $A$, which depends only on $m$ and the $\rho_j$, these cubes $P'$ have total measure at most $\sum_jA^{-\rho_j}\abs P\le\frac12\abs P$. For $Q\subseteq Q_0$ let $P\in\mathcal S$ be the smallest cube that contains $Q$; then $a_j(Q)\le A\,a_j(P)$ for all $j$. As $\alpha>0$,
\[
 \sum_{Q\subseteq P}\abs Q^{1+\alpha}=\abs P^{1+\alpha}\sum_{k=0}^\infty2^{-kd\alpha}\le C\abs P^{1+\alpha} .
\]
Since $\sum_{j\le m+1}\frac1{u_j}=1+\alpha\ge1$, H\"older's inequality for sums shows that
\[
 \sum_{Q\subseteq Q_0}\abs Q^{1+\alpha}\prod_{j=1}^{m+1}a_j(Q)\le C\sum_{P\in\mathcal S}\prod_{j=1}^{m+1}\abs P^{\frac1{u_j}}a_j(P)\le C\prod_{j=1}^{m+1}\Big(\sum_{P\in\mathcal S}\abs P\,a_j(P)^{u_j}\Big)^{\frac1{u_j}}\le C\prod_{j=1}^{m+1}\Norm{\one_{Q_0}h_j}_{L^{u_j}} .
\]
The last step holds because $\mathcal S$ is sparse and $\rho_j<u_j$. We sum over the disjoint cubes $Q_0$, use H\"older's inequality for sums again, and let $N\to\infty$. So the left-hand side of \eqref{fracdy} is at most $C\prod_{j\le m+1}\Norm{h_j}_{L^{u_j}}$, and the claim follows by duality.

\emph{Step 2: proof of \textup{(a)}.} By Step 1 and Theorem \ref{t:off}(i) the estimate in (a) holds for all $\vec p$ and $\vec W$ as in (a) and all $f_j\in L^\infty_c\cap L^{p_j}_{W_j}$. Indeed, fix such $f_j$, and note that the constant in Step 1 can be chosen as an increasing function of the weight constant. If a factor $\Norm{f_j}_{L^{u_j}_{V_j}}$ is infinite for some $\vec V\in A_{\vec u,(\vec r,s_\alpha)}$, then there is nothing to show for $\vec V$, because no factor vanishes if all $f_j\ne0$. Now let $f_j\in L^{p_j}_{W_j}$ be arbitrary, let $E_N$ be the set of all $\abs x\le N$ with $\abs{f_j(x)}\le N$ for all $j$, and let $w_j:=\Norm{W_j^{-1}}^{-1}$. Since $w_j(x)\Norm{W_j(y)^{-1}}\le\Norm{W_j(x)W_j(y)^{-1}}$, the scalar tuple $\vec w$ is in $A_{\vec p,(\vec r,s_\alpha)}$, with $[\vec w]\le[\vec W]$, and $w_j\abs{f_j}\le\abs{W_jf_j}$. We apply the estimate to $\vec w$ and the scalar functions $\one_{E_N}\abs{f_j}$. By monotone convergence $I_\beta(\abs{f_1},\dots,\abs{f_m})$ has a finite norm in $L^{p^*}_w$, $w:=\prod_jw_j$. So it is finite a.e., and the integral $\widetilde I_\beta(\vec f)(x)$ converges absolutely for a.e.\ $x$. By dominated convergence it is the limit of $\widetilde I_\beta(\one_{E_N}f_1,\dots,\one_{E_N}f_m)(x)$ for $N\to\infty$, and Fatou's lemma gives (a).

\emph{Step 3: proof of \textup{(b)}.} We may assume that $f_j\ne0$ for all $j$. Let $\frac1{p_j}:=\alpha_j+\eps$ with $\eps>0$ so small that $\alpha_j+\eps<1$ for all $j$. These exponents satisfy \eqref{admC}, with $\frac1{p^*}=m\eps$, and $p_j>1$. By Theorem \ref{TJ} there is $\vec W\in A_{\vec p,(\vec r,s_\alpha)}$ with $f_j\in L^{p_j}_{W_j}$ for all $j$. So $\widetilde I_\beta(\vec f)$ is defined a.e.\ by (a). Again by (a) the family of all tuples $(\widetilde I_\beta(\vec f),f_1,\dots,f_m)$ with $f_j\in\mathbf X_j$ satisfies the assumption of Theorem \ref{thmF} for these $\vec p$, and this theorem gives the claim.
\end{proof}

\section*{Declarations}

\subsection*{Acknowledgments} Not applicable.

\subsection*{Research ethics} Not applicable.

\subsection*{Author contributions} This has been a joint collaboration in all senses.

\subsection*{Competing interests} The authors state no conflict of interest.

\subsection*{Research funding}
S. L. was supported by the ERC Synergy grant HALF 101224275.

\subsection*{Data availability}
Not applicable.

\subsection*{AI disclosure statement}
During the preparation of this article we were in constant exchange with Claude, an AI model of the company Anthropic, in its versions Fable 5.2, Opus 5.5 and Opus 5.6. The questions studied here are ours, and so is the choice of the results and of the form in which they appear. The arguments and the text took shape in this exchange. We supplied part of the references, and the model helped us to find further literature and to search for mistakes. Up to now we have verified a part of the arguments ourselves, but not every one of them. We are responsible for everything that is stated here.

\end{document}